\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[margin=1.02in]{geometry}
\usepackage{microtype}
\DeclareMicrotypeSet[expansion]{bodytext}{encoding=T1,size={10.95}}
\UseMicrotypeSet[expansion]{bodytext}
\usepackage{xcolor}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linktoc=all,linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink,pdfstartview=Fit}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns}
\setlist[itemize]{leftmargin=2em,itemsep=0.25em,topsep=0.35em}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\DeclareMathOperator{\diver}{div}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Op}{Op}
\DeclareMathOperator{\dist}{dist}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\HH}{\mathbb H}
\newcommand{\eps}{\varepsilon}
\newcommand{\av}[1]{\langle #1\rangle}
\title[Blowup for defocusing wave equations in three dimensions]{Finite-time Blowup for Energy-Supercritical Defocusing Nonlinear Wave Equations in Three Spatial Dimensions}
\author{Hyungjun Choi}
\thanks{Hyungjun Choi: Princeton University, \href{mailto:hyungjun.choi@princeton.edu}{\texttt{hyungjun.choi@princeton.edu}}}
\author{Hans Lindblad}
\thanks{Hans Lindblad: Johns Hopkins University, \href{mailto:lindblad@math.jhu.edu}{\texttt{lindblad@math.jhu.edu}}}
\date{}
\hypersetup{pdfauthor={Hyungjun Choi and Hans Lindblad},pdftitle={Finite-time Blowup for Energy-Supercritical Defocusing Nonlinear Wave Equations in Three Spatial Dimensions}}
\begin{document}
\raggedbottom
\begin{abstract}
For every sufficiently large odd integer~$p$ we construct smooth, compactly supported real initial data for which the solution of~$u_{tt}-\Delta u+u^p=0$ on~$\R^3$ becomes unbounded in finite time. We build the solution from a nonlinear oscillation whose frequency grows toward the vertex of a backward light cone. The frequency determines the amplitude, so at leading order blowup reduces to an equation for the phase alone. 

The level surfaces of the phase have to contract to the vertex and to cross the light cone. In three dimensions a self-similar phase which is smooth at the center cannot do this. To overcome this obstruction, we use a leading phase whose profile is quasiperiodic in self-similar time. Near the light cone the level surfaces of the phase carry small waves which travel in the angular directions. To first order these waves average out, but their nonlinear interaction has a mean effect on the surfaces, which allows them to cross the light cone. 

Once we have an approximate solution that blows up, we correct it by duality, requiring only that the correction decays toward the blowup time. The estimate for the adjoint linearized equation which this requires follows from the exponential growth of solutions in the instability intervals of Hill's equation, and from the geometry of the phase between them. The initial data of the correction are implicitly determined by the construction.
\end{abstract}
\maketitle
{\centering\footnotesize\emph{Note.} This article was produced using AI. See Section~\ref{sec:ai} for a detailed account of the procedure.\par}
\addtocontents{toc}{\protect\setlength{\protect\baselineskip}{15pt}}
\tableofcontents

\clearpage
\section{Introduction}\label{sec:intro}

Consider the defocusing equation for a single real function of time and the spatial variable $x\in \R^3$,
\begin{equation} \label{eq:nlw}
 u_{tt}-\Delta_x u+u^p=0,\qquad u(0,x)=u_0(x),\qquad u_t(0,x)=u_1(x)\,.
\end{equation}
We write~$\Box=\partial_t^2-\Delta_x$ for the d'Alembertian, so that the equation reads~$\Box u+u^p=0$.

The conserved energy is
\[ E[u](t)=\int_{\R^3}\left(\frac{1}{2}u_t^2+\frac{1}{2}|\nabla_x u|^2+\frac{1}{p+1}u^{p+1}\right)\,dx\,. \]
Write~$\alpha=\frac{2}{p-1}$. Replacing~$u(t,x)$ by~$\lambda^\alpha u(\lambda t,\lambda x)$ preserves the equation and multiplies the energy by~$\lambda^{2\alpha-1}$. At~$p=5$ each rescaled copy costs the same energy. For~$p>5$ this energy tends to zero as~$\lambda\to\infty$. We show that the equation can produce concentration for every large odd power.

\begin{theorem}\label{thm:main}
There is an integer~$p_0>5$ such that for every odd integer~$p\ge p_0$ there exist~$u_0,u_1\in C^\infty_c(\R^3;\R)$ for which the maximal forward smooth solution of~\eqref{eq:nlw} has finite lifespan $T_*>0$ and satisfies
\[ \limsup_{t\uparrow T_*}\|u(t,\cdot)\|_{L^\infty(\R^3)}=\infty\,. \]
\end{theorem}

The proof requires a large power and uses both angular variables. The threshold~$p_0$ results from finitely many successive choices, and we do not compute it. The starting point is the nonlinear geometric optics of Lebeau~\cite{LebeauOptics} and the imploding waves of Shao, Wei and Zhang~\cite{SWZC,SWZR}. The two main contributions concern the geometry of the leading phase and the construction of an exact solution around it. Section~\ref{sec:strategy} describes the whole proof, and Section~\ref{sec:comparison} compares it with previous approaches. Sections~\ref{sec:wkb} and~\ref{sec:angular-intro} explain the first contribution, and Section~\ref{sec:correction-intro} explains the second.

We place the prospective singularity at~$(0,0)$ and consider times~$t<0$. It suffices to solve the equation in a neighborhood of the cone~$|x|\le-t$ for~$-T_0\le t<0$, with unbounded values along a sequence tending to the vertex on the time axis. Indeed, cut off both Cauchy data at~$t=-T_0$ just outside the base of the cone. By finite propagation the solution with the new data agrees with the given one in the cone as long as it exists. Thus its lifespan is at most~$T_0$. Even if it loses regularity earlier elsewhere, the continuation criterion in Proposition~\ref{prop:cauchy} gives the asserted divergence. This explains why the construction must reach the entire boundary of the cone to prove growth at a single point.

\subsection{The global regularity problem}

Bourgain asked whether classical solutions of the defocusing supercritical wave and Schr\"odinger equations exist globally~\cite[p.~37]{Bourgain}. We recall how the scale criticality of the energy enters this equation.

\subsubsection*{The energy critical case}
The global-in-time regularity for the energy subcritical case was proved by J\"orgens~\cite{Jorgens}, Brenner and von Wahl~\cite{BW}, and Ginibre and Velo~\cite{GV1,GV2}. At the quintic power in three dimensions the additional issue is to exclude concentration of a positive amount of energy at the vertex of a light cone. Struwe~\cite{Struwe} proved global regularity for radial data and Grillakis~\cite{G90} treated general data. The higher-dimensional theory and the passage to data in the energy space were developed in~\cite{G92,Kapitanski,SS1,SS2}. For decay, spacetime bounds and further background see~\cite{BS,TaoCrit,Yang} and the books~\cite{SSbook,Sogge,Strauss}.

Several results extend this theory slightly past the criticality threshold. Tao~\cite{TaoLog} proved global regularity for a logarithmic enlargement of the quintic nonlinearity with radial data. Roy~\cite{Roy} treated a doubly logarithmic enlargement for general data. Colombo and Haffter~\cite{CH} allowed the power itself to exceed five by an amount depending on a bound for the initial data in a stronger norm. This dependence matters when both the power and the initial state are chosen in a construction.

For the defocusing Schr\"odinger equation the energy is scaling critical at the quintic power in three dimensions. Bourgain~\cite{BourgainNLS} proved global well-posedness and scattering for radial data by an induction on the energy, and Grillakis~\cite{GrillakisNLS} gave another proof. Colliander, Keel, Staffilani, Takaoka and Tao~\cite{CKSTT} removed the symmetry assumption. Ryckman and Visan~\cite{RV} treated the energy critical power in four dimensions and Visan~\cite{Visan} in five and higher dimensions. For the focusing equation with radial data, Kenig and Merle~\cite{KMNLS} introduced an approach by concentration compactness and rigidity, which also underlies the conditional results~\cite{KM,KV} below.

\subsubsection*{Scaling critical bounds}
At a fixed power~$p>5$ the norm preserved by scaling is
\[ \|(u,u_t)\|_{\dot H^{s_c}\times\dot H^{s_c-1}},\qquad s_c=\frac{3}{2}-\frac{2}{p-1}>1\,. \]
For the powers considered here, a uniform bound on this norm throughout the lifespan implies global existence and scattering. Kenig and Merle~\cite{KM} proved the radial result and Killip and Visan~\cite{KV} removed the symmetry assumption. Thus the solution of Theorem~\ref{thm:main} must also have unbounded critical norm. For stronger radial conclusions on the approach to the maximal time see Duyckaerts and Roy~\cite{DR} and Duyckaerts and Yang~\cite{DY}. Higher-dimensional conditional results include~\cite{Bulut,Bulut5,KVR}. The numerical experiments of Murphy and Zhang~\cite{MZ} track the critical norm for several families of radial data.

For small, sufficiently localized data, dispersion makes the nonlinear term integrable in time at high powers. Klainerman's work on global existence and decay~\cite{Klainerman,KlainermanDecay} shows how to exploit this mechanism by combining energy estimates with pointwise decay. In particular, commuting the wave operator with the generators of Lorentz transformations gives control of derivatives tangent to hyperboloids. Lindblad and Sogge~\cite{LSreg,LS} studied the regularity and lifespan of solutions of semilinear wave equations. Their spacetime estimates relate the smoothness required for local existence and small-data scattering to the power of the nonlinearity.

The class of global solutions also includes large data. Krieger and Schlag~\cite{KS} constructed smooth global forward solutions of the radial septic equation with infinite critical norm. Beceanu and Soffer~\cite{BeS} treated large outgoing radial data. D'Ancona~\cite{DA} studied perturbations of large radial data in the exterior of a ball, where the origin is excluded. Global weak existence in the energy class~\cite{Strauss} and probabilistic weak existence at lower regularity~\cite{Latocca} concern a different continuation question.

\subsubsection*{Instability and ill-posedness}
Lebeau~\cite{LebeauOptics} used nonlinear geometric optics to show that uniform continuity of the solution map on bounded sets can fail in the supercritical energy space. In a subsequent paper~\cite{Lebeau} he constructed data of Sobolev regularity~$1<s<s_c$ for which every weak solution loses regularity at arbitrarily small positive times. See also~\cite{CCT,IMM}. The distinction between instability and blowup is important here. Two nearby data can produce waves that rapidly drift out of phase while each amplitude stays bounded. To prove Theorem~\ref{thm:main} we must make the amplitude of a single wave grow without bound from smooth data.

\subsection{Blowup for defocusing equations}

\subsubsection*{Self-similar singularities of related equations}
Many known singularities of geometric wave equations are self-similar. Bizo\'n proved the existence of a countable family of smooth self-similar equivariant wave maps from~$\R^{1+3}$ to the three-sphere~\cite{Bizon00} and of an analogous family for the spherically symmetric Yang--Mills equations in five space dimensions~\cite{Bizon02}. The first member of each family is explicit. Donninger~\cite{Donninger11,Donninger14} proved that it is nonlinearly stable under equivariant perturbations, assuming a spectral property which was verified later, see the survey~\cite{Donninger24}. Bizo\'n and Biernat~\cite{BiernatBizon15} found explicit self-similar solutions of both equations in higher dimensions.

In general relativity Christodoulou~\cite{Christodoulou} constructed naked singularities for the spherically symmetric Einstein-scalar field system from a self-similar ansatz. Rodnianski and Shlapentokh-Rothman~\cite{RSR} constructed asymptotically self-similar solutions of the Einstein vacuum equations in a region outside an incoming null cone. A singularity can also repeat itself only at a discrete sequence of scales. The numerical experiments of Choptuik~\cite{Choptuik} on the Einstein-scalar field system led to this picture of discrete self-similarity at the threshold of black hole formation. For the same system Cicortas and Kehle~\cite{CicortasKehle} constructed solutions with discretely self-similar profiles in the region outside the past light cone of the singularity. For an equation of wave maps type Glogi\'c, Hilditch and Wallauch~\cite{GHW} proved existence and, up to finitely many directions, stability of discretely self-similar blowup.

For incompressible Euler, Elgindi~\cite{Elgindi} constructed a self-similar singularity with velocity of class~$C^{1,\alpha}$ for a small positive H\"older exponent~$\alpha$. We discuss in Section \ref{sec:multiscale} the recently flourishing multiscale construction proofs of singularity formation for incompressible fluid models.

\subsubsection*{Systems and complex waves}
Tao~\cite{Tao} constructed finite-time blowup in three dimensions for a defocusing wave system with a suitably chosen potential. The construction prescribes a stress-energy tensor and realizes it using the freedom afforded by many components. See also~\cite{TaoNLS} for a forced Schr\"odinger system. For the scalar equation~\eqref{eq:nlw}, all the components of the stress-energy tensor have to come from the same real function. There is also a restriction on the simplest possible profile. The monotonicity argument of~\cite[Proposition 2.2]{Tao} excludes a nonzero continuously self-similar solution~$(-t)^{-\alpha}U(\frac{x}{-t})$ smooth up to the light cone in three dimensions.

For dispersive equations, a particularly useful connection is with the implosion of a compressible fluid. Merle, Rapha\"el, Rodnianski and Szeftel~\cite{MRRS1,MRRS2,MRRS} related blowup of the defocusing nonlinear Schr\"odinger equation to smooth imploding solutions of compressible Euler. See~\cite{BCG,CGSS,CGSSNLS} for further constructions of imploding profiles and nonradial solutions. Buck, Carballeira, G\'omez-Serrano and Shi~\cite{BCGS} constructed profiles directly for the Schr\"odinger equation in dimensions three, four and five.

For the complex wave equation with nonlinearity~$|u|^{p-1}u$, Shao, Wei and Zhang~\cite{SWZE,SWZC} identified the corresponding fluid as a relativistic one. Writing~$u=Ae^{i\theta}$ separates an exact conservation law from an equation in which one first neglects~$\Box A$. Their construction gives blowup for odd~$p\ge29$ in dimension four and odd~$p\ge17$ in dimensions at least five. Buckmaster and Chen~\cite{BC} constructed higher imploding profiles and reached the septic power in dimension four. Taking the real part gives a nonlinear term~$A^p\cos\theta$, whereas the equation for a real field requires~$A^p\cos^p\theta$. The discrepancy is already of leading order.

\subsubsection*{Real waves}
Cadiot, Ionescu and Palasek~\cite{CIP} first constructed a real quintic solution in ten dimensions. Its rescaled profile is periodic in~$-\log(-t)$ and analytic across the light cone. Their computer-assisted proof solves for the full profile by a Newton--Kantorovich argument in Fourier and Chebyshev coefficients. The expanded paper treats the cubic equation for~$d\ge9$, the quintic for~$d\ge7$ and the septic for~$d\ge6$.

In their work on the complex equation, Shao, Wei and Zhang~\cite{SWZC} already proposed replacing the exponential by the periodic solution of a nonlinear oscillator for a real field. They carried this out in~\cite{SWZR}, proving blowup in every dimension~$d\ge4$ for all sufficiently large odd powers, with a common threshold. The construction is radial in dimensions four and five. Constant extension in the additional variables and finite propagation give the higher-dimensional result.

Their radial self-similar relativistic Euler profile requires a homogeneity parameter~$\beta$ satisfying~\cite[Remark 1.3 and Lemma A.3]{SWZR}
\[ d-1>\beta\left(1+2\alpha+\sqrt{1+2\alpha}\right),\qquad \beta>1\,. \]
In three dimensions the left side equals two and the right side exceeds two for every finite~$p$. Increasing~$p$ makes the discrepancy small as~$\beta$ approaches one, but preserves its sign. We retain the real oscillator and allow the geometry of the compression to change from scale to scale.

\subsection{Related multiscale constructions}\label{sec:multiscale}

Two aspects of the proof have precedents in recent developments in mathematical fluid dynamics. One is the use of interactions between waves to change a mean flow, familiar also from nonlinear geometric optics~\cite{JMR}. The other is the choice of data for an unstable evolution, which we discuss in Section~\ref{sec:comparison}.

\subsubsection*{Amplification across scales}
Tao~\cite{TaoNS} realized a transfer of energy to finer scales in an averaged Navier--Stokes equation. For axisymmetric incompressible Euler without swirl, C\'ordoba, Mart\'inez-Zoroa and Zheng~\cite{CMZE} found an amplification mechanism for the vorticity placed across infinitely many different scales.

This amplification idea recently led to rapid development in the study of singularity formation for incompressible fluid models. C\'ordoba and Mart\'inez-Zoroa used localized layers to prove blowup for forced two-dimensional Boussinesq~\cite{CLM}, forced three-dimensional Euler~\cite{CM}, and forced hypodissipative Navier--Stokes~\cite{CMZ}. The unforced Euler constructions~\cite{ABC,OAE} add localized oscillations to smooth approximate or exact solutions and correct the error at each step. The forced Navier--Stokes construction~\cite{OANS} uses convex-integration arguments that utilize an oscillatory stress to correct a well-prepared background flow. Multiscale constructions have also been used to construct blowup for other unforced incompressible fluid equations, including the incompressible porous media equation~\cite{DaiIPM,ZhengIPM}, the inviscid surface quasi-geostrophic equation~\cite{Silvestre}, the axisymmetric Euler equations with swirl~\cite{SWZEuler}, and the three-dimensional Euler equations with unbounded velocity~\cite{BangC}.

\subsubsection*{Nonuniqueness}
For the unforced two-dimensional Euler equation, two families of multiscale constructions transmit a disturbance from arbitrarily small scales to a fixed observable scale. Choi~\cite{Choi} and Hou, Qin, Song and Zhang~\cite{HQSZE} couple quadrupole configurations over infinitely many scales. A change in the relative positions of the vortices at a smaller scale produces a strain that changes the motion of the next larger configuration. In the constructions of Coiculescu~\cite{Coic} and the preprint~\cite{HexEuler}, the vortices are arranged in concentric rings. An unstable angular mode on one ring excites a mode on a larger ring.

For Navier--Stokes, Coiculescu and Palasek~\cite{CP} construct two distinct solutions, smooth for positive times, from the same critical initial data. Cheskidov, Dai and Palasek~\cite{CDP} construct an inverse energy cascade from arbitrarily high frequencies. Hou, Qin, Song and Zhang~\cite{HQSZN} use the stress generated by an unstable perturbation of a viscous swirl to excite a larger swirl. Buckmaster, Coiculescu and Li~\cite{BCL} also prove nonuniqueness of Leray--Hopf solutions without forcing, using a discretely self-similar background built from thin vortex rings.

\subsection{Strategy of the proof}\label{sec:strategy}
We first describe the whole proof without estimates. The results named here are stated in Section~\ref{sec:results}, which also deduces Theorem~\ref{thm:main} from them.

\subsubsection*{Reduction to a phase equation}
Let~$P$ be the solution of~$P''+P^p=0$ with positive maximum at zero and least period~$2\pi$. We look for a solution close to~$AP(\theta)$ with a rapidly increasing phase~$\theta(t,x)$ and a slowly varying amplitude~$A$. The nonlinear oscillator ties the amplitude to the frequency. At leading order the wave equation gives
\[ A=\big(\theta_t^2-|\nabla_x\theta|^2\big)^{\frac{1}{p-1}} \]
and a conservation law for~$\theta$ alone, the phase equation. Blowup thus becomes a question about the surfaces on which~$\theta$ is constant. They have to contract to the origin. By finite propagation we also need them in the whole backward light cone~$|x|\le-t$ including its boundary. We label these phase surfaces by a slow time~$\tau$ which differs from~$-\log(-t)$ by a bounded function, and take
\[ \frac{d\theta}{d\tau}=\frac{1}{h},\qquad h=h_0e^{-\delta\tau}\,, \]
with small constants~$h_0,\delta>0$. Then the amplitude has size~$(-t)^{-\alpha(1+\delta)}$. The small parameter in all expansions of the wave is~$h$, which tends to zero at the vertex.

\subsubsection*{The phase}
We call a phase stationary if~$\tau+\log(-t)$ depends only on~$\frac{x}{-t}$. No stationary solution of the phase equation which is smooth at the center extends to the boundary of the cone, whether it is radial or depends on the angle. We add waves which travel over the spheres~$|x|=\mathrm{const.}$ near the cone. The period of each of them in the slow time is of order~$\eps$, with~$\frac{1}{\eps}$ comparable to~$\log p$. The single waves are small, but the cubic interaction of many triples changes the sign of a coefficient of size~$\eps^2$, and this sign decides whether we can solve the phase equation in the outward direction. We then leave the radial solution in a thin layer and continue the phase across the light cone. Theorem~\ref{prop:phase-geometry} gives exact solutions of the phase equation with bounds for their derivatives.

\subsubsection*{The approximate wave}
The function~$AP(\theta)$ solves the wave equation up to the term~$(\Box A)P$. We remove this error and finitely many subsequent ones, which are of higher order in~$h$. Each step changes the waveform and moves the phase surfaces by a power of~$h$. The displacement solves the linearized phase equation, which we invert in Theorem~\ref{prop:line}. Proposition~\ref{prop:approx-wave} gives an approximate wave~$u_{\rm app}$ with an error of order~$h^{199}$ in the normalization~\eqref{eq:residual}.

\subsubsection*{The adjoint of the linearized operator}
Even this error can become large over infinitely many oscillations, since the linearized wave equation has rapidly growing solutions. We do not follow the error from given initial data. We solve the linearized equation by duality, and the initial data of the correction result from the construction. For this we must bound compactly supported functions by their image under the adjoint of the linearized operator. At a fixed spatial frequency~$k$ the main part of this operator is Hill's operator, an ordinary differential operator with a periodic potential. The frequencies at which its solutions grow exponentially form the instability intervals. There the bound follows from the growth itself, since a compactly supported function has to return to zero. Theorem~\ref{prop:gaps} gives such intervals about~$k_j\to\infty$ with~$\frac{k_{j+1}}{k_j}$ bounded independently of~$p$. Between the intervals we use the geometry of the phase. If the bound failed, a finite nonzero measure on positions and frequencies would be transported along certain trajectories. The angular waves are placed so that each of these trajectories moves, toward one of its ends, in one direction of time on average, and this excludes the measure. The result is Theorem~\ref{prop:scalar}.

\subsubsection*{The exact solution}
A bound in~$L^2$ gives neither smoothness of the correction nor control of its powers. We therefore require faster decay in time at higher spatial frequencies and construct one right inverse of the linearized operator which serves at every order of differentiation (Theorem~\ref{prop:regular}). A contraction then gives an exact smooth solution near the cone for all~$t<0$ sufficiently close to zero (Proposition~\ref{prop:near-cone}). It is unbounded on the time axis, and we cut off its data as described at the beginning.

\subsubsection*{Where the large $p$ hypotheses enter}
For large~$p$ the phase equation near the cone is close to a simpler equation, in which we can compute the interaction of the waves, and the potential in Hill's equation is close to an explicit one. The constants which describe the geometry of the phase are chosen before~$p$, see Table~\ref{tab:constants}. The spheres in~$\R^3$ have two angular variables, and the construction uses both. For our choice of the frequencies the cubic mean of three waves vanishes if their wave vectors are parallel.

\subsubsection*{Organization of the paper}
Section~\ref{sec:results} contains the main results, the order of all constants and the proof of Theorem~\ref{thm:main}. Sections~\ref{sec:waves} to~\ref{sec:phase-wave} construct the phase and the approximate wave. Section~\ref{sec:waves} studies the radial solution and the angular waves and determines the sign mentioned above, Section~\ref{sec:transition} treats the transition layer and the continuation across the light cone, and Section~\ref{sec:interior} inverts the linearized phase equation inside the cone. Section~\ref{sec:phase-wave} combines these results and proves Theorems~\ref{prop:phase-geometry} and~\ref{prop:line} and Proposition~\ref{prop:approx-wave}. Section~\ref{sec:trajectories} studies the trajectories and shows that they transport no finite measure. Section~\ref{sec:transport} constructs the measure, derives its transport equation and proves Theorem~\ref{prop:scalar}. Section~\ref{sec:inverse-solution} proves Theorem~\ref{prop:regular} and Proposition~\ref{prop:near-cone}. Appendix~\ref{sec:hill} proves Theorem~\ref{prop:gaps} and can be read independently. Appendix~\ref{app:tools} collects tools from Fourier analysis, symmetric systems and the heat equation on the sphere. Appendix~\ref{sec:notation} lists frequently used notation.

Sections~\ref{sec:trajectories} to~\ref{sec:inverse-solution} use the construction of the phase only through the statements of Section~\ref{sec:results}, the formulas for the phase equation and its radial solution in Section~\ref{sec:waves}, and Corollary~\ref{cor:wave-coefficients}. On a first reading one can skip Section~\ref{sec:inward}, which continues the angular waves toward the center, Section~\ref{sec:interior} after its first subsection, and the proofs in Appendices~\ref{sec:hill} and~\ref{app:tools}.

\subsection{Comparison with previous approaches}\label{sec:comparison}
The constructions of blowup for defocusing supercritical wave equations mentioned above differ in what repeats itself at smaller scales, and in how they pass from an approximate to an exact solution.

\subsubsection*{Self-similar phases}
In the constructions of Shao, Wei and Zhang~\cite{SWZC,SWZR} and of Buckmaster and Chen~\cite{BC} the leading phase is continuously self-similar,
\[ \theta=(-t)^{1-\beta}\,\Phi\left(\frac{x}{-t}\right),\qquad \beta>1\,, \]
and the leading amplitude is~$(-t)^{-\alpha\beta}$ times a function of~$\frac{x}{-t}$. Both come from a smooth radial solution of the relativistic Euler equations, in the same way as a solution of the compressible Euler equations is used for the Schr\"odinger equation in~\cite{MRRS}. The wave itself is not self-similar, because its frequency grows faster than~$\frac{1}{|t|}$. In three dimensions no solution of the phase equation which has this form and is smooth at the center extends to the light cone. For radial phases see~\cite[Remark 1.3]{SWZR}. Section~\ref{sec:phase} shows that dependence on the angle does not help.

\subsubsection*{Discretely self-similar solutions}
Cadiot, Ionescu and Palasek~\cite{CIP} solve for the whole wave. In the light cone their solution has the form
\[ u=(-t)^{-\alpha}\,U\left(-\log(-t),\frac{x}{-t}\right)\,, \]
where~$U$ is periodic in the first variable. The solutions of systems by Tao~\cite{Tao} have this form as well. The amplitude grows at the rate given by the scaling of the equation, and each period contains the same finite number of oscillations.

Our phase combines properties of both approaches. The self-similar phases above are stationary in the sense of Section~\ref{sec:strategy}, with~$\beta=1+\delta$. Ours is not. Since the angular waves travel, at fixed~$\frac{x}{-t}$ the function~$\tau+\log(-t)$ is quasiperiodic in~$\tau$ with two incommensurable frequencies. Since the derivative of~$-\log(-t)$ in~$\tau$ is positive, the change from~$\tau$ to the self-similar time~$-\log(-t)$ is induced by a diffeomorphism of the two-dimensional torus, and~$\tau+\log(-t)$ is also quasiperiodic in~$-\log(-t)$ with the same frequencies. Thus~$\theta=(-t)^{-\delta}\,\Phi\big({-\log(-t)},\frac{x}{-t}\big)$, where~$\Phi$ is quasiperiodic in the first variable. For~$\delta=0$ the function~$AP(\theta)$ would be~$(-t)^{-\alpha}$ times a bounded function of~$\frac{x}{-t}$ and~$\tau$, quasiperiodic in~$\tau$, which is the analog of a discretely self-similar wave. We take~$\delta>0$. Then the frequency and the amplitude grow faster than the scaling predicts, as in~\cite{SWZC,SWZR}, and the error of the expansion, relative to~$A$, tends to zero at the vertex. So we need a solution of the phase equation only, not a profile for the full equation. But this phase has to change from scale to scale and to be regular up to the light cone.

\subsubsection*{The correction and its initial data}
For complex waves the exact solution is obtained in~\cite{SWZC} by solving backward from times close to the singularity, and for real waves in~\cite{SWZR} by solving forward, where the component of the data in a finite-dimensional space of unstable directions is chosen such that the correction decays.

Our way to an exact solution is inspired by the strategy of Alp\"oge, Buckmaster and Coiculescu~\cite{ABC} for the Euler equations, see also~\cite{OAE}. At each step of their construction a localized wave of high frequency and an expansion of WKB type give a function which solves the equation with a small additional force. Such errors arise when waves are localized and transported by the preceding flow. The part of the force which does not oscillate is then removed by a correction. To first order this mean correction does not displace the particles at either endpoint of the time interval. An upper bound on the pressure Hessian, modified by the derivative of the residual for an approximate flow, makes the second variation of the action coercive in particle coordinates. The initial velocity of the correction is not prescribed but selected by the endpoint condition, so that the growing modes of the linearized flow are not excited. The force tends to zero in the limit of infinitely many steps.

We proceed in the same order, but one step suffices, and we also use a completely different approach for the correction. The approximate wave~$u_{\rm app}$ is already unbounded at the vertex and solves~\eqref{eq:nlw} up to a force which is smaller than~$A^p$, the size of the nonlinear term, by a high power of~$h$. One correction removes this force completely, and its initial data result from the construction. The inequality behind this step has to be a different one, since the analogous quadratic action functional for the wave equation is indefinite. On a compactly supported real variation~$v$ it equals
\[ \iint \left(v_t^2-|\nabla_x v|^2-pu^{p-1}v^2\right)\,dx\,dt\,. \]
Modulating a fixed bump at high temporal or high spatial frequency gives opposite signs on arbitrarily short time intervals. We retain the freedom to select the initial state and obtain the necessary bounds from the geometry of the phase and the periodic linearized equation.

\subsubsection*{Angular waves and the adjoint estimate}
We mention two of the new ideas which differ from previous approaches. One is to use a phase which is neither self-similar nor discretely self-similar. Small angular waves travel over the phase surfaces near the light cone. The cubic interaction of~$N^2$ triples, formed by only~$4N-1$ waves with a large number~$N$, changes the sign which decides whether we can solve the phase equation outward. This opens a passage from the radial solution, which does not reach the light cone, to a second solution which crosses it. This is what allows us to treat three space dimensions. The constructions for a single equation described above are in dimension four or higher.

Quasiperiodicity has two benefits. The waves travel in different angular directions. If their temporal frequencies were commensurable, as for a discretely self-similar phase, some products of waves would oscillate in the angle but not in time. Our temporal frequencies are integer combinations of~$1$ and~$\sqrt2$, up to a common factor, and every product which oscillates in the angle also oscillates in time. Integration in time then removes the oscillating terms, and only the mean effect described above remains. The second benefit is that the phase is a function on a torus times a ball. Its bounds are therefore uniform at all scales up to the vertex, as for a self-similar phase.

The other concerns the passage to an exact solution, where an inequality for the adjoint takes the place of coercivity. Lebeau~\cite{LebeauOptics} used the instability of the oscillator to separate two evolutions. Here we use it to bound functions with compact support in time. Such a function cannot follow the exponential growth in an instability interval, and therefore the growth bounds it by its image under the adjoint operator. A solution of the linearized equation follows by duality, and no unstable direction has to be removed by a choice of parameters. Between the instability intervals the bound comes from the phase, because each trajectory along which a measure could be transported runs, toward one of its ends, in one direction of time on average. This needs regions of each sphere without waves. The same deformation of the phase thus serves both steps.

\subsection{The phase and the obstruction to radial compression}\label{sec:wkb}
In this subsection and the next two we explain the main steps by calculations in which smaller terms are neglected without an estimate. We begin with the calculation common to~\cite{LebeauOptics,SWZR} and the present proof, in which the nonlinearity is as large as the terms where both derivatives fall on the fast variable. For functions of spacetime write~$[f,g]=f_tg_t-\nabla_x f\cdot\nabla_x g$. For a positive amplitude~$A$ and a phase~$\theta$, the chain rule and~$P''=-P^p$ give
\[ \Box(AP(\theta))+(AP(\theta))^p=(\Box A)P+\big(2[A,\theta]+A\Box\theta\big)P'+A\big(A^{p-1}-[\theta,\theta]\big)P^p\,. \]
Choose~$\theta_t>|\nabla_x\theta|$. The last two coefficients vanish if
\begin{equation} \label{eq:intro-phase}
 A=[\theta,\theta]^{\frac{\alpha}{2}},\qquad \partial_t\big([\theta,\theta]^\alpha\theta_t\big)-\diver_x\big([\theta,\theta]^\alpha\nabla_x\theta\big)=0\,.
\end{equation}
Indeed, the divergence is~$A$ times the coefficient of~$P'$. The second equation is the phase equation, which takes the form~$\mathcal B_\delta(\psi)=0$ in Section~\ref{sec:results}. The density~$[\theta,\theta]^\alpha\theta_t$ is transported with velocity~$-\frac{\nabla_x\theta}{\theta_t}$. At a point where the spatial phase gradient vanishes, it equals~$\theta_t^\ell$ with~$\ell=1+2\alpha$. Compression can therefore increase the frequency and with it the amplitude.

The conserved quantity is the wave action of Whitham~\cite{Whitham}. In Lebeau's formulation~\cite[(3.17)--(3.18)]{LebeauOptics} the factor multiplying the derivatives of the phase is the integral of the squared derivative of the periodic profile, up to normalization. Here the profile is~$AP$, and this factor is~$A^2$ times a constant, which cancels. In the complex problem of Shao, Wei and Zhang~\cite{SWZC}, taking the imaginary part after division by the phase factor gives this law exactly. In their real problem~\cite[(2.2)--(2.4)]{SWZR}, as here, the two equations above cancel the coefficients of~$P^p$ and~$P'$, leaving~$(\Box A)P$.

\subsubsection*{An increasing frequency}
We choose the slow time~$\tau$ such that~$\tau+\log(-t)$ is bounded and~$m=\sqrt{[\tau,\tau]}$ is comparable to~$\frac{1}{|t|}$. Since~$\theta=\frac{1}{\delta h}$, the number of oscillations per unit of~$\tau$ grows like~$(-t)^{-\delta}$, and the amplitude~$A=(\frac{m}{h})^\alpha$ grows like~$(-t)^{-\alpha(1+\delta)}$. The energy density of~$AP(\theta)$ is~$O((-t)^{-2(1+\alpha)(1+\delta)})$, and the energy in a ball of radius~$-t$ is~$O((-t)^{3-2(1+\alpha)(1+\delta)})$. The exponent is positive for sufficiently small~$\delta>0$ precisely because~$\alpha<\frac{1}{2}$, that is, $p>5$. So the energy does not exclude this growth. The question is whether the compression can persist out to~$|x|=-t$.

Lebeau~\cite[Theorem 4 and Sections 2--5]{LebeauOptics} rescales radial data near a singular point of the initial trace. On shrinking annuli he constructs two evolutions whose initial data have the same asymptotic expansion there and whose oscillations separate at times tending to zero. Our small parameter~$h$ tends to zero along a single evolution starting from smooth data, and we need the phase in the whole cone at every sufficiently late time. The blowup construction of Shao, Wei and Zhang~\cite{SWZR} already achieves this in dimensions four and five. Write the phase surfaces as graphs,
\[ -\log(-t)=\tau+\psi\left(\tau,\frac{x}{-t}\right),\qquad \theta=\frac{(-t)^{-\delta}}{\delta h_0}\exp\left(-\delta\psi\left(\tau,\frac{x}{-t}\right)\right)\,. \]
The phase is stationary if~$\psi$ does not depend on~$\tau$. We allow~$\psi$ to depend on the direction and to oscillate in~$\tau$. This deformation is fixed while~$h$ tends to zero. A displacement of order~$h$ in~$\tau$ already changes~$\theta$ by order one. The deformation therefore has to enter the phase before we expand in~$h$ and cannot be treated as an additive error in the wave~$AP(\theta)$.

\subsubsection*{Stationary phase surfaces do not cross the cone}
Let~$\delta=0$, so that~$\frac{d\theta}{d\tau}=\frac{1}{h_0}$. Inside the light cone we use the hyperbolic radius~$\rho$ with~$\frac{|x|}{-t}=\tanh\rho$ and write the phase surfaces as
\[ -\log\sqrt{t^2-|x|^2}=\tau+g\,. \]
If~$g$ does not depend on~$\tau$, the phase equation in~\eqref{eq:intro-phase} becomes an equation on hyperbolic space,
\begin{equation} \label{eq:intro-stationary}
 \Delta g+\alpha\nabla g\cdot\nabla\log(1-|\nabla g|^2)=2(1-\alpha)\,.
\end{equation}
For a radial function~$g(\rho)$ and~$v=g'$ it reads
\[ \frac{1-\ell v^2}{1-v^2}\,v'=2(1-\alpha)-2v\coth\rho,\qquad v(0)=0\,. \]
The coefficient on the left is positive up to~$v=1-\alpha$, since~$1-\ell(1-\alpha)^2=\alpha^2(3-2\alpha)>0$. At this value the right side is negative. Hence the solution from the center stays below~$1-\alpha$, and~$g(\rho)-\rho\le g(0)-\alpha\rho$. Since~$\tau=-\log(|x|-t)-(g-\rho)$, the slow time tends to infinity as we approach the boundary of the cone away from its vertex. No phase surface reaches this boundary, and~$\theta$ and~$A$ are unbounded there. Figure~\ref{fig:cone} compares these surfaces with the ones that we construct.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  >={Stealth[length=4.5pt]},
  surface/.style={line width=0.85pt,line join=round},
  radial/.style={line width=0.45pt,black!60},
  outside/.style={black!11},
  every node/.style={font=\small}]
\begin{scope}
  \fill[outside] (0,0)--(4.45,-4.45)--(5.05,-4.45)--(5.05,0)--cycle;
  \draw[->] (0,-4.45)--(0,0.45) node[left] {$t$};
  \draw[->] (0,0)--(5.4,0) node[above=1pt] {$|x|$};
  \node[left] at (0,-2.85) {$\tau$};
  \node[left] at (0,-1.048) {$\tau+1$};
  \node[left] at (0,-0.386) {$\tau+2$};
  \node at (3.95,-1.9) {$|x|>-t$};
\draw[surface] plot coordinates {(0.000,-2.850)(0.254,-2.856)(0.506,-2.875)(0.758,-2.906)(1.008,-2.949)
(1.255,-3.003)(1.511,-3.072)(1.763,-3.152)(2.011,-3.243)(2.266,-3.348)(2.515,-3.462)(2.770,-3.591)
(3.030,-3.735)(3.293,-3.893)(3.550,-4.058)(3.821,-4.244)(4.095,-4.445)
};
\draw[surface] plot coordinates {(0.000,-1.048)(0.191,-1.058)(0.380,-1.087)(0.569,-1.134)(0.757,-1.200)
(0.950,-1.286)(1.142,-1.390)(1.339,-1.515)(1.542,-1.662)(1.724,-1.807)(1.917,-1.973)(2.138,-2.173)
(2.394,-2.415)(3.092,-3.098)(4.449,-4.450)};
\draw[surface] plot coordinates {(0.000,-0.386)(0.089,-0.391)
(0.180,-0.409)(0.269,-0.438)(0.360,-0.478)(0.451,-0.530)(0.545,-0.595)(0.644,-0.673)(0.757,-0.772)
(0.962,-0.967)(1.315,-1.316)(4.449,-4.449)};
\end{scope}
\begin{scope}[xshift=8.0cm]
  \fill[outside] (0,0)--(4.45,-4.45)--(5.05,-4.45)--(5.05,0)--cycle;
  \draw[->] (0,-4.45)--(0,0.45) node[left] {$t$};
  \draw[->] (0,0)--(5.4,0) node[above=1pt] {$|x|$};
  \node[left] at (0,-2.85) {$\tau$};
  \node[left] at (0,-1.048) {$\tau+1$};
  \node[left] at (0,-0.386) {$\tau+2$};
  \node at (3.95,-1.9) {$|x|>-t$};
\draw[radial] plot coordinates {(2.162,-3.304)(2.403,-3.409)(2.638,-3.523)(2.879,-3.650)(3.115,-3.785)
(3.355,-3.932)(3.600,-4.092)(3.850,-4.266)(4.095,-4.445)};
\draw[surface] plot coordinates {(0.000,-2.850)
(0.179,-2.853)(0.354,-2.862)(0.531,-2.877)(0.707,-2.899)(1.022,-2.952)(1.204,-2.990)(1.434,-3.048)
(1.617,-3.109)(1.761,-3.141)(1.812,-3.164)(1.926,-3.228)(1.972,-3.247)(2.013,-3.251)(2.074,-3.237)
(2.109,-3.243)(2.161,-3.275)(2.317,-3.391)(2.381,-3.429)(2.409,-3.440)(2.436,-3.444)(2.458,-3.439)
(2.515,-3.414)(2.540,-3.414)(2.567,-3.421)(2.639,-3.456)(2.841,-3.580)(2.917,-3.615)(2.973,-3.622)
(3.053,-3.595)(3.107,-3.597)(3.185,-3.625)(3.426,-3.749)(3.525,-3.787)(3.592,-3.795)(3.693,-3.767)
(3.757,-3.768)(3.857,-3.799)(4.110,-3.908)(4.213,-3.944)(4.260,-3.955)(4.306,-3.959)(4.345,-3.955)
(4.382,-3.944)};
\draw[radial] plot coordinates {(0.795,-1.215)(0.925,-1.274)(1.059,-1.343)(1.196,-1.423)
(1.332,-1.510)(1.471,-1.609)(1.612,-1.717)(1.924,-1.979)(2.257,-2.284)(2.698,-2.710)(4.449,-4.450)
};
\draw[surface] plot coordinates {(0.000,-1.048)(0.123,-1.052)(0.246,-1.064)(0.358,-1.082)(0.496,-1.113)
(0.610,-1.144)(0.680,-1.175)(0.734,-1.181)(0.831,-1.244)(0.845,-1.245)(0.869,-1.234)(0.887,-1.237)
(1.010,-1.309)(1.030,-1.311)(1.060,-1.301)(1.084,-1.305)(1.222,-1.373)(1.244,-1.376)(1.282,-1.366)
(1.308,-1.368)(1.441,-1.425)(1.482,-1.437)(1.505,-1.437)(1.551,-1.426)(1.591,-1.432)
};
\draw[radial] plot coordinates {(0.293,-0.447)(0.423,-0.513)(0.559,-0.605)(0.707,-0.727)(0.897,-0.905)
(1.488,-1.489)(4.449,-4.449)};
\draw[surface] plot coordinates {(0.000,-0.386)(0.088,-0.391)(0.177,-0.408)
(0.258,-0.431)(0.293,-0.452)(0.310,-0.449)(0.355,-0.476)(0.381,-0.474)(0.429,-0.499)(0.458,-0.497)
(0.517,-0.522)(0.552,-0.520)(0.594,-0.535)};
\end{scope}
\end{tikzpicture}
\caption{Phase surfaces near the vertex of the backward light cone. The shaded region is the exterior~$|x|>-t$. Left: three surfaces~$\tau=\mathrm{const.}$ of the radial solution, computed for~$p=7$ and labeled by the value of~$\tau$. They approach the boundary~$|x|=-t$ and never meet it. Right (schematic): the surfaces of Theorem~\ref{prop:phase-geometry} in a fixed direction~$\frac{x}{|x|}$. Near the cone they leave the radial solution (thin lines), carry the angular waves and cross the boundary. We need them only up to a small distance outside the cone. The waves and the distances from the cone are enlarged.}\label{fig:cone}
\end{figure}

A stationary deformation in the angular variables meets the same obstruction. Let~$g$ solve~\eqref{eq:intro-stationary} and be smooth at the center, with~$g-\rho$ bounded, as is necessary for surfaces that cross the cone. Since~$\ell>1$, the function~$g-\frac{\rho}{\sqrt\ell}$ has a minimum, and it does not lie at the center. At the minimum~$\nabla g=\frac{1}{\sqrt\ell}\partial_\rho$, the second radial derivatives in~\eqref{eq:intro-stationary} cancel, and the left side is at least~$\frac{2\coth\rho}{\sqrt\ell}>2(1-\alpha)$. This is a contradiction. Section~\ref{sec:phase} gives the details and includes~$\delta>0$. We therefore let the angular waves travel.

\subsubsection*{Two solutions near the cone}
Near the cone we use~\eqref{eq:graph}, written here with~$-t$ in place of~$t$,
\[ \kappa=\frac{-t-|x|}{\alpha L(|x|-t)},\qquad -\log(|x|-t)=\tau+\alpha G,\qquad R=2G_\kappa\,. \]
Here~$L>0$ is small, and~$\kappa$ decreases outward and vanishes on the cone. For large~$p$ the leading part of the phase equation with~$\delta=0$ is
\begin{equation} \label{eq:intro-model}
 R_\tau+\left(\kappa-\frac{1}{R}\right)R_\kappa+\frac{1}{2}\Delta_\omega G+2L=0\,,
\end{equation}
where the angular variable~$\omega$ belongs to a sphere of large radius (Section~\ref{sec:waves}). For a stationary radial solution and~$L=0$ one of the two factors in~$(\kappa-\frac{1}{R})R_\kappa$ must vanish. This gives the solution~$R=\frac{1}{\kappa}$ and the constant solutions. The radial solution from the center follows~$R=\frac{1}{\kappa}$ and is singular on the cone. The constant~$R=1$ has a regular continuation across~$\kappa=0$. The two meet at~$\kappa=1$ with different slopes. We have to pass from the first to the second (Figure~\ref{fig:branches}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  >={Stealth[length=4.5pt]},
  solution/.style={line width=0.95pt,line join=round},
  branch/.style={line width=0.5pt,dash pattern=on 3.5pt off 2pt},
  tick/.style={line width=0.4pt},
  every node/.style={font=\small}]
\begin{scope}
  \fill[black!13] (6.3625,0) rectangle (6.5625,3.95);
  \draw[->] (0,0)--(0,4.2) node[left] {$R$};
  \draw (0,0)--(9.95,0) node[above=1pt] {$\kappa$};
  \foreach \X/\l in {1.0575/\kappa_+,4.1125/2,6.4625/1,8.8125/0,9.4/-\tfrac14}
    \draw[tick] (\X,0.07)--(\X,-0.07) node[below=1pt] {$\l$};
  \draw[tick] (0.07,1.9)--(-0.07,1.9) node[left] {$1$};
  \draw[branch] (0,1.9)--(9.4,1.9);
  \node[right] at (7.7,3.45) {$R=\frac{1}{\kappa}$};
  \node[above] at (2.2,1.9) {$R=1$};
\draw[branch] plot coordinates {(7.673,3.918)(7.567,3.585)(7.450,3.276)(7.320,2.992)(7.179,2.734)(7.027,2.500)
(6.862,2.289)(6.768,2.184)(6.674,2.088)(6.474,1.910)};
\draw[solution] plot coordinates {(9.400,1.938)(9.339,1.932)(9.273,1.912)(9.038,1.787)(8.986,1.774)
(8.939,1.775)(8.883,1.793)(8.827,1.830)(8.657,1.997)(8.601,2.044)(8.545,2.073)(8.493,2.080)(8.451,2.070)
(8.408,2.049)(8.234,1.904)(8.159,1.865)(8.112,1.860)(8.065,1.870)(8.014,1.898)(7.873,1.994)(7.830,2.010)
(7.788,2.013)(7.746,2.002)(7.699,1.975)(7.562,1.855)(7.511,1.818)(7.459,1.796)(7.407,1.791)(7.233,1.822)
(7.083,1.807)(7.027,1.814)(6.961,1.854)(6.834,1.987)(6.806,2.004)(6.777,2.010)(6.754,2.004)(6.726,1.984)
(6.618,1.840)(6.594,1.819)(6.571,1.813)(6.547,1.823)(6.524,1.852)(6.444,2.035)(6.420,2.067)(6.401,2.074)
(6.378,2.056)(6.350,1.996)(6.237,1.576)(6.209,1.506)(6.181,1.471)(6.162,1.468)(6.143,1.478)(6.054,1.603)
(6.030,1.623)(6.007,1.626)(5.988,1.616)(5.964,1.588)(5.866,1.401)(5.842,1.370)(5.819,1.353)(5.795,1.350)
(5.772,1.361)(5.664,1.465)(5.640,1.473)(5.616,1.471)(5.579,1.448)(5.490,1.350)(5.443,1.315)(5.405,1.302)
(5.325,1.296)(5.288,1.286)(5.245,1.263)(5.151,1.190)(5.104,1.162)(4.949,1.122)(4.803,1.063)(4.752,1.056)
(4.648,1.066)(4.597,1.061)(4.427,0.999)(4.286,0.992)(4.235,0.983)(4.047,0.904)(3.868,0.886)(3.694,0.841)
(3.492,0.828)(2.975,0.745)(2.655,0.703)(1.546,0.595)(0.555,0.523)(0.000,0.489)};
  \begin{scope}[yshift=-0.9cm]
    \draw[tick] (0,0)--(9.4,0);
    \foreach \X in {1.0575,6.3625,6.5625,9.4} \draw[tick] (\X,0.08)--(\X,-0.08);
    \node[below] at (0.45,0) {center};
    \node[below] at (3.7,0) {inner solution\vphantom{y}};
    \node[below] at (6.4,0) {layer};
    \node[below] at (8.15,0) {outgoing solution\vphantom{y}};
  \end{scope}
\end{scope}
\begin{scope}[xshift=12.95cm,yshift=1.95cm]
  \fill[black!13] (-1.95,-1.95) rectangle (2.95,2.0);
  \draw[branch] (-1.95,0)--(2.95,0);
  \draw[branch] (-1.36,-1.916)--(1.4,1.973);
\draw[solution] plot coordinates {(-1.364,-1.949)(-1.078,-1.568)(-0.814,-1.232)(-0.594,-0.967)(-0.374,-0.721)
(-0.154,-0.496)(0.044,-0.313)(0.242,-0.148)(0.462,0.015)(0.704,0.173)(0.946,0.310)(1.210,0.441)(1.474,0.556)
(1.760,0.666)(2.090,0.776)(2.442,0.880)(2.816,0.976)};
  \node[left] at (1.08,1.62) {$R=\frac{1}{\kappa}$};
  \node[below] at (2.35,0) {$R=1$};
  \draw[<->,tick] (-1.95,-2.15)--(2.95,-2.15);
  \node[below] at (0.5,-2.17) {$O(\eps^2\log\frac{1}{\eps})$};
\end{scope}
\end{tikzpicture}
\caption{The slope~$R=2G_\kappa$ near the light cone~$\kappa=0$. The outward direction is to the right, so~$\kappa$ decreases from left to right. Left (schematic): the slope follows the radial solution~$R=\frac{1}{\kappa}$ up to a layer at~$\kappa=1$ (shaded) and then stays within~$O(\eps)$ of the constant~$R=1$, which is regular at~$\kappa=0$. The oscillations are the angular waves, which are damped toward the center. Section~\ref{sec:waves} contains the radial solution, which we use alone for~$\kappa\ge\kappa_+$, and the inner solution, Section~\ref{sec:transition} the layer and the outgoing solution. Section~\ref{sec:interior} solves the linearized equation from the center to the layer. Right: the mean of~$R$ in the layer, magnified, from the equation for~$\hat R_0$ in Section~\ref{sec:angular-intro} with~$\Gamma=1$. The mean of~$R_\kappa$ changes from~$-1$ to~$0$.}\label{fig:branches}
\end{figure}

To continue the phase outward from a surface near~$\kappa=1$ we pose a Cauchy problem there, and the initial surface must be spacelike for the phase equation. Divide the principal symbol of~\eqref{eq:intro-model} by two, using~$R=2G_\kappa$. On a covector~$(\zeta_\tau,\zeta_\kappa,\zeta_\omega)$ it is
\[ \zeta_\tau\zeta_\kappa+\left(\kappa-\frac{1}{R}\right)\zeta_\kappa^2+\frac{1}{4}|\zeta_\omega|^2\,. \]
This form has one negative and three positive squares. A surface is spacelike if the form is negative on its conormal. On the sphere~$\kappa=1$ we obtain~$1-\frac{1}{R}$. The radial solution has~$R=1+2L$ there up to smaller terms, so the value is close to~$2L>0$, and the sphere fails this test.

\subsection{Angular oscillations change a sign}\label{sec:angular-intro}
Consider a slightly deformed sphere~$\kappa=B(\tau,\omega)$ and write~$R(B)$ for the values of~$R$ on it. On the conormal~$d(\kappa-B)$ the form above equals
\begin{equation} \label{eq:intro-normal}
 \mathcal N=B-\frac{1}{R(B)}-B_\tau+\frac{1}{4}|\nabla_\omega B|^2\,.
\end{equation}
We call~$\mathcal N$ the normal coefficient and need~$\mathcal N<0$. The formula explains the choice of scale. Take~$L=\eps^2L_0$ and an oscillation of size~$\eps$ in~$R$ with wavelength~$\eps$ in~$\tau$ and~$\omega$. Moving the sphere by~$O(\eps^2)$ changes~$B_\tau$ by~$O(\eps)$, just enough to cancel the first variation of~$-\frac{1}{R}$. The squared slope of the surface contributes at order~$\eps^2$, the same order as~$2L$.

To compute the mean effect, hold the slowly varying amplitudes fixed. On functions of the fast variables~$\frac{\tau}{\eps}$ and~$\frac{\omega}{\eps}$ write~$\partial_\Omega=\eps\partial_\tau$ and~$\mathcal K=\eps\nabla_\omega$. Let~$Q$ be a periodic function of these variables with mean zero, and take
\[ B=1+\eps^2 Q+O(\eps^3),\qquad R(B)=1+\eps\partial_\Omega Q+O(\eps^2)\,. \]
The two terms~$\pm\eps\partial_\Omega Q$ in~$\mathcal N$ cancel. We choose the next correction of~$B$ so that~$\mathcal N$ is independent of the fast variables through order~$\eps^2$, and average~\eqref{eq:intro-model} over the surface. The mean of~$R_\kappa$ on the surface is~$-1+o(1)$. Integration by parts in the fast variables leaves
\[ \mathcal N=2L+\frac{1}{4}\langle R(B)\Delta_\omega B\rangle_\Theta+o(\eps^2)\,, \]
where the brackets denote the mean over the fast variables. The term of order~$\eps$ on the right vanishes, since~$\langle (\partial_\Omega Q)\mathcal K^2Q\rangle_\Theta=-\frac{1}{2}\langle \partial_\Omega|\mathcal KQ|^2\rangle_\Theta=0$. At the next order the condition on~$\mathcal N$ determines the coefficient of~$\eps^2$ in~$R(B)$. By~\eqref{eq:intro-normal} it is~$(\partial_\Omega Q)^2-\frac{1}{4}|\mathcal KQ|^2-Q$ up to terms whose contributions to the mean vanish or cancel. Hence
\[ \mathcal N=\eps^2(2L_0+\mathcal J)+o(\eps^2),\qquad \mathcal J=\frac{1}{4}\left\langle|\mathcal KQ|^2+(\mathcal K^2 Q)\left((\partial_\Omega Q)^2-\frac{1}{4}|\mathcal KQ|^2\right)\right\rangle_\Theta\,. \]
The quadratic part of~$\mathcal J$ is positive. For one sinusoid the cubic part averages to zero. For three waves, the product of two oscillations contains their sum frequency. If the third wave has that frequency, the product of all three can have a nonzero mean, and the phase of the third wave determines its sign.

\subsubsection*{Many triples with small individual slopes}
Choose a large parameter~$\Lambda$ and prescribe the temporal frequency~$n_i$ of each wave as a linear function of its angular wave vector~$\eta_i\in\R^2$. The linearized equation near~$\kappa=1$ then determines its radial frequency~$\lambda_i$. In the fast variables the two frequencies are
\[ n_i=\frac{(1,\sqrt{2})\cdot \eta_i}{\Lambda}>0,\qquad \lambda_i=\frac{|\eta_i|^2}{4n_i}\,. \]
Thus an angular sum~$\eta_i+\eta_j=\eta_l$ also gives~$n_i+n_j=n_l$. With equal amplitudes~$a_0$ in~$\partial_\Omega Q$ and phases~$0,0,\frac{\pi}{2}$, the triple contributes to~$\mathcal J$
\[ \frac{a_0^3}{2}\left(1-\frac{\Lambda^2}{6}\right)(\lambda_i+\lambda_j-\lambda_l),\qquad \lambda_i+\lambda_j-\lambda_l=\frac{3|\det(\eta_i,\eta_j)|^2}{4\Lambda^2 n_i n_j n_l}\,. \]
This is negative for~$\Lambda>\sqrt{6}$ and vanishes only if~$\eta_i,\eta_j$ are parallel. There is still a size problem. Increasing a single amplitude enough to overcome the quadratic mean would make its radial derivative large.

Take two arithmetic progressions of~$N$ wave vectors with the same increment, one in each of two separated directions. Add the waves whose vectors are sums of one vector from each progression. The sum depends only on the sum of the two indices. Thus the~$N^2$ pairs require just~$2N-1$ additional waves, and there are~$4N-1$ waves in all. Figure~\ref{fig:triples} shows the wave vectors.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  >={Stealth[length=5pt]},
  first/.style={->,line width=0.9pt,shorten >=1.7pt},
  side/.style={line width=0.4pt},
  second/.style={line width=0.4pt,dash pattern=on 2.5pt off 1.8pt},
  line/.style={line width=0.4pt},
  every node/.style={font=\small}]
\begin{scope}
\draw[second] (0,0)--(3.068,0.980)--(4.004,3.920)--(0.936,2.940)--cycle;
\draw[first] (0,0)--(4.004,0.980); \draw[first] (0,0)--(0.000,2.940); \draw[first] (0,0)--(4.004,3.920);
\draw[side] (4.004,0.980)--(4.004,3.920)--(0.000,2.940);
\fill (2.600,0.980) circle[radius=1.7pt];
\fill (3.068,0.980) circle[radius=1.7pt];
\fill (3.536,0.980) circle[radius=1.7pt];
\fill (4.004,0.980) circle[radius=1.7pt];
\fill (0.000,2.940) circle[radius=1.7pt];
\fill (0.468,2.940) circle[radius=1.7pt];
\fill (0.936,2.940) circle[radius=1.7pt];
\fill (1.404,2.940) circle[radius=1.7pt];
\fill (2.600,3.920) circle[radius=1.7pt];
\fill (3.068,3.920) circle[radius=1.7pt];
\fill (3.536,3.920) circle[radius=1.7pt];
\fill (4.004,3.920) circle[radius=1.7pt];
\fill (4.472,3.920) circle[radius=1.7pt];
\fill (4.940,3.920) circle[radius=1.7pt];
\fill (5.408,3.920) circle[radius=1.7pt];
  \node[below left=-2pt] at (0,0) {$0$};
  \node[below right=-1pt] at (2.2,0.5) {$\eta_i$};
  \node[left] at (0,1.55) {$\eta_j$};
  \node at (1.42,1.95) {$\eta_l$};
  \node[right] at (4.2,0.98) {first progression, phase~$0$};
  \node[left,align=right] at (-0.2,2.94) {second\\progression,\\phase~$0$};
  \node[right] at (5.6,3.92) {sums, phase~$\frac{\pi}{2}$};
\end{scope}
\begin{scope}[xshift=9.9cm,yshift=0.75cm]
\draw[line] (-0.310,0.310)--(0.310,-0.310);
\draw[line] (-0.310,1.170)--(1.170,-0.310);
\draw[line] (-0.310,2.030)--(2.030,-0.310);
\draw[line] (-0.310,2.890)--(2.890,-0.310);
\draw[line] (0.550,2.890)--(2.890,0.550);
\draw[line] (1.410,2.890)--(2.890,1.410);
\draw[line] (2.270,2.890)--(2.890,2.270);
\fill (0.000,0.000) circle[radius=1.7pt];
\fill (0.000,0.860) circle[radius=1.7pt];
\fill (0.000,1.720) circle[radius=1.7pt];
\fill (0.000,2.580) circle[radius=1.7pt];
\fill (0.860,0.000) circle[radius=1.7pt];
\fill (0.860,0.860) circle[radius=1.7pt];
\fill (0.860,1.720) circle[radius=1.7pt];
\fill (0.860,2.580) circle[radius=1.7pt];
\fill (1.720,0.000) circle[radius=1.7pt];
\fill (1.720,0.860) circle[radius=1.7pt];
\fill (1.720,1.720) circle[radius=1.7pt];
\fill (1.720,2.580) circle[radius=1.7pt];
\fill (2.580,0.000) circle[radius=1.7pt];
\fill (2.580,0.860) circle[radius=1.7pt];
\fill (2.580,1.720) circle[radius=1.7pt];
\fill (2.580,2.580) circle[radius=1.7pt];
\draw (2.580,0.000) circle[radius=3.8pt]; \draw[densely dashed] (0.860,1.720) circle[radius=3.8pt];
  \foreach \k in {0,...,3} {\node at (0.86*\k,-0.62) {$\k$}; \node at (-0.62,0.86*\k) {$\k$};}
  \node at (3.15,-0.62) {$i$};
  \node at (-0.62,3.1) {$j$};
\end{scope}
\end{tikzpicture}
\caption{The~$N^2$ triples formed by~$4N-1$ waves, for~$N=4$. Left: the wave vectors up to a common factor (schematic, the horizontal scale and the spacing in the rows are enlarged). The two lower rows are the arithmetic progressions, and the upper row contains their sums. Two pairs with the same sum are drawn, $\eta_i+\eta_j=\eta_l$ with solid lines and another one with dashed lines. Right: the pairs~$(i,j)$ of indices in the two progressions. Each pair gives a triple, and all pairs on a line share one wave of the upper row. The circles mark the two pairs drawn on the left.}\label{fig:triples}
\end{figure}

For~$n_i\asymp1$, $|\eta_i|\asymp\Lambda$ and separated directions of the two progressions, the positive quadratic mean has size~$N\Lambda^2 a_0^2$ and the negative cubic mean has size~$N^2\Lambda^4a_0^3$. Taking~$a_0=\frac{D_*}{\Lambda^2 N}$ gives
\[ \mathcal J=\frac{c_2 D_*^2-c_3D_*^3}{\Lambda^2 N},\qquad a_0\lambda_i=O\left(\frac{D_*}{N}\right)\,, \]
with~$c_2,c_3$ bounded above and away from zero. Choose~$D_*$ large, then~$N$ large. The mean is negative, and each wave contributes at most~$a_0\lambda_i$ to~$R_\kappa$. The sum of these contributions is not small, since~$\mathcal J<0$ forces it to exceed one in absolute value somewhere. In the energy estimate inside the cone each wave interacts strongly only with the Fourier components of the solution near one line through the origin, and different waves have different lines. A correction of the multiplier removes the other interactions. At a given high frequency the remaining error involves at most one wave.

\subsubsection*{From a local sign to a global transition}
Near~$\kappa=1$ the angular waves are concentrated in disjoint balls on the sphere, the wave packets. Between the packets~$\mathcal J$ vanishes, leaving the positive contribution~$2L_0$. We add to~$G$ a slowly varying term~$\eps^2\bar G_0$, which contributes~$\frac{1}{2}\Delta_\omega\bar G_0$ to~$\eps^{-2}\mathcal N$, with~$\Delta_\omega\bar G_0<-4L_0$ between the packets. The integral of this Laplacian over the sphere must be zero. We place the compensating positive part inside the packets, where the negative cubic term can absorb it. With~$L_0$ sufficiently small this gives
\[ \mathcal N=-\eps^2\Gamma+O(\eps^3),\qquad \inf\Gamma>0\,. \]

How does this small change of sign allow the radial derivative to change by order one? Measure outward distance from the surface~$\kappa=B$ in units of~$\eps^2$ and denote the resulting coordinate by~$\hat s$. Subtract~$\eps^2 \hat R_0(\hat s)$ from the value of~$R$ in the inner solution, which consists of the radial solution and the angular waves. This changes the leading normal coefficient from~$-\eps^2\Gamma$ to~$-\eps^2(\Gamma+\hat R_0)$. Averaging the equation in these coordinates gives, to leading order,
\[ (\Gamma+\hat R_0)\partial_{\hat s} \hat R_0=\hat R_0,\qquad \hat R_0+\Gamma\log \hat R_0=\hat s,\qquad \hat R_0>0\,. \]
The second equality fixes the origin of~$\hat s$. On the inner side~$\hat R_0$ decays like~$e^{\frac{\hat s}{\Gamma}}$ as~$\hat s\to-\infty$, so we can begin the transition within the error of the inner approximation. Since~$\kappa$ decreases outward, the mean of~$R_\kappa$ is~$-1+\partial_{\hat s}\hat R_0=-\frac{\Gamma}{\Gamma+\hat R_0}$, which starts at~$-1$ and tends to zero. Thus the solution leaves~$R=\frac{1}{\kappa}$ and follows~$R=1$, which stays regular at~$\kappa=0$. The normal coefficient remains negative, and we can solve the phase equation outward across the light cone.

\subsection{From the approximate wave to an exact solution}\label{sec:correction-intro}
The calculation at the beginning of Section~\ref{sec:wkb} left the error~$(\Box A)P$. To remove it and the errors at subsequent orders we need to know which changes in the waveform are possible at a fixed phase. The linearized oscillator~$\partial_\theta^2+\mathcal V$ with~$\mathcal V=pP^{p-1}$ annihilates~$P'$ by translation invariance. Its other independent solution~$\alpha P+\theta P'$ changes by~$2\pi P'$ under translation by one period. Thus the only obstruction to solving the periodic equation is the component of the source along~$P'$.

At the first step this component vanishes because~$\int_0^{2\pi}PP'\,d\theta=0$. The same orthogonality condition occurs in Lebeau's expansion~\cite[Section 3]{LebeauOptics} and in the construction of Shao, Wei and Zhang~\cite[Sections 2.2 and 3]{SWZR}, who correct the leading angle by its reciprocal times a polynomial in its logarithm with coefficients depending on the spatial variables. We remove the component along~$P'$ by moving the phase surfaces. A displacement~$h^jf$ of the graph changes~$\theta$ by order~$h^{j-1}$, and
\[ \partial_\tau(h^j f)=h^j(\partial_\tau-j\delta)f\,. \]
Thus~$f$ solves the linearized phase equation with a shift~$j\delta$ in the time derivative. The coefficients of this equation depend on the angles of the traveling waves, and we solve for~$f$ as a periodic function of these angles (Theorem~\ref{prop:line}). Finitely many steps give the approximate wave~$u_{\rm app}$ of Proposition~\ref{prop:approx-wave}.

\subsubsection*{Why we estimate the adjoint}
The remaining error~\eqref{eq:residual} is small, but it can grow over infinitely many periods. Lebeau~\cite[Proposition 4.1 and Section 5]{LebeauOptics} proves the existence of an open instability interval of the linearized oscillator at positive spectral parameter and uses the expanding direction to separate two evolutions. Shao, Wei and Zhang~\cite[Sections 4--6]{SWZR} control the forward growth by periodic matrix multipliers in an analytic energy estimate.

We instead test the adjoint on functions that vanish at both ends of their time support. To see why this suffices, let~$\mathcal L$ be the linearized operator in the coordinates~$(\tau,\frac{x}{-t})$ and suppose that we can prove
\[ \|w\|_2\le C\|\mathcal L^*w\|_2 \]
for smooth compactly supported~$w$. Then~$\mathcal L^*w\mapsto\langle w,F\rangle$ is a bounded functional on the range of the adjoint for any~$F\in L^2$. Extend it by continuity to the closure of the range and by zero on the orthogonal complement. Its representing vector~$q$ satisfies~$\mathcal L q=F$ in distributions, and we have not prescribed either of its initial data. The decay in time comes from an exponential weight in the same estimate.

\subsubsection*{Hill's equation}
Freeze the spatial metric and measure the spatial frequency~$k>0$ in units of the fast oscillation. The leading part of the linearized equation becomes Hill's equation
\[ X''+(k^2+\mathcal V(\theta))X=0\,. \]
The transfer matrix over a period has determinant one. Where the absolute value of its trace exceeds two, the matrix has one expanding and one contracting direction~\cite{MW}. We call a maximal open interval of such frequencies an instability interval. An estimate for the adjoint must work at arbitrarily high frequencies. Theorem~\ref{prop:gaps} gives~$k_j\to\infty$ and~$w_j>0$ such that the intervals~$|k-k_j|\le4w_j$ are contained in instability intervals and
\[ \frac{k_{j+1}}{k_j}\le C_{\rm gap},\qquad w_j\ge c_p e^{-2a_p k_j}\,. \]
Here~$C_{\rm gap}$ is independent of~$p$, and~$a_p=\frac{\pi}{2}\tan\frac{\pi}{p+1}$ is the distance from the real axis to the nearest singularity of~$\mathcal V$ (Appendix~\ref{sec:hill}). The first bound limits the change in frequency between consecutive intervals, so we can choose the geometry of the angular waves before fixing~$p$. The exponential rate determines how far this estimate reaches as~$h$ decreases. The Fourier coefficients of the potential, which we use at higher frequencies, decay exponentially at every rate smaller than~$a_p$.

The lower bound for~$w_j$ needs an argument of its own. For large~$p$, and after a rescaling, $\mathcal V$ is close to~$2\operatorname{sech}^2$ near each of its maxima. This potential reflects no waves, and in the limit the instability intervals close. We therefore need the small reflection coefficient itself. At high frequencies we compute it along a line in the complex~$\theta$ plane close to the nearest singularities of~$\mathcal V$ (Appendix~\ref{sec:hill}).

To use an instability interval, write Hill's equation as~$Y'=\mathsf A Y$ for~$Y=(X,\frac{X'}{k})^t$. A forward energy estimate bounds the rate of increase of a positive definite quadratic form. We seek a quadratic form that \emph{increases} on both the expanding and the contracting solutions. For~$\mathsf A=\operatorname{diag}(c,-c)$ with~$c>0$ this is~$S=\operatorname{diag}(1,-1)$, so the form can take either sign. For~$|k-k_j|\le4w_j$ Theorem~\ref{prop:gaps} gives a bounded periodic symmetric matrix~$S$ satisfying
\[ S'+\mathsf A^t S+S \mathsf A\ge c_p w_j I\,. \]
For a compactly supported real function~$Y$ set~$F=Y'-\mathsf AY$. Integrating the derivative of~$Y^t S Y$ gives
\[ c_p w_j\int |Y|^2\,d\theta\le -2\int Y^t S F\,d\theta\le 2\|S\|_\infty\|Y\|_2\|F\|_2\,, \]
since both endpoint terms vanish. The constant does not depend on the length of the support. Compact support thus turns the exponential growth, which is an obstacle for the Cauchy problem, into a bound for~$Y$ by~$F$.

\subsubsection*{Trajectories between the instability intervals}
Between these intervals we follow the propagation in space. For a complex solution of Hill's equation the conserved current~$\operatorname{Im}(\overline X X')$ has either sign and can even vanish. When~$\overline X X'$ agrees at the two endpoints of a period, integration by parts gives
\[ \frac{1}{2}\left\langle\left(1-\frac{\mathcal V}{k^2}\right)|X|^2+\frac{|X'|^2}{k^2}\right\rangle_\theta=\left\langle|X|^2\right\rangle_\theta\,. \]
The left side is the coefficient of spatial propagation in the averaged equation. The right side is strictly positive for every nonzero solution. We can therefore follow the spatial motion even when the time component of the motion changes sign.

Suppose the adjoint estimate fails. We could then find compactly supported functions with spatial Sobolev norm one whose images under the adjoint tend to zero. The functions themselves may converge to zero in~$L^2$ while their spatial gradients retain a nonzero norm. A microlocal defect measure~\cite{Tartar,Gerard} records where these gradients concentrate in position and frequency. This finite measure~$\mu$ satisfies
\[ \int\big(Z_0f-v\,\mathcal Tf+qf\big)\,d\mu=0 \]
for all test functions~$f$. The fields~$Z_0$ and~$\mathcal T$ and the quotient~$\frac{q}{v}$ are known. The field~$Z_0$ contains no derivative in time, and~$\mathcal T\tau=1$. The function~$v$ is bounded, but it can have either sign and can vanish. The integral curves of the fields~$Z_0-v\mathcal T$ are the trajectories. If the integral of~$q$ along every trajectory grows linearly toward one of its ends, then the transport would increase the mass of~$\mu$ exponentially, and hence~$\mu=0$.

Here the region between the wave packets enters a second time. Near the cone a trajectory which is nearly tangent to a sphere would have to traverse this region. There~$R_\kappa$ is negative by~\eqref{eq:phase-between}, and the radial component of the frequency would change by more than its possible size. Farther inside, the radial component of the frequency can only change from inward to outward. It therefore changes at most once. Section~\ref{sec:trajectories} deduces that toward one end of every complete trajectory the integral of~$q$ grows at a positive linear rate along a sequence of times. Section~\ref{sec:transport} first treats bounded frequencies, where the direction~$P'$ reappears and we use Theorem~\ref{prop:line} once more, and then derives the equation for~$\mu$ at all other frequencies.

\subsubsection*{A single solution at every order of regularity}
Applying duality separately at successive orders of differentiation could select different solutions. We therefore impose progressively stronger decay at high frequencies in a single weighted estimate. We compare successive weights by means of cutoffs in frequency which vary only inside an instability interval, where we have the extra control just described. At the highest frequencies a backward wave estimate gains a derivative. Theorem~\ref{prop:regular} combines the two estimates into one right inverse of the linearized operator.

The remaining nonlinear terms contain at least two factors of the correction. One factor supplies the decay required of the source. The extra decay from the other factors makes the iteration a contraction if we start sufficiently late in~$\tau$. The resulting solution is smooth near the cone, and on the time axis
\[ \frac{u}{A}=P(\theta)+o(1)\,. \]
Each time the phase reaches a multiple of~$2\pi$, the leading oscillation returns to its positive maximum~$P(0)$, while the amplitude grows like~$(-t)^{-\alpha(1+\delta)}$. Cutting off the data outside the base of the cone gives Theorem~\ref{thm:main}.

\subsection{Use of AI and development of the proof}\label{sec:ai}
We used ChatGPT and Claude to develop the mathematical argument, draft the manuscript, and review successive versions. LLM agents were also used to formalize the proof in Lean.

Two suggestions mainly guided the search. Hyungjun Choi proposed adapting ideas from recent constructions of blowup for the unforced Euler equations~\cite{ABC,OAE} to the nonlinear wave equation. Hans Lindblad proposed using nonlinear WKB analysis along the lines of Lebeau's work~\cite{LebeauOptics,Lebeau}.

The LLM agents began their search on November~18. In the initial stage of the project, with their assistance, we ruled out several strategies, including radial phases and exactly self-similar phases. We also asked them to look for a mechanism that amplifies a wave across infinitely many scales, but this attempt failed. On December~19, HC suggested considering a phase whose profile is quasiperiodic in~$-\log(-t)$. In the search that followed, the agents found that cubic resonances of angular waves allow the phase to cross the light cone. LLM agents were also guided to first construct a blowup solution of the equation with a small force and then remove the force. Finally, the proof of Theorem \ref{thm:main} was found on December~20.

The formalization in Lean was completed on December~22. The Lean formalization for the proof of Theorem~\ref{thm:main} is available at \url{https://github.com/choi-hj1/NLW_Blowup}.

\subsubsection*{Acknowledgments}
HC thanks Matei Coiculescu for his lecture at the December~11 workshop at the Courant Institute. The lecture and questions from the audience deepened HC's understanding of the proof of blowup for the unforced Euler equations~\cite{ABC}. HC also thanks Scott Armstrong for sharing his workflow and skills in his December~2 talk, and the Department of Mathematics at Johns Hopkins University for its hospitality.

\section{Main results and proof of the theorem}\label{sec:results}

Theorem~\ref{thm:main} follows from seven statements. Theorem~\ref{prop:phase-geometry} constructs the phase and Theorem~\ref{prop:line} inverts its linearized equation. They give the approximate wave of Proposition~\ref{prop:approx-wave}. Theorem~\ref{prop:gaps} describes the instability intervals of the oscillator. We use it in Theorem~\ref{prop:scalar} to bound compactly supported functions by their image under the adjoint of the linearized wave operator. Theorem~\ref{prop:regular} and Proposition~\ref{prop:near-cone} convert this bound into an exact solution near the light cone. We state these results, fix the order of all constants in Table~\ref{tab:constants}, and then prove Theorem~\ref{thm:main}.

We write~$C,c$ for positive constants which may change from line to line. An absolute constant depends on nothing, in particular not on~$p$. For all other constants we name the rows of Table~\ref{tab:constants} on which they depend. In the operators~$\mathcal L_c$ and~$\mathcal L_c^*$ below, $c$ denotes a shift.

\subsection{The phase equation}\label{sec:phase-equation}

Let~$p>5$ be an odd integer and put~$\alpha=\frac{2}{p-1}$, $\ell=1+2\alpha$. The wave equation in~\eqref{eq:nlw} does not change if~$t$ is replaced by~$-t$. From now on we use this to reverse the direction of time and write~$t$ for the variable which was~$-t$ in Section~\ref{sec:intro}. So~$t>0$ is the time that remains until the singularity, the light cone is~$|x|\le t$ with its vertex at the origin, and the solution approaches the singularity as~$t$ decreases to zero. The slow time~$\tau$ introduced below increases toward the singularity. Time runs forward again, as in~\eqref{eq:nlw}, only in Proposition~\ref{prop:cauchy} and in the last step of the proof of Theorem~\ref{thm:main}. Write
\[ \Box=\partial_t^2-\Delta_x,\qquad [f,g]=f_tg_t-\nabla_xf\cdot\nabla_xg\,. \]
Let~$P$ be the even solution of~$P''+P^p=0$ with positive maximum at zero and least period~$2\pi$. It is unique, and~$P(\theta+\pi)=-P(\theta)$ (Section~\ref{sec:waves}). We describe the phase surfaces as the level sets of a slow time~$\tau(t,x)$, given implicitly by a graph over the similarity variable~$y$,
\begin{equation} \label{eq:phase-graph}
 \hat t=\tau+\psi(\tau,y),\qquad \hat t=-\log t,\qquad y=\frac{x}{t}\,.
\end{equation}
In the literature on self-similar solutions~$\tau$ often denotes~$-\log t$ itself. Here this variable is~$\hat t$, and the slow time~$\tau$ differs from it by~$\psi$, which is bounded for the graphs that we construct. If~$\hat t_\tau=1+\psi_\tau>0$, the first equation in~\eqref{eq:phase-graph} determines~$\tau$, and we can use~$(\tau,y)$ as coordinates. Assume also~$\tau_t<0$ and~$[\tau,\tau]>0$. For~$h_0>0$ and~$\delta\ge0$ set
\[ m=\sqrt{[\tau,\tau]},\qquad h=h_0e^{-\delta\tau},\qquad \frac{d\theta}{d\tau}=\frac{1}{h},\qquad A=\left(\frac{m}{h}\right)^\alpha\,, \]
with~$\theta=\frac{1}{\delta h}$ for~$\delta>0$. Let~$V$ be a function of~$(t,x)$ and of a periodic variable~$\theta$. Since~$A^{p-1}=\frac{m^2}{h^2}$, the chain rule gives
\begin{equation} \label{eq:scalar}
 \frac{h^2}{m^2A}\big(\Box(AV)+(AV)^p\big)=V_{\theta\theta}+V^p+h(2\mathcal D+\mathcal B_\delta)V_\theta+\frac{h^2}{m^2A}\Box(AV)\,,
\end{equation}
where~$\theta=\theta(\tau)$ on both sides, the derivatives in~$(t,x)$ on the right keep~$\theta$ fixed, and
\[ \mathcal DV=\frac{[\tau,V]}{m^2},\qquad \mathcal B_\delta=\frac{\Box \tau+2\alpha[\log m,\tau]}{m^2}+\ell\delta\,. \]
Indeed, $\Box\theta=\frac{\Box \tau+\delta m^2}{h}$, and the derivative of~$A$ in the mixed term adds~$\frac{2\alpha[\log m,\tau]}{m^2}+2\alpha\delta$ to the coefficient of~$hV_\theta$. For~$V=P$ the right side of~\eqref{eq:scalar} is~$h\mathcal B_\delta P'+\frac{h^2\Box A}{m^2A}P$. The phase equation is therefore
\begin{equation} \label{eq:phase-equation}
 \mathcal B_\delta(\psi)=0\,.
\end{equation}
Here~$\mathcal B_\delta(\psi)$ is~$\mathcal B_\delta$ in the coordinates~$(\tau,y)$. The powers of~$t$ cancel, and it depends only on~$y$ and on the first and second derivatives of~$\psi$. The phase equation is a conservation law, since for a function~$\Phi$ of~$\tau$ with~$\Phi'=e^{\delta\tau}$ we have
\begin{equation} \label{eq:current}
 \partial_t\big([\Phi,\Phi]^\alpha\Phi_t\big)-\diver_x\big([\Phi,\Phi]^\alpha\nabla_x\Phi\big)=e^{\ell\delta\tau}m^{2+2\alpha}\mathcal B_\delta\,.
\end{equation}

\subsubsection*{Coordinates near the cone}
The angular waves have a small wavelength~$\eps$, which we tie to~$p$. For a constant~$L_0>0$ let
\begin{equation} \label{eq:scale}
 L=\eps^2L_0,\qquad p=1+2Le^{\frac{1}{\eps}},\qquad \kappa_+=\eps^{-\frac{1}{32}}\,.
\end{equation}
The function~$\eps^2e^{\frac{1}{\eps}}$ decreases on~$(0,\frac{1}{2}]$ from infinity to~$\frac{e^2}{4}$. Hence every odd~$p\ge1+\frac{e^2}{2}L_0$ determines exactly one~$\eps=\eps(p)\in(0,\frac{1}{2}]$, and~$\eps(p)\to0$ as~$p\to\infty$. We only use these values of~$\eps$. A statement for all sufficiently small~$\eps$ is then a statement for all sufficiently large odd~$p$. By~\eqref{eq:scale} we have~$\alpha L=e^{-\frac{1}{\eps}}$. Set
\begin{equation} \label{eq:graph}
 \kappa=\frac{t-|x|}{\alpha L(t+|x|)}=e^{\frac{1}{\eps}}\,\frac{1-|y|}{1+|y|},\qquad -\log(t+|x|)=\tau+\alpha G(\tau,\kappa,\omega),\qquad R=2G_\kappa\,.
\end{equation}
Thus~$\kappa=0$ on the light cone and~$\kappa$ increases toward the axis. For~$c>0$ the ball~$\{\kappa\ge-c\}$ of points~$y$ is slightly larger than the closed unit ball. The angular variable~$\omega=\frac{Jx}{|x|}$ belongs to the round sphere~$S_J$ of radius~$J=\sinh\frac{1}{2\eps}$, whose metric we use for~$\nabla_\omega$. Derivatives of~$G$ and~$R$ in one of the variables~$\tau,\kappa,\omega$ keep the other two fixed. The two graphs are related by~$\psi=\alpha G+\log(1+|y|)$.

Inside the cone we also use the hyperbolic radius~$\rho$ and the graph~$g$ defined by
\[ |y|=\tanh\rho,\qquad -\log\sqrt{t^2-|x|^2}=\tau+g,\qquad g=\psi+\log\cosh\rho\,. \]
The radial solution~$g_b(\rho)$ is the solution of~\eqref{eq:phase-equation} with~$\delta=0$ which depends on~$\rho$ only and is smooth at the axis. Its derivative~$v_b=g_b'$ is given by
\[ \frac{1-\ell v_b^2}{1-v_b^2}\,v_b'=2(1-\alpha)-2v_b\coth\rho,\qquad v_b(0)=0\,. \]
We normalize it by~$g_b=\rho$ at~$\kappa=1$. By Lemma~\ref{lem:center} it exists for all~$\rho\ge0$.

\subsection{The phase}

The phases that we construct depend on~$\tau$ through two angles. Let~$\T^2=(\R/2\pi\mathbb Z)^2$ and
\[ \Theta=\frac{\Omega \tau}{\eps}\in\T^2,\qquad \Omega=\frac{(1,\sqrt2)}{10N}\,, \]
with an integer~$N\ge1$. On functions of~$\Theta$ we write~$\partial_\tau=\frac{1}{\eps}\Omega\cdot\partial_\Theta$. Thus~\eqref{eq:phase-equation} becomes an equation on~$\T^2$ times a ball.

\begin{theorem}[Phase]\label{prop:phase-geometry}\label{lem:chirp}
Let~$n\ge3$ and~$B_*\ge1$ be integers and let~$0<\eta_*\le1$. For every sufficiently large~$d_0$, every integer~$\Lambda$ sufficiently large depending on~$d_0$, and every~$N$ sufficiently large depending on~$\Lambda$ and~$n$, there are~$L_0,c_{\mathcal O},C_1>0$, depending only on~$n,\eta_*,d_0,\Lambda,N$, such that the following holds for all sufficiently small~$\eps$ with~\eqref{eq:scale}. There are~$\delta_*>0$, functions~$\psi_\delta\in C^n(\T^2\times\{\kappa\ge-\frac{1}{4}\})$ for~$0\le\delta\le\delta_*$, and finitely many points of~$S_J$ with mutual distances at least~$d_0$, with the properties \textup{(P1)} to~\textup{(P5)}. We denote by~$\mathcal O\subset S_J$ the complement of the open balls of radius~$\frac{d_0}{4}$ about these points, and by~$g,G,R$ the functions which belong to~$\psi_\delta$. The points are the centers of the wave packets, and~$\mathcal O$ is the region between the packets. The constant~$C$ is absolute.
\begin{enumerate}[label=\textup{(P\arabic*)},leftmargin=2.9em,itemsep=0.35em]
\item \emph{Equation.} We have~$\mathcal B_\delta(\psi_\delta)=0$ and~$\psi_\delta\to\psi_0$ in~$C^n$ as~$\delta\to0$. Moreover~$\tau_t<0$, and~$1+\partial_\tau\psi_\delta$ and~$tm$ are bounded above and below by positive constants independent of~$\delta$.
\item \emph{Core.} On~$\kappa\ge\kappa_+$ all derivatives of~$g-g_b$ of order at most~$n$, in~$\tau$ and in the hyperbolic metric~$d\rho^2+\sinh^2\!\rho\,\frac{d\omega^2}{J^2}$, are at most~$\alpha\eps^{B_*}$.
\item \emph{Near and far from the cone.} On~$-\frac{1}{4}\le\kappa\le2$ we have
\begin{equation} \label{eq:phase-near}
 \frac{1}{C}\le R\le C,\qquad |R_\kappa|\le C,\qquad |R_\tau|\le\frac{C}{\Lambda^2},\qquad |\nabla_\omega R|\le\frac{C}{\Lambda}\,,
\end{equation}
on~$2\le\kappa\le\kappa_+$ we have
\begin{equation} \label{eq:phase-far}
 \frac{1}{C\kappa}\le R\le\frac{C}{\kappa},\qquad -\frac{2}{\kappa^2}\le R_\kappa\le-\frac{1}{2\kappa^2},\qquad |R_\tau|+|\nabla_\omega R|\le\frac{C}{\Lambda\kappa^2}\,,
\end{equation}
and on the union of the two intervals
\begin{equation} \label{eq:phase-G}
\begin{aligned}
 |G_\tau|&\le\frac{C\eps}{\Lambda^{\frac{7}{2}}},&
 |\nabla_\omega G|&\le\frac{C\eps}{\Lambda^{\frac{5}{2}}},&
 |G_{\tau \tau}|&\le\frac{C}{\Lambda^{\frac{7}{2}}},\\
 |\nabla_\omega G_\tau|&\le\frac{C}{\Lambda^{\frac{5}{2}}},&
 |\nabla_\omega^2G|&\le\frac{C}{\Lambda^{\frac{3}{2}}},&
 \frac{|R_\tau|}{R}&\le\frac{C}{\Lambda^2}\,.
\end{aligned}
\end{equation}
On~$-\frac{1}{4}\le\kappa\le\kappa_+$ all derivatives of~$G$ of order at most~$n$ are bounded by~$\eps^{-B}$ with a constant~$B$ independent of~$\eps$.
\item \emph{Between the packets.} We have
\begin{equation} \label{eq:phase-between}
 R_\kappa\le-c_{\mathcal O}\eps^2\qquad\text{for }-\frac{1}{4}\le\kappa\le2,\ \omega\in\mathcal O\,.
\end{equation}
\item \emph{Joining function.} There is a real~$C^1$ function~$Z_*$ on~$\T^2\times[-\frac{1}{4},\kappa_+]\times S_J$, independent of~$\delta$ and zero near~$\kappa=\kappa_+$, such that on this set
\begin{equation} \label{eq:phase-Z}
 \kappa-\frac{1}{R}\le C_1\eps,\qquad 1+\frac{\kappa R_\kappa}{R}\ge\partial_\tau Z_*-\eta_*,\qquad |Z_*|\le C\eps,\qquad |\partial_\kappa Z_*|+|\nabla_\omega Z_*|\le C_1\,.
\end{equation}
\end{enumerate}
\end{theorem}

These phase surfaces cross the light cone, while those of the radial solution~$g_b$ never meet it. Theorem~\ref{prop:line} uses the construction of~$\psi_\delta$. Of the properties above, the approximate wave and the exact solution use only~(P1), and~(P2) to~(P5) enter only in Section~\ref{sec:trajectories}. There~(P2) and~(P3) control the equations of motion of the trajectories, (P4) excludes trajectories nearly tangent to a sphere near the cone, and~(P5) bounds an expansion rate from below on average. The proof occupies Sections~\ref{sec:waves} to~\ref{sec:phase-wave}.

\subsection{The approximate wave}

To correct the wave we move the phase surfaces, and for this we invert the linearization of~\eqref{eq:phase-equation}. A displacement~$h^jf$ satisfies~$\partial_\tau(h^jf)=h^j(\partial_\tau-j\delta)f$. We therefore need the operators
\begin{equation} \label{eq:shifted-acoustic}
 \mathcal B'_{\delta,\gamma}(\psi)f=e^{\gamma \tau}\,\mathcal B_\delta'(\psi)(e^{-\gamma \tau}f)\,,
\end{equation}
where~$\mathcal B_\delta'(\psi)$ is the derivative of~$\mathcal B_\delta$ at~$\psi$. On~$\T^2$ this means that~$\partial_\tau$ is replaced by~$\partial_\tau-\gamma$ in the derivatives of~$f$.

\begin{theorem}[Linearized phase equation]\label{lem:torus-inverse}\label{prop:line}
Let~$\psi_\delta$ be the phases constructed in the proof of Theorem~\ref{prop:phase-geometry}. The lower bounds for~$n$ below depend only on the orders of differentiation. For given~$n$ we increase the lower bound for~$N$ and decrease the upper bound for~$\eps$ in that theorem if necessary.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item For every finite set of integers~$n'\ge0$ the following holds if~$n$ is sufficiently large and then~$\delta_*$ is sufficiently small. Let~$0<\delta\le\delta_*$ and~$\gamma=j\delta$ with an integer~$2\le j\le199$. For every real~$F\in C^{n'+60}(\T^2\times\{\kappa\ge-\frac{1}{4}\})$ the equation~$\mathcal B'_{\delta,\gamma}(\psi_\delta)f=F$ has a real solution~$f\in C^{n'}(\T^2\times\{\kappa\ge-\frac{1}{4}\})$.
\item If~$n$ is sufficiently large, there are~$\delta_*,\gamma_*,\iota>0$ and~$C$ such that the following holds for~$0\le\delta\le\delta_*$ and~$|\gamma|\le\gamma_*$. Let~$\psi$ be a function on~$\R\times\{\kappa>-\frac{1}{8}\}$ which differs from~$\psi_\delta(\frac{\Omega \tau}{\eps},y)$ by at most~$\iota$ in~$C^{48}$. Then~$\mathcal B'_{\delta,\gamma}(\psi)$ has a right inverse~$F\mapsto f$ on~$H^{40}(\R\times\{\kappa>-\frac{1}{8}\})$ with
\begin{equation} \label{eq:line}
 \|f\|_{H^{41}(d\tau\,dy)}\le C\|F\|_{H^{40}(d\tau\,dy)}\,.
\end{equation}
\end{enumerate}
\end{theorem}

Part~(i) is used finitely many times to construct the approximate wave, and part~(ii) once, at~$\gamma=101\delta$, in the proof of Theorem~\ref{prop:scalar}. In~(ii) no periodicity in~$\tau$ is assumed. Both parts are proved in Section~\ref{sec:phase-wave}.

We now linearize the wave equation at~$AV$ for a graph~$\psi$ as in~\eqref{eq:phase-graph} and a function~$V$. In the coordinates~$(\tau,y)$ define a vector~$\mathbf b$ and a symmetric matrix~$b^{ij}$ by
\begin{equation} \label{eq:metric}
 \mathcal D=\partial_\tau+\mathbf b\cdot\nabla_y,\qquad \frac{[y_i,y_j]}{m^2}=\mathbf b^i\mathbf b^j-b^{ij}\,.
\end{equation}
The matrix is positive, since the covectors~$dy_i-\mathbf b^id\tau$ are independent and orthogonal to the timelike covector~$d\tau$. Put
\[ D=\mathcal D+\frac{1}{2}\diver_y\mathbf b,\qquad M=-\partial_i(b^{ij}\partial_j),\qquad \sigma=e^{-2(1-\alpha)\psi}(tm)^{2+2\alpha}(1+\psi_\tau),\qquad c_\delta=1-\alpha-\alpha\delta\,. \]
The operator~$D$ is skew and~$M$ is symmetric in~$L^2(d\tau\,dy)$. For~$u_{\rm app}=AV$ let
\[ \mathcal Lq=\frac{\sigma^{\frac{1}{2}}}{m^2A}\left(\Box+pu_{\rm app}^{p-1}\right)\left(A\sigma^{-\frac{1}{2}}q\right)\,. \]
By the binomial theorem and~$A^{p-1}=\frac{m^2}{h^2}$, the function~$u=A(V+\sigma^{-\frac{1}{2}}q)$ solves~$\Box u+u^p=0$ if and only if
\begin{equation} \label{eq:remainder}
 \mathcal Lq=\mathcal R-h^{-2}\sum_{l=2}^p\binom{p}{l}\sigma^{\frac{1-l}{2}}V^{p-l}q^l,\qquad \mathcal R=-\sigma^{\frac{1}{2}}\,\frac{\Box u_{\rm app}+u_{\rm app}^p}{m^2A}\,.
\end{equation}

\begin{proposition}[Approximate wave]\label{prop:approx-wave}
Let the order~$n$ in Theorem~\ref{prop:phase-geometry} be larger than an absolute constant, and let~$\eps$ and then~$\delta>0$ be sufficiently small. There are~$\overline h>0$ and real smooth functions~$\psi_h(\Theta,y)$ and~$V(h,\Theta,y,\theta)$, defined for~$0<h\le \overline h$, $\Theta\in\T^2$, $\kappa\ge-\frac{1}{4}$ and~$2\pi$-periodic in~$\theta$, with the following properties. The constants depend on rows~$1$ to~$8$ of Table~\ref{tab:constants}.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item With all derivatives of order at most~$150$ in~$\Theta,y,\theta$ and~$h\partial_h$,
\begin{equation} \label{eq:trial}
 \psi_h-\psi_\delta=O(h^2),\qquad V-P=O(h^2),\qquad \mathcal E=O(h^{201})\,,
\end{equation}
where~$\mathcal E$ is the right side of~\eqref{eq:scalar} for the graph~$\psi_h$ and the function~$V$, with~$h$ and~$\theta$ as independent variables and~$\partial_\tau=\frac{1}{\eps}\Omega\cdot\partial_\Theta-\delta h\partial_h$.
\end{enumerate}
Let~$0<h_0\le \overline h$ and~$\tau\ge0$. Insert~$h=h_0e^{-\delta\tau}$, $\Theta=\frac{\Omega \tau}{\eps}$, $\theta=\frac{1}{\delta h}$, and form~$A,\mathbf b,b^{ij},\sigma,\mathcal L$ with the graph~$\psi=\psi_h$ and with~$V$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em,resume]
\item The function~$|\psi_h|$ is bounded, $\tau_t<0$, and~$1+\partial_\tau\psi_h$ and~$tm$ are bounded above and below by positive constants.
\item The function~$u_{\rm app}=AV$ satisfies
\begin{equation} \label{eq:residual}
 \frac{\Box u_{\rm app}+u_{\rm app}^p}{m^2A}=O(h^{199})
\end{equation}
with all derivatives in~$y$ of order at most~$100$. The derivatives in~$y$ of this quotient of any order~$j$ are at most~$C_jh^{-2-\frac{j}{2}}$.
\item For every constant~$\gamma$ and~$c=c_\delta+\gamma$ the formal adjoint of~$\mathcal L_c=e^{\gamma \tau}\mathcal Le^{-\gamma \tau}$ in~$L^2(d\tau\,dy)$ is
\begin{equation} \label{eq:adjoint}
 \mathcal L_c^*=(D+c)^2+M+h^{-2}\mathcal V(\theta)+\mathcal V_1,\qquad \mathcal V=pP^{p-1}\,,
\end{equation}
with a real function~$\mathcal V_1$. The matrix~$b^{ij}$ is uniformly positive, and~$\psi_h,\sigma^{\pm\frac{1}{2}},\mathbf b,b^{ij}$ have bounded derivatives in~$(\tau,y)$ of order at most~$100$. The functions~$\mathcal V_1,V,\sigma^{\pm\frac{1}{2}}$ and~$\partial_\tau^i\mathbf b,\partial_\tau^ib^{ij}$ for~$0\le i\le3$ have bounded derivatives in~$y$ of order at most~$100$, and their derivatives in~$y$ of any order~$j$ are at most~$C_jh^{-\frac{j}{2}}$.
\end{enumerate}
\end{proposition}

The error in~\eqref{eq:residual} is small, but it can grow over infinitely many oscillations. In~\eqref{eq:adjoint} the large potential depends only on time and therefore commutes with every localization in~$y$. The proof in Section~\ref{sec:phase-wave} corrects~$\psi_\delta$ and~$P$ up to the powers~$h^{199}$ and~$h^{200}$ and then smooths at the scale~$\sqrt h$.

\subsection{Hill's equation and the adjoint inequalities}

Since~$\frac{d\theta}{d\tau}=\frac{1}{h}$, the main part of~\eqref{eq:adjoint} at a fixed spatial frequency~$\xi$ is~$h^{-2}$ times Hill's equation with~$k=h(b^{ij}\xi_i\xi_j)^{\frac{1}{2}}$. For~$k>0$ consider
\begin{equation} \label{eq:hill}
 X''+(k^2+\mathcal V(\theta))X=0,\qquad \mathsf A(\theta,k)=\begin{pmatrix}0&k\\-k-\frac{\mathcal V}{k}&0\end{pmatrix}\,,
\end{equation}
where~$\mathsf A$ is the matrix of the equation for the vector~$(X,\frac{X'}{k})^t$. The potential~$\mathcal V$ has period~$\pi$. An instability interval is a maximal open interval of~$k$ on which the transfer matrix over one period has a trace of absolute value greater than two. Let~$\langle\cdot\rangle_\theta$ be the mean over a period and~$\mathsf J=\frac{1}{2i}\big(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\big)$.

\begin{theorem}[Hill's equation]\label{prop:gaps}\label{lem:small-hill}
The following holds for all sufficiently large odd~$p$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item The potential~$\mathcal V$ is holomorphic on a maximal strip~$|\operatorname{Im}\theta|<a_p$ with~$0<a_p<\infty$. There are~$k_j\to\infty$ and~$w_j>0$, $j\ge1$, such that the intervals~$|k-k_j|\le4w_j$ are disjoint and contained in instability intervals, and
\begin{equation} \label{eq:gaps}
 \frac{1}{2}\le k_1\le2,\qquad k_{j+1}-k_j\ge\frac{1}{C},\qquad \frac{k_{j+1}}{k_j}\le C_{\rm gap},\qquad c_pe^{-2a_pk_j}\le w_j\le\frac{C_p}{k_j}\,.
\end{equation}
Here~$C,C_{\rm gap}$ are absolute constants, and~$\frac{k_{j+1}}{k_j}\to1$ as~$j\to\infty$ at fixed~$p$.
\item For~$|k-k_j|\le4w_j$ there is a real symmetric matrix~$S(\theta,k)$, smooth and of period~$\pi$ in~$\theta$, with
\begin{equation} \label{eq:gap-form}
 S_\theta+\mathsf A^tS+S\mathsf A\ge c_pw_jI\,.
\end{equation}
At fixed~$p$ the matrix~$S$ and each of its derivatives in~$k$ are bounded uniformly in~$j$. Additional derivatives in~$\theta$ cost at most a fixed power of~$1+k_j$.
\item Let~$k_-=\frac{1}{8}$. For~$0<k<k_-$ there is a smooth matrix~$\Psi=(\Psi_+,\Psi_-)$ of period~$2\pi$ in~$\theta$ with~$\Psi_-=\overline{\Psi_+}$ and
\begin{equation} \label{eq:frame}
 \Psi_\theta=\mathsf A\Psi-\Psi\operatorname{diag}(i\nu,-i\nu),\qquad \Psi^*\mathsf J\Psi=\operatorname{diag}(1,-1),\qquad \big\langle|(\Psi_\pm)_1|^2\big\rangle_\theta=\nu'(k)\,.
\end{equation}
The characteristic exponent~$\nu(k)$ is smooth on~$[0,k_-]$ with~$\nu(0)=0$, $\nu'(0)=\frac{1}{\sqrt\ell}$ and~$|\nu'-1|\le C\alpha$ with an absolute constant~$C$.
\end{enumerate}
\end{theorem}

The constant~$C_{\rm gap}$ is absolute, so we can choose the geometry of the phase before~$p$. The form~$S$ increases on the growing and on the decaying solution, and~\eqref{eq:gap-form} bounds a compactly supported function by its image under~$\partial_\theta-\mathsf A$. The proof is in Appendix~\ref{sec:hill}, which uses no other section. The appendix also gives a form of~$\Psi$ which is regular at~$k=0$, and a bound for the current~$\frac{1}{k}\operatorname{Im}(\overline XX')$ by~$\int|X|^2\,d\theta$. We use both in Section~\ref{sec:transport}.

Let~$\xi$ be the Fourier variable dual to~$y$ and~$\lambda=\langle\xi\rangle=(1+|\xi|^2)^{\frac{1}{2}}$. A function of~$(\tau,\lambda)$ acts on functions of~$(\tau,y)$ as a multiplier of their Fourier transform in~$y$. We write~$\|\cdot\|_2$ for the norm of~$L^2(d\tau\,dy)$ and set~$c_*=c_\delta+100\delta$. For a smooth function~$c=c(\tau)$ the operator~$\mathcal L_c^*$ is defined by the right side of~\eqref{eq:adjoint}, so that~$(D+c)^2$ contains~$c'$.

\begin{theorem}[Adjoint inequalities]\label{prop:scalar}
Let the constants in rows~$1$ to~$8$ of Table~\ref{tab:constants} be chosen in this order, with~$\eps$ sufficiently small in terms of rows~$1$ to~$6$ and~$\overline h$ sufficiently small in terms of all preceding constants. The functions~$w$ are complex valued. The constants below do not depend on~$h_0\in(0,\overline h]$ or on the support of~$w$ in time.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item Let~$0<h_0\le \overline h$. Every smooth function~$w$ with compact support in~$\{\tau>0,\ \kappa>-\frac{1}{8}\}$ satisfies
\begin{equation} \label{eq:basic-adjoint}
 \|\lambda w\|_2+\|\min(1,h\lambda)\,\partial_\tau w\|_2\le C\|\mathcal L_{c_*}^*w\|_2\,.
\end{equation}
\item For every~$\overline c\ge c_*$ there are~$h_*,\iota_*,\overline C>0$ with the following property. Let~$\tau_1\ge0$ and let~$c(\tau)$ be smooth on~$[\tau_1,\infty)$ with~$c_*\le c\le\overline c$ and~$|c'|\le\iota_*$. Every smooth~$w$ with compact support in~$\{\tau>\tau_1,\ h<h_*,\ \kappa>-\frac{1}{8}\}$ satisfies
\begin{equation} \label{eq:large-shift}
 \|\lambda w\|_2+\|\partial_\tau w\|_2+\|h^{-1}w\|_2\le\overline C\left(\|\mathcal L_c^*w\|_2+\|{\bf1}_{h\lambda\le2}h^{-1}w\|_2\right)\,.
\end{equation}
\end{enumerate}
\end{theorem}

By duality~\eqref{eq:basic-adjoint} solves~$\mathcal Lq=F$ with the decay rate~$100\delta$ and without prescribed initial data. Inequality~\eqref{eq:large-shift} allows any larger rate, at the price of a term at low frequencies. Sections~\ref{sec:trajectories} and~\ref{sec:transport} contain the proof, which uses Theorem~\ref{prop:line}(ii) at bounded frequencies, Theorem~\ref{prop:gaps} inside the instability intervals, and~(P2) to~(P5) between them.

\subsection{The exact solution near the cone}

A bound in~$L^2$ controls neither the products in~\eqref{eq:remainder} nor the smoothness of~$q$. We therefore require faster decay at higher frequencies. Fix open balls~$\mathbb B_0,\mathbb B_1,\mathbb B_2$ of points~$y$ with center~$0$ and radii greater than one, $\overline{\mathbb B_0}\subset\mathbb B_1$, $\overline{\mathbb B_1}\subset\mathbb B_2$ and~$\overline{\mathbb B_2}\subset\{\kappa>-\frac{1}{8}\}$. Let~$C_b\ge10$ be a constant which is large in terms of the bounds for~$b^{ij}$. From the numbers~$k_j$ of Theorem~\ref{prop:gaps} select~$K_1<K_2<\dots$ with
\[ K_1>100C_b,\qquad K_{i+1}>10^5pC_b^4K_i\,. \]
For~$i\ge1$ let~$\phi_i$ be a smooth function on~$\R$ which vanishes on~$(-\infty,0]$, with~$0\le\phi_i'\le1$, $\phi_i'=1$ on some half-line~$[t_i,\infty)$ and~$\frac{\delta}{32}|\phi_i''|\le\iota_*$, where~$\iota_*$ is the number of Theorem~\ref{prop:scalar}(ii) for~$\overline c=c_*+\frac{i\delta}{32}$. For starting times~$0<A_1<A_2<\dots$ with~$A_i\to\infty$ set
\begin{equation} \label{eq:levels}
 f_j(\tau)=100\delta\tau+\frac{\delta}{32}\sum_{i=1}^j\phi_i(\tau-A_i),\qquad f(\tau)=\lim_{j\to\infty}f_j(\tau)\,,
\end{equation}
\begin{equation} \label{eq:weights}
 \mathcal W_s(\tau,\lambda)=e^{f_j(\tau)}\quad\text{with }j=\#\{i:h\lambda\ge sK_i\},\qquad s>0\,.
\end{equation}
Each level~$i$ adds the decay rate~$\frac{\delta}{32}$ above the frequency~$\frac{sK_i}{h}$ after the time~$A_i$, and~$\frac{f(\tau)}{\tau}\to\infty$. Let~$\mathcal X$ be the space of functions~$F$ on~$(\tau_*,\infty)\times\R^3$ with finite norm
\begin{equation} \label{eq:source}
 \|F\|_\mathcal X=\big\||\log h|^{\frac{1}{4}}\,\mathcal W_{1/C_b}\lambda^{-1}F\big\|_2+\big\||\log h|^{\frac{1}{4}}e^fh^{20}\lambda^3{\bf1}_{\lambda\ge h^{-2}}F\big\|_2\,.
\end{equation}
Let~$\mathcal S_n$ be the class of functions~$v$ with~$h^{-B}v\in L^2((\tau_*,\infty);H^n(\R^3))$ for every~$B>0$. Put~$\lambda_h=\lambda+h^{-1}$ and~$\varpi_4=1+(h^5\lambda)^4$.

\begin{theorem}[Regular right inverse]\label{prop:regular}
Let~$h_0>0$ be sufficiently small, and choose the times~$A_1,A_2,\dots$ one after the other, each sufficiently large depending on the preceding ones. For all sufficiently large~$\tau_*$ there is a real linear map~$F\mapsto q$ on~$\mathcal X$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item We have~$\mathcal Lq=F$ on~$(\tau_*,\infty)\times\mathbb B_1$, and
\begin{equation} \label{eq:regular}
 \|\mathcal W_{4C_b}\varpi_4q\|_2+\|\mathcal W_{4C_b}\varpi_4\lambda_h^{-1}\partial_\tau q\|_2\le C\|F\|_\mathcal X
\end{equation}
with~$C$ independent of~$\tau_*$. The support of~$q$ in~$y$ lies in a fixed compact subset of~$\mathbb B_2$.
\item Let~$F\in \mathcal X$ and let~$n\ge4$ be an integer. If~${\bf1}_{\lambda\ge h^{-4}}F\in\mathcal S_n$, then~${\bf1}_{\lambda\ge h^{-2}}q\in\mathcal S_{n+1}$. Moreover~$q\in L^2(I;H^{n+1}(\R^3))$ and~$\partial_\tau q\in L^2(I;H^n(\R^3))$ for every bounded interval~$I\subset(\tau_*,\infty)$.
\end{enumerate}
\end{theorem}

The same map serves for all~$n$, so~(ii) improves the regularity of one given solution. Below the frequency~$h^{-4}$ the inverse comes from Theorem~\ref{prop:scalar} by duality, with one weight that contains all levels. Above~$h^{-5}$ we solve backward from~$\tau=\infty$ and gain a derivative.

\begin{proposition}[Solution near the cone]\label{prop:near-cone}
For~$h_0,A_i$ and~$\tau_*$ as in rows~$9$ and~$10$ of Table~\ref{tab:constants} there is a real function~$q\in C^\infty((\tau_*,\infty)\times\mathbb B_0)$ which satisfies~\eqref{eq:remainder} and
\begin{equation} \label{eq:small-q}
 \sup_{y\in\mathbb B_0}|q(\tau,y)|\le Ch^{-20}e^{-100\delta\tau}=Ch_0^{-20}e^{-80\delta\tau}\,.
\end{equation}
\end{proposition}

We obtain~$q$ by a contraction in the unit ball of~$\mathcal X$. Every nonlinear term in~\eqref{eq:remainder} contains at least two factors~$q$, and one of them, of size~$O(h^{80})$, absorbs the factor~$h^{-2}$. Theorem~\ref{prop:regular} and Proposition~\ref{prop:near-cone} are proved in Section~\ref{sec:inverse-solution}.

\subsection{The order of the constants}

Table~\ref{tab:constants} lists all choices. The constants in a row depend only on the preceding rows and, within a row, only on those to their left. Letters which have not occurred so far are introduced in the sections named in the table. Any other constant chosen in a proof is used only in that proof.

\begin{table}[ht]
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}r@{\hspace{0.8em}}p{0.46\textwidth}@{\hspace{1.2em}}p{0.44\textwidth}@{}}
\hline
& Constants & Chosen in terms of\\
\hline
1 & Absolute constants: $C_{\rm gap}$, $k_-=\frac{1}{8}$, $l_0=10^{-7}$ (Sect.~\ref{sec:transport}); $C_0$, $k_+$, $n_0$; $\eta_*$; the amplitude~$D_*$ of the waves; the constants~$C_{\rm prop},D_{\rm prop}$ of propagation & $C_0$ by Theorem~\ref{prop:gaps}(iii) and the bound for the current (App.~\ref{sec:hill}); above~$k_+>\max(2C_{\rm gap},10^9)$ the control is~$\pm1$; $n_0$ small in terms of~$C_0$ (Sect.~\ref{sec:trajectories}); $C_0\eta_*<\frac{1}{4}$; $D_*$, $C_{\rm prop}$, $D_{\rm prop}$ in Sect.~\ref{sec:waves}, \ref{sec:transition}\\
2 & Orders of differentiation, among them~$n$ in Theorem~\ref{prop:phase-geometry}; the exponents in the interior linear estimate (Sect.~\ref{sec:interior}) & Proposition~\ref{prop:approx-wave}, backward from~\eqref{eq:residual}; Theorem~\ref{prop:line} with the orders~$40,41,48$\\
3 & $d_0$; $\Lambda$; $N$ and the frequencies of the waves & $d_0$ in terms of row~1, $\Lambda$ of~$d_0$ and row~1, $N$ of~$\Lambda$ and row~2\\
4 & The Laplacian~$-2A_*$ of the mean between the packets; $L_0$; bounds for~$\Gamma$; the shift~$c_0$ of the surfaces & Row~3 (Sect.~\ref{sec:waves}, \ref{sec:transition})\\
5 & $R_0$; $M_1$; $c_{\mathcal O},C_1$; the growth constants in the comparison estimates for the exact phase & $R_0$ in terms of~$\eta_*$ and rows~2 to~4; $M_1$ of rows~2 to~4 (Sect.~\ref{sec:transition}, \ref{sec:phase-wave})\\
6 & Accuracies: of the comparison, among them~$B_*$; of the contraction for the interior phase; of the residual. Then the number of terms in the expansions and the end~$M_2>M_1$ of the layer & Rows~1 to~5\\
7 & $\eps$, or equivalently~$p$. They fix~$\alpha$, $L$, $\kappa_+$, $J$, $a_p$, $k_j$, $w_j$ & $\eps$ is small in terms of rows~1 to~6 (Theorems~\ref{prop:phase-geometry}, \ref{prop:line}, \ref{prop:scalar}, Proposition~\ref{prop:approx-wave})\\
8 & $\delta_*,\gamma_*$; $\delta$, and with it~$c_*$; $\overline h$ & Theorems~\ref{prop:phase-geometry} and~\ref{prop:line}; $0<\delta\le\delta_*$, $200\delta\le\gamma_*$, $\delta<\frac{1}{4}$, $c_*>\frac{3}{4}$; $\overline h$ by Proposition~\ref{prop:approx-wave}, by the~$\iota$ of Theorem~\ref{prop:line}(ii) and by Theorem~\ref{prop:scalar}(i)\\
9 & $\mathbb B_0,\mathbb B_1,\mathbb B_2$ and cutoffs; $C_b$; $K_i$; $\phi_i$ & Bounds for~$b^{ij}$; $p$; the~$\iota_*$ of Theorem~\ref{prop:scalar} for~$\overline c=c_*+\frac{i\delta}{32}$\\
10 & $h_0$; $A_1$, $A_2$, \dots\ one after the other; $\tau_*$ & $h_0\le\min(\overline h,e^{-1})$; $A_i$ in terms of row~9, $h_0$ and~$A_1,\dots,A_{i-1}$; $\tau_*$ in terms of all~$A_i$\\
\hline
\end{tabular}
\medskip
\caption{The order of the constants.}\label{tab:constants}
\end{table}

Two points are essential. Rows~1 to~6 do not depend on~$p$. The growth constants in row~5 do not depend on the accuracies in row~6, which can therefore be chosen to absorb the growth.

\subsection{The Cauchy problem and the proof of Theorem~\ref{thm:main}}

We use the following classical facts, see~\cite{SSbook,Sogge}.

\begin{proposition}\label{prop:cauchy}
Let~$p>1$ be an odd integer and~$u_0,u_1\in C_c^\infty(\R^3;\R)$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item There are~$0<T_*\le\infty$ and a real smooth solution~$u$ of~\eqref{eq:nlw} on~$[0,T_*)\times\R^3$ which cannot be extended as a smooth solution to a longer interval. Every smooth solution on an interval~$[0,T')$ with the same data is a restriction of~$u$.
\item If~$T_*<\infty$, then~$\limsup_{t\uparrow T_*}\|u(t,\cdot)\|_{L^\infty(\R^3)}=\infty$.
\item Let~$0<b<r$, and let~$u,v$ be smooth solutions of~$\Box u+u^p=0$ on a neighborhood in~$[0,\infty)\times\R^3$ of the truncated cone~$\{0\le t\le b,\ |x|\le r-t\}$. If~$u=v$ and~$u_t=v_t$ for~$t=0$, $|x|\le r$, then~$u=v$ on the truncated cone.
\end{enumerate}
\end{proposition}

Part~(iii) follows from the energy identity in the truncated cone and Gronwall's inequality, since the difference~$d=u-v$ satisfies~$\Box d+\big(\sum_{j=0}^{p-1}u^{p-1-j}v^j\big)d=0$ with a bounded coefficient. By translation it implies the uniqueness in~(i). For~(ii), if~$\|u(t,\cdot)\|_{L^\infty}$ is bounded on~$[0,T_*)$ with~$T_*<\infty$, then~$\|u^p\|_{H^s}\le C_s\|u\|_{L^\infty}^{p-1}\|u\|_{H^s}$ and Gronwall's inequality bound all Sobolev norms, and local existence extends~$u$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{Step 1: Every large odd~$p$ occurs.} Fix the constants in rows~1 to~6 of Table~\ref{tab:constants}. They do not depend on~$p$. Hence there is~$\eps_0\in(0,\frac{1}{2}]$ such that Theorems~\ref{prop:phase-geometry}, \ref{prop:line} and~\ref{prop:scalar} and Proposition~\ref{prop:approx-wave} apply for all~$\eps\in(0,\eps_0)$ for which~\eqref{eq:scale} gives an odd integer~$p$. By the monotonicity of~$\eps^2e^{\frac{1}{\eps}}$ there is~$p_0>5$ such that every odd~$p\ge p_0$ has the form~\eqref{eq:scale} with some~$\eps\in(0,\eps_0)$. We increase~$p_0$ so that Theorem~\ref{prop:gaps} also holds. Fix an odd~$p\ge p_0$ and this~$\eps$, and then the constants in rows~8 to~10, which may depend on~$p$.

\emph{Step 2: A solution near the cone.} Let~$q$ be the function of Proposition~\ref{prop:near-cone} and~$u=A(V+\sigma^{-\frac{1}{2}}q)$. By Proposition~\ref{prop:approx-wave}(ii) there is~$C$ with~$|\psi_h|\le C$, and for fixed~$y$ the function~$\tau\mapsto \tau+\psi_h$ is increasing. Its values on~$(\tau_*,\infty)$ contain~$(\tau_*+C,\infty)$. Let~$T_0=e^{-\tau_*-C}$. In the coordinates~$(t,x)$ the function~$u$ is thus defined, real and smooth on the set~$\{0<t<T_0,\ \frac{x}{t}\in\mathbb B_0\}$, and it satisfies~$\Box u+u^p=0$ there by~\eqref{eq:remainder}. The radius of~$\mathbb B_0$ is greater than one, so this set is a neighborhood of~$\{0<t<T_0,\ |x|\le t\}$.

\emph{Step 3: Growth on the axis.} Let~$\tau_n\to\infty$ be a sequence of slow times at which~$\frac{1}{\delta h}$ is a multiple of~$2\pi$, and let~$t_n\downarrow0$ be the corresponding times on the axis~$y=0$. There~$V=P(0)+O(h^2)$ by~\eqref{eq:trial}, with~$P(0)>0$, and~$\sigma^{-\frac{1}{2}}q\to0$ by~\eqref{eq:small-q} and the bound for~$\sigma^{-\frac{1}{2}}$. Since~$tm\ge c$ and~$|\hat t-\tau|\le C$, we have~$m\ge ct^{-1}$ and~$h\le C_{h_0}t^\delta$. Therefore
\begin{equation} \label{eq:axis-growth}
 |u(t_n,0)|\ge\frac{P(0)}{2}A\ge c_{h_0}t_n^{-\alpha(1+\delta)}\longrightarrow\infty
\end{equation}
for all large~$n$.

\emph{Step 4: Compactly supported data.} Choose~$t_0\in(0,T_0)$ and a smooth cutoff~$\chi$ with compact support in~$t_0\,\mathbb B_0$ and~$\chi=1$ near~$|x|\le t_0$. We return to the original direction of time, with the new time zero at~$t_0$, and put~$\tilde u(s,x)=u(t_0-s,x)$ for~$0\le s<t_0$. Let~$v(s,x)$ be the maximal smooth solution with the data
\[ v(0,\cdot)=\chi\tilde u(0,\cdot)=\chi u(t_0,\cdot),\qquad v_s(0,\cdot)=\chi\tilde u_s(0,\cdot)=-\chi u_t(t_0,\cdot) \]
in~$C_c^\infty(\R^3;\R)$, given by Proposition~\ref{prop:cauchy}, and let~$[0,T_*)$ be its interval of existence. We claim~$T_*\le t_0$. Otherwise~$v$ is smooth on a neighborhood of the point~$s=t_0$, $x=0$ and hence bounded there. For every~$b\in(0,t_0)$ both~$\tilde u$ and~$v$ are smooth solutions near~$\{0\le s\le b,\ |x|\le t_0-s\}$, and their data at~$s=0$ agree on~$|x|\le t_0$. By Proposition~\ref{prop:cauchy}(iii) with~$r=t_0$ they agree on this set. Letting~$b\uparrow t_0$ gives~$v(t_0-t_n,0)=u(t_n,0)$ for all large~$n$, which contradicts~\eqref{eq:axis-growth}. Thus~$T_*\le t_0<\infty$, and Proposition~\ref{prop:cauchy}(ii) gives~$\limsup_{s\uparrow T_*}\|v(s,\cdot)\|_{L^\infty(\R^3)}=\infty$. This proves the theorem.
\end{proof}
\section{The radial solution and the angular waves}\label{sec:waves}

The phase equation has a radial solution which is smooth at the axis. It follows~$R=\frac{1}{\kappa}$ toward the light cone (Figure~\ref{fig:branches}), and the coefficient of~$R_\kappa$ in the equation stays positive along it. On the cone the coefficient is~$-\frac{1}{R}<0$, so it has to change its sign along a solution which starts at the axis and crosses the cone. In this section we construct an approximate solution~$G^{\mathrm{in}}$ of the phase equation with~$\delta=0$ on~$\kappa\ge\kappa_-=1-\eps^{\frac{1}{8}}$, the inner solution. It is radial for large~$\kappa$ and carries angular waves of size~$\eps$ in~$R^{\mathrm{in}}=2G^{\mathrm{in}}_\kappa$ near~$\kappa=1$. The main result is Lemma~\ref{lem:sign}: there is a surface~$\kappa=B(\tau,\omega)=1+O(\eps^2)$ on which the coefficient is negative, that is,
\[ B-\frac{1}{R^{\mathrm{in}}(B)}-\partial_\tau B+\frac{1}{4}|\nabla_\omega B|^2=-\eps^2\Gamma+O(\eps^3),\qquad \Gamma\ge\frac{c}{\Lambda^2N}>0\,. \]
The last two terms on the left appear because the surface moves and is not a sphere.

Section~\ref{sec:phase} writes the phase equation in two coordinate systems. Section~\ref{sec:radial} contains the properties of the radial solution that we use in the whole paper. In Section~\ref{sec:angular} we choose the waves and their supports. Section~\ref{sec:inner} describes the inner solution (Proposition~\ref{prop:incident}) and proves Lemma~\ref{lem:sign}. The construction of the inner solution in Section~\ref{sec:inward} can be skipped.

Unless stated otherwise, constants depend on rows~1 to~4 of Table~\ref{tab:constants} and on the orders of differentiation, and~$\eps$ is sufficiently small in terms of them. A bound holds \emph{with derivatives} if it also holds, with other constants, after any fixed number of derivatives in the variables of the function. On~$S_J$ we use the round metric. A bound is polynomial if it has the form~$C\eps^{-C}$. We write~$O(\eps^\infty)$ for a quantity which is at most~$C_j\eps^j$ for every~$j$. By~\eqref{eq:scale} we have~$\alpha=\frac{1}{L}e^{-\frac{1}{\eps}}=O(\eps^\infty)$, and this remains true after multiplication by a polynomial bound.

\subsection{The phase equation in two coordinate systems}\label{sec:phase}

\subsubsection*{The oscillator}
We first verify what we said about~$P$ in Section~\ref{sec:results}. An even solution of~$P''+P^p=0$ with~$P(0)>0$ satisfies~$(P')^2=\frac{2}{p+1}\big(P(0)^{p+1}-P^{p+1}\big)$. Hence it decreases to zero in the time
\[ \theta_0=P(0)^{-\frac{1}{\alpha}}\int_0^1\left(\frac{2}{p+1}(1-x^{p+1})\right)^{-\frac{1}{2}}dx<\infty\,. \]
Since~$p$ is odd, $-P(2\theta_0-\theta)$ solves the same equation with the same data at~$\theta_0$. Thus~$P(\theta+2\theta_0)=-P(-\theta)=-P(\theta)$ and the least period is~$4\theta_0$. It is equal to~$2\pi$ for exactly one value~$P(0)>0$. This proves that~$P$ exists and is unique, and that~$P(\theta+\pi)=-P(\theta)$.

\subsubsection*{Hyperbolic coordinates}
Inside the cone put~$\hat t_{\HH}=-\log\sqrt{t^2-|x|^2}$. With~$\rho,\omega,g$ from Section~\ref{sec:results} we have~$t=e^{-\hat t_{\HH}}\cosh\rho$, $|x|=e^{-\hat t_{\HH}}\sinh\rho$, $\hat t_{\HH}=\tau+g(\tau,\rho,\omega)$ and~$\hat t_\tau=1+g_\tau$. Let~$\nabla,\Delta$ denote the gradient and the Laplacian of the hyperbolic metric~$d\rho^2+\sinh^2\!\rho\,\frac{d\omega^2}{J^2}$ and put~$W=1-|\nabla g|^2$. The Minkowski metric is~$e^{-2\hat t_{\HH}}$ times the difference of~$d\hat t_{\HH}^2$ and the hyperbolic metric. As a function of~$(\hat t_{\HH},\rho,\omega)$ the slow time~$\tau$ has the time derivative~$\frac{1}{\hat t_\tau}$ and the gradient~$-\frac{\nabla g}{\hat t_\tau}$. Hence
\begin{equation} \label{eq:m-interior}
 m^2=\frac{e^{2\hat t_{\HH}}W}{\hat t_\tau^2}\,,
\end{equation}
and a graph with~$\hat t_\tau>0$ is admissible in Section~\ref{sec:results} if~$W>0$.

\begin{lemma}\label{lem:inverse}
Where~$\hat t_\tau,W>0$ we have
\begin{equation} \label{eq:inverse}
\frac{W}{\hat t_\tau}\mathcal B_\delta=\Delta g+\alpha\nabla g\cdot\nabla\log W+\ell(\partial_\tau+\delta)\frac{W}{\hat t_\tau}-2(1-\alpha)\,.
\end{equation}
\end{lemma}

\begin{proof}
We write~\eqref{eq:current} in the coordinates~$(\tau,\rho,\omega)$. The volume density relative to~$d\tau$ and the hyperbolic volume is~$\hat t_\tau e^{-4\hat t_{\HH}}$. The Minkowski gradient of~$\tau$ has the components~$e^{2\hat t_{\HH}}\big(\frac{W}{\hat t_\tau^2},\frac{\nabla g}{\hat t_\tau}\big)$, and~$[\Phi,\Phi]^\alpha$ times the differential of~$\Phi$ is~$e^{\ell\delta\tau}m^{2\alpha}d\tau$. The left side of~\eqref{eq:current} multiplied by the density is therefore the divergence of
\[ e^{\ell\delta\tau-2(1-\alpha)\hat t_{\HH}}W^\alpha\hat t_\tau^{-2\alpha}\left(\frac{W}{\hat t_\tau},\nabla g\right)\,. \]
By~\eqref{eq:m-interior} the right side is~$\frac{W}{\hat t_\tau}\mathcal B_\delta$ times the scalar factor in front of this vector. We divide by the factor. Its derivatives through~$\hat t_{\HH}$ contribute~$-2(1-\alpha)(W+|\nabla g|^2)=-2(1-\alpha)$. Its remaining derivatives contribute
\[ \ell\delta\frac{W}{\hat t_\tau}+\alpha\frac{W_\tau}{\hat t_\tau}-2\alpha\frac{W\partial_\tau\hat t_\tau}{\hat t_\tau^2}+\alpha\nabla g\cdot\nabla\log W-2\alpha\frac{\nabla g\cdot\nabla\hat t_\tau}{\hat t_\tau}\,. \]
Since~$W_\tau=-2\nabla g\cdot\nabla\hat t_\tau$, the last term equals~$\alpha\frac{W_\tau}{\hat t_\tau}$. The second, third and fifth terms add up to~$2\alpha\partial_\tau\frac{W}{\hat t_\tau}$. Together with~$\partial_\tau\frac{W}{\hat t_\tau}+\Delta g$ this gives~\eqref{eq:inverse}.
\end{proof}

\subsubsection*{Stationary graphs do not reach the cone}
Suppose that~$g$ solves~\eqref{eq:phase-equation} on all of hyperbolic space and does not depend on~$\tau$, and that~$g-\rho$ is bounded, as it is for every graph~$\psi$ which is continuous up to the light cone. Since~$\ell>1$, the function~$g-\frac{\rho}{\sqrt\ell}$ tends to infinity with~$\rho$ and attains its minimum. The minimum is not at~$\rho=0$, where some directional derivative of~$g$ is nonpositive. At the minimum~$\nabla g=\frac{1}{\sqrt\ell}\partial_\rho$ and~$W=\frac{2\alpha}{\ell}$, so that~$\alpha\nabla g\cdot\nabla\log W=-g_{\rho\rho}$ cancels the radial part of~$\Delta g$. The rest of~$\Delta g$ is at least~$\frac{2\coth\rho}{\sqrt\ell}$. Hence~\eqref{eq:inverse} gives
\[ 0\ge2\left(\frac{\coth\rho}{\sqrt\ell}-(1-\alpha)\right)+2\alpha\delta>0\,, \]
because~$1-\ell(1-\alpha)^2=\alpha^2(3-2\alpha)>0$. This is a contradiction. A solution which reaches the cone therefore depends on~$\tau$, whatever its angular variation is.

\subsubsection*{Coordinates through the light cone}
By~\eqref{eq:graph} we have~$\kappa=e^{\frac{1}{\eps}-2\rho}$, and~$\alpha L=e^{-\frac{1}{\eps}}$. Thus~$\rho=\frac{1}{2\eps}$ at~$\kappa=1$, and~$J=\sinh\frac{1}{2\eps}$ gives
\begin{equation} \label{eq:W-hat}
\begin{gathered}
 \rho=\frac{1}{2\eps}-\frac{1}{2}\log\kappa,\qquad \coth\rho=\frac{1+\alpha L\kappa}{1-\alpha L\kappa},\qquad \frac{J^2}{\sinh^2\rho}=\kappa b_J,\qquad b_J=\left(\frac{1-\alpha L}{1-\alpha L\kappa}\right)^2,\\
 g=\rho+\alpha G,\qquad g_\rho=1-\alpha\kappa R,\qquad \hat t_\tau=1+\alpha G_\tau,\\
 W=\alpha\kappa\hat W,\qquad \hat W=2R-\alpha\kappa R^2-\alpha b_J|\nabla_\omega G|^2\,.
\end{gathered}
\end{equation}
Since~$t-|x|=\alpha L\kappa(t+|x|)$, formula~\eqref{eq:m-interior} becomes
\begin{equation} \label{eq:m-outer}
 m^2=\frac{\hat W}{L(t+|x|)^2\hat t_\tau^2}\,.
\end{equation}
In this form the identity extends to~$\kappa\le0$, and there we need~$\hat t_\tau,\hat W>0$.

\begin{lemma}\label{lem:scaled}
Where~$|x|>0$ and~$\hat t_\tau,\hat W>0$, the expression~$\frac{\hat W\mathcal B_\delta}{2\hat t_\tau}$ equals
\begin{equation} \label{eq:scaled}
\begin{aligned}
 &\kappa R_\kappa+\frac{b_J}{2}\Delta_\omega G+\frac{2L}{1-\alpha L\kappa}+\left(\alpha-\frac{2\alpha L\kappa}{1-\alpha L\kappa}\right)R\\
 &\qquad -(1-\alpha\kappa R)\frac{\hat W_\kappa}{\hat W}+\frac{\alpha b_J}{2\hat W}\nabla_\omega G\cdot\nabla_\omega\hat W+\frac{\ell}{2}(\partial_\tau+\delta)\frac{\hat W}{\hat t_\tau}\,.
\end{aligned}
\end{equation}
If~$R>0$ and if~$L,\delta,\kappa,\frac{1}{R}$ and the derivatives of~$G$ of order at most two have polynomial bounds, then this expression is
\begin{equation} \label{eq:model}
 R_\tau+\left(\kappa-\frac{1}{R}\right)R_\kappa+\frac{1}{2}\Delta_\omega G+\delta R+2L+O(\alpha\eps^{-C})
\end{equation}
with a fixed~$C$. The error is~$\alpha$ times an expression which is affine in the second derivatives of~$G$. Its coefficients are smooth functions of~$\alpha,L,\delta,\kappa$ and the first derivatives of~$G$, and they have polynomial bounds with all their derivatives. Thus~\eqref{eq:model} also holds after a fixed number of derivatives if the corresponding derivatives of~$G$ have polynomial bounds.
\end{lemma}

\begin{proof}
First let~$\kappa>0$. We divide~\eqref{eq:inverse} by~$2\alpha\kappa$ and use~$\partial_\rho=-2\kappa\partial_\kappa$ and~\eqref{eq:W-hat}. From~$\Delta g$ we obtain~$R+\kappa R_\kappa+\coth\rho\,\big(\frac{1}{\alpha\kappa}-R\big)+\frac{b_J}{2}\Delta_\omega G$. The term with~$\log W=\log(\alpha\kappa)+\log\hat W$ gives
\[ -(1-\alpha\kappa R)\left(\frac{1}{\kappa}+\frac{\hat W_\kappa}{\hat W}\right)+\frac{\alpha b_J}{2\hat W}\nabla_\omega G\cdot\nabla_\omega\hat W\,. \]
The terms of these two expressions which contain no derivative of~$R$ or~$\hat W$ and no derivative in~$\omega$, together with the constant~$-\frac{1-\alpha}{\alpha\kappa}$, add up to
\[ (\coth\rho-1)\left(\frac{1}{\alpha\kappa}-R\right)+\alpha R,\qquad \coth\rho-1=\frac{2\alpha L\kappa}{1-\alpha L\kappa}\,, \]
and we obtain~\eqref{eq:scaled}. By~\eqref{eq:graph} the derivatives of~$\tau$ of order at most two are rational functions of~$t+|x|$, $\kappa$ and the derivatives of~$G$ of order at most two. Hence both sides of the asserted identity are rational in these variables. They agree for~$\kappa>0$ and thus wherever they are defined.

For the second assertion we compare the terms one by one. The functions~$b_J-1$, $\hat W-2R$ and~$\hat t_\tau-1$ are~$\alpha$ times smooth functions of the variables listed in the lemma. So are the differences of~$\frac{1}{\hat W}$, $\frac{1}{\hat t_\tau}$ from~$\frac{1}{2R}$, $1$, which have polynomial bounds since~$\alpha=O(\eps^\infty)$. The second derivatives of~$G$ enter~\eqref{eq:scaled} linearly, through~$R_\kappa$, $\Delta_\omega G$ and the derivatives of~$\hat W$ and~$\hat t_\tau$. This gives~\eqref{eq:model}.
\end{proof}

\subsection{The radial solution}\label{sec:radial}

Let~$g_b(\rho)$ be the radial solution, $v_b=g_b'$, and let~$G_b,R_b$ be the functions which belong to it by~\eqref{eq:graph}. We normalized it by~$G_b=0$ at~$\kappa=1$. For~$\delta=0$ and a function of~$\rho$, equation~\eqref{eq:inverse} with~$\mathcal B_\delta=0$ is
\begin{equation} \label{eq:radial}
 A_bv_b'=2(1-\alpha)-2v_b\coth\rho,\qquad v_b(0)=0\,,
\end{equation}
where
\[ W_b=1-v_b^2,\qquad A_b=1-\frac{2\alpha v_b^2}{W_b}=\frac{1-\ell v_b^2}{1-v_b^2},\qquad \Upsilon_b=\kappa A_b\,. \]
By~\eqref{eq:W-hat} we have~$R_b=\frac{1-v_b}{\alpha\kappa}=Le^{2\rho}(1-v_b)$. A direct calculation with~$\alpha\kappa R_b=1-v_b$ shows that~$\Upsilon_b$ is the exact coefficient of~$R_\kappa$ in~\eqref{eq:scaled} for~$G=G_b$ and~$\delta=0$.

\begin{lemma}\label{lem:center}
Equation~\eqref{eq:radial} has exactly one solution~$v_b$ on~$[0,\infty)$ which is smooth at the axis. It extends to an odd smooth function of~$\rho$, and with~$v_0=\coth\rho-\frac{\rho}{\sinh^2\rho}$ we have for~$\rho>0$
\begin{equation} \label{eq:center}
 0<v_b<1-\alpha,\qquad 0<v_b'\le2(1-v_b),\qquad (1-\alpha)v_0\le v_b\le v_0\,.
\end{equation}
Consequently~$0<A_b\le1$, $A_b$ is nonincreasing in~$\rho$, and~$R_b$ is nonincreasing in~$\kappa$. Moreover~$1-v_0\asymp(1+\rho)e^{-2\rho}$, and with absolute constants
\begin{equation} \label{eq:deficit}
 1-v_b\asymp W_b\asymp\alpha+(1+\rho)e^{-2\rho},\qquad 1-v_b>\alpha\,.
\end{equation}
\end{lemma}

\begin{proof}
Put~$v_b=\rho V$. Then~\eqref{eq:radial} becomes~$(\rho\partial_\rho+3)V=2(1-\alpha)+\rho^2f(\rho^2,V)$ with a function~$f$ which is analytic near~$\big(0,\frac{2(1-\alpha)}{3}\big)$. For bounded~$V$ this is equivalent to
\[ V(\rho)=\int_0^1t^2\big(2(1-\alpha)+(t\rho)^2f((t\rho)^2,V(t\rho))\big)\,dt\,. \]
On even holomorphic functions in a small disk the right side is a contraction of a ball about~$\frac{2(1-\alpha)}{3}$, because of the factor~$\rho^2$. The same holds for continuous functions on a short interval, and a solution which is smooth at the axis has~$V(0)=\frac{2(1-\alpha)}{3}$. This gives existence and uniqueness near the axis. The disk, the interval and the bounds are uniform in~$\alpha$.

For~$0\le v_b\le1-\alpha$ we have~$1-\ell v_b^2\ge1-\ell(1-\alpha)^2=\alpha^2(3-2\alpha)>0$, so~$A_b>0$. The right side of~\eqref{eq:radial} is positive at~$v_b=0$ and negative at~$v_b=1-\alpha$. Hence the solution stays between these values and exists for all~$\rho$. Suppose that~$v_b'$ has a first zero. There~$A_bv_b''=\frac{2v_b}{\sinh^2\rho}>0$, by differentiation of~\eqref{eq:radial}, but~$v_b''\le0$ since~$v_b'>0$ before. This contradiction shows~$v_b'>0$.

A direct calculation from~\eqref{eq:radial} gives
\[ v_b'=2(1-v_b\coth\rho)-\frac{2\alpha}{1-\ell v_b^2}\big((1-v_b)^2(1+2v_b)+2v_b^3(\coth\rho-1)\big)\le2(1-v_b\coth\rho)\,. \]
In particular~$v_b'\le2(1-v_b)$. Since~$A_b\le1$ we also have~$v_b'\ge2(1-\alpha)-2v_b\coth\rho$. Therefore~$2(1-\alpha)\sinh^2\rho\le(\sinh^2\!\rho\,v_b)'\le2\sinh^2\rho$, and integration proves the last part of~\eqref{eq:center}. The monotonicity of~$A_b$ follows from~$v_b'>0$, and that of~$R_b$ from~$(e^{2\rho}(1-v_b))'=e^{2\rho}(2(1-v_b)-v_b')\ge0$. The function~$1-v_0=\frac{\rho}{\sinh^2\rho}-\frac{e^{-\rho}}{\sinh\rho}$ is positive because~$e^{-\rho}\sinh\rho<\rho$, it tends to one as~$\rho\to0$, and it is asymptotic to~$4\rho e^{-2\rho}$ as~$\rho\to\infty$. This proves the estimate for~$1-v_0$. Finally~$\max(\alpha,1-v_0)\le1-v_b\le\alpha+1-v_0$ and~$1-v_b\le W_b\le2(1-v_b)$ give~\eqref{eq:deficit}.
\end{proof}

\begin{lemma}\label{lem:radial-expansion}
Let~$0<c<1$ be fixed. On~$c\le\kappa\le8\kappa_+$ one has
\begin{equation} \label{eq:radial-expansion}
 R_b=\frac{1}{\kappa}+2L+O(L^2\kappa),\qquad \Upsilon_b=2L\kappa^2(1+O(L\kappa))\,.
\end{equation}
More generally, there are numbers~$\gamma_1=2,\gamma_2,\gamma_3,\dots$ such that for every~$j\ge1$
\[ R_b=\frac{1}{\kappa}\left(1+\sum_{i=1}^{j}\gamma_i(L\kappa)^i+O_j\big((L\kappa)^{j+1}\big)\right)\,. \]
All these estimates persist under any fixed number of applications of~$\kappa\partial_\kappa$.
\end{lemma}

\begin{proof}
We consider~$X=\kappa R_b=\frac{1-v_b}{\alpha}$ as a function of~$t=L\kappa$. In this proof~$t$ is not the time. It satisfies an equation which has a formal solution in powers of~$t$. The coefficient of~$X_t$ is small but positive, so an error decays faster than every power of~$t$ as~$t$ decreases, and~$X$ is close to the formal solution.

By Lemma~\ref{lem:center} we have~$X>1$, $\alpha X<1$ and~$X_t>0$. We insert~$v_b=1-\alpha X$, $\coth\rho=\frac{1+\alpha t}{1-\alpha t}$ and~$\partial_\rho=-2t\partial_t$ in~\eqref{eq:radial} and obtain
\begin{equation} \label{eq:radial-ratio}
 tA_bX_t=X-1-2t\,\frac{1-\alpha X}{1-\alpha t},\qquad A_b=1-\frac{1}{X}+\alpha\frac{3-2\alpha X}{2-\alpha X}\,.
\end{equation}

\emph{Step 1: $X-1\asymp t$.} By~\eqref{eq:center} we have~$X-1\le\frac{1-v_0}{\alpha}\le C(1+\rho)t$, since~$e^{-2\rho}=\alpha t$. For~$\kappa\ge1$ this is at most~$\frac{Ct}{\eps}$, and~$X$ increases with~$t$. So there is an absolute constant~$c'>0$ with~$X-1\le1$ for~$t\le e^4c'\eps$. We only consider~$cL\le t\le e^4c'\eps$, where~$2\alpha\le t$ for small~$\eps$. Where~$X-1\ge4t$, the right side of the first equation in~\eqref{eq:radial-ratio} is at least~$\frac{1}{2}(X-1)$, and~$A_b\le X-1+2\alpha\le2(X-1)$. Hence~$tX_t\ge\frac{1}{4}$ there. As~$t$ decreases from~$e^4c'\eps$, the difference~$X-1$ thus falls below~$4t$ before~$t=c'\eps$, and it stays below since~$\partial_t(X-1-4t)>0$ where~$X-1=4t$. On the other hand~$X_t>0$ and~\eqref{eq:radial-ratio} give~$X-1>2t\,\frac{1-\alpha X}{1-\alpha t}\ge t$. Consequently
\[ t\le X-1\le4t,\qquad \frac{t}{2}\le A_b\le5t\qquad(cL\le t\le c'\eps)\,. \]

\emph{Step 2: The coefficients.} For~$\alpha=0$ equation~\eqref{eq:radial-ratio} multiplied by~$X$ is~$t(X-1)X_t=X(X-1-2t)$. It has exactly one solution~$1+\sum_{i\ge1}\gamma_it^i$ as a formal power series, because the coefficient of~$t^i$ determines~$\gamma_i$ in terms of the preceding ones, and~$\gamma_1=2$. For~$j\ge1$ let~$X_j$ be the sum of the terms of order at most~$j$ and~$Y=X-X_j$. Then~\eqref{eq:radial-ratio} takes the form
\begin{equation} \label{eq:radial-remainder}
 tA_bY_t=(1+O(t))\,Y+O(t^{j+1})\,.
\end{equation}
Here the factor of~$Y$ is a smooth function of~$t,\alpha,Y$, and the last term is a sum of~$t^{j+1}$ and~$\alpha$ multiplied by such functions. Indeed, for~$\alpha=Y=0$ only the terms of order at least~$j+1$ remain by the choice of the~$\gamma_i$, the derivative of~$A_b$ in~$X$ is multiplied by~$t\partial_tX_j=O(t)$, and~$\alpha=O(t^{j+1})$ for~$t\ge cL$ and small~$\eps$.

\emph{Step 3: $Y=O(t^{j+1})$.} Let~$K$ be large. Where~$|Y|\ge Kt^{j+1}$, equation~\eqref{eq:radial-remainder} and~$A_b\le5t$ give
\[ \partial_t\log|Y|\ge\frac{1}{2tA_b}\ge\frac{1}{10t^2}>\partial_t\log(Kt^{j+1})\,. \]
Hence, if~$|Y|>Kt^{j+1}$ at some~$t\le c'\eps$, then the same holds up to~$c'\eps$, and integration gives
\[ |Y(t)|\le|Y(c'\eps)|\exp\left(-\frac{1}{10}\left(\frac{1}{t}-\frac{1}{c'\eps}\right)\right)\,. \]
Here~$Y(c'\eps)$ is bounded by Step~1. For~$t\le\frac{c'\eps}{2}$ the right side is smaller than every power of~$t$. In both cases~$Y=O(t^{j+1})$. This covers~$\kappa\le8\kappa_+$ since~$8L\kappa_+=8L_0\eps^{2-\frac{1}{32}}\le\frac{c'\eps}{2}$.

\emph{Step 4: Derivatives.} We claim~$\partial_t^kY=O(t^{j+1-2k})$ for~$0\le2k\le j$. Suppose that this holds for all orders less than~$k\ge1$, and apply~$\partial_t^{k-1}$ to~\eqref{eq:radial-remainder}. Each term on the right contains a derivative of~$t^{j+1}$, a factor~$\alpha$ or some~$\partial_t^iY$ with~$i\le k-1$, and all other factors are bounded. So the right side is~$O(t^{j+3-2k})$. For~$1\le i\le k-1$ the derivative~$\partial_t^i(tA_b)$ is bounded, hence the terms~$\partial_t^i(tA_b)\,\partial_t^{k-i}Y$ on the left have the same bound. Therefore~$tA_b\partial_t^kY=O(t^{j+3-2k})$, and~$tA_b\ge\frac{t^2}{2}$ proves the claim. Given~$j$ and~$k$, we use it for~$j+2k$ in place of~$j$ and find
\[ \partial_t^k(X-X_j)=\partial_t^k(X-X_{j+2k})+\partial_t^k(X_{j+2k}-X_j)=O(t^{j+1-k})\,. \]
Since~$R_b=\frac{X}{\kappa}$ and~$\kappa\partial_\kappa=t\partial_t$, this proves the expansion of~$R_b$. By~\eqref{eq:radial-ratio} we have~$\frac{\Upsilon_b}{\kappa}=1-\frac{1}{X}+O(\alpha)=2t+O(t^2)$ with the same derivatives.
\end{proof}

We collect the bounds of the radial solution that we need between the axis and~$\kappa=\kappa_+$.

\begin{lemma}\label{lem:radial-bounds}
Let~$\rho_+=\frac{1}{2\eps}-\frac{1}{2}\log\kappa_+$ be the value of~$\rho$ at~$\kappa=\kappa_+$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item We have~$A_b\ge c\,\eps^2\kappa_+$ for~$0\le\rho\le\rho_++1$, and~$R_b\le\frac{2}{\kappa_+}$ for~$\kappa\ge\kappa_+$.
\item With an absolute constant~$C$,
\begin{equation} \label{eq:radial-primitive}
 0\le g_b-\rho\le\int_0^{\frac{1}{2\eps}}(1-v_b)\,d\rho\le C\qquad\text{for }0\le\rho\le\frac{1}{2\eps}\,.
\end{equation}
\item For~$1\le\rho\le\rho_++1$ and every~$j\ge1$,
\begin{equation} \label{eq:radial-derivatives}
 |\partial_\rho^jv_b|\le C_j\eps^{-C_j}(1-v_b)\,.
\end{equation}
All derivatives of~$A_b,\frac{\alpha}{W_b}$ and~$\frac{v_b'}{W_b}$ have polynomial bounds there. On the ball~$\rho\le2$ the function~$g_b$ is smooth on hyperbolic space with bounds independent of~$\eps$, and~$W_b\ge c$ with an absolute constant~$c$.
\item For all~$\rho>0$,
\begin{equation} \label{eq:radial-frame}
 \coth\rho-\frac{v_bv_b'}{W_b}\ge\frac{1-v_b}{1+v_b},\qquad A_bW_b\left(\coth\rho-\frac{v_bv_b'}{W_b}\right)\ge2e^{-2\rho}\,.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since~$A_b$ is nonincreasing in~$\rho$, it is at least its value at~$\rho_++1$, that is, at~$\kappa=e^{-2}\kappa_+$. By~\eqref{eq:radial-expansion} this value is~$2Le^{-2}\kappa_+(1+o(1))$. For~$\kappa\ge\kappa_+$ we have~$R_b\le R_b(\kappa_+)=\frac{1+o(1)}{\kappa_+}$ by monotonicity.

(ii) Because~$g_b=\rho$ at~$\rho=\frac{1}{2\eps}$, we have~$g_b-\rho=\int_\rho^{\frac{1}{2\eps}}(1-v_b)$, and by~\eqref{eq:deficit} the integral from zero is at most~$C\big(\frac{\alpha}{\eps}+1\big)$.

(iii) By~\eqref{eq:deficit} and~$\rho\ge1$, the function~$\coth\rho-1$ and its derivatives are at most~$C(1-v_b)$. Suppose that~\eqref{eq:radial-derivatives} holds for the orders~$1,\dots,j$, where~$j\ge0$. Then the derivatives of~$W_b$ of these orders are at most~$C\eps^{-C}W_b$, and those of~$\frac{\alpha}{W_b}\le1$ and of~$A_b$ have polynomial bounds. The right side of~\eqref{eq:radial},
\[ 2(1-v_b)-2\alpha-2v_b(\coth\rho-1)\,, \]
and its derivatives of order at most~$j$ are at most~$C\eps^{-C}(1-v_b)$. Differentiating~\eqref{eq:radial} $j$ times and dividing by~$A_b\ge c\,\eps^2\kappa_+$, we obtain~\eqref{eq:radial-derivatives} for~$j+1$. This proves the first two assertions. On~$\rho\le2$ we have~$1-v_b\ge1-v_0\ge c$, so~$A_b\ge c$ for small~$\alpha$. The analytic solution near the axis and the equation away from it give uniform bounds, and an even smooth function of~$\rho$ is smooth on hyperbolic space.

(iv) The first inequality follows from~$\coth\rho\ge1$ and~$v_b'\le2(1-v_b)$. By~\eqref{eq:radial} and~$A_bW_b=1-\ell v_b^2$ the left side of the second one equals
\[ (1+(1-2\alpha)v_b^2)\coth\rho-2(1-\alpha)v_b=(1+(1-2\alpha)v_b^2)(\coth\rho-1)+(1-v_b)(1-(1-2\alpha)v_b)\,. \]
The last term is positive and~$\coth\rho-1\ge2e^{-2\rho}$.
\end{proof}

\subsubsection*{Variation over the sphere is necessary}
Let~$R$ solve the leading part of~\eqref{eq:model} with~$\delta=0$ up to errors~$O(\eps^\infty)$, and suppose that~$R$ changes from~$R_b$ at~$\kappa=\kappa_+$ to values near one at~$\kappa=\frac{1}{2}$. We denote by a bar the mean over~$S_J$ and over the time angles. The mean of the equation is
\[ \left(\kappa-\frac{1}{\overline R}\right)\partial_\kappa\overline R+\partial_\kappa\left(\log\overline R-\overline{\log R}\right)=-2L+O(\eps^\infty)\,. \]
The first factor is positive at~$\kappa_+$ and negative at~$\frac{1}{2}$. Where it vanishes, the nonnegative function~$\log\overline R-\overline{\log R}$ has a strictly negative derivative and is therefore positive. Thus~$R$ must vary on the very sphere on which its mean crosses~$\frac{1}{\kappa}$.

\subsection{Angular waves and their supports}\label{sec:angular}

Variation of size~$\eps$ in~$R$ changes the coefficient~$\kappa-\frac{1}{R}$ at first order. We compensate this change by evaluating the equation on a surface~$\kappa=B$ that moves with the waves. The mean of what remains at second order has a positive quadratic and a cubic part. We choose the waves so that the cubic part is negative and larger, although the slope of every single wave is small.

\subsubsection*{The leading equation on a surface}
We call
\begin{equation} \label{eq:flat}
 R_\tau+\left(\kappa-\frac{1}{R}\right)R_\kappa+\frac{1}{2}\Delta_\omega G+2L=0,\qquad R=2G_\kappa\,,
\end{equation}
the leading equation. Our solutions depend on~$\tau$ through~$\Theta=\frac{\Omega \tau}{\eps}\in\T^2$ and oscillate on~$S_J$ with a wavelength of order~$\eps$. Put
\[ \partial_\Omega=\Omega\cdot\partial_\Theta=\eps\partial_\tau,\qquad \mathcal K=\frac{\Lambda}{10N}\partial_\Theta\,. \]
On a chart of~$S_J$ with coordinates~$\omega\in\R^2$ we describe a function on~$\T^2\times S_J$ by a function~$f(\Theta,\omega)$ of independent variables, evaluated at a translated angle,
\begin{equation} \label{eq:chart}
 f\left(\Theta+\frac{\Lambda\omega}{10N\eps},\omega\right),\qquad\text{so that}\qquad \eps\nabla_\omega=\mathcal K+\eps\partial_\omega
\end{equation}
in the flat metric. Here and below~$\partial_\tau,\nabla_\omega,\Delta_\omega$ are derivatives of the function on~$\T^2\times S_J$, and~$\partial_\omega$ keeps the translated angle fixed. We write~$\av{\cdot}_\Theta$ for the mean over~$\T^2$ at fixed~$\omega$. The translation does not change it.

For a function~$B$ on~$\T^2\times S_J$ and a function~$R$ of~$(\Theta,\kappa,\omega)$ let~$R(B)$ be the value at~$\kappa=B$, and define the normal coefficient
\begin{equation} \label{eq:tilt}
 \mathcal N_B(R)=B-\frac{1}{R(B)}-\partial_\tau B+\frac{1}{4}|\nabla_\omega B|^2\,.
\end{equation}
The left side of the leading equation at~$\kappa=B$ is
\begin{equation} \label{eq:graph-identity}
 \mathcal N_B(R)R_\kappa(B)+\partial_\tau(R(B))+2L+\frac{1}{2}\Delta_\omega(G(B))-\frac{1}{4}R(B)\Delta_\omega B-\frac{1}{2}\nabla_\omega B\cdot\nabla_\omega(R(B))\,.
\end{equation}
This follows from the chain rule, since for example~$\Delta_\omega(G(B))=(\Delta_\omega G)(B)+(\nabla_\omega R)(B)\cdot\nabla_\omega B+\frac{1}{2}R_\kappa(B)|\nabla_\omega B|^2+\frac{1}{2}R(B)\Delta_\omega B$. We take the mean over~$\Theta$ and write the last term of~\eqref{eq:graph-identity} as the sum of a divergence and~$\frac{1}{2}R(B)\Delta_\omega B$. The mean of the left side of~\eqref{eq:flat} at~$\kappa=B$ is therefore
\begin{equation} \label{eq:tilt-mean}
 \av{\mathcal N_B(R)R_\kappa(B)}_\Theta+2L+\frac{1}{4}\av{R(B)\Delta_\omega B}_\Theta+\frac{1}{2}\Delta_\omega\av{G(B)}_\Theta-\frac{1}{2}\diver_\omega\av{R(B)\nabla_\omega B}_\Theta\,.
\end{equation}

\subsubsection*{Many triples of waves}
We use the~$4N-1$ labels
\begin{equation} \label{eq:labels}
 (10N+i,\,10N),\qquad (j,\,30N),\qquad (10N+k,\,40N)\,,
\end{equation}
where~$0\le i,j<N$ and~$0\le k\le2N-2$, and denote them by~$\mathbf m_1,\dots,\mathbf m_{4N-1}$. For~$0\ne\mathbf m\in\mathbb Z^2$ put
\begin{equation} \label{eq:frequencies}
 n_{\mathbf m}=\Omega\cdot\mathbf m,\qquad \eta_{\mathbf m}=\frac{\Lambda\mathbf m}{10N},\qquad v_{\mathbf m}=\frac{\eta_{\mathbf m}}{2n_{\mathbf m}},\qquad \lambda_{\mathbf m}=\frac{|\eta_{\mathbf m}|^2}{4n_{\mathbf m}}=n_{\mathbf m}|v_{\mathbf m}|^2\,,
\end{equation}
and write~$n_i,\eta_i,v_i,\lambda_i$ for~$\mathbf m=\mathbf m_i$. These are the temporal and the angular frequency, the velocity and the radial frequency of the~$i$th wave. Since~$\Omega=\frac{(1,\sqrt2)}{10N}$ we have~$1\le n_i\le8$ and~$\Lambda\le|\eta_i|\le5\Lambda$, hence~$|v_i|\asymp\Lambda$ and~$\lambda_i\asymp\Lambda^2$ with absolute constants. The number~$\lambda_i$ is chosen so that~$e^{i(\mathbf m_i\cdot\Theta-\lambda_iz)}$ is annihilated by the operator~$2\partial_\Omega\partial_z+\frac{1}{2}\mathcal K^2$, the principal part of~\eqref{eq:flat} near~$R=\frac{1}{\kappa}$ in the variable~$z=\frac{\kappa-1}{\eps}$. For a smooth function~$Q$ on~$\T^2$ with mean zero put
\begin{equation} \label{eq:cubic}
 \mathcal J=\frac{1}{4}\left\langle|\mathcal KQ|^2+\mathcal K^2Q\left((\partial_\Omega Q)^2-\frac{1}{4}|\mathcal KQ|^2\right)\right\rangle_\Theta\,.
\end{equation}
In the proof of Lemma~\ref{lem:sign} we will see that~$\eps^2\mathcal J$ is the contribution of the waves to~\eqref{eq:tilt-mean}.

\begin{lemma}\label{lem:triples}
The labels~\eqref{eq:labels} are pairwise nonparallel. For every sufficiently large~$\Lambda$ and every~$N\ge1$ there are phases~$\varphi_i$ such that, for all numbers~$D_*>0$ and~$0\le\chi_{\rm p}\le1$, the function~$Q$ with
\[ \partial_\Omega Q=a_0\sum_i\cos(\mathbf m_i\cdot\Theta+\varphi_i),\qquad a_0=\frac{D_*\chi_{\rm p}}{\Lambda^2N},\qquad \av{Q}_\Theta=0 \]
satisfies
\[ \mathcal J=\frac{c_2D_*^2\chi_{\rm p}^2-c_3D_*^3\chi_{\rm p}^3}{\Lambda^2N}\,, \]
where~$c_2,c_3$ do not depend on~$D_*,\chi_{\rm p}$ and lie between positive absolute constants. In particular we can fix an absolute constant~$D_*$ such that~$\mathcal J\le-\frac{1}{\Lambda^2N}$ for~$\chi_{\rm p}=1$, while~$a_0\lambda_i\le\frac{C}{N}$ for every~$i$ with an absolute constant~$C$.
\end{lemma}

\begin{proof}
In the three groups of~\eqref{eq:labels} the quotients of the first by the second coordinate are distinct and lie in the disjoint intervals~$[1,\frac{11}{10}]$, $[0,\frac{1}{30}]$ and~$[\frac{1}{4},\frac{3}{10}]$. This proves the first assertion. The second coordinates are~$1,3,4$ in units of~$10N$, and the only relation~$x+y=z$ among these numbers is~$1+3=4$. Hence the sums of three labels~$\pm\mathbf m_i$ that vanish are, up to order and a common sign, the~$N^2$ triples~$\mathbf m_i+\mathbf m_j=\mathbf m_l$ given by~$(10N+i,10N)+(j,30N)=(10N+i+j,40N)$.

Take the phases~$0,0,\frac{\pi}{2}$ in the three groups. The terms of~$Q$ are~$\frac{a_0}{n_i}\sin(\mathbf m_i\cdot\Theta+\varphi_i)$, so the quadratic part of~$\mathcal J$ is~$\frac{a_0^2}{2}\sum_i|v_i|^2$. For a triple~$\mathbf m_i+\mathbf m_j=\mathbf m_l$ the mean of the sine with index~$l$ times the cosines with indices~$i,j$ is~$\frac{1}{4}$, and with the sine at~$i$ or~$j$ instead it is~$-\frac{1}{4}$. The contribution of the triple to~$\mathcal J$ is therefore
\[ \frac{a_0^3}{2}\left(\lambda_i+\lambda_j-\lambda_l+\frac{|\eta_l|^2\eta_i\cdot\eta_j-|\eta_i|^2\eta_j\cdot\eta_l-|\eta_j|^2\eta_i\cdot\eta_l}{16n_in_jn_l}\right)\,. \]
Since~$\eta_l=\eta_i+\eta_j$, the numerator is~$-2\det(\eta_i,\eta_j)^2$. Since~$n_i=\frac{1}{\Lambda}(1,\sqrt2)\cdot\eta_i$, we have
\[ \lambda_i+\lambda_j-\lambda_l=\frac{|n_i\eta_j-n_j\eta_i|^2}{4n_in_jn_l}=\frac{3\det(\eta_i,\eta_j)^2}{4\Lambda^2n_in_jn_l}\,. \]
Thus the triple contributes~$\frac{a_0^3}{2}\big(1-\frac{\Lambda^2}{6}\big)(\lambda_i+\lambda_j-\lambda_l)$. For labels~$(10N+i,10N)$ and~$(j,30N)$ the determinant is~$\Lambda^2\big(3+\frac{3i-j}{10N}\big)\in[2\Lambda^2,4\Lambda^2]$, so the last factor is comparable to~$\Lambda^2$. There are~$4N-1$ quadratic terms of size~$a_0^2\Lambda^2$ and~$N^2$ triples of size~$a_0^3\Lambda^4$. This proves the formula for~$\mathcal J$. The remaining assertions follow, since~$c_3D_*^3-c_2D_*^2\ge1$ for large~$D_*$ and~$a_0\lambda_i\le\frac{CD_*}{N}$.
\end{proof}

Since~$|\partial_\Omega Q|\le\frac{\sqrt3}{\Lambda}|\mathcal KQ|$, formula~\eqref{eq:cubic} shows for~$\Lambda\ge4$ that~$\mathcal J$ can only be negative if~$\frac{1}{4}|\mathcal K^2Q|>1$ somewhere. By~\eqref{eq:trace} below, $-\frac{1}{4}\mathcal K^2Q$ is the oscillating part of~$R_\kappa$ at~$\kappa=1$. Each wave contributes only~$O(\frac{1}{N})$ to it, but the sum is not small. Section~\ref{sec:interior} deals with this.

\subsubsection*{Packets on the sphere}
The waves must leave a part of the sphere free, since the trajectories in Section~\ref{sec:trajectories} need regions in which~$R_\kappa<0$. In these regions the cubic term is absent, and we obtain the sign from the term~$\frac{1}{2}\Delta_\omega\av{G(B)}_\Theta$ in~\eqref{eq:tilt-mean} instead. Let~$d_0,\Lambda,N$ be as in row~3 of Table~\ref{tab:constants}, and put~$d_1=\eps^{-\frac{1}{256}}$. Take a maximal set of points of~$S_J$ with mutual distances at least~$20d_1$, the centers of the charts. In the ball of radius~$d_1$ about each of them take a maximal set of points with mutual distances at least~$d_0$ which contains the center. These are the centers of the packets. Their number in each chart is comparable to~$\big(\frac{d_1}{d_0}\big)^2$. On the balls of radius~$6d_1$ about the centers of the charts, which are disjoint, we use geodesic normal coordinates~$\omega\in\R^2$. In polar coordinates the metric is
\begin{equation} \label{eq:chart-metric}
 dr^2+J^2\sin^2\!\Big(\frac{r}{J}\Big)\,d\varphi^2,\qquad r=|\omega|\le6d_1\,.
\end{equation}
Since~$J=\sinh\frac{1}{2\eps}$, it differs from the flat metric~$|d\omega|^2$ by~$O(\eps^\infty)$ with derivatives.

\begin{lemma}\label{lem:envelopes}
One can choose a smooth function~$0\le\chi_{\rm p}\le1$ and a smooth function~$F$ on~$S_J$, and constants~$A_*,L_0>0$, such that
\begin{equation} \label{eq:envelope}
 2L_0+\mathcal J+\frac{F}{2}\le-\frac{c}{\Lambda^2N},\qquad A_*>2L_0\,.
\end{equation}
Here~$\mathcal J$ uses the value~$\chi_{\rm p}(\omega)$ in Lemma~\ref{lem:triples}. Outside the balls of radius~$\frac{d_0}{10}$ about the centers of the packets we have~$\chi_{\rm p}=0$ and~$F=-2A_*$. The integral of~$F$ vanishes over the Voronoi region of each center of a chart, that is, over the set of points of~$S_J$ for which this center is the closest one. The functions~$\chi_{\rm p}$ and~$\Lambda^2NF$ are bounded with derivatives independently of~$\eps,\Lambda,N$, and~$c>0$ is an absolute constant.
\end{lemma}

\begin{proof}
Let~$\chi_{\rm p}$ be the sum of identical radial cutoffs about the centers of the packets, equal to one up to the radius~$\frac{d_0}{20}$ and zero outside a slightly larger one. By Lemma~\ref{lem:triples} we have~$\Lambda^2N\mathcal J\le c_2D_*^2$ for all~$0\le\chi_{\rm p}\le1$. We define~$\Lambda^2NF$ as the sum of three terms. The first is the constant~$-2\Lambda^2NA_*$, with~$\Lambda^2NA_*>0$ still to be chosen. The second is~$-2(c_2D_*^2+1)$ times a cutoff which is one where~$0<\chi_{\rm p}<1$ and is supported in slightly larger annuli between the radii~$\frac{d_0}{30}$ and~$\frac{d_0}{10}$. The third is a nonnegative function of height at most~$\frac{1}{2}$ supported in the balls of radius~$\frac{d_0}{30}$.

Each Voronoi region contains the ball of radius~$10d_1$ about its center and lies in the ball of radius~$20d_1$. Hence the balls of radius~$\frac{d_0}{30}$ about the centers of the packets fill at least a fixed fraction of its area. If~$\Lambda^2NA_*$ and the relative widths of the annuli are sufficiently small absolute constants, then a third term of height~$\frac{1}{2}$ has an integral that exceeds the absolute value of the integral of the first two. Multiplying it in each region by a factor in~$[0,1]$, we obtain~$\int F=0$ there. The third term vanishes near the boundary of the region, so~$F$ is smooth with the asserted bounds.

Put~$L_0=\frac{A_*}{16}$. We multiply the left side of~\eqref{eq:envelope} by~$\Lambda^2N$. It is at most~$-\frac{7}{8}\Lambda^2NA_*$ where~$\chi_{\rm p}=0$. Where~$0<\chi_{\rm p}<1$ the second term cancels the bound for~$\mathcal J$ and leaves at most~$-1$. Where~$\chi_{\rm p}=1$ we obtain at most~$-1+\frac{1}{4}$ by Lemma~\ref{lem:triples}. This proves~\eqref{eq:envelope}.
\end{proof}

\subsubsection*{A slowly varying mean}
The mean of the inner solution will satisfy a heat equation in which~$\kappa$ plays the role of time. It must decay as~$\kappa\to\infty$, and at~$\kappa=1$ its Laplacian should be the function~$F$. Both are possible up to a small error, because the integrals of~$F$ over the Voronoi regions vanish.

\begin{lemma}\label{lem:heat}
Suppose that~$f(\kappa,\omega)$ for~$\kappa\ge\kappa_-$ is, with derivatives, at most~$C_j(1+\frac{\kappa}{d_1^4})^{-j}$ for every~$j$. There is a solution of~$(\partial_\kappa-\frac{1}{4}\Delta_\omega)U=f$ which satisfies these bounds with an extra factor~$d_1^4$. If the bounds of the source are~$C_j(1+\kappa)^{-j}$, then the bounds of the solution improve to~$C_j(1+\frac{\kappa}{d_1^4})^{-j}$, still on the longer scale. In the latter case there is also a solution~$\bar G_0$ which satisfies, with derivatives in~$\omega$ and with the function~$F$ of Lemma~\ref{lem:envelopes},
\begin{equation} \label{eq:heat-trace}
 \Delta_\omega\bar G_0(1)=F+O(\eps^{\frac{1}{256}})\,.
\end{equation}
For~$\bar G_0$ itself we allow the extra factor~$d_1^4$, while for~$\Delta_\omega\bar G_0$ and~$\partial_\kappa\bar G_0$ the decay bounds on the scale~$d_1^4$ hold, with derivatives, without that factor.
\end{lemma}

The proof is in Appendix~\ref{app:tools}.

\subsection{The inner solution and the sign of the normal coefficient}\label{sec:inner}

The inner solution is a finite sum of profiles. A profile is a function~$f(\kappa,z,\Theta,\omega)$ of independent variables, evaluated at~$z=\frac{\kappa-1}{\eps}$ and in the charts at the translated angle~\eqref{eq:chart}. For profiles~$\partial_\kappa$ keeps~$z$ fixed, so the derivative in~$\kappa$ after the substitution is~$\partial_\kappa+\frac{1}{\eps}\partial_z$. Bounds with derivatives refer to the independent variables and are uniform in~$z,\Theta$. In each chart we extend~$\chi_{\rm p}$ by zero from~$|\omega|\le6d_1$ to~$\omega\in\R^2$. Let~$\chi_{\rm c}(\omega)$ be a smooth cutoff with~$\chi_{\rm c}=1$ for~$|\omega|\le3d_1$ and~$\chi_{\rm c}=0$ for~$|\omega|\ge4d_1$. From now on~$a_0(\omega)$ and~$Q(\Theta,\omega)$ are the amplitude and the function of Lemma~\ref{lem:triples} for~$\chi_{\rm p}=\chi_{\rm p}(\omega)$, and~$\vartheta_i=\mathbf m_i\cdot\Theta-\lambda_iz+\varphi_i$ is the phase of the~$i$th wave.

\begin{proposition}[Inner solution]\label{prop:incident}
There are real functions~$\bar G_j(\kappa,\omega)$ and profiles~$\tilde G_j(\kappa,z,\Theta,\omega)$ on~$\kappa\ge\kappa_-$, $j=0,1,2,\dots$, with the following properties. The bounds hold with derivatives.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item \emph{Waves.} We have~$2\partial_z\tilde G_0=q^{\mathrm{in}}$ with~$q^{\mathrm{in}}=\chi_{\rm c}\sum_iq_i^{\mathrm{in}}(\kappa,\omega,\vartheta_i)$, where~$q_i^{\mathrm{in}}$ is the smooth solution of
\begin{equation} \label{eq:inward-burgers}
 (\partial_\kappa+v_i\cdot\partial_\omega)q_i^{\mathrm{in}}+|v_i|^2q_i^{\mathrm{in}}+n_i|v_i|^4\kappa^2q_i^{\mathrm{in}}\partial_\vartheta q_i^{\mathrm{in}}=0,\qquad q_i^{\mathrm{in}}(1,\omega,\vartheta)=a_0(\omega)\cos\vartheta
\end{equation}
for~$\omega\in\R^2$, with period~$2\pi$ and mean zero in~$\vartheta$. The support of~$q_i^{\mathrm{in}}(\kappa,\cdot)$ is contained in~$\supp\chi_{\rm p}+(\kappa-1)v_i$. With absolute constants~$C,c$
\begin{equation} \label{eq:damping}
 |q_i^{\mathrm{in}}|+|\partial_\vartheta q_i^{\mathrm{in}}|\le\frac{C}{\Lambda^2N}e^{-c\Lambda^2\max(\kappa-1,0)}\,,
\end{equation}
and with derivatives~$q_i^{\mathrm{in}}$ is at most~$C_s(1+\kappa)^{-s}$ for every~$s$.
\item \emph{Mean.} The function~$\bar G_0$ satisfies~\eqref{eq:heat-trace} and
\begin{equation} \label{eq:first-heat}
 \Big(\partial_\kappa-\frac{1}{4}\Delta_\omega\Big)\bar G_0=\frac{1}{4}\partial_\kappa\big(\kappa^2\av{(q^{\mathrm{in}})^2}_\Theta\big)\,.
\end{equation}
\item \emph{Bounds and supports.} For every~$s\ge0$
\begin{equation} \label{eq:inward-bounds}
\begin{aligned}
 |\tilde G_j|&\le C_{j,s}\,d_1^{16j}(1+\kappa)^{-s}(1+\dist(\omega,\supp\chi_{\rm p}))^{-s},\\
 |\bar G_j|&\le C_{j,s}\,d_1^{16j+4}\left(1+\frac{\kappa}{d_1^4}\right)^{-s}\,.
\end{aligned}
\end{equation}
For~$\tilde G_1$ the first bound holds without the factor~$d_1^{16}$, and for~$\partial_\kappa\bar G_0$ and~$\Delta_\omega\bar G_0$ the second one without the factor~$d_1^4$. The profiles~$\tilde G_j$ vanish outside the balls of radius~$4d_1$ about the centers of the charts. For~$|\kappa-1|\le\eps^{\frac{1}{8}}$ and~$\dist(\omega,\supp\chi_{\rm p})\ge1$ they are~$O(\eps^\infty)$.
\item \emph{Equation.} Let~$\chi_+(\kappa)$ be a cutoff, made by rescaling a fixed function, with~$\chi_+=1$ for~$\kappa\le\frac{\kappa_+}{4}$ and~$\chi_+=0$ for~$\kappa\ge\frac{\kappa_+}{2}$. Given a number of derivatives and~$A>0$, the following holds for all sufficiently large~$j_0$. The function
\begin{equation} \label{eq:series}
 G^{\mathrm{in}}=G_b+\chi_+\sum_{j=0}^{j_0}\eps^{j+2}(\bar G_j+\tilde G_j),\qquad R^{\mathrm{in}}=2G^{\mathrm{in}}_\kappa\,,
\end{equation}
is smooth on~$\kappa_-\le\kappa\le2\kappa_+$ and satisfies~$\frac{1}{2}\le\kappa R^{\mathrm{in}}\le2$. For~$G=G^{\mathrm{in}}$ and~$\delta=0$ the expression~\eqref{eq:scaled} is~$O(\eps^A)$ with the given number of derivatives in~$\Theta,\kappa,\omega$.
\item \emph{Leading terms.} On~$\kappa_-\le\kappa\le\frac{\kappa_+}{4}$, with derivatives of the error terms as profiles,
\begin{equation} \label{eq:inner-leading}
 G^{\mathrm{in}}=G_b+\eps^2(\bar G_0+\tilde G_0)+O(\eps^3d_1^{20}),\qquad R^{\mathrm{in}}=R_b+\eps q^{\mathrm{in}}+O(\eps^2)\,.
\end{equation}
In particular at~$\kappa=1$, with the function~$Q(\Theta,\omega)$ introduced above,
\begin{equation} \label{eq:trace}
 R^{\mathrm{in}}=1+\eps\partial_\Omega Q+O(\eps^2),\qquad R^{\mathrm{in}}_\kappa=-1+q_z+O(\eps),\qquad q_z=-\frac{1}{4}\mathcal K^2Q\,,
\end{equation}
and~$R^{\mathrm{in}}_{\kappa\kappa}=O(\eps^{-1})$ for~$\kappa_-\le\kappa\le2$, with derivatives in~$\Theta,\omega$.
\end{enumerate}
The constants do not depend on~$j_0$, which only affects how small~$\eps$ has to be.
\end{proposition}

In~\eqref{eq:trace} the derivative~$R^{\mathrm{in}}_\kappa$ is taken after the substitution of~$z$. The value of~$R^{\mathrm{in}}$ is close to one, but its derivative contains the waves at leading order.

\subsubsection*{The sign of the normal coefficient}
Let~$c_0$ be a constant independent of~$\eps$. We use the surface~$\kappa=B_0$,
\[ B_0=1+\eps^2(Q+c_0)+\eps^3B_1\,, \]
with a function~$B_1$ on~$\T^2\times S_J$ which is still to be chosen. The function~$Q$ is a profile on the charts and vanishes outside the packets.

\begin{lemma}\label{lem:sign}
There is a real function~$B_1$ of mean zero in~$\Theta$, bounded with derivatives, such that~$\Gamma=-\frac{1}{\eps^2}\av{\mathcal N_{B_0}(R^{\mathrm{in}})}_\Theta$ satisfies
\begin{equation} \label{eq:Gamma}
 \mathcal N_{B_0}(R^{\mathrm{in}})=-\eps^2\Gamma+O(\eps^3),\qquad \frac{c}{\Lambda^2N}\le\Gamma\le C\,.
\end{equation}
Here~$c$ is absolute and~$C$ may depend on row~3 of Table~\ref{tab:constants}. The function~$\Gamma$ is bounded with derivatives in~$\omega$. Outside the balls of radius~$\frac{d_0}{10}+1$ about the centers of the packets we have, with these derivatives,
\[ \Gamma=\Gamma_*+O(\eps^{\frac{1}{256}}),\qquad \Gamma_*=A_*-2L_0>0,\qquad B_1=O(\eps^\infty)\,. \]
\end{lemma}

\begin{proof}
We choose~$B_1$ such that~$\mathcal N_{B_0}(R^{\mathrm{in}})$ does not depend on~$\Theta$ up to~$O(\eps^3)$. Its value then follows from the mean of the leading equation on the surface, and Lemma~\ref{lem:envelopes} gives the sign.

\emph{The choice of~$B_1$.} First let~$B_1=0$. Then~$\partial_\tau B_0=\eps\partial_\Omega Q$ and~$\nabla_\omega B_0=\eps(\mathcal K+\eps\partial_\omega)Q$. Here and below we use the flat metric in the charts, which by~\eqref{eq:chart-metric} costs only~$O(\eps^\infty)$. At~$\kappa=B_0$ the variable~$z$ is~$O(\eps)$, so~$R^{\mathrm{in}}(B_0)=1+\eps\partial_\Omega Q+O(\eps^2)$ by~\eqref{eq:trace}. The terms of order~$\eps$ in~\eqref{eq:tilt} cancel, and~$\mathcal N_{B_0}(R^{\mathrm{in}})=\eps^2f$ with a function~$f$ on~$\T^2\times S_J$ which is bounded with derivatives. We define~$B_1$ at every~$\omega$ by~$\partial_\Omega B_1=f-\av{f}_\Theta$ and~$\av{B_1}_\Theta=0$. This commutes with the translation in~\eqref{eq:chart}. For~$0\ne\mathbf m\in\mathbb Z^2$ we have~$|m_1+m_2\sqrt2|\ge\frac{1}{2|\mathbf m|}$, so~$B_1$ is bounded with derivatives. The term~$\eps^3B_1$ changes~$-\partial_\tau B_0$ by~$-\eps^2\partial_\Omega B_1$ and the other terms of~\eqref{eq:tilt} by~$O(\eps^3)$. This proves the first formula in~\eqref{eq:Gamma}.

\emph{The mean.} We insert~$B=B_0$ and~$R=R^{\mathrm{in}}$ in~\eqref{eq:tilt-mean}. By~\eqref{eq:model} and Proposition~\ref{prop:incident}(iv) the sum is~$O(\eps^A)$ with~$A\ge3$. Since~$R^{\mathrm{in}}_\kappa(B_0)=-1+q_z+O(\eps)$ and~$q_z$ has mean zero, the first term is~$\eps^2\Gamma+O(\eps^3)$. For the third term we solve~\eqref{eq:tilt} with~$\mathcal N_{B_0}(R^{\mathrm{in}})=-\eps^2\Gamma+O(\eps^3)$ for~$R^{\mathrm{in}}(B_0)$, and expand~$\Delta_\omega B_0$. This gives
\[ \begin{aligned}
 R^{\mathrm{in}}(B_0)&=1+\eps\partial_\Omega Q+\eps^2\left((\partial_\Omega Q)^2-Q-c_0+\partial_\Omega B_1-\frac{1}{4}|\mathcal KQ|^2-\Gamma\right)+O(\eps^3),\\
 \Delta_\omega B_0&=\mathcal K^2Q+\eps(2\mathcal K\cdot\partial_\omega Q+\mathcal K^2B_1)+O(\eps^2)\,.
\end{aligned} \]
Since~$\av{B_0}_\Theta$ is constant, $\Delta_\omega B_0$ has mean zero, and we may subtract one from~$R^{\mathrm{in}}(B_0)$ in the mean of the product. The term of order~$\eps$ vanishes, because~$2(\partial_\Omega Q)\mathcal K^2Q$ has the same mean as~$-\partial_\Omega|\mathcal KQ|^2$. At order~$\eps^2$ the two terms with~$B_1$ cancel after integration by parts, and~$-\av{Q\mathcal K^2Q}_\Theta=\av{|\mathcal KQ|^2}_\Theta$. By~\eqref{eq:cubic} we obtain
\[ \frac{1}{4}\av{R^{\mathrm{in}}(B_0)\Delta_\omega B_0}_\Theta=\eps^2\left(\mathcal J+\frac{1}{2}\av{(\partial_\Omega Q)\,\mathcal K\cdot\partial_\omega Q}_\Theta\right)+O(\eps^3)\,. \]
Integration by parts in~$\Theta$ shows~$2\av{(\partial_\Omega Q)\,\mathcal K\cdot\partial_\omega Q}_\Theta=\diver_\omega\av{(\partial_\Omega Q)\mathcal KQ}_\Theta$, and the last term of~\eqref{eq:tilt-mean} is~$-\frac{\eps^2}{2}$ times this divergence up to~$O(\eps^3)$. For the fourth term we use~$G_b=0$ at~$\kappa=1$ and~$R^{\mathrm{in}}=1+O(\eps)$. By~\eqref{eq:inner-leading}
\[ \av{G^{\mathrm{in}}(B_0)}_\Theta=\av{G^{\mathrm{in}}(1)}_\Theta+\frac{1}{2}\av{B_0-1}_\Theta+O(\eps^3)=\eps^2\left(\bar G_0(1)+\frac{c_0}{2}\right)+O(\eps^3d_1^{20})\,, \]
because~$\tilde G_0$ has mean zero. All these formulas hold with derivatives in~$\omega$. Together with~\eqref{eq:heat-trace} we find
\begin{equation} \label{eq:sign-mean}
 -\Gamma=2L_0+\mathcal J+\frac{F}{2}-\frac{1}{4}\diver_\omega\av{(\partial_\Omega Q)\mathcal KQ}_\Theta+O(\eps^{\frac{1}{256}})\,.
\end{equation}

\emph{Conclusion.} Different labels are orthogonal, so~$\av{(\partial_\Omega Q)\mathcal KQ}_\Theta=\frac{a_0^2}{2}\sum_i\frac{\eta_i}{n_i}$ and its divergence is at most~$\frac{C}{\Lambda^3N}$, where~$C$ does not depend on~$\Lambda,N$ by Lemma~\ref{lem:envelopes}. We take~$\Lambda$ so large that this is at most~$\frac{c}{\Lambda^2N}$ with the constant~$c$ of~\eqref{eq:envelope}, independently of~$N$. Then~\eqref{eq:envelope} gives~$\Gamma\ge\frac{c}{2\Lambda^2N}$ for small~$\eps$. The upper bound and the bounds for the derivatives are contained in~\eqref{eq:sign-mean}. Outside the balls of radius~$\frac{d_0}{10}+1$ we have~$Q=0$ and~$F=-2A_*$, which gives~$\Gamma=\Gamma_*+O(\eps^{\frac{1}{256}})$. There all~$\tilde G_j$ are~$O(\eps^\infty)$ by Proposition~\ref{prop:incident}(iii). Hence~$f-\av{f}_\Theta$ and~$B_1$ are~$O(\eps^\infty)$.
\end{proof}

Figure~\ref{fig:gaps} (left) shows the terms of~$-\Gamma$. The constant~$c_0$ is still free. We will choose it in Section~\ref{sec:transition}, where the surface~$\kappa=B_0$ is the first of a family of surfaces which move across the light cone.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  >={Stealth[length=4.5pt]},
  region/.style={black!13},
  first/.style={line width=0.6pt,dash pattern=on 3.5pt off 2pt},
  second/.style={line width=0.45pt},
  total/.style={line width=1.1pt},
  path/.style={line width=0.5pt},
  inside/.style={line width=1.6pt},
  every node/.style={font=\small}]
\begin{scope}[yshift=2.9cm]
  \fill[region] (0,-2.7) rectangle (0.675,1.0) (2.425,-2.7) rectangle (4.175,1.0) (5.925,-2.7) rectangle (6.6,1.0);
  \draw[line width=0.4pt] (0,0)--(6.6,0) node[right] {$0$};
\draw[first] plot coordinates {(0.000,0.319)(0.880,0.319)(0.980,0.324)(1.020,0.314)(1.040,0.296)(1.060,0.266)
(1.100,0.153)(1.120,0.065)(1.160,-0.190)(1.200,-0.553)(1.280,-1.466)(1.320,-1.828)(1.340,-1.940)(1.360,-2.005)
(1.380,-2.033)(1.400,-2.041)(1.460,-2.041)(1.700,-2.041)(1.720,-2.033)(1.740,-2.005)(1.760,-1.940)
(1.800,-1.667)(1.900,-0.553)(1.940,-0.190)(1.960,-0.049)(2.000,0.153)(2.040,0.266)(2.060,0.296)(2.080,0.314)
(2.120,0.324)(2.320,0.319)(4.360,0.319)(4.480,0.324)(4.520,0.314)(4.540,0.296)(4.560,0.266)(4.600,0.153)
(4.640,-0.049)(4.660,-0.190)(4.700,-0.553)(4.800,-1.667)(4.840,-1.940)(4.860,-2.005)(4.880,-2.033)
(4.900,-2.041)(5.180,-2.041)(5.220,-2.033)(5.240,-2.005)(5.260,-1.940)(5.280,-1.828)(5.320,-1.466)
(5.400,-0.553)(5.440,-0.190)(5.480,0.065)(5.500,0.153)(5.540,0.266)(5.560,0.296)(5.580,0.314)(5.620,0.324)
(5.720,0.319)(6.600,0.319)};
\draw[second] plot coordinates {(0.000,-1.357)(0.940,-1.356)(1.000,-1.339)
(1.040,-1.297)(1.080,-1.207)(1.100,-1.140)(1.160,-0.821)(1.200,-0.507)(1.280,0.247)(1.320,0.538)(1.340,0.628)
(1.360,0.679)(1.380,0.701)(1.400,0.707)(1.460,0.708)(1.700,0.707)(1.720,0.701)(1.740,0.679)(1.760,0.628)
(1.800,0.409)(1.900,-0.507)(1.960,-0.948)(2.000,-1.140)(2.040,-1.259)(2.080,-1.322)(2.120,-1.349)
(2.200,-1.357)(4.400,-1.357)(4.460,-1.354)(4.500,-1.339)(4.540,-1.297)(4.580,-1.207)(4.620,-1.053)
(4.640,-0.948)(4.700,-0.507)(4.800,0.409)(4.840,0.628)(4.860,0.679)(4.880,0.701)(4.900,0.707)(5.180,0.708)
(5.220,0.701)(5.240,0.679)(5.260,0.628)(5.280,0.538)(5.320,0.247)(5.400,-0.507)(5.440,-0.821)(5.500,-1.140)
(5.520,-1.207)(5.560,-1.297)(5.600,-1.339)(5.660,-1.356)(6.600,-1.357)
};
\draw[total] plot coordinates {(0.000,-1.038)(0.900,-1.038)(0.960,-1.030)(1.080,-0.988)(1.120,-0.989)
(1.160,-1.011)(1.200,-1.060)(1.300,-1.258)(1.340,-1.313)(1.380,-1.332)(1.460,-1.333)(1.700,-1.333)
(1.740,-1.326)(1.760,-1.313)(1.800,-1.258)(1.880,-1.094)(1.920,-1.032)(1.960,-0.997)(2.000,-0.986)
(2.040,-0.993)(2.160,-1.034)(2.320,-1.038)(4.400,-1.038)(4.460,-1.030)(4.560,-0.993)(4.600,-0.986)
(4.640,-0.997)(4.680,-1.032)(4.720,-1.094)(4.820,-1.290)(4.860,-1.326)(4.900,-1.333)(5.200,-1.333)
(5.240,-1.326)(5.260,-1.313)(5.300,-1.258)(5.400,-1.060)(5.440,-1.011)(5.480,-0.989)(5.520,-0.988)
(5.640,-1.030)(5.700,-1.038)(6.600,-1.038)};
  \node[above] at (3.3,0.98) {$\mathcal O$};
  \node[above] at (1.55,0.98) {packet};
  \node[above] at (5.05,0.98) {packet};
  \node[above] at (3.3,0.3) {$2L_0+\mathcal J$};
  \node[below] at (3.3,-1.35) {$\frac{1}{2}\Delta_\omega\bar G_0$};
  \node[above] at (3.3,-1.05) {sum};
\end{scope}
\begin{scope}[xshift=8.4cm]
  \begin{scope}
  \clip (0,0) rectangle (7.4,4.5);
  \fill[region] (0,0) rectangle (7.4,4.5);
\fill[white] (3.125,2.799) circle[radius=0.4875];
\fill[white] (-0.109,2.359)
 circle[radius=0.4875];
\fill[white] (5.269,4.940) circle[radius=0.4875];
\fill[white] (3.185,0.214)
 circle[radius=0.4875];
\fill[white] (7.810,4.158) circle[radius=0.4875];
\fill[white] (6.917,1.336)
 circle[radius=0.4875];
\fill[white] (5.630,2.889) circle[radius=0.4875];
\fill[white] (5.214,0.175)
 circle[radius=0.4875];
\fill[white] (1.540,1.301) circle[radius=0.4875];
\fill (3.125,2.799)
 circle[radius=0.0975];
\fill (-0.109,2.359) circle[radius=0.0975];
\fill (5.269,4.940)
 circle[radius=0.0975];
\fill (3.185,0.214) circle[radius=0.0975];
\fill (7.810,4.158)
 circle[radius=0.0975];
\fill (6.917,1.336) circle[radius=0.0975];
\fill (5.630,2.889)
 circle[radius=0.0975];
\fill (5.214,0.175) circle[radius=0.0975];
\fill (1.540,1.301)
 circle[radius=0.0975];
\draw[inside] plot coordinates {(2.135,2.701)(2.397,2.677)(2.655,2.659)
};
\draw[path] plot coordinates {(2.655,2.659)(3.118,2.637)(3.581,2.630)
};
\draw[inside] plot coordinates {(3.581,2.630)(3.980,2.636)(4.380,2.653)(4.779,2.681)(5.172,2.720)
};
\draw[path] plot coordinates {(5.172,2.720)(5.597,2.774)(6.021,2.841)};
  \end{scope}
  \node at (4.35,3.75) {$\mathcal O$};
  \draw[<->,line width=0.4pt] (1.54,1.3)--(1.8847,1.6447);
  \node[right] at (1.95,1.62) {$\frac{d_0}{4}$};
\end{scope}
\end{tikzpicture}
\caption{The region~$\mathcal O$ between the wave packets (shaded) is used twice. Left (schematic): the leading terms of~$\eps^{-2}\mathcal N$ on a line in~$S_J$ through the centers of two packets. The first, $2L_0+\mathcal J$, is negative only in the packets, and the second, $\frac{1}{2}\Delta_\omega\bar G_0$, is positive only there. Their sum is~$-\Gamma$ up to small terms and is negative everywhere. Right: a part of~$S_J$. The waves have their full size in the black balls of radius~$\frac{d_0}{20}$ about the centers. Near the cone a trajectory which is nearly tangent to a sphere~$|x|=\mathrm{const.}$ follows an almost straight arc of length~$2d_0$ on~$S_J$. One of its parts in~$\mathcal O$ (thick) has length at least~$\frac{d_0}{2}$. There~$R_\kappa<0$ forces the radial component of the covector to change by more than its possible size.}\label{fig:gaps}
\end{figure}

\subsection{Construction of the inner solution}\label{sec:inward}

This subsection proves Proposition~\ref{prop:incident}. We solve the leading equation~\eqref{eq:flat} by a power series in~$\eps$ whose coefficients are profiles. Toward the axis each wave is damped, and since the single amplitudes are small, this happens before the quadratic interaction can steepen the wave. Products of waves create infinitely many new frequencies, among them resonant ones, at which the principal operator is not invertible. The order matters: at each step we determine first the mean over~$\Theta$ and then the resonant waves.

\subsubsection*{Frequencies and resonances}
Our profiles are sums of exponentials~$e^{i(\mathbf m\cdot\Theta-\lambda'z)}$ with coefficients depending on~$(\kappa,\omega)$. The frequencies~$(\mathbf m,\lambda')$ which occur are the finite sums of the frequencies~$\pm(\mathbf m_i,\lambda_i)$ of the waves. They form a group. We denote by~$|(\mathbf m,\lambda')|$ the least number of summands, which is subadditive. The principal operator~$2\partial_\Omega\partial_z+\frac{1}{2}\mathcal K^2$ has the symbol~$2n_{\mathbf m}\lambda'-\frac{1}{2}|\eta_{\mathbf m}|^2$ for~$\mathbf m\ne0$, and zero for~$\mathbf m=0$. We call a frequency resonant if the symbol vanishes. This is the case for~$\mathbf m=0$, and for~$\mathbf m\ne0$ if~$\lambda'=\lambda_{\mathbf m}$. By~\eqref{eq:frequencies} the numbers~$\Lambda^{-2}\lambda_i$ have the form~$x+y\sqrt2$ with rational~$x,y$. Up to fixed factors, $n_{\mathbf m}$, $\lambda'$ and the symbol are therefore numbers~$x+y\sqrt2$ with integers~$x,y$ which are bounded by~$C(1+|(\mathbf m,\lambda')|)^2$. If such a number is not zero, then~$|x+y\sqrt2|\,|x-y\sqrt2|=|x^2-2y^2|\ge1$. Hence the reciprocals of the nonzero values of these three quantities are at most~$C(1+|(\mathbf m,\lambda')|)^2$. For~$\mathbf m,\mathbf m',\mathbf m+\mathbf m'\ne0$ we have
\[ \lambda_{\mathbf m}+\lambda_{\mathbf m'}-\lambda_{\mathbf m+\mathbf m'}=\frac{n_{\mathbf m}n_{\mathbf m'}}{n_{\mathbf m}+n_{\mathbf m'}}\,|v_{\mathbf m}-v_{\mathbf m'}|^2\,. \]
Therefore the sum of two resonant frequencies with nonzero labels~$\mathbf m,\mathbf m'$ is resonant only if~$\mathbf m,\mathbf m'$ are parallel. If~$\mathbf m+\mathbf m'=0$, then also~$\lambda_{\mathbf m}+\lambda_{\mathbf m'}=0$. This has two consequences which we use at every order. The mean over~$\Theta$ of a product of two resonant sums with labels~$\mathbf m\ne0$ does not depend on~$z$. And a wave with label~$\mathbf m_i$ interacts resonantly only with frequencies on its own line.

We say that a profile on~$\omega\in\R^2$ is \emph{rapidly decreasing of size~$d_1^r$} if its coefficients~$f_{\mathbf m,\lambda'}(\kappa,\omega)$ satisfy, with derivatives and for every~$s$,
\begin{equation} \label{eq:rapid}
 \sum_{(\mathbf m,\lambda')}(1+|(\mathbf m,\lambda')|)^s|f_{\mathbf m,\lambda'}(\kappa,\omega)|\le C_sd_1^r(1+\kappa)^{-s}(1+\dist(\omega,\supp\chi_{\rm p}))^{-s}\,,
\end{equation}
and that a function of~$(\kappa,\omega)$ is \emph{slowly decreasing of size~$d_1^r$} if it is, with derivatives and for every~$s$, at most~$C_sd_1^r(1+\frac{\kappa}{d_1^4})^{-s}$. The product of a rapidly decreasing profile with a rapidly or slowly decreasing one is rapidly decreasing, and the sizes multiply. Rapid decrease and its size are preserved by multiplication by powers of~$\kappa$ and by derivatives, and by the inverses of~$\partial_\Omega$, $\partial_z$ and the principal operator on the frequencies on which their symbols do not vanish. Multiplication of a slowly decreasing function by~$\kappa^l$ costs a factor~$d_1^{4l}$ in the size.

\subsubsection*{The leading waves}
The characteristics of~\eqref{eq:inward-burgers} which start at~$(\omega_0,\vartheta_0)$ for~$\kappa=1$ are
\begin{equation} \label{eq:characteristics}
 \omega=\omega_0+(\kappa-1)v_i,\qquad \vartheta=\vartheta_0+n_i|v_i|^4a_0(\omega_0)\cos\vartheta_0\int_1^\kappa t^2e^{-|v_i|^2(t-1)}\,dt\,,
\end{equation}
and along them~$q_i^{\mathrm{in}}=a_0(\omega_0)\cos\vartheta_0\,e^{-|v_i|^2(\kappa-1)}$. For~$\kappa\ge1$ the difference~$\big|\frac{\partial\vartheta}{\partial\vartheta_0}-1\big|$ is at most
\[ n_i|v_i|^4a_0\int_1^\infty t^2e^{-|v_i|^2(t-1)}\,dt=n_ia_0\left(|v_i|^2+2+\frac{2}{|v_i|^2}\right)\le\frac{C}{N}\le\frac{1}{4}\,, \]
if~$N$ is larger than an absolute constant. For~$\kappa_-\le\kappa\le1$ the same bound holds for small~$\eps$ since~$\kappa_-\to1$. So the solution is smooth, and~\eqref{eq:damping} and the statement on the support follow with~$|v_i|\asymp\Lambda$. The mean of~$q_i^{\mathrm{in}}$ in~$\vartheta$ satisfies a linear damped transport equation, since the last term of~\eqref{eq:inward-burgers} is a derivative in~$\vartheta$, and it vanishes for~$\kappa=1$. Hence it is zero.

Differentiating the explicit formulas, we see that all derivatives of~$q_i^{\mathrm{in}}$ decay exponentially in~$\kappa$. A point~$\omega$ in the support has distance at most~$C|\kappa-1|$ from~$\supp\chi_{\rm p}$. The Fourier series of~$q_i^{\mathrm{in}}$ in~$\vartheta$ therefore shows that~$q_i^{\mathrm{in}}(\kappa,\omega,\vartheta_i)$ is rapidly decreasing of size one. Let~$\tilde G_0$ be the sum of the primitives of~$\frac{1}{2}q_i^{\mathrm{in}}(\kappa,\omega,\vartheta_i)$ in~$z$ with mean zero in~$\vartheta_i$.

\subsubsection*{The equations for the coefficients}
We first work on one chart with the flat metric and all~$\omega\in\R^2$. By Lemma~\ref{lem:radial-expansion} the expansion of~$R_b$ in powers of~$\eps$ is~$\frac{1}{\kappa}+\sum_{i\ge1}\eps^iR_i^b$, where~$R_{2i}^b=\gamma_iL_0^i\kappa^{i-1}$ and~$R_i^b=0$ for odd~$i$. In any case~$|R_i^b|\le C_i(1+\kappa)^{i-2}$ for~$i\ge2$, with derivatives. We write
\begin{equation} \label{eq:formal-series}
\begin{gathered}
 G=G_b+\sum_{j\ge0}\eps^{j+2}(\bar G_j+\tilde G_j),\qquad R=\frac{1}{\kappa}+\sum_{i\ge1}\eps^iR_i\,,\\
 R_i=2\partial_z\tilde G_{i-1}+2\partial_\kappa(\bar G_{i-2}+\tilde G_{i-2})+R_i^b,\qquad \bar G_{-1}=\tilde G_{-1}=0\,.
\end{gathered}
\end{equation}
The functions~$\bar G_j$ depend only on~$(\kappa,\omega)$, and the profiles~$\tilde G_j$ do not contain the frequency~$(0,0)$. Since~$\big(\kappa-\frac{1}{R}\big)R_\kappa=\frac{d}{d\kappa}(\kappa R-\log R)-R$, we define coefficients~$T_i$ by
\[ \sum_{i\ge2}\eps^iT_i=\kappa R-1-\log(\kappa R)=\sum_{l\ge2}\frac{(-1)^l}{l}\Big(\sum_{i\ge1}\eps^i\kappa R_i\Big)^l\,. \]
Then~$\kappa R-\log R=1+\log\kappa+\sum\eps^iT_i$, and the terms of order~$\eps^i$, $i\ge1$, in~\eqref{eq:flat} give
\begin{equation} \label{eq:profile-i}
 \partial_\Omega R_{i+1}+\frac{1}{2}\mathcal K^2\tilde G_i+\mathcal K\cdot\partial_\omega\tilde G_{i-1}+\frac{1}{2}\partial_\omega^2(\bar G_{i-2}+\tilde G_{i-2})+\partial_\kappa T_i+\partial_zT_{i+1}-R_i+2L_0{\bf1}_{i=2}=0\,.
\end{equation}
Here~$\partial_\Omega R_{i+1}=2\partial_\Omega\partial_z\tilde G_i+2\partial_\Omega\partial_\kappa\tilde G_{i-1}$, so the principal operator acts on~$\tilde G_i$. The equation of order zero states that it annihilates~$\tilde G_0$, which holds since the waves are resonant. The coefficient~$T_i$ contains only~$R_1,\dots,R_{i-1}$, and for~$i\ge2$ the function~$R_i$ occurs in~$T_{i+1}$ only in the term~$\kappa^2q^{\mathrm{in}}R_i$. In this subsection~$q^{\mathrm{in}}=R_1=2\partial_z\tilde G_0$ still stands for the sum without~$\chi_{\rm c}$.

For~$i=1$ equation~\eqref{eq:profile-i} reads
\[ \Big(2\partial_\Omega\partial_z+\frac{1}{2}\mathcal K^2\Big)\tilde G_1+2\partial_\Omega\partial_\kappa\tilde G_0+\mathcal K\cdot\partial_\omega\tilde G_0-q^{\mathrm{in}}+\kappa^2q^{\mathrm{in}}\partial_zq^{\mathrm{in}}=0\,. \]
Its mean over~$\Theta$ vanishes, because~$\av{(q^{\mathrm{in}})^2}_\Theta$ does not depend on~$z$. Among the resonant frequencies only those on the lines of the~$\mathbf m_i$ occur. There~$\partial_z=-\lambda_i\partial_\vartheta$, so~$2\partial_\Omega\partial_\kappa$ and~$\mathcal K\cdot\partial_\omega$ applied to the primitive of~$\frac{1}{2}q_i^{\mathrm{in}}$ give~$-\frac{n_i}{\lambda_i}\partial_\kappa q_i^{\mathrm{in}}$ and~$-\frac{1}{2\lambda_i}\eta_i\cdot\partial_\omega q_i^{\mathrm{in}}$. After multiplication by~$-\frac{\lambda_i}{n_i}=-|v_i|^2$ the resonant part of the equation is~\eqref{eq:inward-burgers}. The remaining frequencies are not resonant, and we determine this part of~$\tilde G_1$ by inverting the principal operator.

\subsubsection*{The recursion}
Let~$i\ge2$. Suppose that we know~$\tilde G_j$ for~$j\le i-2$, $\bar G_j$ for~$j\le i-3$ and the nonresonant part of~$\tilde G_{i-1}$. For~$i=2$ this is the present situation. We determine~$\bar G_{i-2}$, the rest of~$\tilde G_{i-1}$ and the nonresonant part of~$\tilde G_i$ from~\eqref{eq:profile-i}. Its mean over~$\Theta$ is
\begin{equation} \label{eq:mean-i}
 \av{R_i}_\Theta=\partial_\kappa\av{T_i}_\Theta+\partial_z\av{T_{i+1}}_\Theta+\frac{1}{2}\partial_\omega^2\av{\bar G_{i-2}+\tilde G_{i-2}}_\Theta+2L_0{\bf1}_{i=2}\,.
\end{equation}
On the right side~$\partial_z\av{T_{i+1}}_\Theta$ is known. Indeed, $R_i$ enters it through~$\kappa^2\partial_z\av{q^{\mathrm{in}}R_i}_\Theta$. The unknown~$\av{R_i}_\Theta$ gives no contribution since~$\av{q^{\mathrm{in}}}_\Theta=0$. The unknown resonant part of~$R_i$ with labels~$\mathbf m\ne0$ gives none either, since its product with~$q^{\mathrm{in}}$ has a mean independent of~$z$.

\emph{Step 1: $\bar G_{i-2}$.} We take the coefficient of the frequency~$(0,0)$ in~\eqref{eq:mean-i}, that is, the mean over~$\Theta$ and~$z$. The functions~$R_i^b$ alone satisfy the same equation, since for~$\alpha=0$ equation~\eqref{eq:radial-ratio} is the radial form of~\eqref{eq:flat}. We subtract it and obtain
\begin{equation} \label{eq:mean-heat}
 \Big(\partial_\kappa-\frac{1}{4}\Delta_\omega\Big)\bar G_{i-2}=\frac{1}{2}\partial_\kappa\av{T_i}_{\Theta,z}\,,
\end{equation}
where the products which contain only functions~$R_{i'}^b$ are omitted from~$T_i$. For~$i=2$ the right side is~$\frac{1}{4}\partial_\kappa(\kappa^2\av{(q^{\mathrm{in}})^2}_\Theta)$. We choose for~$\bar G_0$ the solution of Lemma~\ref{lem:heat} with~\eqref{eq:heat-trace}, and for~$\bar G_{i-2}$, $i\ge3$, the solution in the first part of that lemma.

\emph{Step 2: $\mathbf m=0$, $\lambda'\ne0$.} At these frequencies~\eqref{eq:mean-i} gives~$2\partial_z\av{\tilde G_{i-1}}_\Theta$ in terms of known functions, and we invert~$\partial_z$.

\emph{Step 3: Resonances with~$\mathbf m\ne0$.} Let~$U$ be the part of~$2\partial_z\tilde G_{i-1}$ at these frequencies. In~\eqref{eq:profile-i} the unknown~$\tilde G_i$ does not contribute to them. Since~$\av{R_i}_\Theta$ is known now, the only quadratic term with~$U$ is~$\kappa^2\partial_z(q^{\mathrm{in}}U)$. We multiply by~$-\frac{\lambda_{\mathbf m}}{n_{\mathbf m}}=-|v_{\mathbf m}|^2$ as before. If~$\mathbf m$ is not parallel to any~$\mathbf m_{i'}$, then~$q^{\mathrm{in}}U$ has no component at~$(\mathbf m,\lambda_{\mathbf m})$, and the coefficient~$U_{\mathbf m}$ satisfies
\[ (\partial_\kappa+v_{\mathbf m}\cdot\partial_\omega+|v_{\mathbf m}|^2)U_{\mathbf m}=f_{\mathbf m},\qquad |v_{\mathbf m}|^2=\frac{\Lambda^2|\mathbf m|^2}{4(m_1+\sqrt2m_2)^2}\ge\frac{\Lambda^2}{12}\,, \]
with a known~$f_{\mathbf m}$. We take the solution which vanishes at~$\kappa_-$.

On the line of~$\mathbf m_{i'}$ the resonant frequencies are rational multiples of~$(\mathbf m_{i'},\lambda_{i'})$, since~$\lambda_{\mathbf m}$ is homogeneous of degree one. The factors, together with zero, form a group which contains~$1$, and they map~$\mathbf m_{i'}$ to integer vectors. Hence this group is~$\frac{1}{l}\mathbb Z$ with a common divisor~$l$ of the coordinates of~$\mathbf m_{i'}$, and the part of~$U$ on the line is a function~$U(\kappa,\omega,\vartheta_{i'})$ of period~$2\pi l$ in the last variable. This makes sense because~$\Theta\in\T^2$ determines~$\vartheta_{i'}$ up to multiples of~$2\pi l$. The function satisfies
\[ (\partial_\kappa+v_{i'}\cdot\partial_\omega+|v_{i'}|^2)U+n_{i'}|v_{i'}|^4\kappa^2\partial_\vartheta(q_{i'}^{\mathrm{in}}U)=f\,. \]
The source~$f$ is known and has mean zero in~$\vartheta$, because it contains only nonzero frequencies. The characteristics are those of~\eqref{eq:inward-burgers}, and along~\eqref{eq:characteristics} the logarithmic derivative of~$\frac{\partial\vartheta}{\partial\vartheta_0}$ in~$\kappa$ is~$n_{i'}|v_{i'}|^4\kappa^2\partial_\vartheta q_{i'}^{\mathrm{in}}$. Therefore
\begin{equation} \label{eq:duhamel-line}
 \Big(\frac{d}{d\kappa}+|v_{i'}|^2\Big)\Big(\frac{\partial\vartheta}{\partial\vartheta_0}U\Big)=\frac{\partial\vartheta}{\partial\vartheta_0}f
\end{equation}
along the characteristic, and we take the solution with~$U=0$ at~$\kappa_-$. The mean of~$U$ in~$\vartheta$ solves a homogeneous damped equation and vanishes. We obtain the part of~$\tilde G_{i-1}$ in this step from~$U$ by inverting~$2\partial_z$.

\emph{Step 4: Nonresonant frequencies.} Now~$\tilde G_{i-1}$, $R_i$ and~$T_{i+1}$ are known, and~\eqref{eq:profile-i} gives the nonresonant part of~$\tilde G_i$ by inverting the principal operator. This completes the step from~$i$ to~$i+1$.

\subsubsection*{Bounds}
We claim that~$\tilde G_j$ is rapidly decreasing of size~$d_1^{16j}$ and~$\bar G_j$ slowly decreasing of size~$d_1^{16j+4}$. Moreover~$\tilde G_1$ has size one, and~$\partial_\kappa\bar G_0$, $\Delta_\omega\bar G_0$ are slowly decreasing of size one.

\emph{Transport.} The solutions in Step~3 are integrals over~$t\in[\kappa_-,\kappa]$ of the source at the point~$\omega-(\kappa-t)v_{\mathbf m}$ with the factor~$e^{-|v_{\mathbf m}|^2(\kappa-t)}$, and for~\eqref{eq:duhamel-line} also with a quotient of two values of~$\frac{\partial\vartheta}{\partial\vartheta_0}$. They preserve rapid decrease and its size. This follows from
\[ 1+\kappa\le(1+t)(1+\kappa-t),\qquad 1+\dist(\omega)\le\big(1+\dist(\omega-(\kappa-t)v_{\mathbf m})\big)\big(1+(\kappa-t)|v_{\mathbf m}|\big) \]
for~$\kappa\ge t\ge\kappa_-$, where~$\dist(\omega)$ is the distance to~$\supp\chi_{\rm p}$. The additional powers of~$\kappa-t$ are absorbed by the exponential, and the powers of~$|v_{\mathbf m}|\le C(1+|\mathbf m|)^2$ by the weights in~\eqref{eq:rapid}. Derivatives in~$\omega$ commute with the equation for~$U_{\mathbf m}$, and those in~$\kappa$ follow from it. In~\eqref{eq:duhamel-line} the characteristic map and the reciprocal of~$\frac{\partial\vartheta}{\partial\vartheta_0}$ have bounded derivatives by~\eqref{eq:characteristics}, and smoothness in~$\vartheta$ gives the decay in the frequency on the line.

\emph{Products.} Assume the claim for the functions which are known at the beginning of step~$i\ge2$. The part of~$\kappa R_{i'}$ with~$\tilde G$ is rapidly decreasing of size~$d_1^{16(i'-1)}$. The other two parts occur only for~$i'\ge2$. The function~$2\kappa\partial_\kappa\bar G_{i'-2}$ is slowly decreasing of size~$d_1^{16(i'-2)+8}$, and~$\kappa R_{i'}^b$ is at most~$C(1+\kappa)^{i'-1}$, which in a product with a slowly decreasing function costs a factor~$d_1^{4(i'-1)}\le d_1^{16(i'-2)+8}$. Consider a product of~$l\ge2$ such factors in~$T_i$, whose indices~$i'$ have the sum~$i$. If at least one factor is rapidly decreasing, then so is the product. Each factor contributes at most~$16(i'-1)$ to the exponent, and the size is
\begin{equation} \label{eq:count-rapid}
 d_1^{16(i-l)}\le d_1^{16(i-2)}\,.
\end{equation}
If there is no such factor, but at least one slowly decreasing one, then the product is slowly decreasing, and its size is~$d_1$ to the power~$16(i-2l)+8l\le16(i-3)$. The products of functions~$R_{i'}^b$ alone do not occur in~\eqref{eq:mean-heat}.

\emph{Conclusion.} The right side of~\eqref{eq:mean-heat} is therefore slowly decreasing of size~$d_1^{16(i-2)}$, and Lemma~\ref{lem:heat} gives the claim for~$\bar G_{i-2}$. For~$i=2$ the source is rapidly decreasing of size one, and the lemma also gives the claims for~$\partial_\kappa\bar G_0$ and~$\Delta_\omega\bar G_0$. In Steps~2 and~3 all known terms contain a rapidly decreasing factor. By~\eqref{eq:count-rapid} for~$T_{i+1}$ they have the size~$d_1^{16(i-1)}$, which is the claim for~$\tilde G_{i-1}$. In Step~4 the size is~$d_1^{16(i-1)}$ as well. For~$i=2$ all terms in Steps~2 and~3 are products of~$q^{\mathrm{in}}$, $\tilde G_0$, the nonresonant part of~$\tilde G_1$, $\partial_\kappa\bar G_0$ and radial functions, and their derivatives. These have size one, hence also~$\tilde G_1$.

\subsubsection*{From the charts to the sphere}
We now let the charts interact through the functions~$\bar G_j$, which are defined on all of~$S_J$. In the equations for~$\tilde G_j$ on a chart we replace~$\bar G_j$ by its product with a cutoff which is one for~$|\omega|\le5d_1$ and zero for~$|\omega|\ge6d_1$. In~\eqref{eq:mean-heat} we use the Laplacian of~$S_J$, and on its right side we multiply every rapidly decreasing factor by the cutoff~$\chi_{\rm c}$ of its chart before we form the products. The right side for~$\bar G_{i-2}$ contains only functions from earlier steps, so the recursion determines all functions, and the bounds do not change. The functions~$\tilde G_j$ of Proposition~\ref{prop:incident} are the products of the constructed ones with~$\chi_{\rm c}$. This proves~(ii) and~\eqref{eq:inward-bounds}.

These changes cause errors~$O(\eps^\infty)$ in~\eqref{eq:profile-i}. Indeed, the metric differs from the flat one by~$O(\eps^\infty)$ in the charts. Where~$\chi_{\rm c}$ is not one, the distance to~$\supp\chi_{\rm p}$ is at least~$d_1$ and the rapidly decreasing functions are at most~$C_sd_1^{-s}=C_s\eps^{\frac{s}{256}}$ times a fixed power of~$d_1$. Outside the supports of the~$\chi_{\rm c}$ the equations contain only~$R_i^b,\bar G_j$, and they are~\eqref{eq:mean-heat} and its radial analogue.

It remains to prove the last assertion of~(iii). Let~$|\kappa-1|\le\eps^{\frac{1}{8}}$. The operations of the recursion act pointwise in~$(\kappa,\omega)$ on the profiles, except for the heat equation and the transport in~\eqref{eq:characteristics} and in Step~3. The functions~$\bar G_j$ enter the equations for~$\tilde G_j$ only through products with a rapidly decreasing factor. The transport moves points by at most~$2\eps^{\frac{1}{8}}|v_{\mathbf m}|$. This is at most~$2\eps^{\frac{1}{16}}$ if~$|v_{\mathbf m}|\le\eps^{-\frac{1}{16}}$. For all other~$\mathbf m$ the coefficients are~$O(\eps^\infty)$ by~\eqref{eq:rapid}, because~$|v_{\mathbf m}|\le C(1+|\mathbf m|)^2$. Hence each step enlarges the neighborhood of~$\supp\chi_{\rm p}$ outside of which the functions are~$O(\eps^\infty)$ by at most~$2\eps^{\frac{1}{16}}$. For every fixed~$j$ this proves the assertion for small~$\eps$.

\begin{proof}[Proof of Proposition~\ref{prop:incident}]
We have proved~(i) to~(iii). For~$i\ge1$ and~$\kappa\le\kappa_+$ the bounds give
\[ \eps^i\kappa|R_i|\le C_i\eps^i\kappa_+^{i}+C_i\eps^i\kappa_+d_1^{16(i-1)}\le C_i\eps^{\frac{3i}{4}}\,, \]
since~$d_1^{16}=\eps^{-\frac{1}{16}}$ and~$\kappa_+=\eps^{-\frac{1}{32}}$. In particular~$\kappa R^{\mathrm{in}}=1+O(\eps^{\frac{3}{4}})$ for~$\kappa\le\kappa_+$, and for~$\kappa\ge\frac{\kappa_+}{2}$ we have~$R^{\mathrm{in}}=R_b$. This proves~$\frac{1}{2}\le\kappa R^{\mathrm{in}}\le2$ and~$\hat W,\hat t_\tau>0$ for small~$\eps$.

Consider first~$\kappa\le\frac{\kappa_+}{4}$. By Lemma~\ref{lem:radial-expansion} the function~$R_b$ differs from~$\frac{1}{\kappa}+\sum_{i\le j_0}\eps^iR_i^b$ by~$O(\eps^{\frac{3j_0}{4}})$ with derivatives. We insert the finite sum~\eqref{eq:formal-series} in~\eqref{eq:flat} and expand the logarithm. All terms of order at most~$j_0$ in~$\eps$ cancel by~\eqref{eq:profile-i}, up to~$O(\eps^\infty)$. The remaining terms are bounded by~$\eps^{\frac{3j_0}{4}-C}$, where~$C$ accounts for the factors~$\frac{1}{\eps}$ in~$\partial_\tau,\nabla_\omega,\partial_\kappa$, including those in the given number of derivatives. For large~$j_0$ this is~$O(\eps^{A+1})$. On~$\frac{\kappa_+}{4}\le\kappa\le2\kappa_+$ the sum in~\eqref{eq:series} is~$O(\eps^\infty)$ by~\eqref{eq:inward-bounds}, because~$\frac{\kappa_+}{d_1^4}=\eps^{-\frac{1}{64}}$. For~$G_b$ the expression~\eqref{eq:scaled} vanishes. By Lemma~\ref{lem:scaled} the passage from~\eqref{eq:flat} to~\eqref{eq:scaled} costs~$O(\alpha\eps^{-C})=O(\eps^\infty)$. This proves~(iv).

For~(v) we use~\eqref{eq:inward-bounds} and the better bounds for~$\tilde G_1$ and~$\partial_\kappa\bar G_0$. The terms of~$R^{\mathrm{in}}-R_b$ with a factor~$\eps^2$ are~$2\partial_z\tilde G_1+2\partial_\kappa(\tilde G_0+\bar G_0)=O(1)$, and those with~$\eps^i$, $i\ge3$, are~$O(d_1^{16(i-1)})$. This proves~\eqref{eq:inner-leading}. For~$\kappa=1$ we have~$z=0$ and~$R_b=1+O(\eps^2)$, $\partial_\kappa R_b=-1+O(\eps^2)$ by~\eqref{eq:radial-expansion}. Moreover~$q^{\mathrm{in}}=a_0\sum_i\cos(\mathbf m_i\cdot\Theta+\varphi_i)=\partial_\Omega Q$ and~$\partial_zq^{\mathrm{in}}=a_0\sum_i\lambda_i\sin(\mathbf m_i\cdot\Theta+\varphi_i)=-\frac{1}{4}\mathcal K^2Q$, since~$\lambda_i=\frac{|\eta_i|^2}{4n_i}$. The derivative in~$\kappa$ after the substitution is~$\partial_\kappa+\frac{1}{\eps}\partial_z$, which gives~\eqref{eq:trace} and the bound for~$R^{\mathrm{in}}_{\kappa\kappa}$.
\end{proof}
\section{The transition layer and the outgoing solutions}\label{sec:transition}

At~$\kappa=1$ the inner solution~$R^{\mathrm{in}}$ of Proposition~\ref{prop:incident} still has the mean slope~$-1$. By Lemma~\ref{lem:sign} the normal coefficient on the surface~$\kappa=B_0$ is negative, so we can solve from this surface toward smaller~$\kappa$. We do this here for the leading equation~\eqref{eq:flat}, on a family of surfaces~$\kappa=B(s)$ which move with the waves. Section~\ref{sec:phase-wave} compares the exact phase with the solutions which we obtain.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=0.25em]
\item In a layer of width~$\eps^2\log\frac{1}{\eps}$, Proposition~\ref{lem:layer} gives an approximate solution of any prescribed accuracy. The mean of~$R_\kappa$ changes there from~$-1$ to a value close to zero (Figure~\ref{fig:branches}, right), although~$R$ changes only by~$O(\eps^2\log\frac{1}{\eps})$. Corollary~\ref{cor:interior-approximation} adapts this approximation to the interior problem.
\item From the end of the layer to~$\kappa<-\frac{1}{4}$, Proposition~\ref{prop:outgoing} gives an exact solution of~\eqref{eq:flat} on each chart. It is close to the explicit profile of Lemma~\ref{lem:out-profile}, which carries the same waves on the branch~$R=1$.
\item Between the packets, Lemma~\ref{lem:slow} gives a solution without oscillations with~$R_\kappa\le-c\eps^2$.
\end{enumerate}
The surfaces and an identity for the difference of two solutions are in Section~\ref{sec:departure}. A reader who accepts these statements and those in~(a) to~(c) can skip the proofs. Section~\ref{sec:phase-wave} uses in addition the form~\eqref{eq:out-coeff} of the coefficients and the function~$d_{\rm prop}$ in~\eqref{eq:reach}.

Rows~1 to~4 of Table~\ref{tab:constants} are fixed. The numbers~$R_0>2$ and then~$M_1$ are large in terms of these rows (row~5), the accuracy of the layer and then~$M_2$ follow (row~6), and~$\eps$ is small in terms of all of them. We write~$O_{R_0}$ and~$C_{R_0}$ if a constant depends on~$R_0$. All other constants depend only on rows~1 to~4 and on orders of differentiation. In particular they do not depend on the accuracy, since additional terms in the expansions only reduce the admissible~$\eps$.

\subsection{Surfaces that move with the waves}\label{sec:departure}

We use the charts and the translation~\eqref{eq:chart} of the angles. Thus~$\partial_\Theta,\partial_\omega$ are the derivatives of a function of~$(\Theta,\omega)\in\T^2\times\R^2$, and~$\eps\partial_\tau=\partial_\Omega$, $\eps\nabla_\omega=\mathcal K+\eps\partial_\omega$. A bound holds \emph{with derivatives} if it also holds, with other constants, after any fixed number of derivatives~$\partial_\Theta,\partial_\omega$ and~$\eps\partial_\kappa$ or~$\eps\partial_s$. If another radial derivative is meant, we name it. Outside the balls of radius~$4d_1$ about the centers of the charts nothing depends on~$\Theta$, and we take~$\partial_\omega$ in geodesic normal coordinates. The oscillating part of a function~$f$ is~$f-\av{f}_\Theta$. On functions with mean zero over~$\Theta$ the operator~$\partial_\Omega$ has an inverse~$\partial_\Omega^{-1}$ which loses finitely many derivatives, because~$|\Omega\cdot\mathbf m|\ge\frac{c}{|\mathbf m|}$ for~$0\ne\mathbf m\in\mathbb Z^2$.

Let~$\mathcal E(G)$ be the left side of~\eqref{eq:flat} for a function~$G$ with~$R=2G_\kappa>0$. On a surface~$\kappa=B$ let
\begin{equation} \label{eq:time-coefficient}
 \mathcal A(R)=-\mathcal N_B(R)=\frac{1}{R}-B+\partial_\tau B-\frac{1}{4}|\nabla_\omega B|^2\,.
\end{equation}
We often use the following equation for the difference of two functions.

\begin{lemma}\label{lem:difference}
Let~$\kappa=B(s,\Theta,\omega)$ be a family of surfaces with~$d_B=-B_s>0$. Let~$G,G'$ be functions near these surfaces with~$R=2G_\kappa>0$ and~$R'=2G'_\kappa>0$. On the surfaces, with~$\partial_\tau$ and~$\nabla_\omega$ at fixed~$s$, the functions~$U=R-R'$ and~$V=G-G'$ satisfy
\begin{equation} \label{eq:difference}
\begin{aligned}
 \mathcal A(R)\partial_sU+d_B\Big(\partial_\tau-\frac{1}{2}\nabla_\omega B\cdot\nabla_\omega\Big)U+\frac{d_B}{2}\Delta_\omega V+c_1U&=d_B\big(\mathcal E(G)-\mathcal E(G')\big),\\
 \partial_sV&=-\frac{d_B}{2}U\,,
\end{aligned}
\end{equation}
with~$c_1=d_B\big(\frac{R'_\kappa}{RR'}-\frac{1}{4}\Delta_\omega B\big)$.
\end{lemma}

\begin{proof}
The second equation holds since~$\partial_s$ on the surfaces is~$-d_B\partial_\kappa$. By~\eqref{eq:graph-identity} we have on the surfaces
\[ \mathcal E(G)=-\mathcal A(R)R_\kappa+\partial_\tau R+2L+\frac{1}{2}\Delta_\omega G-\frac{1}{2}\nabla_\omega B\cdot\nabla_\omega R-\frac{1}{4}R\,\Delta_\omega B\,, \]
where~$\partial_\tau,\nabla_\omega$ on the right act at fixed~$s$. Subtract the same identity for~$G'$. Since~$\mathcal A(R)-\mathcal A(R')=-\frac{U}{RR'}$, the first terms contribute~$-\mathcal A(R)U_\kappa+\frac{R'_\kappa}{RR'}U$. Multiplying by~$d_B$ and using~$d_BU_\kappa=-\partial_sU$ gives the first equation.
\end{proof}

\subsubsection*{The outgoing waves}
For~$\kappa\le1$ we look for solutions near~$R=1$ with the same waves at~$\kappa=1$. For~$0\ne\mathbf m\in\mathbb Z^2$ take~$n_{\mathbf m},\eta_{\mathbf m},v_{\mathbf m}$ from~\eqref{eq:frequencies} and put
\begin{equation} \label{eq:outgoing-root}
 \varsigma_{\mathbf m}(\kappa)=\sqrt{1+4|v_{\mathbf m}|^2(1-\kappa)},\qquad \lambda_{\mathbf m}(\kappa)=\frac{2n_{\mathbf m}|v_{\mathbf m}|^2}{1+\varsigma_{\mathbf m}(\kappa)}\,.
\end{equation}
Then~$\lambda_{\mathbf m}(1)=\frac{|\eta_{\mathbf m}|^2}{4n_{\mathbf m}}$ is the radial frequency on the inner side, and a direct calculation gives
\begin{equation} \label{eq:root-identities}
 (\kappa-1)\lambda_{\mathbf m}^2-n_{\mathbf m}\lambda_{\mathbf m}+\frac{|\eta_{\mathbf m}|^2}{4}=0,\qquad n_{\mathbf m}-2(\kappa-1)\lambda_{\mathbf m}=n_{\mathbf m}\varsigma_{\mathbf m},\qquad \lambda_{\mathbf m}'=\frac{\lambda_{\mathbf m}^2}{n_{\mathbf m}\varsigma_{\mathbf m}}\,.
\end{equation}
On~$[-1,1]$ each derivative of~$\lambda_{\mathbf m}$ grows at most polynomially in~$|\mathbf m|$. For the labels~$\mathbf m_i$ of the finitely many waves we write~$\lambda_i,\varsigma_i$. The~$i$th wave has the phase and the profile
\[ \vartheta_i^{\mathrm{out}}=\mathbf m_i\cdot\Theta-\frac{1}{\eps}\int_1^\kappa\lambda_i(t)\,dt+\varphi_i,\qquad q^{\mathrm{out}}=\sum_iq_i^{\mathrm{out}}(\kappa,\omega,\vartheta_i^{\mathrm{out}})\,, \]
where~$q_i^{\mathrm{out}}$ solves
\begin{equation} \label{eq:outgoing-burgers}
 \Big(\partial_\kappa+\frac{v_i}{\varsigma_i}\cdot\partial_\omega\Big)q_i^{\mathrm{out}}-\frac{|v_i|^2}{\varsigma_i^2}q_i^{\mathrm{out}}+\lambda_i'\,q_i^{\mathrm{out}}\partial_\vartheta q_i^{\mathrm{out}}=0,\qquad q_i^{\mathrm{out}}(1,\omega,\vartheta)=a_0(\omega)\cos\vartheta
\end{equation}
with the amplitude~$a_0=\frac{D_*\chi_{\rm p}}{\Lambda^2N}$ of~\eqref{eq:inward-burgers}. Lemma~\ref{lem:out-profile} explains this equation. Its characteristics are explicit. The solution is~$q_i^{\mathrm{out}}=\varsigma_i^{-\frac{1}{2}}a_0(\omega_0)\cos\vartheta_0$ at the point
\[ \omega=\omega_0-\frac{\varsigma_i-1}{2|v_i|^2}v_i,\qquad \vartheta=\vartheta_0-a_0(\omega_0)\cos\vartheta_0\int_\kappa^1\lambda_i'(t)\varsigma_i(t)^{-\frac{1}{2}}\,dt\,. \]
For~$\kappa\le1$ the integral lies between~$0$ and~$\lambda_i(1)$, and~$a_0\lambda_i(1)\le\frac{C}{N}$ by Lemma~\ref{lem:triples}. For large~$N$ the map~$\vartheta_0\mapsto\vartheta$ is therefore a diffeomorphism of the circle whose derivative is close to one. Hence~$q_i^{\mathrm{out}}$ is smooth. It has mean zero in~$\vartheta$, since the mean solves a linear homogeneous equation, and with absolute constants
\begin{equation} \label{eq:outgoing-size}
 |q_i^{\mathrm{out}}|+|\partial_\vartheta q_i^{\mathrm{out}}|\le\frac{C}{\Lambda^2N\sqrt{\varsigma_i}},\qquad 0<\lambda_i\le C\Lambda^2,\qquad |\omega-\omega_0|\le\sqrt{1-\kappa}
\end{equation}
on~$-1\le\kappa\le1$. All this extends, with larger constants, to a short interval to the right of one.

The envelopes lie well inside the charts and move by at most~$\sqrt2$, so~$q^{\mathrm{out}}$ is a function on the sphere. Let~$Q^{\mathrm{out}}(s)$ be the value of~$\partial_\Omega^{-1}q^{\mathrm{out}}$ at~$\kappa=1-s$. This function is bounded with derivatives and has mean zero over~$\Theta$. At~$s=0$ the waves have the same phases and amplitudes as the inner waves, and~$\eps\partial_\kappa\vartheta_i^{\mathrm{out}}=-\lambda_i(1)$ there. Therefore
\begin{equation} \label{eq:Q-out}
 Q^{\mathrm{out}}(0)=Q,\qquad \eps\partial_\Omega\partial_sQ^{\mathrm{out}}(0)=\sum_i\lambda_i(1)\partial_\vartheta q_i^{\mathrm{out}}+O(\eps)=-q_z+O(\eps)
\end{equation}
with~$q_z=-\frac{1}{4}\mathcal K^2Q$ from~\eqref{eq:trace}.

\subsubsection*{The surfaces}
Fix~$c_0<-2-\sup|Q^{\mathrm{out}}|$, and let~$B_1$ be the function of Lemma~\ref{lem:sign} for this~$c_0$. Put~$\hat s_-=-M_2\log\frac{1}{\eps}$. For~$\eps^2\hat s_-\le s\le\frac{3}{2}$ we use the surfaces~$\kappa=B(s)$ with
\begin{equation} \label{eq:graphs}
 B(s)=1-s+\eps^2\big(Q^{\mathrm{out}}(s)+c_0\big)+\eps^3B_1,\qquad d_B=-B_s,\qquad \hat s=\frac{s}{\eps^2}\,.
\end{equation}
The \emph{layer} is the interval~$\hat s_-\le\hat s\le R_0+1$. A translation of~$B_0$ alone would not do. It changes~$\mathcal A(R^{\mathrm{in}})$ at the rate~$q_z$, hence over a distance~$O(\eps^2)$ by an amount comparable with~$\mathcal A(R^{\mathrm{in}})$ itself. The motion of~$Q^{\mathrm{out}}$ cancels this change.

\begin{lemma}\label{lem:graphs}
The surfaces~\eqref{eq:graphs} have the following properties.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item The functions~$\eps^{-1}(d_B-1)$, $\eps^{-1}\partial_\tau B$ and~$\eps^{-1}\nabla_\omega B$ are bounded with derivatives, and~$|\nabla_\omega B|\le\frac{C\eps}{\Lambda}+O(\eps^2)$ with an absolute constant~$C$. For~$s\ge0$ we have~$B<1$.
\item In the layer we have, with derivatives in~$\hat s,\Theta,\omega$,
\begin{equation} \label{eq:move}
 \mathcal A(R^{\mathrm{in}})=\eps^2\big(\Gamma+O(\eps(1+\hat s^2))\big),\qquad R^{\mathrm{in}}_\kappa=-1+q_z+O(\eps(1+|\hat s|))\,.
\end{equation}
\item Outside the balls of radius~$\frac{d_0}{10}+1$ about the packet centers for~$s\le\frac{1}{2}$, and outside the balls of radius~$\frac{d_0}{10}+2$ for all~$s$, we have~$B=1-s+\eps^2c_0+O(\eps^\infty)$ with derivatives.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) We have~$d_B-1=-\eps(\eps\partial_sQ^{\mathrm{out}})$, $\partial_\tau B=\eps\partial_\Omega Q^{\mathrm{out}}+\eps^2\partial_\Omega B_1$ and~$\nabla_\omega B=\eps\mathcal KQ^{\mathrm{out}}+O(\eps^2)$. On the~$i$th wave~$\mathcal KQ^{\mathrm{out}}$ is~$\frac{\eta_i}{n_i}q_i^{\mathrm{out}}$. There are~$4N-1$ waves with~$|\eta_i|\le5\Lambda$ and~$n_i\ge1$, so~\eqref{eq:outgoing-size} gives~$|\mathcal KQ^{\mathrm{out}}|\le\frac{C}{\Lambda}$. For~$s\ge0$ the choice of~$c_0$ gives~$B\le1-2\eps^2+O(\eps^3)$.

(ii) In the layer~$|B-1|\le C\eps^2(1+|\hat s|)$. The second derivative of~$R^{\mathrm{in}}$ in~$\kappa$ is~$O(\eps^{-1})$, and~\eqref{eq:trace} gives the second formula. At~$s=0$ the surface is~$\kappa=B_0$, and~$\mathcal A(R^{\mathrm{in}})=\eps^2\Gamma+O(\eps^3)$ by~\eqref{eq:Gamma}. Differentiation of~\eqref{eq:time-coefficient} gives
\[ \partial_s\mathcal A(R^{\mathrm{in}})=d_B\Big(1+\frac{R^{\mathrm{in}}_\kappa}{(R^{\mathrm{in}})^2}\Big)-\partial_\tau d_B+\frac{1}{2}\nabla_\omega B\cdot\nabla_\omega d_B\,. \]
The first term is~$q_z+O(\eps(1+|\hat s|))$, because~$R^{\mathrm{in}}=1+O(\eps(1+|\hat s|))$. The second is~$\eps\partial_\Omega\partial_sQ^{\mathrm{out}}(s)$. It has bounded derivatives in~$\eps\partial_s$, and~$\frac{|s|}{\eps}=\eps|\hat s|$, so it equals~$-q_z+O(\eps(1+|\hat s|))$ by~\eqref{eq:Q-out}. The last term is~$O(\eps)$. Hence~$\partial_s\mathcal A(R^{\mathrm{in}})=O(\eps(1+|\hat s|))$, and integration from~$0$ to~$s=\eps^2\hat s$ gives the first formula. All functions here are bounded with derivatives in~$\eps\partial_s$, and~$\partial_{\hat s}=\eps(\eps\partial_s)$. Thus the bounds also hold with further derivatives.

(iii) The envelope~$\chi_{\rm p}$ vanishes outside the balls of radius~$\frac{d_0}{10}$. By~\eqref{eq:outgoing-size} the waves have moved by at most one for~$s\le\frac{1}{2}$ and by less than two for~$s\le\frac{3}{2}$. So~$Q^{\mathrm{out}}=0$ in the region considered, and~$B_1=O(\eps^\infty)$ there by Lemma~\ref{lem:sign}.
\end{proof}

\subsection{The transition layer}\label{sec:layer}

In the layer we look for a solution of the form
\[ R=R^{\mathrm{in}}-\eps^2\hat R,\qquad G=G^{\mathrm{in}}+\eps^4\hat G,\qquad \partial_{\hat s}\hat G=\frac{d_B}{2}\hat R\,, \]
where the inner solution is evaluated on the surfaces. Lemma~\ref{lem:difference} with~$G'=G^{\mathrm{in}}$, multiplied by~$-\eps^{-2}$, becomes
\begin{equation} \label{eq:layer}
\begin{aligned}
 \frac{\mathcal A}{\eps^2}\partial_{\hat s}\hat R+d_B\Big(\partial_\tau-\frac{1}{2}\nabla_\omega B\cdot\nabla_\omega\Big)\hat R-\frac{\eps^2d_B}{2}\Delta_\omega\hat G+c_1\hat R&=\frac{d_B}{\eps^2}\big(\mathcal E(G^{\mathrm{in}})-\mathcal E(G)\big),\\
 \frac{\mathcal A}{\eps^2}=\frac{\mathcal A(R^{\mathrm{in}})}{\eps^2}+\frac{\hat R}{R^{\mathrm{in}}R},\qquad c_1&=d_B\Big(\frac{R^{\mathrm{in}}_\kappa}{R^{\mathrm{in}}R}-\frac{1}{4}\Delta_\omega B\Big)\,.
\end{aligned}
\end{equation}
The largest term is~$\partial_\tau\hat R=\eps^{-1}\partial_\Omega\hat R$, so the leading part of~$\hat R$ does not depend on~$\Theta$. By Lemma~\ref{lem:graphs} the coefficient of~$\partial_{\hat s}\hat R$ is then~$\Gamma+\hat R$ up to~$O(\eps)$ at bounded~$\hat s$. Moreover~$-\frac{1}{4}\Delta_\omega B=q_z+O(\eps)$, hence~$c_1=-1+2q_z+O(\eps)$. Since~$q_z$ has mean zero over~$\Theta$, the mean of the first equation leads to
\begin{equation} \label{eq:logarithmic}
 (\Gamma+\hat R_0)\partial_{\hat s}\hat R_0=\hat R_0,\qquad \hat R_0+\Gamma\log\hat R_0=\hat s,\qquad \hat R_0>0\,.
\end{equation}
The second formula is the solution with integration constant zero. For every~$\omega\in S_J$ it defines an increasing function of~$\hat s\in\R$. Put
\[ \hat G_0=\frac{1}{2}\int_{-\infty}^{\hat s}\hat R_0\,dt=\frac{1}{2}\Gamma\hat R_0+\frac{1}{4}\hat R_0^2\,. \]
The slope~$R_\kappa=R^{\mathrm{in}}_\kappa+\frac{1}{d_B}\partial_{\hat s}\hat R$ then has the leading part
\[ -1+q_z+\frac{\hat R_0}{\Gamma+\hat R_0}=q_z-\frac{\Gamma}{\Gamma+\hat R_0}\,, \]
whose mean increases from~$-1$ to a value close to zero as~$\hat s$ increases.

For~$\hat s\le0$ we have~$0<\hat R_0<1$ and~$\hat R_0=e^{\frac{\hat s-\hat R_0}{\Gamma}}$, so~$\hat R_0$ lies between two positive multiples of~$e^{\frac{\hat s}{\Gamma}}$. Implicit differentiation gives~$\partial_\omega\hat R_0=-\frac{\hat R_0\log\hat R_0}{\Gamma+\hat R_0}\partial_\omega\Gamma$. Each derivative in~$\omega$ therefore costs at most a factor~$C(1+|\hat s|)$. For~$\hat s\ge2$ we have~$\hat s-\hat R_0=\Gamma\log\hat R_0$ and~$\partial_{\hat s}(\hat s-\hat R_0)=\frac{\Gamma}{\Gamma+\hat R_0}$, hence
\begin{equation} \label{eq:layer-growth}
 |\hat s-\hat R_0|\le C(1+\log\hat s),\qquad |\partial_{\hat s}^j(\hat s-\hat R_0)|\le\frac{C_j}{\hat s}\quad(j\ge1)\,,
\end{equation}
also with derivatives in~$\omega$. We write~$\sup\Gamma$ for the supremum over~$\omega\in S_J$, over the number~$j_0$ of terms in~\eqref{eq:series} and over all~$\eps$ which are small in terms of~$j_0$. It is finite, since the constant~$C$ in~\eqref{eq:Gamma} does not depend on~$j_0$.

\begin{proposition}[Transition layer]\label{lem:layer}
Let~$n,A\ge1$ be integers, and let~$M_2$ be sufficiently large in terms of~$A$. For small~$\eps$ there is a function~$G^{\mathrm{lay}}$ on the surfaces~\eqref{eq:graphs} with~$\hat s_-\le\hat s\le R_0+1$, $\hat s_-=-M_2\log\frac{1}{\eps}$, and~$\omega\in S_J$ with the following properties. Put~$R^{\mathrm{lay}}=2G^{\mathrm{lay}}_\kappa$. All bounds hold with derivatives in~$\hat s,\Theta,\omega$ of order at most~$n$, and the constants in~\textup{(ii)} and~\textup{(iii)} do not depend on~$A,M_2,R_0$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item We have~$\mathcal E(G^{\mathrm{lay}})=O(\eps^A)$, and~$G^{\mathrm{lay}}=G^{\mathrm{in}}$ for~$\hat s\le\hat s_-+1$.
\item We have~$R^{\mathrm{lay}}=R^{\mathrm{in}}-\eps^2\hat R^{\mathrm{lay}}$ and~$G^{\mathrm{lay}}=G^{\mathrm{in}}+\eps^4\hat G^{\mathrm{lay}}$, where
\begin{equation} \label{eq:layer-trace}
 |\hat R^{\mathrm{lay}}-\hat R_0|+|\hat G^{\mathrm{lay}}-\hat G_0|\le C\eps(1+|\hat s|)^Ce^{\frac{\min(\hat s,0)}{\Gamma}}\qquad\text{for }\hat s\ge\hat s_-+2\,.
\end{equation}
In the whole layer~$|\hat R^{\mathrm{lay}}|+|\hat G^{\mathrm{lay}}|\le C(1+|\hat s|)^Ce^{\frac{\min(\hat s,0)}{\Gamma}}$.
\item We have~$\mathcal A(R^{\mathrm{lay}})=\eps^2\big(\Gamma+\hat R_0+O(\eps(1+|\hat s|)^C)\big)$, and this is at least~$c\eps^2$ with~$c>0$.
\item Outside the balls of radius~$\frac{d_0}{10}+1$ about the packet centers, $R^{\mathrm{lay}}$ and~$G^{\mathrm{lay}}$ differ from their means over~$\Theta$ by~$O(\eps^A)$.
\end{enumerate}
\end{proposition}

\begin{proof}
We correct~$\hat R_0$ by one power of~$\eps$ at a time. The inverse of the large term~$\eps^{-1}\partial_\Omega$ removes the oscillating part of an error. To remove its mean we solve the linearization of~\eqref{eq:logarithmic}, whose homogeneous equation has the solution~$\partial_{\hat s}\hat R_0$.

Consider functions~$f(\hat s,\Theta,\omega)$ in the layer which may also depend on~$\eps$. Let~$\mathcal C_0$ be the class of those~$f$ which are at most~$C(1+|\hat s|)^C$ with derivatives in~$\hat s,\Theta,\omega$, and~$\mathcal C$ the class with the bound~$C(1+|\hat s|)^Ce^{\frac{\min(\hat s,0)}{\Gamma}}$. The constants must not depend on~$\eps,M_2,R_0$. Products of~$\mathcal C_0$ and~$\mathcal C$ belong to~$\mathcal C$. The class~$\mathcal C$ is preserved by derivatives, by the mean over~$\Theta$, by~$\partial_\Omega^{-1}$ on functions of mean zero, and by~$f\mapsto\int_{\hat s_-}^{\hat s}f\,dt$. We have~$\hat R_0,\hat G_0\in\mathcal C$, and~$f\in\mathcal C$ implies~$\frac{f}{\hat R_0}\in\mathcal C_0$ by the bounds for~$\hat R_0$.

\emph{One step.} For~$\hat R\in\hat R_0+\eps\mathcal C$ let
\[ \hat G=\hat G_0+\frac{1}{2}\int_{\hat s_-}^{\hat s}(d_B\hat R-\hat R_0)\,dt\in\hat G_0+\eps\mathcal C\,, \]
so that~$\partial_{\hat s}\hat G=\frac{d_B}{2}\hat R$, and let~$Y(\hat R)$ be the left side of~\eqref{eq:layer}. By Lemma~\ref{lem:graphs}, with~$\eps^2\Delta_\omega=|\mathcal K+\eps\partial_\omega|^2$ up to~$O(\eps^\infty)$ and~$-\frac{1}{4}\Delta_\omega B\in q_z+\eps\mathcal C_0$, we have
\[ Y(\hat R)=\frac{1}{\eps}\partial_\Omega\hat R+(\Gamma+\hat R)\partial_{\hat s}\hat R+(2q_z-1)\hat R+\dots\,, \]
where the dots stand for linear terms in~$\partial_\Theta\hat R,\partial_\Theta^2\hat G$ and for~$\eps$ times a smooth expression in~$\hat R,\hat G$ and their derivatives which vanishes for~$\hat R=\hat G=0$, all with coefficients in~$\mathcal C_0$. Since~$\hat R_0$ does not depend on~$\Theta$ and solves~\eqref{eq:logarithmic}, the function~$\hat R^{(1)}=\hat R_0-2\eps\,\partial_\Omega^{-1}(q_z\hat R_0)$ satisfies~$Y(\hat R^{(1)})\in\eps\mathcal C$. Let~$j\ge1$, $\hat R^{(j)}\in\hat R_0+\eps\mathcal C$ and~$Y(\hat R^{(j)})=\eps^jf$ with~$f\in\mathcal C$. For~$b,g\in\mathcal C$ with~$b$ independent of~$\Theta$ we get, since the corresponding change of~$\hat G$ is~$\frac{\eps^j}{2}\int_{\hat s_-}^{\hat s}b\,dt$ up to~$\eps^{j+1}\mathcal C$,
\[ Y(\hat R^{(j)}+\eps^jb+\eps^{j+1}g)\in\eps^j\big(f+\partial_\Omega g+(\Gamma+\hat R_0)\partial_{\hat s}b+(\partial_{\hat s}\hat R_0-1+2q_z)b\big)+\eps^{j+1}\mathcal C\,. \]
Differentiating~\eqref{eq:logarithmic} shows that~$\partial_{\hat s}\hat R_0$ solves~$(\Gamma+\hat R_0)\partial_{\hat s}b+(\partial_{\hat s}\hat R_0-1)b=0$. Since~$(\Gamma+\hat R_0)\partial_{\hat s}\hat R_0=\hat R_0$, the mean of the bracket over~$\Theta$ vanishes for
\[ b=-\partial_{\hat s}\hat R_0\int_0^{\hat s}\frac{\av{f}_\Theta}{\hat R_0}\,dt\,. \]
The integrand is in~$\mathcal C_0$, and therefore~$b\in\mathcal C$. The rest of the bracket vanishes for~$g=-\partial_\Omega^{-1}(f-\av{f}_\Theta+2q_zb)\in\mathcal C$. Thus~$\hat R^{(j+1)}=\hat R^{(j)}+\eps^jb+\eps^{j+1}g$ satisfies~$Y(\hat R^{(j+1)})\in\eps^{j+1}\mathcal C$.

\emph{Conclusion.} Take~$\hat R=\hat R^{(A)}$ with the corresponding~$\hat G$, and a smooth function~$\chi$ on~$\R$ with~$\chi(t)=0$ for~$t\le1$ and~$\chi(t)=1$ for~$t\ge2$. Define
\[ \hat G^{\mathrm{lay}}=\chi(\hat s-\hat s_-)\hat G,\qquad \hat R^{\mathrm{lay}}=\frac{2}{d_B}\partial_{\hat s}\hat G^{\mathrm{lay}}\,. \]
For~$\hat s\ge\hat s_-+2$ this changes nothing. For~$\hat s\le\hat s_-+2$ all functions of class~$\mathcal C$ are at most~$C(1+|\hat s_-|)^C\eps^{\frac{M_2}{\sup\Gamma}}$, and the left side of~\eqref{eq:layer} loses at most a factor~$\eps^{-1}$. If~$M_2>(A+2)\sup\Gamma$, then~\eqref{eq:layer} gives~$\mathcal E(G^{\mathrm{lay}})=\mathcal E(G^{\mathrm{in}})+O(\eps^A)$. By Proposition~\ref{prop:incident} and~\eqref{eq:model} we can choose~$G^{\mathrm{in}}$ with~$\mathcal E(G^{\mathrm{in}})=O(\eps^A)$. This proves~(i).

By construction~$\hat R-\hat R_0\in\eps\mathcal C$ and~$\hat G-\hat G_0\in\eps\mathcal C$. Only the terms with the factor~$\eps^2$ and higher powers depend on~$A$. In the layer~$|\hat s|\le C\log\frac{1}{\eps}$, so for small~$\eps$ these terms satisfy~\eqref{eq:layer-trace} with a constant which does not depend on~$A$. This gives~(ii), and the second formula in~\eqref{eq:layer} gives~(iii), since~$\Gamma$ is bounded below. For~$\hat s\le\hat s_-+2$ we use here that~$\hat R_0$ and~$\hat R^{\mathrm{lay}}$ are~$O(\eps)$.

For~(iv) consider the region outside the balls. There the oscillating parts of~$R^{\mathrm{in}},G^{\mathrm{in}}$ are~$O(\eps^\infty)$ by Proposition~\ref{prop:incident}(iii), and those of~$B$ by Lemma~\ref{lem:graphs}(iii). In particular~$q_z=0$. All operations above are local in~$\omega$. By induction the oscillating part of~$f$ and the function~$g$ are~$O(\eps^\infty)$ in each step.
\end{proof}

In Section~\ref{sec:phase-wave} we find the exact phase inside by a contraction around an approximate solution~$G^{\mathrm{app}}$. There~$G^{\mathrm{app}}-G^{\mathrm{in}}$ has to be~$O(\eps^l)$ with a power~$l$ which is fixed before the accuracy. We therefore use~$G^{\mathrm{lay}}$ only as long as it is this close to~$G^{\mathrm{in}}$.

\begin{corollary}[Interior approximation]\label{cor:interior-approximation}
Let~$n,l\ge1$ be integers, let~$M_1>(n+l+10)\sup\Gamma$, and put~$\hat s_1=-M_1\log\frac{1}{\eps}$. For every~$A$ there is~$M_2$ such that for small~$\eps$ there is a function~$G^{\mathrm{app}}$ on~$\kappa_-\le\kappa\le2\kappa_+$ which equals~$G^{\mathrm{lay}}$ in the part~$\hat s\le\hat s_1+1$ of the layer, and equals~$G^{\mathrm{in}}$ for~$\hat s\ge\hat s_1+3$ and outside the layer. With~$R^{\mathrm{app}}=2G^{\mathrm{app}}_\kappa$ and with~$n$ derivatives in~$z=\frac{\kappa-1}{\eps}$, $\Theta$ and~$\frac{\omega}{\eps}$ we have
\begin{equation} \label{eq:interior-approximation}
 G^{\mathrm{app}}-G^{\mathrm{in}}=O(\eps^l),\qquad R^{\mathrm{app}}-R^{\mathrm{in}}=O(\eps^l)\,,
\end{equation}
and for~$\hat s\le\hat s_1+1$ and all larger~$\kappa$ the expression~\eqref{eq:scaled} with~$\delta=0$ is~$O(\eps^A)$ for~$G=G^{\mathrm{app}}$, with the same derivatives.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{lem:layer} with a higher accuracy, with an order larger than~$n$ and with~$M_2>M_1+1$. In the layer put~$G^{\mathrm{app}}=G^{\mathrm{in}}+\eps^4(1-\chi(\hat s-\hat s_1))\hat G^{\mathrm{lay}}$ with the function~$\chi$ of the preceding proof. The second term vanishes for~$\hat s\ge\hat s_1+2$, and for~$\hat s\le\hat s_1+2$ it is at most~$C\eps^4(1+|\hat s|)^C\eps^{\frac{M_1}{\sup\Gamma}}$ with derivatives in~$\hat s,\Theta,\omega$. At fixed~$(\Theta,\omega)$ we have~$\partial_z=-\frac{1}{\eps d_B}\partial_{\hat s}$, and at fixed~$\kappa$ the derivatives~$\partial_\Theta$ and~$\eps\partial_\omega$ add~$\frac{\partial_\Theta B}{\eps^2d_B}\partial_{\hat s}$ and~$\frac{\partial_\omega B}{\eps d_B}\partial_{\hat s}$, whose coefficients are bounded. Hence each derivative costs at most~$C\eps^{-1}$, and~\eqref{eq:interior-approximation} follows. The last assertion follows from Propositions~\ref{prop:incident} and~\ref{lem:layer}(i) and from~\eqref{eq:model}. The change of variables costs a fixed power of~$\eps^{-1}$, which the higher accuracy absorbs.
\end{proof}

\subsection{The outgoing profile}\label{sec:outward}

From~$s_0=\eps^2R_0$ on we work on one chart, with the flat metric. By~\eqref{eq:chart-metric} this changes~\eqref{eq:flat} only by~$O(\eps^\infty)$. The reference function is explicit. It contains the outgoing waves, their products, and free waves with which we match the data at~$s_0$.

\begin{lemma}[Outgoing profile]\label{lem:out-profile}
On each chart, for~$|\omega|\le3d_1$ and~$-1\le\kappa\le1$, there is a function
\begin{equation} \label{eq:out-profile}
 G^{\mathrm{out}}=\frac{\kappa-1}{2}+\av{G^{\mathrm{in}}(1)}_\Theta+\eps^2\tilde G_0^{\mathrm{out}}+\eps^3\tilde G_1^{\mathrm{out}},\qquad R^{\mathrm{out}}=2G^{\mathrm{out}}_\kappa=1+\eps q^{\mathrm{out}}+O(\eps^2)\,,
\end{equation}
where~$\tilde G_0^{\mathrm{out}}$ is the sum of the primitives with mean zero of the waves, $-2\lambda_i\partial_\vartheta\tilde G_{0,i}^{\mathrm{out}}=q_i^{\mathrm{out}}$, and~$\tilde G_1^{\mathrm{out}}$ is bounded with derivatives and has mean zero over~$\Theta$, such that the following holds.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item We have~$\mathcal E(G^{\mathrm{out}})=O(\eps^2)$ with derivatives.
\item There is a function~$\beta(\Theta,\omega)$, bounded with derivatives, such that on the surfaces with~$|\hat s-R_0|\le1$, with derivatives in~$\hat s,\Theta,\omega$,
\begin{equation} \label{eq:out-match}
 R^{\mathrm{lay}}-R^{\mathrm{out}}=\eps^2\big(\hat s-\hat R_0+\beta\big)+O_{R_0}(\eps^3)\,.
\end{equation}
On the surface~$s=s_0$ the function~$G^{\mathrm{lay}}-G^{\mathrm{out}}$ is~$O_{R_0}(\eps^4)$, and its oscillating part is~$O_{R_0}(\eps^5)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The waves.} We write~$q_i$ for~$q_i^{\mathrm{out}}$. Consider first~$G=\frac{\kappa-1}{2}+\eps^2\tilde G_0^{\mathrm{out}}$. Then~$R=1+\eps q^{\mathrm{out}}+2\eps^2\partial_\kappa\tilde G_0^{\mathrm{out}}$, where~$\partial_\kappa$ keeps the phases~$\vartheta_i^{\mathrm{out}}$ fixed, so that~$2\partial_\vartheta\partial_\kappa\tilde G_{0,i}^{\mathrm{out}}=-\partial_\kappa\big(\frac{q_i}{\lambda_i}\big)$. The terms of order zero in~\eqref{eq:flat} are the products of~$-\frac{1}{\lambda_i}\partial_\vartheta q_i$ with the left side of the first identity in~\eqref{eq:root-identities}. They vanish. The terms of order~$\eps$ which contain only the~$i$th wave are
\[ -\big(n_i-(\kappa-1)\lambda_i\big)\partial_\kappa\Big(\frac{q_i}{\lambda_i}\Big)+(\kappa-1)\partial_\kappa q_i-\frac{\eta_i\cdot\partial_\omega q_i}{2\lambda_i}-\lambda_iq_i\partial_\vartheta q_i\,. \]
By~\eqref{eq:root-identities} we have~$n_i-(\kappa-1)\lambda_i=\frac{n_i}{2}(1+\varsigma_i)$. Multiplication by~$-\frac{\lambda_i}{n_i\varsigma_i}$ therefore gives the left side of~\eqref{eq:outgoing-burgers}, and these terms vanish.

\emph{Products of two waves.} There remain the terms~$-\eps\lambda_jq_i\partial_\vartheta q_j$ with~$i\ne j$. A term~$\eps^3g(\kappa,\omega)e^{i\vartheta}$ in~$G$ with the phase~$\vartheta=\mathbf m\cdot\Theta-\frac{1}{\eps}\int_1^\kappa\tilde\lambda(t)\,dt$ contributes
\begin{equation} \label{eq:free-symbol}
 \eps\Big(2n_{\mathbf m}\tilde\lambda-2(\kappa-1)\tilde\lambda^2-\frac{1}{2}|\eta_{\mathbf m}|^2\Big)g\,e^{i\vartheta}+O(\eps^2)
\end{equation}
to~$\mathcal E$. The bracket is a quadratic form in~$(n_{\mathbf m},\tilde\lambda,\eta_{\mathbf m})$, and it vanishes for~$(n_i,\lambda_i,\eta_i)$ by~\eqref{eq:root-identities}. For the phase~$l\vartheta_i^{\mathrm{out}}+l'\vartheta_j^{\mathrm{out}}$ only the mixed terms remain, and the bracket is
\[ ll'\big(2n_i\lambda_j+2n_j\lambda_i-4(\kappa-1)\lambda_i\lambda_j-\eta_i\cdot\eta_j\big)=\frac{ll'}{2\lambda_i\lambda_j}|\lambda_j\eta_i-\lambda_i\eta_j|^2\,, \]
where we wrote~$4(\kappa-1)\lambda_i\lambda_j$ as~$2\lambda_j(\kappa-1)\lambda_i+2\lambda_i(\kappa-1)\lambda_j$ and inserted~$(\kappa-1)\lambda_i=n_i-\frac{|\eta_i|^2}{4\lambda_i}$ and the same formula for~$j$. Since~$\eta_i,\eta_j$ are not parallel, the factor after~$ll'$ on the right is bounded away from zero on~$[-1,1]$. Expand~$\lambda_jq_i\partial_\vartheta q_j$ in its Fourier series, in which all harmonics~$l,l'$ are different from zero, and divide the coefficients by these brackets. This defines a part of~$\tilde G_1^{\mathrm{out}}$ which cancels the products. Its mean over~$\Theta$ is zero because~$l\mathbf m_i+l'\mathbf m_j\ne0$.

\emph{Free waves.} For a smooth function~$g(\Theta,\omega)=\sum_{\mathbf m\ne0}g_{\mathbf m}(\omega)e^{i\mathbf m\cdot\Theta}$ consider
\begin{equation} \label{eq:free-trace}
 \sum_{\mathbf m\ne0}g_{\mathbf m}(\omega)\exp\Big(i\mathbf m\cdot\Theta-\frac{i}{\eps}\int_1^\kappa\lambda_{\mathbf m}(t)\,dt\Big)\,.
\end{equation}
Its trace at~$\kappa=1$ is~$g$, and by~\eqref{eq:root-identities} the bracket in~\eqref{eq:free-symbol} vanishes for~$\tilde\lambda=\lambda_{\mathbf m}$. Since~$\lambda_{\mathbf m}$ and its derivatives grow at most polynomially in~$|\mathbf m|$, we can add such a sum to~$\tilde G_1^{\mathrm{out}}$ at the cost of~$O(\eps^2)$ in~$\mathcal E$. We do this twice.

Choose first~$g$ such that~$G^{\mathrm{out}}=G^{\mathrm{in}}$ at~$\kappa=1$. The means over~$\Theta$ already agree. The functions~$\tilde G_0^{\mathrm{out}}$ and~$\tilde G_0$ have the same trace at one, because both are the primitives with mean zero of the same waves. By Proposition~\ref{prop:incident} the rest of the oscillating part of~$G^{\mathrm{in}}(1)$ is~$O(\eps^3)$, so~$g$ is bounded with derivatives. By~\eqref{eq:trace}, \eqref{eq:out-profile} and the form of the waves we now have at~$\kappa=1$
\[ G^{\mathrm{in}}-G^{\mathrm{out}}=0,\qquad R^{\mathrm{in}}-R^{\mathrm{out}}=O(\eps^2),\qquad R^{\mathrm{in}}_\kappa-R^{\mathrm{out}}_\kappa=-1+O(\eps)\,, \]
since~$\sum_i(-\lambda_i\partial_\vartheta q_i)=q_z$ there. The second derivatives in~$\kappa$ are~$O(\eps^{-1})$. For~$|\hat s-R_0|\le1$ we have~$B=1+\eps^2(Q+c_0-\hat s)+O_{R_0}(\eps^3)$. Taylor's formula and~\eqref{eq:layer-trace} give~\eqref{eq:out-match} with~$\beta=\eps^{-2}\big(R^{\mathrm{in}}(1)-R^{\mathrm{out}}(1)\big)-Q-c_0$. Integrating~$\frac{1}{2}(R^{\mathrm{in}}-R^{\mathrm{out}})$ from~$1$ to~$B(s_0)$, we find~$G^{\mathrm{lay}}-G^{\mathrm{out}}=O_{R_0}(\eps^4)$ on the surface~$s=s_0$.

For the second sum let~$\eps^4g$ be the oscillating part of this difference on the surface~$s=s_0$. We add~$\eps^4$ times the sum~\eqref{eq:free-trace} to~$G^{\mathrm{out}}$. On the surface it differs from~$\eps^4g$ by~$O_{R_0}(\eps^5)$, since~$|B(s_0)-1|\le C_{R_0}\eps^2$ and a derivative in~$\kappa$ costs~$\eps^{-1}$. This proves the last assertion of~(ii). The new term is~$\eps^3$ times a function of size~$O_{R_0}(\eps)$. It changes~$R^{\mathrm{out}}$ and~$\mathcal E$ by~$O_{R_0}(\eps^3)$, and the bounds for~$\tilde G_1^{\mathrm{out}}$ stay independent of~$R_0$ for small~$\eps$.

\emph{The residual.} The terms of order zero and one have vanished. All others are~$O(\eps^2)$, among them~$2L=2\eps^2L_0$ and~$\frac{1}{2}\Delta_\omega\av{G^{\mathrm{in}}(1)}_\Theta$. For the latter use that~$\Delta_\omega\bar G_0(1)$ and~$\tilde G_1$ are bounded and that the other terms of~\eqref{eq:series} are at most~$C\eps^3d_1^{20}$ by~\eqref{eq:inward-bounds}. This proves~(i).
\end{proof}

\subsection{Outgoing solutions on the charts}\label{sec:charts}

Let~$G^{\mathrm{ch}}$ with~$R^{\mathrm{ch}}=2G^{\mathrm{ch}}_\kappa$ be a solution of~\eqref{eq:flat} on a chart, for~$s\ge s_0$, with the data~$G^{\mathrm{lay}},R^{\mathrm{lay}}$ on~$s=s_0$. For the differences~$w_1=R^{\mathrm{ch}}-R^{\mathrm{out}}$ and~$p_1=\nabla_\omega(G^{\mathrm{ch}}-G^{\mathrm{out}})$ on the surfaces, Lemma~\ref{lem:difference} gives the symmetric system
\begin{equation} \label{eq:out-error}
 \mathcal A\partial_sw_1+Xw_1+\frac{d_B}{2}\nabla_\omega\cdot p_1+c_1w_1=-d_B\mathcal E(G^{\mathrm{out}}),\qquad \partial_sp_1+\frac{1}{2}\nabla_\omega(d_Bw_1)=0
\end{equation}
with~$\mathcal A=\mathcal A(R^{\mathrm{ch}})$ and~$X=d_B\big(\partial_\tau-\frac{1}{2}\nabla_\omega B\cdot\nabla_\omega\big)$. Conversely, let~$(w_1,p_1)$ solve~\eqref{eq:out-error} and let~$V$ solve~$\partial_sV=-\frac{d_B}{2}w_1$ with~$V=G^{\mathrm{lay}}-G^{\mathrm{out}}$ at~$s_0$. If~$p_1=\nabla_\omega V$ at~$s_0$, then this holds for all~$s$, and~$G^{\mathrm{out}}+V$ solves~\eqref{eq:flat}.

On the surfaces~$\frac{1}{R^{\mathrm{out}}}=1-\eps q^{\mathrm{out}}+O(\eps^2)$ and~$\partial_\tau B=\eps\partial_\Omega Q^{\mathrm{out}}+O(\eps^2)$, where~$\partial_\Omega Q^{\mathrm{out}}(s)$ is the value of~$q^{\mathrm{out}}$ at~$\kappa=1-s$. The waves therefore cancel in~$\mathcal A$, and
\begin{equation} \label{eq:out-coeff}
 \mathcal A=s-\frac{w_1}{R^{\mathrm{out}}R^{\mathrm{ch}}}+O(\eps^2),\qquad c_1=c_1^0+O(w_1)\,,
\end{equation}
where~$c_1^0$ is the value for~$w_1=0$ and~$O(w_1)$ is~$w_1$ times a smooth bounded function of~$w_1$ and of known coefficients. The term~$O(\eps^2)$ has this size with derivatives. The functions~$\eps^{-1}(d_B-1),c_1^0,\eps^{-2}\mathcal E(G^{\mathrm{out}})$ and the coefficients of the first-order operator~$X-\partial_\tau$ in~$\partial_\Theta,\partial_\omega$ are bounded with derivatives. All these constants are independent of~$R_0$. Up to~$O(\eps)$ we have
\begin{equation} \label{eq:out-means}
 X-\partial_\tau=-(\eps\partial_sQ^{\mathrm{out}})\,\partial_\Omega-\frac{1}{2}\mathcal KQ^{\mathrm{out}}\cdot\mathcal K,\qquad c_1^0=-\frac{1}{4}\mathcal K^2Q^{\mathrm{out}}-\sum_i\lambda_i\partial_\vartheta q_i^{\mathrm{out}}\,.
\end{equation}
So these coefficients have means~$O(\eps)$ over~$\Theta$. The components of~$X$ in the directions~$\partial_\omega$ are~$O(\eps)$, with an absolute constant by Lemma~\ref{lem:graphs}(i).

\subsubsection*{Domains}
The propagation speed of~\eqref{eq:out-error} is of order~$\frac{1}{\sqrt s}$, since~$\mathcal A$ is close to~$s$. For an absolute constant~$C_{\rm prop}$ put
\begin{equation} \label{eq:reach}
 d_{\rm prop}(s)=C_{\rm prop}\Big(\sqrt s-\sqrt{s_0}+\eps\log\frac{s}{s_0}\Big),\qquad \mathbb D_s=\{|\omega-\omega_*|<2D_{\rm prop}+4-d_{\rm prop}(s)\}\,,
\end{equation}
where~$D_{\rm prop}$ is an absolute constant with~$d_{\rm prop}(\frac{3}{2})\le D_{\rm prop}$ for small~$\eps$. The radii lie between two absolute constants, and the constants in Sobolev's inequality on~$\T^2\times\mathbb D_s$ are uniform. For a pair~$(w,p)$ in place of~$(w_1,p_1)$ in~\eqref{eq:out-error}, the energy density~$\mathcal A|w|^2+|p|^2$ has through~$\partial\mathbb D_s$ a flux of size at most~$C(\eps|w|^2+|w||p|)$ with an absolute constant~$C$, by the last remark on~$X$. If~$\mathcal A\ge\frac{s}{3}$, this is at most~$C\big(\frac{\eps}{s}+\frac{1}{\sqrt s}\big)$ times the density, and we choose~$C_{\rm prop}$ so large that~$d_{\rm prop}'(s)$ exceeds a large absolute multiple of this factor. Then~\eqref{eq:cone-condition} holds for the disks~$\mathbb D_s$, and we can use the energy inequality~\eqref{eq:moving-energy} without boundary terms. This applies also to the systems in Lemma~\ref{lem:slow} and in Section~\ref{sec:phase-wave}.

\begin{proposition}[Outgoing solutions]\label{prop:outgoing}
Let~$j\ge14$ be an integer, and put~$L_s=1+\log\frac{s}{s_0}$ and~$M_s=R_0^{\frac{1}{8}}L_s^{2(j+3)^2}$. Let~$R_0$ be sufficiently large in terms of~$j$, let the accuracy~$A$ and the order~$n$ in Proposition~\ref{lem:layer} be sufficiently large in terms of~$j$, and let~$\eps$ be small. On each chart~\eqref{eq:flat} has a solution~$G^{\mathrm{ch}}$ for~$s_0\le s\le\frac{3}{2}$ and~$|\omega|<3d_1-d_{\rm prop}(s)$ with~$G^{\mathrm{ch}}=G^{\mathrm{lay}}$, $R^{\mathrm{ch}}=R^{\mathrm{lay}}$ on the surface~$s=s_0$. It satisfies~$R^{\mathrm{ch}}=1+O(\eps)$ and~$\frac{s}{2}\le\mathcal A(R^{\mathrm{ch}})\le2s$. Moreover, for every derivative~$\partial^l$ of order~$l$ in~$\Theta,\omega$ and all~$l+m\le j-3$,
\begin{equation} \label{eq:out-control}
 |\partial^lw_1|\le C\eps^2M_s,\qquad |\partial^lp_1|\le C\eps^2\sqrt s\,M_s,\qquad |\partial^l(\eps^2\partial_s)^mw_1|\le\frac{C\eps^3M_s}{\sqrt s}\quad(m\ge1)\,.
\end{equation}
In particular~$|\partial_sw_1|\le CR_0^{-\frac{3}{8}}$. The constants~$C$ do not depend on~$R_0$.
\end{proposition}

\begin{proof}
We bound energies of the derivatives of~$(w_1,p_1)$ by a continuity argument. Since~$\mathcal A$ is close to~$s$, a coefficient of size one in front of~$w_1$ could cost a power of~$\frac{s}{s_0}$ in Gronwall's inequality. By~\eqref{eq:out-means} the means of these coefficients over~$\Theta$ are~$O(\eps)$, and a correction of the energy removes their oscillating parts (Step~3). Moreover, the differentiated equation contains products with~$\partial_sw_1$, which the equation itself bounds only by~$\frac{\eps}{s}$, up to logarithms. We therefore also estimate~$(\eps^2\partial_s)^mw_1$ for~$m\ge1$. Here the additional term~$m\mathcal A_s$ has a good sign and improves~$\frac{\eps}{s}$ to~$\frac{\eps}{\sqrt s}\le R_0^{-\frac{1}{2}}$, so the products are small for large~$R_0$ (Steps~4 and~5).

Let~$\omega_*$ be a point with~$|\omega_*|\le3d_1-2D_{\rm prop}-4$. We solve~\eqref{eq:out-error} on~$\T^2\times\mathbb D_s$ and prove~\eqref{eq:out-control} there, with constants independent of~$\omega_*$. Lemma~\ref{lem:symmetric-systems}(iii) gives local solutions on the shrinking disks, their uniqueness, and continuation as long as~$R^{\mathrm{ch}}$ stays in a compact subset of~$(0,\infty)$, $\mathcal A\ge\frac{2s}{5}$ and the norm in~$H^8$ remains bounded. For~$\mathcal A>\frac{s}{3}$ we have~\eqref{eq:cone-condition}, as we saw after~\eqref{eq:reach}. By uniqueness the solutions for different~$\omega_*$ agree on common points, because the backward domain of dependence of such a point lies in both families of disks. The union of the disks~$\mathbb D_s$ is~$\{|\omega|<3d_1-d_{\rm prop}(s)\}$.

\emph{Step 1: The data.} At~$s=s_0$, for~$l+m\le j$ and~$m\ge1$, we claim
\begin{equation} \label{eq:out-data}
\begin{aligned}
 |\partial^lw_1|&\le C\eps^2(1+\log R_0),&
 |\partial^lp_1|&\le C_{R_0}\eps^4,\\
 |\partial^l(\eps^2\partial_s)^mw_1|&\le\frac{C\eps^2}{R_0},&
 |\partial^l(\eps^2\partial_s)^mp_1|&\le C\eps^3(1+\log R_0)\,.
\end{aligned}
\end{equation}
The first bound follows from~\eqref{eq:out-match} and~\eqref{eq:layer-growth}. For the second write~$\nabla_\omega=\eps^{-1}\mathcal K+\partial_\omega$. The operator~$\mathcal K$ sees only the oscillating part of~$G^{\mathrm{lay}}-G^{\mathrm{out}}$, which is~$O_{R_0}(\eps^5)$. If~$w_1$ were the function~$R^{\mathrm{lay}}-R^{\mathrm{out}}$ also for~$s>s_0$, the third bound would follow in the same way, and the fourth from the second equation of~\eqref{eq:out-error}. It remains to estimate~$U=R^{\mathrm{ch}}-R^{\mathrm{lay}}$ and~$V=G^{\mathrm{ch}}-G^{\mathrm{lay}}$, which vanish at~$s_0$. By Lemma~\ref{lem:difference}
\[ \frac{\mathcal A}{\eps^2}\partial_{\hat s}U=-XU-\frac{d_B}{2}\Delta_\omega V-c_1U-d_B\mathcal E(G^{\mathrm{lay}}),\qquad \partial_{\hat s}V=-\frac{\eps^2d_B}{2}U\,, \]
with~$c_1$ formed with~$R^{\mathrm{lay}}$. At~$s_0$ the function~$\frac{\mathcal A}{\eps^2}=\Gamma+\hat R_0+O_{R_0}(\eps)$ is comparable with~$R_0$. Since~$\mathcal E(G^{\mathrm{lay}})=O(\eps^A)$ and each further derivative~$\partial_{\hat s}$ costs at most one factor~$\eps^{-1}$ from~$X$ or~$\nabla_\omega$, we find by induction~$\partial_{\hat s}^iU=O_{R_0}(\eps^{A+1-i})$ and~$\partial_{\hat s}^iV=O_{R_0}(\eps^{A+4-i})$ for~$i\ge1$ at~$s_0$, with derivatives~$\partial^l$. For~$A\ge j+3$ these terms are smaller than the claimed bounds. A high accuracy is necessary here, since an error~$\eps^3\cos(\mathbf m\cdot\Theta)$ in~$R^{\mathrm{lay}}$ alone would add a term of size~$\eps$ to~$(\eps^2\partial_s)^2w_1$.

\emph{Step 2: Norms.} Let~$\|\cdot\|$ be the norm of~$L^2(\T^2\times\mathbb D_s)$. For~$l+m\le j$ let~$W_{ml}$ and~$P_{ml}$ be the vectors of all~$\partial^l(\eps^2\partial_s)^mw_1$ and~$\partial^l(\eps^2\partial_s)^mp_1$ with exactly~$l$ derivatives in~$\Theta,\omega$. Put
\begin{equation} \label{eq:XY}
\begin{aligned}
 I_{0l}(s)&=\eps^{-2}\Big(\|W_{0l}\|^2+\frac{1}{s}\|P_{0l}\|^2\Big)^{\frac{1}{2}},\\
 I_{ml}(s)&=\eps^{-3}\Big(\sup_{s_0\le t\le s}\big(t\|W_{ml}(t)\|^2+\|P_{ml}(t)\|^2\big)^{\frac{1}{2}}+\Big(\int_{s_0}^s\|W_{ml}(t)\|^2\,dt\Big)^{\frac{1}{2}}\Big)\qquad(m\ge1)\,.
\end{aligned}
\end{equation}
By~\eqref{eq:out-data} all~$I_{ml}(s_0)$ are at most~$C(1+\log R_0)<R_0^{\frac{1}{8}}$ for large~$R_0$ and small~$\eps$. As long as~$I_{ml}\le M_s$ for all~$l+m\le j$, we have
\begin{equation} \label{eq:boot-out}
 \|W_{0l}\|\le\eps^2M_s,\quad \|P_{0l}\|\le\eps^2\sqrt s\,M_s,\quad \|W_{ml}\|\le\frac{\eps^3M_s}{\sqrt s},\quad \|P_{ml}\|\le\eps^3M_s\quad(m\ge1)\,.
\end{equation}
Up to a constant the same bounds hold in the supremum norm if~$l+m\le j-3$, by Sobolev's inequality in dimension four. In a product of factors with total order at most~$j+1$ all factors but one have this property, since~$j\ge14$. We always estimate the factor of highest order in~$L^2$ and the others in the supremum norm. By~\eqref{eq:out-coeff} and~\eqref{eq:boot-out}
\begin{equation} \label{eq:time-coefficient-size}
 |\mathcal A-s|\le C\eps^2M_s,\qquad |\partial_sw_1|+|\mathcal A_s-1|\le\frac{C\eps M_s}{\sqrt s}\,.
\end{equation}
The definition of~$L_s$ gives
\begin{equation} \label{eq:small-time}
 \frac{\eps}{\sqrt s}=R_0^{-\frac{1}{2}}e^{-\frac{L_s-1}{2}},\qquad\text{hence}\qquad \frac{\eps M_s}{\sqrt s}\le C_jR_0^{-\frac{3}{8}}\,.
\end{equation}
Thus~$\frac{\mathcal A}{s}$ and~$\mathcal A_s$ are as close to one as we like if~$R_0$ is large. In particular the discussion after~\eqref{eq:reach} applies. We write~$o(1)$ for terms which tend to zero as~$\eps\to0$ at fixed~$R_0$, for example~$\eps M_s$.

\emph{Step 3: The energy inequality.} Apply~$\partial^l(\eps^2\partial_s)^m$ to~\eqref{eq:out-error} and write~$W=W_{ml}$, $P=P_{ml}$. We obtain
\begin{equation} \label{eq:out-diff}
\begin{aligned}
 \mathcal A\partial_sW+XW+\frac{d_B}{2}\nabla_\omega\cdot P+(m\mathcal A_s+c_1^0+Y_l)W&=F_{ml}+O(|P|),\\
 \partial_sP+\frac{d_B}{2}\nabla_\omega W&=H_{ml}+O(|W|)\,.
\end{aligned}
\end{equation}
The matrix~$Y_l$ contains the terms in which exactly one~$\partial$ falls on~$X$. Its entries are linear combinations of first derivatives of the coefficients of~$X-\partial_\tau$. The term~$m\mathcal A_sW$ comes from one~$\eps^2\partial_s$ on~$\mathcal A$. The terms~$O(|P|)$ and~$O(|W|)$ are those in which exactly one derivative~$\partial$ or~$\nabla_\omega$ falls on~$d_B$. They are bounded because~$d_B-1=O(\eps)$ with derivatives and~$\eps\nabla_\omega=\mathcal K+\eps\partial_\omega$. All other terms are in~$F_{ml},H_{ml}$.

The coefficients~$c_1^0,Y_l$ and~$\diver X$ are of size one, where the divergence is taken in~$\Theta,\omega$. By~\eqref{eq:out-means} their means over~$\Theta$ are~$O(\eps)$. Let~$K_l$ be the symmetric matrix with mean zero over~$\Theta$ for which~$\partial_\Omega K_l$ is the oscillating part of~$2c_1^0+Y_l+Y_l^t-\diver X$. It is bounded with derivatives, and~$X(\eps K_l)=\partial_\Omega K_l+O(\eps)$. Consider the energy
\[ E_{ml}(s)=\int_{\T^2\times\mathbb D_s}\big(\mathcal A\,W\cdot(1+\eps K_l)W+P\cdot(1+\eps K_l)P\big)\,d\Theta\,d\omega\,, \]
where~$K_l$ acts on each of the two components of~$P$ separately. It is comparable with~$s\|W\|^2+\|P\|^2$. By~\eqref{eq:moving-energy} we can compute its derivative without boundary terms. Integrating~$X$ by parts, we get the quadratic form of~$\diver X+X(\eps K_l)-2c_1^0-Y_l-Y_l^t=O(\eps)$ in~$W$. In the terms with~$\nabla_\omega\cdot P$ and~$\nabla_\omega W$ the derivatives fall on~$d_B(1+\eps K_l)$, whose gradient is bounded. Therefore
\begin{equation} \label{eq:out-energy}
\begin{aligned}
 \frac{d}{ds}E_{ml}\le{}&(1-2m)\int_{\T^2\times\mathbb D_s}\mathcal A_s\,W\cdot(1+\eps K_l)W\,d\Theta\,d\omega\\
 &+C\big(E_{ml}+\|W\|\|P\|+\eps\|W\|^2+\|W\|\|F_{ml}\|+\|P\|\|H_{ml}\|\big)\,.
\end{aligned}
\end{equation}

For~$m=0$ divide by~$s$. In the derivative of~$\frac{1}{s}E_{0l}$ the coefficient~$\mathcal A_s$ is replaced by~$\mathcal A_s-\frac{\mathcal A}{s}$, which is at most~$C\eps M_ss^{-\frac{1}{2}}$ by~\eqref{eq:time-coefficient-size}, and the additional term with~$P$ is negative. Hence~$(\frac{1}{s}E_{0l})^{\frac{1}{2}}$ satisfies a linear differential inequality with a coefficient which is at most~$C(s^{-\frac{1}{2}}+\eps M_ss^{-\frac{3}{2}})$. Here we used~$s\le\frac{3}{2}$, $\eps\le\sqrt s$ and~$M_s\ge1$. With~$s=s_0e^t$ the first formula in~\eqref{eq:small-time} shows that the integral of this coefficient over~$[s_0,\frac{3}{2}]$ is at most~$C+C_jR_0^{-\frac{3}{8}}$. For~$m\ge1$ the first term on the right of~\eqref{eq:out-energy} is at most~$-\frac{1}{2}\|W\|^2$ and absorbs the products with~$\|W\|$. Gronwall's inequality gives in the two cases
\begin{equation} \label{eq:XY-estimate}
\begin{aligned}
 I_{0l}(s)&\le CI_{0l}(s_0)+C\eps^{-2}\int_{s_0}^s\Big(\frac{\|F_{0l}\|}{t}+\frac{\|H_{0l}\|}{\sqrt t}\Big)\,dt,\\
 I_{ml}(s)&\le CI_{ml}(s_0)+C\eps^{-3}\Big(\int_{s_0}^s\big(\|F_{ml}\|^2+\|H_{ml}\|^2\big)\,dt\Big)^{\frac{1}{2}}\qquad(m\ge1)\,.
\end{aligned}
\end{equation}

\emph{Step 4: Derivatives in~$\Theta$ and~$\omega$.} Let~$m=0$. We insert the terms of~$F_{0l},H_{0l}$ in the first line of~\eqref{eq:XY-estimate}. The source~$\mathcal E(G^{\mathrm{out}})$ contributes at most~$CL_s$. The terms with at least two~$\partial$ on~$X$ or~$d_B$, or at least one on~$c_1^0$, contain only~$W_{0i},P_{0i}$ with~$i<l$ and contribute at most~$C\sum_{i<l}\int_{s_0}^sI_{0i}(t)\frac{dt}{t}$. The terms from~$(c_1-c_1^0)w_1$ are quadratic and contribute at most~$C\eps^2M_s^2L_s=o(1)$. There remain the products~$(\partial^k\mathcal A)\partial_s\partial^{l-k}w_1$ with~$1\le k\le l$. By~\eqref{eq:out-coeff} and~\eqref{eq:boot-out} the two factors are at most~$C\eps^2M_s$ and~$C\eps M_ss^{-\frac{1}{2}}$ in their norms. By~\eqref{eq:small-time} these products contribute at most
\[ C\eps\int_{s_0}^{\frac{3}{2}}\frac{M_t^2}{t^{\frac{3}{2}}}\,dt\le C_jR_0^{-\frac{1}{4}}\,. \]
Induction on~$l$, with~$I_{0l}(s_0)\le C(1+\log R_0)$, gives
\begin{equation} \label{eq:X-result}
 I_{0l}(s)\le C_j(1+\log R_0)L_s^{l+1}\,.
\end{equation}

\emph{Step 5: Derivatives in~$s$.} Let~$m\ge1$. Each~$\eps^2\partial_s$ on a known coefficient gains a factor~$\eps$. We insert the terms of~$F_{ml},H_{ml}$ in the second line of~\eqref{eq:XY-estimate}, which contains the factor~$\eps^{-3}$.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=0.25em]
\item The source is~$O(\eps^{2+m})$ and contributes at most~$C$. The terms from~$(c_1-c_1^0)w_1$ contain at least two factors~$W_{m'l'}$, each at most~$C\eps^2M_s$ in its norm, and contribute~$o(1)$.
\item The terms in which only derivatives~$\partial$ fall on~$X,d_B,c_1^0$ contain~$W_{ml'},P_{ml'}$ with~$l'<l$ and contribute at most~$C\sum_{l'<l}I_{ml'}(s)$.
\item If~$i\ge1$ derivatives~$\eps^2\partial_s$ fall on~$X,d_B,c_1^0$, the coefficient is~$O(\eps^i)$ and the other factor is~$W_{m-i,l'}$ or~$P_{m-i,l'}$ with~$l'\le l+1$. For~$i=m$ we use~\eqref{eq:X-result} and get at most~$C_j(1+\log R_0)L_s^{j+1}$. For~$i<m$ we get at most~$C\eps M_s=o(1)$.
\item The remaining products, with binomial coefficients, are
\begin{equation} \label{eq:extreme}
 \big((\eps^2\partial_s)^i\partial^k\mathcal A\big)\,\eps^{-2}W_{m+1-i,l-k},\qquad i\le m,\quad k\le l,\quad i+k\ge1,\quad(i,k)\ne(1,0)\,.
\end{equation}
\end{enumerate}

Consider~\eqref{eq:extreme} with~$i=0$, hence~$k\ge1$. If~$k\le j-3$, we estimate~$\eps^{-2}\partial^k\mathcal A$ in the supremum norm by~\eqref{eq:X-result}. If~$k>j-3$, we estimate it in~$L^2$, and the last factor in the supremum norm by three more derivatives~$\partial$. Their number~$l-k+3$ is still less than~$l$, and the total order is at most~$m+1+l-k+3\le j$. In both cases these terms contribute at most~$C_j(1+\log R_0)L_s^{j+1}\sum_{l'<l}I_{m+1,l'}(s)$, where only indices with~$m+1+l'\le j$ occur. If~$\partial^k\mathcal A$ contains several factors~$W_{0l'}$, we use~\eqref{eq:X-result} for the one of highest order and~\eqref{eq:boot-out} for the others, which are small.

Let~$i\ge1$ in~\eqref{eq:extreme}. The term~$s$ of~$\mathcal A$ no longer contributes. If all~$\eps^2\partial_s$ fall on known coefficients, the first factor is at most~$C\eps^3M_s$ in its norm, and by~\eqref{eq:boot-out} the contribution is at most~$C\eps M_s^2L_s=o(1)$. Otherwise at least one factor~$W_{m'l'}$ with~$m'\ge1$ occurs in the first factor of~\eqref{eq:extreme}. The last factor also has~$m+1-i\ge1$. By~\eqref{eq:boot-out} the product is then at most~$C\eps^4M_s^2s^{-1}$ in~$L^2$ and contributes at most
\[ C\eps\Big(\int_{s_0}^{\frac{3}{2}}\frac{M_t^4}{t^2}\,dt\Big)^{\frac{1}{2}}\le C_jR_0^{-\frac{1}{4}}\,. \]

Altogether~$I_{ml}(s)$ is at most~$C_j(1+\log R_0)L_s^{j+1}\big(1+\sum_{l'<l}(I_{ml'}(s)+I_{m+1,l'}(s))\big)$. All terms on the right have a smaller~$l$. Induction on~$l$, simultaneously for all~$m\ge1$ with~$l+m\le j$, gives
\[ I_{ml}(s)\le C_j(1+\log R_0)^{l+2}L_s^{(j+1)(l+1)}\,. \]

\emph{Step 6: Conclusion.} Since~$(j+1)^2<2(j+3)^2$, the last bound and~\eqref{eq:X-result} improve the assumption~$I_{ml}\le M_s$ strictly if~$R_0$ is large in terms of~$j$. Hence the solution exists up to~$s=\frac{3}{2}$ and satisfies~\eqref{eq:boot-out} there. Sobolev's inequality gives~\eqref{eq:out-control}, and~\eqref{eq:time-coefficient-size} and~\eqref{eq:small-time} give the bounds for~$\mathcal A$ and~$\partial_sw_1$. Finally~$R^{\mathrm{ch}}=R^{\mathrm{out}}+w_1=1+O(\eps)$, and~$G^{\mathrm{ch}}$ is obtained from~$(w_1,p_1)$ as explained after~\eqref{eq:out-error}.
\end{proof}

\subsection{Between the packets}\label{sec:between}

Proposition~\ref{prop:outgoing} determines~$\partial_sR^{\mathrm{ch}}$ up to a small constant. Between the packets we need its sign, and it is only of order~$\eps^2$ at the cone. We use a solution which does not depend on~$\Theta$, and the Laplacian~$-2A_*$ which we prescribed there in Lemma~\ref{lem:envelopes}.

Let~$\mathcal O\subset S_J$ be the region between the packets, as in Theorem~\ref{prop:phase-geometry}. By row~3 of Table~\ref{tab:constants} we may assume~$\frac{3d_0}{20}>2D_{\rm prop}+20$. For~$\omega_*\in\mathcal O$ let~$\mathbb D_s\subset S_J$ be the disk about~$\omega_*$ with the radius in~\eqref{eq:reach}. Its points have distance greater than~$\frac{d_0}{10}+10$ from all packet centers. By Lemma~\ref{lem:graphs}(iii) the surfaces there are~$\kappa=1-s+\eps^2c_0+O(\eps^\infty)$. Let~$\bar R,\bar G$ be the means of~$R^{\mathrm{lay}},G^{\mathrm{lay}}$ over~$\Theta$ at~$s=s_0$.

\begin{lemma}[Between the packets]\label{lem:slow}
Let~$\omega_*\in\mathcal O$. All bounds are uniform in~$\omega_*$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item On~$\mathbb D_{s_0}$ the functions~$R^{\mathrm{lay}},G^{\mathrm{lay}}$ at~$s=s_0$ differ from~$\bar R,\bar G$ by~$O(\eps^A)$. There is a constant~$\bar R_*$ with~$|\bar R_*-1|\le C\eps^2(1+\log R_0)$ such that, with derivatives in~$\omega$,
\begin{equation} \label{eq:slow-data}
 \bar R-\bar R_*=O_{R_0}(\eps^{2+\frac{1}{256}}),\qquad \Delta_\omega\bar G=-2A_*\eps^2+O_{R_0}(\eps^{2+\frac{1}{256}})\,.
\end{equation}
\item The leading equation~\eqref{eq:flat} has a solution~$G^{\mathrm{sl}}$, $R^{\mathrm{sl}}=2G^{\mathrm{sl}}_\kappa$, which does not depend on~$\Theta$, for~$\kappa=1-s+\eps^2c_0$, $s_0\le s\le\frac{3}{2}$, $\omega\in\mathbb D_s$, with~$G^{\mathrm{sl}}=\bar G$ and~$R^{\mathrm{sl}}=\bar R$ at~$s=s_0$. It satisfies
\begin{equation} \label{eq:slow-solution}
 \frac{s}{2}\le\frac{1}{R^{\mathrm{sl}}}-1+s-\eps^2c_0\le2s,\qquad \frac{c\eps^2}{s}\le\partial_sR^{\mathrm{sl}}\le\frac{C\eps^2}{s}
\end{equation}
with~$c,C>0$ independent of~$R_0$, and~$R^{\mathrm{sl}}=1+O_{R_0}(\eps^2L_s)$. For~$j\ge1$, also with additional derivatives in~$\omega$,
\begin{equation} \label{eq:slow-derivatives}
 |\partial_s^jR^{\mathrm{sl}}|\le\frac{C_{R_0}\eps^2}{s^j},\qquad |\nabla_\omega^jR^{\mathrm{sl}}|\le C_{R_0}\eps^{2+\frac{1}{512}},\qquad |\nabla_\omega^jG^{\mathrm{sl}}|\le C_{R_0}\eps^2d_1^4\,.
\end{equation}
\end{enumerate}
\end{lemma}

On these surfaces~$\partial_\kappa=-\partial_s$. Hence~$R^{\mathrm{sl}}_\kappa\le-\frac{2c}{3}\eps^2$ up to and beyond the cone.

\begin{proof}
(i) The first assertion is Proposition~\ref{lem:layer}(iv). Near~$\kappa=1$ the waves are~$O(\eps^\infty)$ on~$\mathbb D_{s_0}$ by Proposition~\ref{prop:incident}(iii). Hence there
\[ G^{\mathrm{in}}=G_b+\eps^2\bar G_0+O(\eps^3d_1^{20}),\qquad R^{\mathrm{in}}=R_b+2\eps^2\partial_\kappa\bar G_0+O(\eps^3d_1^{20})\,, \]
and~\eqref{eq:first-heat} gives~$\partial_\kappa\bar G_0=\frac{1}{4}\Delta_\omega\bar G_0+O(\eps^\infty)$. By~\eqref{eq:heat-trace} we have~$\Delta_\omega\bar G_0(1)=F+O(\eps^{\frac{1}{256}})$, and~$F=-2A_*$ between the packets. With~$R_b=\frac{1}{\kappa}+2L+O(L^2)$ from~\eqref{eq:radial-expansion} and~$\Gamma_*=A_*-2L_0$ this yields at~$\kappa=1-\eps^2(R_0-c_0)+O(\eps^\infty)$
\[ R^{\mathrm{in}}=1+\eps^2(R_0-c_0)+\eps^2(2L_0-A_*)+O_{R_0}(\eps^{2+\frac{1}{256}})=1+\eps^2(R_0-c_0-\Gamma_*)+O_{R_0}(\eps^{2+\frac{1}{256}})\,. \]
By Lemma~\ref{lem:sign} we have~$\Gamma-\Gamma_*=O(\eps^{\frac{1}{256}})$, and~\eqref{eq:logarithmic} defines~$\hat R_0$ as a smooth function of~$\Gamma$ and~$\hat s$. With~\eqref{eq:layer-trace} the first formula of~\eqref{eq:slow-data} follows for~$\bar R_*=1+\eps^2\big(R_0-c_0-\Gamma_*-\hat R_0|_{\Gamma=\Gamma_*,\,\hat s=R_0}\big)$, and~\eqref{eq:layer-growth} gives the bound for~$\bar R_*$. The second formula follows from the expansion of~$G^{\mathrm{in}}$, since~$G_b$ is constant in~$\omega$ on the surface and~$\eps^4\hat G^{\mathrm{lay}}=O_{R_0}(\eps^4)$.

(ii) On the surfaces~$\kappa=1-s+\eps^2c_0$ we have~$\mathcal A(R)=\frac{1}{R}-1+s-\eps^2c_0$, and for functions of~$(s,\omega)$ equation~\eqref{eq:flat} is
\begin{equation} \label{eq:slow-equation}
 \mathcal A(R)\partial_sR+\frac{1}{2}\Delta_\omega G+2\eps^2L_0=0,\qquad \partial_sG=-\frac{R}{2}\,.
\end{equation}

\emph{Comparison function.} If the Laplacian were exactly~$-2A_*\eps^2$, the solution would not depend on~$\omega$. Let~$R^0(s)$ solve~$\mathcal A(R^0)\,\partial_sR^0=\eps^2\Gamma_*$ with~$R^0(s_0)=\bar R_*$. As long as~$\frac{s}{2}\le\mathcal A(R^0)\le2s$ we have~$\frac{\Gamma_*\eps^2}{2s}\le\partial_sR^0\le\frac{2\Gamma_*\eps^2}{s}$, and integration gives
\begin{equation} \label{eq:slow-comparison}
 |R^0-1|+|\mathcal A(R^0)-s|\le C\eps^2(\log R_0+L_s)\le\frac{C\log R_0}{R_0}\,s\,.
\end{equation}
The last step uses~$\frac{\eps^2}{s}=\frac{1}{R_0}e^{1-L_s}$. For large~$R_0$ this improves the assumption on~$\mathcal A(R^0)$. So~$R^0$ exists up to~$s=\frac{3}{2}$ and satisfies these bounds.

\emph{Difference.} Put~$w_2=R^{\mathrm{sl}}-R^0$ and~$p_2=\nabla_\omega G^{\mathrm{sl}}-\nabla_\omega\bar G$. Then~$p_2=0$ at~$s_0$, and with~$\mathcal A=\mathcal A(R^{\mathrm{sl}})$ and~$A_*=\Gamma_*+2L_0$ we obtain from~\eqref{eq:slow-equation}
\begin{equation} \label{eq:slow-diff}
 \mathcal A\partial_sw_2+\frac{1}{2}\diver_\omega p_2-\frac{\partial_sR^0}{R^{\mathrm{sl}}R^0}w_2=-\frac{1}{2}\Delta_\omega\bar G-A_*\eps^2,\qquad \partial_sp_2+\frac{1}{2}\nabla_\omega w_2=0\,.
\end{equation}
By~\eqref{eq:slow-data} the right side is~$O_{R_0}(\eps^{2+\frac{1}{256}})$ with derivatives. We use Lemma~\ref{lem:symmetric-systems}(iii) on~$\mathbb D_s$ in geodesic normal coordinates, in which the metric is flat up to~$O(\eps^\infty)$ with derivatives. For an integer~$n\ge8$ let
\[ E(s)=\bigg(\frac{1}{s}\sum_{|I|\le n}\int_{\mathbb D_s}\big(\mathcal A|\partial_\omega^Iw_2|^2+|\partial_\omega^Ip_2|^2\big)\,d\omega\bigg)^{\frac{1}{2}}\,. \]
Assume~$\frac{s}{2}\le\mathcal A\le2s$ and~$E\le\eps^{2+\frac{1}{512}}$. This holds near~$s_0$ for small~$\eps$. Then~$\|w_2\|_{H^n}+s^{-\frac{1}{2}}\|p_2\|_{H^n}\le CE$, and since~$\nabla_\omega\mathcal A=-(R^{\mathrm{sl}})^{-2}\nabla_\omega w_2$ is much smaller than~$s$, the first equation gives
\begin{equation} \label{eq:slow-time}
 \|\partial_sw_2\|_{H^{n-1}}\le\frac{C}{s}\big(E+C_{R_0}\eps^{2+\frac{1}{256}}\big)\,.
\end{equation}
Differentiate~$E^2$. By the choice of~$C_{\rm prop}$ there are no boundary terms, and the additional term with~$p_2$ from the factor~$\frac{1}{s}$ is negative. The terms with~$\diver_\omega p_2$ and~$\nabla_\omega w_2$ cancel up to~$O(\eps^\infty)E^2$. The coefficient of~$|\partial_\omega^Iw_2|^2$ is~$\frac{1}{s}(\partial_s\mathcal A-\frac{\mathcal A}{s})$, and by~\eqref{eq:slow-comparison} and~\eqref{eq:slow-time}
\[ \Big|\partial_s\mathcal A-\frac{\mathcal A}{s}\Big|\le\frac{C\eps^2(\log R_0+L_s)+C\eps^{2+\frac{1}{512}}}{s}\,. \]
The commutators with~$\mathcal A$ are at most~$C\|w_2\|_{H^n}\|\partial_sw_2\|_{H^{n-1}}\le\frac{C}{s}\eps^{2+\frac{1}{512}}E$ in~$L^2$, and the term of order zero is at most~$\frac{C\eps^2}{s}E$ in~$H^n$. Together, for small~$\eps$,
\[ \partial_sE\le C\Big(1+\frac{\eps^2(\log R_0+L_s)}{s^2}\Big)E+\frac{C_{R_0}\eps^{2+\frac{1}{256}}}{s}\,. \]
The integral of the coefficient of~$E$ over~$[s_0,\frac{3}{2}]$ is at most~$C$, because~$\int\frac{\eps^2}{s^2}(\log R_0+L_s)\,ds\le\frac{\log R_0+2}{R_0}$. Hence~$E\le C_{R_0}\eps^{2+\frac{1}{256}}L_s$, which improves the assumption on~$E$. With~\eqref{eq:slow-comparison} it also improves the assumption on~$\mathcal A$. The solution therefore exists up to~$s=\frac{3}{2}$. Sobolev's inequality and~\eqref{eq:slow-time} give~$|w_2|+s|\partial_sw_2|\le C_{R_0}\eps^{2+\frac{1}{256}}L_s$ with derivatives in~$\omega$. Together with the bounds for~$R^0$ this proves~\eqref{eq:slow-solution}, the formula~$R^{\mathrm{sl}}=1+O_{R_0}(\eps^2L_s)$, and the second bound in~\eqref{eq:slow-derivatives}. The third follows by integrating~$\partial_s\nabla_\omega G^{\mathrm{sl}}=-\frac{1}{2}\nabla_\omega R^{\mathrm{sl}}$, since~$\nabla_\omega^j\bar G=O_{R_0}(\eps^2d_1^4)$ by~\eqref{eq:inward-bounds}.

For the first bound in~\eqref{eq:slow-derivatives} write~$\partial_sR^{\mathrm{sl}}=-\mathcal A^{-1}(\frac{1}{2}\Delta_\omega G^{\mathrm{sl}}+2\eps^2L_0)$. The bracket is~$O_{R_0}(\eps^2)$, and its derivative in~$s$ is~$-\frac{1}{4}\Delta_\omega R^{\mathrm{sl}}$. Suppose the bound holds up to order~$j$. Then~$\partial_s^i\mathcal A=O(s^{1-i})$ for~$i\le j$, so each~$\partial_s$ on~$\mathcal A^{-1}$ costs at most~$\frac{C}{s}$. Differentiating~$j$ times gives the bound for order~$j+1$.
\end{proof}
\section{The interior linear problem}\label{sec:interior}

We invert the linearized phase equation in the region from the axis to a neighborhood of~$\kappa=1$. The result is Proposition~\ref{prop:linear}. Together with Lemma~\ref{lem:interior-form} it is used three times in Section~\ref{sec:phase-wave}, once in the contraction for the exact phase and twice for the linearized equation, on the torus and on the line. A reader who accepts these two statements and Lemma~\ref{lem:weights} needs only Section~\ref{sec:interior-problem}, whose formulas Section~\ref{sec:phase-wave} uses.

The difficulty is the coefficient of the second derivative in~$\kappa$. For the radial solution it is~$\Upsilon_b\asymp\eps^2$ near~$\kappa=1$. The waves of Section~\ref{sec:angular} change it by a function~$\Upsilon_1$ of size~$\eps$ which has no sign. In an energy estimate only the derivative of~$\Upsilon_1$ appears, but it is as large as the damping, and its supremum is not small. Each single wave contributes only~$O(\frac{1}{N})$, and a given Fourier component of the solution interacts strongly with very few waves. We prove an estimate for the radial operator (Section~\ref{sec:energy}), construct a multiplier which removes the waves up to~$O(N^{-\frac{1}{2}})$ (Section~\ref{sec:multiplier}), and combine the two (Section~\ref{sec:interior-linear}). Then we treat higher derivatives and existence.

In this section~$\eps$ is small in terms of all other constants, and~$O(\eps^\infty)$ is smaller than every power of~$\eps$. For example~$\alpha=O(\eps^\infty)$ by~\eqref{eq:scale}. The constants~$C,c$ may depend on the number~$n$ of derivatives, on the exponent~$N_0$ in~\eqref{eq:ball-weight} and on rows~3 and~4 of Table~\ref{tab:constants}. The exponents~$C'$ may increase from line to line but depend only on~$n$. All functions are real.

\subsection{The problem and the main estimate}\label{sec:interior-problem}

The time variable belongs to~$\mathcal T=\T^2$ with~$\partial_\tau=\frac{1}{\eps}\Omega\cdot\partial_\Theta$, or to the line~$\mathcal T=\R$. In the second case functions of~$\Theta$ are evaluated at~$\Theta=\frac{\Omega \tau}{\eps}$. Put~$\partial_\Omega=\eps\partial_\tau$. We use the normalized measure~$d\Theta$ on~$\T^2$ and write~$d\Theta$ also for the measure~$d\tau$ on the line.

\subsubsection*{Two representations}
Let
\begin{equation} \label{eq:Lb}
 L_bf=\partial_\rho(A_bf_\rho)+2\coth\rho\,f_\rho+\frac{J^2}{\sinh^2\!\rho}\Delta_\omega f-2\ell v_b\partial_\tau f_\rho-\ell(1-v_b^2)\partial_\tau^2f\,.
\end{equation}
This is the derivative at~$g_b$ of the right side of~\eqref{eq:inverse} with~$\delta=0$. Indeed, the first variation of~$W$ is~$-2v_bf_\rho$ and that of~$\frac{W}{\hat t_\tau}$ is~$-2v_bf_\rho-(1-v_b^2)\partial_\tau f$, and~$A_b=1-\frac{2\alpha v_b^2}{1-v_b^2}$. For~$\kappa\le2\kappa_+$ we use the variable~$z=\frac{\kappa-1}{\eps}$ and remove the second time derivative by a translation. Let~$B_b=\sqrt\ell\,(1-\alpha)$, and define functions~$H_b,d_b$ of~$\rho$ by
\[ \partial_\rho H_b=-\frac{\sqrt\ell\,(1-v_b^2)}{1+\sqrt\ell\,v_b},\qquad \partial_\rho\log d_b=\frac{\coth\rho-B_b}{A_b},\qquad H_b=0,\ d_b=1\ \text{at }\rho=\rho_+\,, \]
where~$\rho_+$ is the value of~$\rho$ at~$\kappa=\kappa_+$. To a field~$f$ and a source~$r$ we associate
\begin{equation} \label{eq:transition}
 F(\Theta,\cdot)=d_b\,f\Big(\Theta-\frac{\Omega H_b}{\eps},\cdot\Big),\qquad r^\sharp(\Theta,\cdot)=\frac{\eps^2d_b}{4\kappa}\,r\Big(\Theta-\frac{\Omega H_b}{\eps},\cdot\Big)\,.
\end{equation}
On the line this is the translation~$\tau\mapsto \tau-H_b$. For an operator~$\mathfrak L$ put~$\mathfrak L^\sharp F=(\mathfrak Lf)^\sharp$. We show in Section~\ref{sec:energy} that~$L_b^\sharp=L_z$, where
\begin{equation} \label{eq:outer-L}
\begin{aligned}
 L_zF&=\partial_z(\Upsilon_bF_z)+(\sqrt\ell\,\partial_\Omega-\eps B_b)F_z+\frac{\eps^2}{4}\Big(b_J\Delta_\omega F-\frac{Q_b}{\Upsilon_b}F\Big),\\
 \Upsilon_b&=\kappa A_b,\qquad Q_b=\frac{1-A_b}{\sinh^2\!\rho}+\alpha^2(3-2\alpha)\,,
\end{aligned}
\end{equation}
and~$b_J$ is the function in~\eqref{eq:W-hat}. For every fixed~$c>0$ we have on~$c\le\kappa\le2\kappa_+$
\begin{equation} \label{eq:outer-coefficients}
 \Upsilon_b\asymp\eps^2\kappa^2,\qquad \partial_z\Upsilon_b=o(\eps),\qquad |b_J-1|+|Q_b|+|d_b-1|+|H_b|=O(\alpha\eps^{-C'})\,,
\end{equation}
the last two relations also with derivatives in~$z$ of any fixed order. This follows from Lemma~\ref{lem:radial-expansion}, since~$1-v_b=\alpha\kappa R_b$, $\coth\rho-1=O(\alpha\kappa)$ and~$1-B_b=O(\alpha^2)$.

Let~$\mathbb B$ be the ball of points~$y$ with~$\kappa\ge1-3\kappa_+$. It consists of the ball~$\kappa\ge\kappa_+$, that is, $\rho\le\rho_+$, and of the outer interval~$z_-\le z\le z_+$ with~$z_-=-\frac{3\kappa_+}{\eps}$ and~$z_+=\frac{\kappa_+-1}{\eps}$. Below~$\kappa=\frac{1}{2}$ the equation will be artificial. We extend~$\Upsilon_b,b_J,Q_b$, $H_b,d_b$ and the factor~$\frac{1}{\kappa}$ in~\eqref{eq:transition} smoothly from~$\kappa\ge\frac{1}{2}$ to the whole outer interval, constant for~$\kappa\le\frac{1}{4}$ with~$b_J=1$ and~$Q_b=0$ there, such that~$c\eps^2\le\Upsilon_b\le C\eps^2$ for~$\kappa\le\frac{1}{2}$, the factor stays positive and the last two bounds in~\eqref{eq:outer-coefficients} persist. From now on~\eqref{eq:transition} and~$L_z$ contain the extended functions, and for~$\kappa\le\frac{1}{2}$ we define~$L_b$ by~$L_b^\sharp=L_z$. On the boundary~$z=z_-$ we impose~$f=0$.

\subsubsection*{The operator}
In the charts of Section~\ref{sec:angular} let~$z'=\frac{\omega}{\eps}$. With the frequencies~\eqref{eq:frequencies}, for which~$4n_i\lambda_i=|\eta_i|^2$, consider the functions
\begin{equation} \label{eq:W-waves}
 p_i=\sum_{l\ne0}a_{i,l}(z,z')e_{i,l},\qquad W_i=\sum_{l\ne0}(-il\lambda_i)a_{i,l}(z,z')e_{i,l},\qquad e_{i,l}=e^{il(\mathbf m_i\cdot\Theta+\eta_i\cdot z'-\lambda_iz)}\,.
\end{equation}
The amplitudes are complex and may contain constant phases. We assume that~$p_i,W_i$ are real, that the amplitudes vanish outside~$|\omega|\le4d_1$, $\frac{1}{2}\le\kappa\le\frac{\kappa_+}{2}$, and that
\begin{equation} \label{eq:slow-wave}
 \|a_{i,l}\|_\infty+\eps^{-\frac{7}{8}}\|\nabla_{z,z'}a_{i,l}\|_{C^j}\le C_{j,m}(1+|l|)^{-m},\qquad \|W_i\|_\infty\le\frac{C_W}{N}
\end{equation}
for all fixed~$j,m$, uniformly in the charts, with an absolute constant~$C_W$. The function~$\Upsilon_1$ also vanishes outside~$\frac{1}{2}\le\kappa\le\frac{\kappa_+}{2}$, and
\begin{equation} \label{eq:P-one}
 \Upsilon_1=\eps\sum_{\mathrm{charts},\,i}p_i+o(\eps),\qquad \partial_z\Upsilon_1=\eps\sum_{\mathrm{charts},\,i}W_i+o(\eps)
\end{equation}
with all derivatives of order at most~$n+1$ in~$z,\Theta$ and~$\eps\nabla_\omega$. The operator of this section is
\begin{equation} \label{eq:joint-operator}
\begin{aligned}
 \mathcal Pf&=L_bf+Ef&&\text{for }\kappa\ge\kappa_+,\\
 (\mathcal Pf)^\sharp&=L_zF+\partial_z(\Upsilon_1F_z)+E^\sharp F&&\text{for }\kappa\le\kappa_+\,.
\end{aligned}
\end{equation}
Here~$E$ is an operator of order at most two on~$\mathcal T\times\mathbb B$ with real coefficients and symmetric principal part. It contains only~$\partial_\tau$ and derivatives in space, and~$E^\sharp=0$ for~$\kappa\le\frac{1}{4}$. By the coefficients of~$E$ we mean those of~$E$ with respect to~$\partial_\tau$ and orthonormal frames of hyperbolic space for~$\kappa\ge\kappa_+$, and those of~$E^\sharp$ with respect to~$\partial_z,\partial_\Omega,\eps\nabla_\omega$ for~$\kappa\le\kappa_+$.

The next lemma explains how the phase equation leads to this operator. The function~$\Upsilon_0$ in it is the part of the coefficient of~$F_{zz}$ which is not small enough to belong to~$E$.

\begin{lemma}[The interior problem]\label{lem:interior-form}
Let~$\chi$ be a smooth function of~$\kappa$ with~$\chi=0$ for~$\kappa\le\kappa_-=1-\eps^{\frac{1}{8}}$ and~$\chi=1$ for~$\kappa\ge1-\frac{1}{2}\eps^{\frac{1}{8}}$. Let~$\mathfrak L$ be a linear differential operator of order at most two and~$\Upsilon_0$ a function on~$\mathcal T\times\{\kappa>\kappa_-\}$, with~$\Upsilon_0=0$ for~$\kappa\ge\frac{\kappa_+}{2}$. Define~$\mathcal P$ by~\eqref{eq:joint-operator} with
\begin{equation} \label{eq:interior-split}
 \Upsilon_1=\chi\Upsilon_0,\qquad
 \begin{cases} E=\mathfrak L-L_b&\text{for }\kappa\ge\kappa_+,\\ E^\sharp=\chi\left(\mathfrak L^\sharp-L_z-\partial_z\Upsilon_0\partial_z\right)&\text{for }\kappa\le\kappa_+\,. \end{cases}
\end{equation}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item Let~$r$ be a function on~$\mathcal T\times\{\kappa>\kappa_-\}$ and~$\chi_{\rm s}$ a cutoff with support in this set. If~$\mathcal Pf=\chi_{\rm s}r$, then~$\mathfrak Lf=r$ in the interior of the set~$\{\chi=\chi_{\rm s}=1\}$.
\item Let~$\psi$ be a graph over~$\{\kappa>\kappa_-\}$ with~$\hat t_\tau,W>0$ and let~$g=\psi+\log\cosh\rho$. Denote by~$\mathfrak F_\delta(g)$ the right side of~\eqref{eq:inverse}. For~$\delta\ge0$ and~$\gamma\in\R$ put~$\mathfrak Lf=e^{\gamma \tau}\mathfrak F_\delta'(g)(e^{-\gamma \tau}f)$. Then
\begin{equation} \label{eq:true-linearization}
 \frac{W}{\hat t_\tau}\,\mathcal B'_{\delta,\gamma}(\psi)f=\mathfrak Lf-\mathcal B_\delta(\psi)\,e^{\gamma \tau}\Big(\frac{W}{\hat t_\tau}\Big)'(e^{-\gamma \tau}f)\,.
\end{equation}
In particular, where~$\mathcal B_\delta(\psi)=0$ the equation~$\mathcal B'_{\delta,\gamma}(\psi)f=F_1$ is the equation~$\mathfrak Lf=\frac{W}{\hat t_\tau}F_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
At an interior point of~$\{\chi=1\}$ with~$\kappa\le\kappa_+$ the definitions give~$L_z+\partial_z\Upsilon_1\partial_z+E^\sharp=\mathfrak L^\sharp$. For~$\kappa\ge\kappa_+$ we have~$L_b+E=\mathfrak L$. This proves~(i). At fixed~$(\tau,y)$ a variation of~$\psi$ is a variation of~$g$. By Lemma~\ref{lem:inverse} we have~$\frac{W}{\hat t_\tau}\mathcal B_\delta(\psi)=\mathfrak F_\delta(g)$, and~(ii) is the product rule.
\end{proof}

The two cases in~\eqref{eq:interior-split} define one operator, since~$\chi=1$ and~$\Upsilon_0=0$ near~$\kappa=\kappa_+$. No derivative of~$\chi$ occurs in~$E$. The set in~(i) contains all points with~$\chi_{\rm s}=1$ on the surfaces~$\kappa=1+O(\eps)$ of Section~\ref{sec:transition}.

\subsubsection*{Weights and norms}
Since the total area of~$S_J$ is exponentially large, we need estimates which are local in the angle. For~$\omega_*\in S_J$ and a large integer~$N_0$ put
\begin{equation} \label{eq:ball-weight}
 \varpi(\rho,\omega)=\Big(1+\eps^{2N_0}\chi_0(\rho)e^{(2-2\eps^3)\rho}\,\frac{|\omega-\omega_*|^2}{J^2}\Big)^{-1}\quad(\rho\le\rho_+),\qquad \varpi_+(\omega)=\varpi(\rho_+,\omega)\,,
\end{equation}
where~$|\omega-\omega_*|$ is the distance in~$\R^3$ and~$\chi_0$ is a smooth nondecreasing function with~$\chi_0=0$ for~$\rho\le1$ and~$\chi_0=1$ for~$\rho\ge2$. We use~$\varpi$ in the ball and~$\varpi_+$ on the outer interval. The constant weight~$\varpi=\varpi_+=1$ is also allowed. In the ball let~$d\mathrm{vol}$ be the hyperbolic volume, and let~$d\omega$ be the area on~$S_J$. For~$j\ge0$ let~$\mathcal X_j(f)$ be the sum of the~$H^j$ norms of
\[ (f,\partial_\tau f,\nabla f)\ \text{ in }L^2(\varpi\,d\mathrm{vol}\,d\Theta),\qquad (F,F_z,\partial_\Omega F,\eps\nabla_\omega F)\ \text{ in }L^2(\varpi_+\,dz\,d\omega\,d\Theta) \]
on the ball and on the outer interval, and let~$\mathcal Y_j(r)$ be the sum of the~$H^j$ norms of~$r$ and~$r^\sharp$ in the same spaces. The derivatives in~$H^j$ are the hyperbolic ones and~$\partial_\Theta$ in the ball and~$\partial_z,\eps\nabla_\omega,\partial_\Theta$ on the outer interval, with~$\partial_\tau$ in place of~$\partial_\Theta$ if~$\mathcal T=\R$, and they act before we multiply by the weight. Finite norms of~$f$, of~$r$ and of the coefficients of~$E$ include the corresponding local regularity across~$\kappa=\kappa_+$. A uniformly local norm is the supremum of the norms on unit balls for the hyperbolic metric or for~$dz^2+\eps^{-2}|d\omega|^2$, times~$\mathcal T$.

\begin{lemma}\label{lem:weights}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item We have~$0<\varpi\le1$, and~$\varpi\ge c$ on every unit ball whose center has the angle~$\omega_*$. Hence the uniformly local~$H^j$ norms of~$f,\partial_\tau f,\nabla f$ and~$F,F_z,\partial_\Omega F,\eps\nabla_\omega F$ are at most~$C\sup_{\omega_*}\mathcal X_j(f)$.
\item If~$\varpi$ is not constant, then~$\int_{\rho\le\rho_+}\varpi\,d\mathrm{vol}+\int_{z_-}^{z_+}\!\int\varpi_+\,d\omega\,dz\le\eps^{-C}$ with~$C$ depending only on~$N_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~$\rho\le2$ we have~$\varpi\ge\frac{1}{2}$. On a unit ball whose center has the angle~$\omega_*$ we have~$|\omega-\omega_*|\le CJe^{-\rho}$ where~$\rho\ge2$, and~$|\omega-\omega_*|\le\eps\le CJe^{-\rho_+}$ on the outer interval. This proves~(i). For~(ii) we use that the ball~$\rho\le2$ has bounded volume, and that the function~$t=\frac{|\omega-\omega_*|^2}{J^2}$ on~$S_J$ has the density~$\pi J^2\,dt$ on~$[0,4]$. For~$2\le\rho\le\rho_+$ we obtain
\[ \int_{S_J}\varpi\,d\omega=\pi J^2\int_0^4\frac{dt}{1+\eps^{2N_0}e^{(2-2\eps^3)\rho}\,t}\le CJ^2(1+\rho)\,\eps^{-2N_0}e^{-(2-2\eps^3)\rho}\,. \]
Since~$\eps^3\rho\le1$, this is at most~$\frac{J^2}{\sinh^2\!\rho}\,\eps^{-2N_0-2}$, and for~$\rho=\rho_+$ the quotient~$\frac{J^2}{\sinh^2\!\rho}$ is at most~$C\kappa_+$. The length of the intervals in~$\rho$ and~$z$ is at most~$\eps^{-2}$.
\end{proof}

\begin{proposition}[Interior linear estimate]\label{prop:linear}
Let~$n\ge32$. There are exponents~$B_n,C_n'$, depending only on~$n$, such that the following holds if~$N$ is sufficiently large depending on~$n$ and on~$C_W$, if~$N_0$ is a sufficiently large fixed integer, and if then~$\eps$ is sufficiently small. Let~$\Upsilon_1$ and~$E$ be as in~\eqref{eq:slow-wave} to~\eqref{eq:joint-operator}.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item \emph{Torus.} Let~$\mathcal T=\T^2$, and let the uniformly local~$H^n$ norms of the coefficients of~$E$ be at most~$\eps^{B_n}$. For every~$r$ with~$\mathcal Y_n(r)<\infty$ there is exactly one~$f$ with~$\mathcal X_n(f)<\infty$, $\mathcal Pf=r$ and~$f=0$ on~$z=z_-$. For all weights~\eqref{eq:ball-weight} and for the constant weight
\begin{equation} \label{eq:linear-bound}
 \mathcal X_j(f)\le\eps^{-C_n'}\mathcal Y_j(r),\qquad j=0,n\,.
\end{equation}

\item \emph{Line.} Let~$\mathcal T=\R$, and let the coefficients of~$E$ on~$\R\times\mathbb B$ and all their derivatives of order at most~$n+4$ in~$\tau$ and in space be at most~$\eps^{B_n}$ in the frames above. For every~$r\in H^n(\R\times\mathbb B)$ there is exactly one~$f\in H^{n+1}(\R\times\mathbb B)$ with~$\mathcal Pf=r$ and~$f=0$ on~$z=z_-$. It satisfies
\begin{equation} \label{eq:directional}
 \|f\|_{H^{j+1}(\R\times\mathbb B)}\le C\|r\|_{H^j(\R\times\mathbb B)},\qquad j=0,n\,,
\end{equation}
where~$C$ may depend on~$\eps$ but not on~$E$.
\end{enumerate}
\end{proposition}

In~(ii) no periodicity of~$E$ is assumed. The exponents~$B_n,C_n'$ do not depend on~$N$ or on the frequencies of the waves. This allows us to fix the size of~$E$ before the accuracy of the approximation in Section~\ref{sec:phase-wave}.

\subsection{The radial operator}\label{sec:energy}

Let~$\rho_*$ be the function of~$\rho$ with~$\frac{d\rho_*}{d\rho}=\frac{1}{A_b}$ and~$\rho_*=0$ at~$\rho=\rho_+$, so that~$\rho_*\le0$ in the ball, and let a prime denote~$\partial_{\rho_*}$. For~$\kappa\ge c$ we claim
\begin{equation} \label{eq:radial-L}
 d_bA_b\,(L_bf)\Big(\Theta-\frac{\Omega H_b}{\eps},\cdot\Big)=F''+2B_bF'-2\sqrt\ell\,\partial_\tau F'+b_J\Upsilon_b\Delta_\omega F-Q_bF\,.
\end{equation}
Since~$\partial_{\rho_*}=A_b\partial_\rho=-\frac{2\Upsilon_b}{\eps}\partial_z$, multiplication by~$\frac{\eps^2}{4\Upsilon_b}$ gives~$L_b^\sharp=L_z$, that is,~\eqref{eq:outer-L}. To prove~\eqref{eq:radial-L} we note that~$H_b'=\ell v_b-\sqrt\ell$ and~$(\log d_b)'=\coth\rho-B_b$. On~$F$ the derivative~$f'$ becomes~$d_b^{-1}SF$ with~$S=\partial_{\rho_*}+H_b'\partial_\tau-(\log d_b)'$, and the left side is
\[ S^2F+2(\coth\rho-\ell v_b\partial_\tau)SF-\ell(1-\ell v_b^2)\partial_\tau^2F+\frac{A_bJ^2}{\sinh^2\!\rho}\Delta_\omega F\,. \]
Here~$\frac{A_bJ^2}{\sinh^2\!\rho}=b_J\kappa A_b=b_J\Upsilon_b$. The coefficients of~$F'$ and~$\partial_\tau F'$ are~$2B_b$ and~$-2\sqrt\ell$. The coefficient of~$\partial_\tau^2F$ is~$(H_b')^2-2\ell v_bH_b'-\ell(1-\ell v_b^2)=0$. By~\eqref{eq:radial} we have~$v_b'=2(1-\alpha)-2v_b\coth\rho$, and the coefficient of~$\partial_\tau F$ is~$\ell v_b'+2\ell v_b\coth\rho-2\sqrt\ell B_b=0$. The coefficient of~$F$ is~$\frac{A_b}{\sinh^2\!\rho}+(\coth\rho-B_b)^2-2(\coth\rho-B_b)\coth\rho=B_b^2-1-\frac{1-A_b}{\sinh^2\!\rho}=-Q_b$.

We also need the size of~$\rho_*$ and~$d_b$. For~$0\le\rho\le\rho_+$ we have
\begin{equation} \label{eq:size-rho-star}
 0\le-\rho_*\le C\eps^{-3},\qquad d_b\asymp\min(\rho,1),\qquad -\rho_*\ge\frac{c}{\eps^2\kappa_+}\ \text{ if }\kappa\ge1.02\,\kappa_+\,.
\end{equation}
The first bound follows from~$A_b\ge c\eps^2\kappa_+$ (Lemma~\ref{lem:radial-bounds}) and~$\rho_+\le\frac{1}{2\eps}$, and the last one from~$-\rho_*=\int_{\kappa_+}^\kappa\frac{d\kappa}{2\Upsilon_b}$ and~\eqref{eq:outer-coefficients}. Near zero~$A_b=1+O(\rho^2)$, hence~$d_b\asymp\rho$. For~$1\le\rho\le\frac{\rho_+}{2}$ we have~$1-A_b\le C\alpha e^{2\rho}=O(\eps^\infty)$ by Lemma~\ref{lem:center}, and for~$\rho\ge\frac{\rho_+}{2}$ the function~$\coth\rho-B_b$ is exponentially small. So the integral of~$\frac{|\coth\rho-B_b|}{A_b}$ over~$[1,\rho_+]$ is bounded.

\subsubsection*{The multiplier}
We use one multiplier~$\mathfrak m$ on~$\mathcal T\times\mathbb B$, a vector field plus a function. Let~$\eps_1=\eps^{\frac{3}{64}}$, so that~$\eps_1\kappa_+=\eps^{\frac{1}{64}}\to0$. On the outer interval we take
\begin{equation} \label{eq:outer-multiplier}
 (\mathfrak mf)^{\mathrm{out}}=\varpi_+\left(F_z+\vartheta\,\partial_\Omega F+\eps\eps_1F\right),\qquad \vartheta=-\eps_1\Big(1+\frac{\eps(z_+-z)}{\kappa_+}\Big)\in[-5\eps_1,-\eps_1]\,.
\end{equation}
For~$\kappa\ge\kappa_+$ let
\begin{equation} \label{eq:ball-multiplier}
 (\mathfrak mf)\Big(\Theta-\frac{\Omega H_b}{\eps},\cdot\Big)=-\frac{J^2d_b}{\sinh^2\!\rho}\left(\varphi_1F'+\varphi(\partial_\tau F-F)\right)
\end{equation}
with
\[ \varphi=\frac{\eps_1\eps^2}{2}\,\varpi\,\exp\Big(-\int_{\rho_*}^0\beta_0\,d\rho_*\Big),\qquad \varphi_1=\frac{\eps^2}{4\Upsilon_b(\kappa_+)}\,\varpi_+\,e^{3\rho_*}\chi_1\,. \]
Here~$\beta_0$ is a smooth nonincreasing function of~$\rho$, equal to~$2B_b$ for~$\rho\le\frac{1}{4}$ and to~$(2-\eps^3)A_b+\eps^5$ for~$\rho\ge\frac{1}{2}$. It exists since~$A_b$ is nonincreasing, $A_b\le1$ and~$2B_b=2+O(\alpha^2)$. The cutoff~$\chi_1$ is a smooth nonincreasing function of~$\frac{\kappa}{\kappa_+}$, one for~$\kappa\le1.02\,\kappa_+$ and zero for~$\kappa\ge1.05\,\kappa_+$. The factor~$\varphi$ controls the solution in the ball, and~$\varphi_1$ is needed only near the interface~$\kappa=\kappa_+$, where it completes the boundary terms. The pairing is
\[ \av{r,\mathfrak mf}=\int_{\kappa\ge\kappa_+}r\,\mathfrak mf\,d\mathrm{vol}\,d\Theta+\int_{z_-}^{z_+}\!\!\int r^\sharp(\mathfrak mf)^{\mathrm{out}}\,d\omega\,d\Theta\,dz\,. \]

\begin{proposition}[Radial operator]\label{prop:joined}
Let~$f$ be a smooth function on~$\mathcal T\times\mathbb B$ with~$f=0$ on~$z=z_-$, rapidly decreasing in~$\tau$ if~$\mathcal T=\R$. For all weights~\eqref{eq:ball-weight} with a sufficiently large~$N_0$, and for the constant weight, we have
\begin{equation} \label{eq:energy-radial}
 \av{L_bf,\mathfrak mf}\le-c\,\eps\,\mathcal E(f)^2
\end{equation}
with an absolute constant~$c>0$, where
\begin{equation} \label{eq:outer-bulk}
 \mathcal E(f)^2=\int_{z_-}^{z_+}\!\!\int\varpi_+\left(F_z^2+\frac{\eps_1}{\kappa_+}|\partial_\Omega F|^2+\eps_1|\eps\nabla_\omega F|^2\right)d\omega\,d\Theta\,dz+\frac{1}{\eps}\,\mathcal I_b
\end{equation}
and~$\mathcal I_b$ is a quadratic form in~$f|_{\kappa\ge\kappa_+}$ with
\begin{equation} \label{eq:physical-ball}
\begin{aligned}
 \int_{\kappa\ge\kappa_+}\varpi\left(|\nabla f|^2+|\partial_\tau f|^2+f^2\right)d\mathrm{vol}\,d\Theta&\le\eps^{-C'}\,\mathcal I_b,\\
 \Big|\int_{\kappa\ge\kappa_+}r\,\mathfrak mf\,d\mathrm{vol}\,d\Theta\Big|&\le\eps^{-C'}\,\|r\|_{L^2(\varpi\,d\mathrm{vol}\,d\Theta)}\,\mathcal I_b^{\frac{1}{2}}\,.
\end{aligned}
\end{equation}
In particular~$\mathcal X_0(f)\le\eps^{-C'}\mathcal Y_0(L_bf)$. The exponents do not depend on~$N_0$.
\end{proposition}

\begin{proof}
We integrate by parts separately with~$\varphi$, with~$\varphi_1$ and on the outer interval. At the interface~$\kappa=\kappa_+$ all boundary terms cancel except for one with the right sign. Since~$d\rho_*\,d\omega=\frac{J^2}{A_b\sinh^2\!\rho}\,d\mathrm{vol}$, the first integral in~$\av{L_bf,\mathfrak mf}$ is by~\eqref{eq:radial-L} the negative of the integral of the right side of~\eqref{eq:radial-L} times~$\varphi_1F'+\varphi(\partial_\tau F-F)$ over the ball with respect to~$d\rho_*\,d\omega\,d\Theta$. We write~$\int$ for this integral, and also for the integrals at a fixed~$\rho_*$ or~$z$. At the axis, $F$, $\partial_\tau F$ and~$\varphi_1$ vanish, so boundary terms arise only at~$\kappa=\kappa_+$.

\emph{Step 1: The factor~$\varphi$.} Integration by parts gives the boundary terms
\begin{equation} \label{eq:t-end}
 \int_{\kappa=\kappa_+}\varphi\Big(F'\partial_\tau F-\sqrt\ell\,|\partial_\tau F|^2-F'F+\Big(\frac{\beta}{2}-B_b\Big)F^2\Big),\qquad \beta=\frac{\varphi'}{\varphi}\,,
\end{equation}
and the interior terms
\begin{equation} \label{eq:t-bulk}
\begin{aligned}
 &\int\varphi\left(F'^2+\sqrt\ell\,\beta|\partial_\tau F|^2+(2B_b-2\sqrt\ell-\beta)F'\partial_\tau F+b_J\Upsilon_b|\nabla_\omega F|^2+KF^2\right)\\
 &\qquad+\int b_J\Upsilon_b\nabla_\omega\varphi\cdot\nabla_\omega F\,(F-\partial_\tau F),\qquad K=B_b\beta-\frac{\beta^2+\beta'}{2}+Q_b\,.
\end{aligned}
\end{equation}
For example~$-\beta F'\partial_\tau F$ comes from~$F''$ tested with~$\varphi\partial_\tau F$, and~$-2\sqrt\ell F'\partial_\tau F$ from the mixed derivative tested with~$-\varphi F$. We claim
\begin{equation} \label{eq:weight-positive}
 c\eps^5\le\beta\le2B_b,\qquad K\ge0,\qquad K\ge c\eps^8\ \text{ for }\rho\ge\frac{1}{2}\,.
\end{equation}
For~$\rho\ge2$ we have~$\beta=\eps^5+A_b\big(2-\eps^3-(2-2\eps^3)(1-\varpi)\big)$. The functions~$A_b$ and~$\varpi$ are nonincreasing in~$\rho$, hence~$\beta'\le0$ and~$\eps^5\le\beta\le2B_b-c\eps^3$. With~$Q_b\ge0$ and~$B_b\beta-\frac{1}{2}\beta^2=\frac{\beta}{2}(2B_b-\beta)$ this gives~\eqref{eq:weight-positive}. For~$\rho\le2$ the function~$\beta-\beta_0$ and its derivative are~$O(\eps^{2N_0})$, and zero for~$\rho\le1$. Here~$\beta_0'\le0$, $\beta_0\le2B_b$ and~$\beta_0\le2B_b-c\eps^3$ for~$\rho\ge\frac{1}{2}$, and~\eqref{eq:weight-positive} follows again.

By~\eqref{eq:weight-positive} and~$B_b-\sqrt\ell=O(\alpha)$ we have~$\sqrt\ell\beta-\frac{1}{4}(2B_b-2\sqrt\ell-\beta)^2\ge c\beta$, so the terms with~$F'$ and~$\partial_\tau F$ in the first line of~\eqref{eq:t-bulk} are at least~$c(F'^2+\beta|\partial_\tau F|^2)$. The last integral vanishes for~$\rho\le1$. For~$\rho\ge1$ we have~$b_J\Upsilon_b=\frac{A_bJ^2}{\sinh^2\!\rho}$ and~$|\nabla_\omega\log\varphi|\le\frac{\eps^{N_0}e^\rho}{J}$, so this integral is at most~$C\eps^{N_0}\int\varphi(b_J\Upsilon_b|\nabla_\omega F|^2+F^2+|\partial_\tau F|^2)$. For large~$N_0$ the sum~\eqref{eq:t-bulk} is therefore at least~$c\mathcal I_b$ with~$\mathcal I_b=\int\varphi\left(F'^2+\beta|\partial_\tau F|^2+b_J\Upsilon_b|\nabla_\omega F|^2+KF^2\right)$.

\emph{Step 2: The factor~$\varphi_1$.} Testing with~$\varphi_1F'$ gives the boundary terms
\begin{equation} \label{eq:a-end}
 \int_{\kappa=\kappa_+}\frac{\varphi_1}{2}\left(F'^2-b_J\Upsilon_b|\nabla_\omega F|^2-Q_bF^2\right)
\end{equation}
and the interior terms
\[ \int\Big(2B_b\varphi_1-\frac{\varphi_1'}{2}\Big)F'^2+\frac{(\varphi_1b_J\Upsilon_b)'}{2}|\nabla_\omega F|^2+\frac{(\varphi_1Q_b)'}{2}F^2-b_J\Upsilon_b\nabla_\omega\varphi_1\cdot\nabla_\omega F\,F'\,. \]
On the support of~$\varphi_1$ we have~$\kappa_+\le\kappa\le1.05\,\kappa_+$ and~$A_b+|\partial_\rho A_b|=O(\eps^2\kappa_+)$ by Lemma~\ref{lem:radial-expansion}. There~$(\log b_J\Upsilon_b)'=\partial_\rho A_b-2A_b\coth\rho\ge-3$ and, since~$\partial_\rho A_b\le0$, also~$Q_b'\ge-2A_b\coth\rho\,Q_b\ge-3Q_b$. As~$\chi_1'\ge0$, the second and the third coefficient are nonnegative. The first one is~$(2B_b-\frac{3}{2})\varphi_1$ minus a term with the bounded function~$\chi_1'$, which vanishes for~$\kappa\le1.02\,\kappa_+$. We have~$\varpi_+\le\varpi$ and~$\int_{\rho_*}^0\beta_0\,d\rho_*\le-2B_b\rho_*$, hence
\begin{equation} \label{eq:phi-one}
 \frac{\varphi_1}{\varphi}\le\eps^{-C'}e^{(3-2B_b)\rho_*}\,,
\end{equation}
also if~$\chi_1$ is omitted in~$\varphi_1$. By the last bound in~\eqref{eq:size-rho-star} the term with~$\chi_1'$ is~$O(\eps^\infty)\varphi F'^2$. The last interior term is~$O(\eps^{N_0-C'})\varphi(b_J\Upsilon_b|\nabla_\omega F|^2+F'^2)$. Thus the interior terms of Step~2 are at least~$-\frac{c}{2}\mathcal I_b$ with the constant~$c$ of Step~1.

\emph{Step 3: The bounds~\eqref{eq:physical-ball}.} By~$-\eps^5\rho_*\le C$ and~$\eps^3\rho_+\le C$ we have~$\int_{\rho_*}^0\beta_0\,d\rho_*=2(\rho_+-\rho)+O(1)$. Since~$\frac{d_b}{\sinh\rho}\asymp e^{-\rho}$ and~$J^2e^{-2\rho_+}\asymp\kappa_+$, we obtain
\begin{equation} \label{eq:measure}
 \mathfrak w:=\frac{J^2d_b^2\varphi}{\sinh^2\!\rho}\asymp\eps^2\eps_1\kappa_+\varpi\,.
\end{equation}
The function~$\mathfrak w$ is smooth at the axis. Indeed, near~$\rho=0$ its logarithmic derivative in~$\rho$ is~$2\coth\rho\,(\frac{1}{A_b}-1)$, a smooth odd function. This is the reason for the choice~$\beta_0=2B_b$ there.

The densities of~$\varphi|\partial_\tau F|^2$ and~$\varphi b_J\Upsilon_b|\nabla_\omega F|^2$ with respect to~$d\mathrm{vol}$ are, after the translation, $\frac{\mathfrak w}{A_b}|\partial_\tau f|^2$ and~$\mathfrak w$ times the square of the tangential part of~$\nabla f$. For~$\rho\ge\frac{1}{2}$ the function~$f$ is controlled by~$K\ge c\eps^8$. For~$\rho\le\frac{1}{2}$ we use Hardy's inequality~$\int_0^{1/2}\rho^{-2}F^2\,d\rho\le4\int_0^{1/2}F_\rho^2\,d\rho$, where~$F_\rho=\frac{F'}{A_b}$, $A_b\ge c$ and~$\varphi$ varies only by a bounded factor. Finally~$d_bA_bf_\rho=F'-(\sqrt\ell-\ell v_b)\partial_\tau F-(\coth\rho-B_b)F$ up to the translation, and~$\coth\rho\le\frac{C}{\rho}$ for~$\rho\le\frac{1}{2}$. This proves the first bound. For the second we write~$\mathfrak mf=-\mathfrak w(\partial_\tau f-f)$ plus the term with~$\varphi_1$, and use~\eqref{eq:phi-one}, \eqref{eq:measure} and the Cauchy--Schwarz inequality.

\emph{Step 4: The outer interval.} Write~$U=F_z$. Integration by parts in~$\int L_zF\,(\mathfrak mf)^{\mathrm{out}}$ gives the boundary terms
\begin{equation} \label{eq:outer-end}
\begin{aligned}
 &\left[\int\varpi_+\Big(\frac{\Upsilon_b}{2}U^2-\frac{b_J}{8}|\eps\nabla_\omega F|^2-\frac{\eps^2Q_b}{8\Upsilon_b}F^2\Big)\right]_{z_-}^{z_+}
 +\left[\int\varpi_+\vartheta\Big(\frac{\sqrt\ell}{2}|\partial_\Omega F|^2+\Upsilon_bU\partial_\Omega F\Big)\right]_{z_-}^{z_+}\\
 &\qquad+\left[\int\varpi_+\eps\eps_1\Big(\Upsilon_bUF-\frac{\eps B_b}{2}F^2\Big)\right]_{z_-}^{z_+}
\end{aligned}
\end{equation}
and the integral of~$\varpi_+$ times
\[ \begin{aligned}
 &\Big(\frac{\partial_z\Upsilon_b}{2}-\eps B_b-\eps\eps_1\Upsilon_b\Big)U^2-\frac{\sqrt\ell}{2}\frac{\eps\eps_1}{\kappa_+}|\partial_\Omega F|^2+\Big(\frac{\partial_zb_J}{8}-\frac{\eps\eps_1b_J}{4}\Big)|\eps\nabla_\omega F|^2+O(\eps^\infty)F^2\\
 &\quad-\Big(\frac{\eps\eps_1}{\kappa_+}\Upsilon_b+\eps B_b\vartheta+\eps\eps_1\sqrt\ell\Big)U\partial_\Omega F-\frac{b_J}{4}(U+\vartheta\partial_\Omega F+\eps\eps_1F)\,\eps\nabla_\omega\log\varpi_+\cdot\eps\nabla_\omega F\,.
\end{aligned} \]
Here we used~$\partial_z\vartheta=\frac{\eps\eps_1}{\kappa_+}$ and that~$U\partial_\Omega U$, $\nabla_\omega F\cdot\nabla_\omega\partial_\Omega F$ and~$F\partial_\Omega F$ have integral zero in time. The term~$O(\eps^\infty)F^2$ comes from~$Q_b$. By~\eqref{eq:outer-coefficients} the coefficients of the three squares are at most~$-\frac{9}{10}\eps$, $-\frac{9}{20}\frac{\eps\eps_1}{\kappa_+}$ and~$-\frac{1}{5}\eps\eps_1$. Since~$\vartheta\in[-5\eps_1,-\eps_1]$, the coefficient of~$U\partial_\Omega F$ is at most~$5\eps\eps_1$ in absolute value, and~$5\eps\eps_1|U\partial_\Omega F|\le\frac{\eps}{4}U^2+25\eps\eps_1^2|\partial_\Omega F|^2$, where~$\eps_1\kappa_+\to0$. The last product is~$O(\eps^{N_0-C'})$ times the sum of the squares, because~$|\eps\nabla_\omega\log\varpi_+|\le C\eps^{N_0}$. Since~$F=0$ at~$z_-$ and~$z_+-z_-\le\frac{4\kappa_+}{\eps}$, we have
\begin{equation} \label{eq:from-the-left}
 \int_{z_-}^{z_+}\!\!\int\varpi_+F^2\le\frac{8\kappa_+^2}{\eps^2}\int_{z_-}^{z_+}\!\!\int\varpi_+U^2\,,
\end{equation}
and all terms with~$F$ are absorbed for large~$N_0$. The interior terms on the outer interval are thus at most~$-\frac{\eps}{8}$ times the integral in~\eqref{eq:outer-bulk}.

\emph{Step 5: The interface.} At~$\kappa=\kappa_+$ we have~$F'=-\frac{2\Upsilon_b}{\eps}U$, $\partial_\tau=\frac{1}{\eps}\partial_\Omega$, $\varphi=\frac{\eps_1\eps^2}{2}\varpi_+$, $\varphi_1=\frac{\eps^2}{4\Upsilon_b}\varpi_+$ and~$\vartheta=-\eps_1$. Hence the first bracket in~\eqref{eq:outer-end} at~$z_+$ is equal to~\eqref{eq:a-end}. The other two are equal to~\eqref{eq:t-end} without the term~$\frac{1}{2}\int\varphi\beta F^2\ge0$. The contribution of the ball to~$\av{L_bf,\mathfrak mf}$ has the opposite sign, so the boundary terms at the interface add up to~$-\frac{1}{2}\int\varphi\beta F^2$. At~$z_-$ only~$-\frac{1}{2}\int\varpi_+\Upsilon_bU^2$ remains. Both are nonpositive. This proves~\eqref{eq:energy-radial}, and the last assertion follows from~\eqref{eq:physical-ball}, \eqref{eq:from-the-left} and the Cauchy--Schwarz inequality.
\end{proof}

The same computation shows that~$(\mathfrak mf)^{\mathrm{out}}$ extends continuously to~$\kappa\ge\kappa_+$. In the variables of the outer interval the pairing over~$\kappa_+\le\kappa\le2\kappa_+$ is~$\int r^\sharp(\mathfrak mf)^{\mathrm{out}}\,d\omega\,d\Theta\,dz$ with
\begin{equation} \label{eq:multiplier-extended}
 (\mathfrak mf)^{\mathrm{out}}=-\frac{2}{\eps}\left(\varphi_1F'+\varphi(\partial_\tau F-F)\right)=\frac{4\Upsilon_b\varphi_1}{\eps^2}F_z-\frac{2\varphi}{\eps^2}\partial_\Omega F+\frac{2\varphi}{\eps}F\,,
\end{equation}
and at~$\kappa=\kappa_+$ this agrees with~\eqref{eq:outer-multiplier}. The coefficients of~$(\mathfrak mf)^{\mathrm{out}}$ on~$\kappa\le2\kappa_+$ are therefore Lipschitz continuous, and with their first derivatives they are at most~$\eps^{-C'}\varpi_+$. For~$\kappa\ge1.05\,\kappa_+$ we have~$\varphi_1=0$ and~$\mathfrak mf=-\mathfrak w(\partial_\tau f-f)$, where~$\mathfrak w$ is smooth with~$|\nabla\mathfrak w|\le\eps^{-C'}\varpi$.

\subsection{A multiplier for the waves}\label{sec:multiplier}

Testing~$\partial_z(\Upsilon_1U)$ with~$U=F_z$ gives~$\frac{1}{2}\int(\partial_z\Upsilon_1)U^2$. By~\eqref{eq:P-one} this can be as large as the damping~$-\eps B_b\int U^2$, since we have no bound for~$\sup|\sum W_i|$ by a small constant. We use that a wave~$W_i$ shifts frequencies in the direction~$(-\lambda_i,\eta_i)$. A Fourier component of~$U$ is therefore resonant with~$W_i$ only near one line, and different~$i$ belong to different lines. The nonresonant part of~$((\partial_z\Upsilon_1)U,U)$ is a commutator with the principal part~$\partial_\Omega U+\frac{\eps^2}{4}\Delta_\omega F$ of~$L_zF$.

Let~$(\cdot,\cdot)$ and~$\|\cdot\|$ be the inner product and the norm of~$L^2(dz\,d\omega\,d\Theta)$ on~$\mathcal T\times(z_-,z_+)\times S_J$. Let~$X_1,X_2,X_3$ be the rotation fields of Appendix~\ref{sec:averages} on the sphere of the points~$\frac{\omega}{\eps}$, which has radius~$\frac{J}{\eps}$. They are skew, $\sum_jX_j^2=\eps^2\Delta_\omega$ and~$\sum_j(X_jF)^2=|\eps\nabla_\omega F|^2$. We write~$(Y_1,\dots,Y_5)=(\partial_z,\partial_\Omega,X_1,X_2,X_3)$.

\begin{lemma}\label{lem:wave-test}
Let~$\Upsilon_1$ be as in~\eqref{eq:W-waves} to~\eqref{eq:P-one}. There is a bounded, real and self-adjoint operator~$\mathcal Q$, which acts on functions of~$(z,\omega)$ at each~$\Theta$ and is cut off near~$z_-$ and~$z_+$ on both sides, such that for all smooth~$F$ on~$\mathcal T\times[z_-,z_+]\times S_J$ (rapidly decreasing in~$\tau$ on the line) and~$U=F_z$
\begin{equation} \label{eq:wave-form}
 \left|\Big(\partial_\Omega U+\frac{\eps^2}{4}\Delta_\omega F,\mathcal QU\Big)+\frac{1}{\eps}\big((\partial_z\Upsilon_1)U,U\big)\right|\le\left(\frac{C}{\sqrt N}+o(1)\right)\|U\|^2\,.
\end{equation}
Here~$C$ depends only on~$C_W$, while~$o(1)$ is taken at fixed directions of the waves. The norms of~$\mathcal Q$ and of~$[Y_i,\mathcal Q]$ are at most~$C_N$, and~$\|[\mathcal Q,e]\partial_z\|\le C_N\|e\|_{C^{20}}$ for functions~$e$ of~$(\Theta,z,\omega)$, where~$C^{20}$ refers to the derivatives~$\partial_z$ and~$\eps\nabla_\omega$ and~$C_N$ may depend on the directions and on~$N$.
\end{lemma}

\begin{proof}
We look for~$\mathcal Q=-\partial_z\mathcal M\partial_z$ with an operator~$\mathcal M$ of order~$-2$ which is linear in the waves. The commutator with the principal part multiplies a wave by a square which vanishes only on the resonant line, and away from the line we can divide by it (Steps~1 and~2). Near the lines only few waves act at each frequency (Step~3).

\emph{Step 1: The operator in a chart.} We identify functions on a chart with functions of~$(z,z')\in\R^3$ by multiplication with the square root of the volume density, which is an isometry in~$L^2$. Let~$(\lambda',\eta)$ be the frequency dual to~$(z,z')$, $D_z=-i\partial_z$ and~$D_{z'}=-i\partial_{z'}$. By Lemma~\ref{lem:triples} no two of the~$4N-1$ vectors~$\eta_i$ are parallel, so the lines spanned by the vectors~$(-\lambda_i,\eta_i)$ are different. Hence there are a ball about the origin with a radius less than~$\frac{1}{4}\min_i|\eta_i|$ and even functions~$0\le\pi_i(\lambda',\eta)\le1$ which are equal to one near the origin and on a cone about the line of~$(-\lambda_i,\eta_i)$, and which outside the ball are homogeneous of degree zero with disjoint supports. This line is the zero set of~$\eta+\lambda'\frac{\eta_i}{\lambda_i}$. Therefore
\[ L_i=\frac{1-\pi_i}{|\eta+\lambda'\frac{\eta_i}{\lambda_i}|^2} \]
is smooth if we put~$L_i=0$ near the line. We denote the Fourier multipliers with the symbols~$\pi_i,L_i$ by the same letters. They have the orders~$0$ and~$-2$. Let
\begin{equation} \label{eq:S}
 \mathcal M=-4\sum_i\big((1+\pi_i)p_iL_i+L_ip_i(1+\pi_i)\big)\,.
\end{equation}
This operator is self-adjoint, and it is real because the symbols are even and the~$p_i$ are real. By Lemma~\ref{lem:commutators} and the bounds for~$p_i$ the operators~$\mathcal M$ and~$[\partial_\Omega,\mathcal M]$ gain two spatial derivatives, and~$[\mathcal M,e]$ gains three. Hence~$D_z\mathcal MD_z$, its commutators with~$\partial_z,\partial_{z'},\partial_\Omega$ and~$[D_z\mathcal MD_z,e]\partial_z$, $[D_z\mathcal MD_z,e]\partial_{z'}$ are bounded in~$L^2$.

\emph{Step 2: The commutator.} Let~$|D_{z'}|^2=-\Delta_{z'}$. For~$F$ with compact support we have~$D_zF=-iU$, and moving the left~$D_z$ to~$\Delta_{z'}F$ gives
\begin{equation} \label{eq:commutator}
\begin{aligned}
 2\Big(\partial_\Omega U+\frac{1}{4}\Delta_{z'}F,D_z\mathcal MD_zU\Big)&=(\mathcal C(\mathcal M)U,U),\\
 \mathcal C(\mathcal M)&=D_z[\mathcal M,\partial_\Omega]D_z+\frac{i}{4}\left(D_z\mathcal M|D_{z'}|^2-|D_{z'}|^2\mathcal MD_z\right)\,.
\end{aligned}
\end{equation}
The second line defines~$\mathcal C$ for every operator. For multiplication by a function~$p$ the terms of third order cancel, and~$\mathcal C(p)$ is a differential operator of order two in which every term contains a derivative of~$p$. Fourier multipliers commute with~$D_z,D_{z'}$ and~$\partial_\Omega$, so the two terms of~\eqref{eq:S} give~$(1+\pi_i)\,\mathcal C(p_i)L_i$ and~$L_i\,\mathcal C(p_i)(1+\pi_i)$. For each term~$a_{i,l}e_{i,l}$ of~$p_i$ we may replace~$\mathcal C(a_{i,l}e_{i,l})$ by~$a_{i,l}\,\mathcal C(e_{i,l})$ and commute~$a_{i,l}$ with the multipliers. The errors contain a derivative of~$a_{i,l}$, at most two derivatives of the input and a gain of two from the multipliers. By~\eqref{eq:slow-wave} and~\eqref{eq:commute-local} their norms are at most~$C_m\eps^{\frac{7}{8}}(1+|l|)^{-m}$.

The operator~$\mathcal C(e_{i,l})$ maps the frequency~$(\lambda',\eta)$ to~$(\lambda'-l\lambda_i,\eta+l\eta_i)$, with the factor
\begin{equation} \label{eq:shift}
 -i\left(ln_i\lambda'(\lambda'-l\lambda_i)+\frac{\lambda'|\eta+l\eta_i|^2-(\lambda'-l\lambda_i)|\eta|^2}{4}\right)=-\frac{il\lambda_i}{4}\left|\eta+\lambda'\frac{\eta_i}{\lambda_i}\right|^2\,,
\end{equation}
where we used~$4n_i\lambda_i=|\eta_i|^2$. The square on the right has the same value at the new frequency. Its product with~$L_i$ is~$1-\pi_i$, also near the line, where both vanish. Summation over~$l$ gives~$\frac{1}{4}(1+\pi_i)W_i(1-\pi_i)$ and~$\frac{1}{4}(1-\pi_i)W_i(1+\pi_i)$ for the two terms. Their sum is~$\frac{1}{2}(W_i-\pi_iW_i\pi_i)$. Therefore
\begin{equation} \label{eq:cancel-shift}
 \mathcal C(\mathcal M)=-2\sum_i(W_i-\pi_iW_i\pi_i)+O(\eps^{\frac{7}{8}})
\end{equation}
in the operator norm of~$L^2$.

\emph{Step 3: The resonant part.} We show that
\begin{equation} \label{eq:resonant}
 \Big|\sum_i(W_i\pi_iU,\pi_iU)\Big|\le\left(\frac{C}{\sqrt N}+C_N\eps^{\frac{7}{8}}\right)\|U\|^2\,.
\end{equation}
Let~$0\le\pi_0\le1$ be a smooth Fourier multiplier which is one on the ball of Step~1 and zero outside the ball of twice the radius. Since the supports of the~$\pi_i$ are disjoint outside the ball of Step~1, we have
\[ \sum_i\|\pi_i(1-\pi_0)U\|^2\le\|U\|^2,\qquad \sum_i\|\pi_i\pi_0U\|^2\le4N\|U\|^2\,. \]
We insert~$\pi_iU=\pi_i(1-\pi_0)U+\pi_i\pi_0U$. By~\eqref{eq:slow-wave} the terms with two factors~$1-\pi_0$ contribute at most~$\frac{C_W}{N}\|U\|^2$, and the mixed terms at most~$\frac{2C_W\sqrt{4N}}{N}\|U\|^2$. It remains to consider~$(\pi_0W_i\pi_0\,\pi_iU,\pi_iU)$. Multiplication by~$e_{i,l}$, $l\ne0$, shifts the frequency by at least~$|\eta_i|$, more than four times the radius of the ball in Step~1. Hence~$\pi_0e_{i,l}\pi_0=0$ and~$\pi_0a_{i,l}e_{i,l}\pi_0=[\pi_0,a_{i,l}]e_{i,l}\pi_0$. By~\eqref{eq:commute-local} the norm is at most~$C_m\eps^{\frac{7}{8}}(1+|l|)^{-m}$. Summation over~$l$ with the factor~$|l\lambda_i|$ proves~\eqref{eq:resonant}.

\emph{Step 4: The sphere and the interval.} In every chart let~$\chi$ be a cutoff in~$(z,z')$ with~$\chi=1$ near the set~$|\omega|\le4d_1$, $\frac{1}{2}\le\kappa\le\frac{\kappa_+}{2}$, with~$\chi=0$ for~$|\omega|\ge5d_1$ and near~$z_\pm$, and with derivatives of order~$j$ at most~$C_j(\frac{\eps}{d_1})^j$. This is possible since~$d_1\le\kappa_+$. Let~$\mathcal Q$ be the sum of~$D_z\chi\mathcal M\chi D_z$ over all charts. The charts are disjoint, so the bounds are uniform in their number. The identity~\eqref{eq:commutator} holds on the sphere and on the interval with~$\sum\chi\mathcal M\chi$ and~$-\eps^2\Delta_\omega$ in place of~$\mathcal M$ and~$|D_{z'}|^2$, for every smooth~$F$, because of the cutoffs. We compare its right side with~\eqref{eq:cancel-shift} in each chart. By~\eqref{eq:chart-metric} the operator~$\mathcal G=-\eps^2\Delta_\omega-|D_{z'}|^2$ has order two and coefficients~$O(\eps^\infty)$ which do not depend on~$z$. We extend them from~$|\omega|\le5d_1$ to the plane by a cutoff, since~$\mathcal M$ is not local. Both terms of~$D_z\mathcal M\mathcal G-\mathcal G\mathcal MD_z=[D_z,\mathcal M]\mathcal G+[\mathcal M,\mathcal G]D_z$ are bounded by~$O(\eps^\infty)$, since~$[D_z,\mathcal M]$ gains two derivatives and~$[\mathcal M,\mathcal G]$ gains one. If~$D_z$ or~$|D_{z'}|^2$ is commuted with~$\chi$, at least one derivative falls on~$\chi$ and the rest is bounded by the gain of~$\mathcal M$. This costs~$O(\frac{\eps}{d_1})$. Hence~\eqref{eq:cancel-shift}, applied to~$\chi U$ in each chart, gives the right side of~\eqref{eq:commutator} up to~$o(1)\|U\|^2$. Since~$\chi=1$ on the supports of the~$W_i$, we have~$(W_i\chi U,\chi U)=(W_iU,U)$, and~\eqref{eq:wave-form} follows from~\eqref{eq:resonant} and~\eqref{eq:P-one}.

The bounds for~$\mathcal Q$ and its commutators follow from those in Step~1. In the variables~$(z,z')$ the fields~$X_j$ have bounded coefficients with bounded derivatives, so~$[X_j,\mathcal Q]$ involves only~$[D_z\mathcal MD_z,e]\partial_{z'}$ and bounded operators. In~$[\mathcal Q,e]$ we may multiply~$e$ by a slightly larger cutoff.
\end{proof}

\subsection{Perturbations at order zero}\label{sec:interior-linear}

We add~$\Upsilon_1$ and~$E$ to the radial operator. Both contain two derivatives of~$f$, while~$\mathcal X_0(f)$ contains only one. Since~$E$ has a symmetric principal part, its pairing with a first-order multiplier can be integrated by parts. The existence proof does not admit the loss of a derivative, and~$\partial_z\Upsilon_1\partial_z+E$ maps~$\{\mathcal X_n<\infty\}$ only to~$\{\mathcal Y_{n-1}<\infty\}$. We therefore regularize both perturbations by averages and prove all estimates uniformly in the width of the averages.

\subsubsection*{Averages}
For~$0<\varsigma\le\frac{1}{100}$ let~$\Pi_\varsigma$ be the average of Lemma~\ref{lem:averages} over translations in~$z$, translations of~$\Theta$ along~$\Omega$ (of~$\tau$ on the line) and rotations of~$S_J$, with width~$\varsigma$ in each of the five directions~$Y_i$. We do not average in the direction of~$\T^2$ transverse to~$\Omega$. Let~$\Pi_\varsigma^{\HH}$ be the corresponding average over translations along~$\Omega$ and over balls of hyperbolic space. For~$\varsigma=0$ both are the identity. They are self-adjoint contractions, and~$\Pi_\varsigma$ commutes with all~$Y_i$ and with~$\partial_{\Theta_1},\partial_{\Theta_2}$. We write~$U=F_z$, $F_\varsigma=\Pi_\varsigma F$ and~$U_\varsigma=\Pi_\varsigma U$. By Lemmas~\ref{lem:averages} and~\ref{lem:wave-test} we have, uniformly in~$\varsigma$,
\begin{equation} \label{eq:commute-smooth}
 \|[\Pi_\varsigma,e]Y_i\|+\|Y_i[\Pi_\varsigma,e]\|\le C\max_j\sup|Y_je|,\qquad \|[\Pi_\varsigma,\mathcal Q]\partial_z\|+\|\partial_z[\Pi_\varsigma,\mathcal Q]\|\le C_N
\end{equation}
for functions~$e$. We apply~$\Pi_\varsigma$ only next to functions or operators which vanish near~$z_-$ and for~$\kappa\ge\frac{3}{2}\kappa_+$, and there it does not matter how a function of~$z$ is extended.

Let~$\chi_2$ be a smooth function of~$\frac{\kappa}{\kappa_+}$ with~$\chi_2=1$ for~$\kappa\le1.1\kappa_+$ and~$\chi_2=0$ for~$\kappa\ge1.3\kappa_+$. We use~$\chi_2E$ always in the representation~$F$, also for~$\kappa_+\le\kappa\le1.3\kappa_+$, and consider
\begin{equation} \label{eq:averaged}
 \mathcal P_\varsigma f=L_bf+f_1+\Pi_\varsigma^{\HH}(1-\chi_2)E\,\Pi_\varsigma^{\HH}f,\qquad f_1^\sharp=\Pi_\varsigma\big(\partial_z\Upsilon_1\partial_z+\chi_2E^\sharp\big)F_\varsigma\,.
\end{equation}
Thus~$\mathcal P_0=\mathcal P$.

\subsubsection*{Second-order perturbations}
In the next lemma~$(\cdot,\cdot)$ and~$\|\cdot\|$ belong to~$L^2(dz\,d\omega\,d\Theta)$ on~$z_-\le z\le\frac{2\kappa_+-1}{\eps}$, and~$\|F\|_1^2=\|F\|^2+\sum_i\|Y_iF\|^2$.

\begin{lemma}\label{lem:second-order}
Let~$P=Y_ie^{ij}Y_j+e^iY_i+e^0$ with real functions~$e^{ij}=e^{ji},e^i,e^0$ which vanish near~$z_-$ and for~$\kappa\ge1.3\kappa_+$. Let these functions, their first derivatives~$Y_k$ and their derivatives of order at most~$20$ in~$\partial_z,\eps\nabla_\omega$ be at most~$\iota$. Let~$\mathfrak n=c^kY_k+c^0$ with functions~$|c^k|,|c^0|,|Y_jc^k|,|Y_jc^0|\le1$, and let~$A=\Pi_\varsigma^2\mathcal Q$ or~$A=\Pi_\varsigma\mathcal Q\Pi_\varsigma$. Then for all smooth~$F$
\begin{equation} \label{eq:principal-small}
 |(\Pi_\varsigma PF_\varsigma,\mathfrak nF)|+|(PF,A\partial_zF)|\le C_N\,\iota\,\|F\|_1^2\,.
\end{equation}
If~$P=\partial_ze\partial_z$, then~$|(PF,A\partial_zF)|\le C_N\,\iota\,\|\partial_zF\|^2$.
\end{lemma}

\begin{proof}
The terms with~$e^i$ and~$e^0$ are clear, as~$\Pi_\varsigma,A,\mathcal Q$ and the operators in~\eqref{eq:commute-smooth} are bounded. Let~$P=Y_ie^{ij}Y_j$. The first pairing is~$(PF_\varsigma,\mathfrak nF_\varsigma)+(PF_\varsigma,[\Pi_\varsigma,\mathfrak n]F)$. In the second term we integrate~$Y_i$ by parts, and~$Y_i[\Pi_\varsigma,\mathfrak n]F$ is bounded by~$C\|F\|_1$ according to~\eqref{eq:commute-smooth}. In the first term we integrate~$Y_i$ and then~$Y_k$ by parts. By the symmetry of~$e^{ij}$
\[ (Y_ie^{ij}Y_jF_\varsigma,c^kY_kF_\varsigma)=\frac{1}{2}\int Y_k(c^ke^{ij})\,Y_iF_\varsigma\,Y_jF_\varsigma-(e^{ij}Y_jF_\varsigma,[Y_i,c^kY_k]F_\varsigma)\,, \]
and the commutator on the right has order one.

For the second pairing we use that~$[Y_i,A]$ is bounded. Up to~$O(\iota\|F\|_1^2)$ it is therefore
\[ -(e^{ij}Y_jF,A\partial_zY_iF)=-\frac{1}{2}\big((e^{ij}A\partial_z-\partial_zA^*e^{ij})Y_iF,Y_jF\big)\,, \]
again by the symmetry of~$e^{ij}$. For a single function~$e$ we have
\[ eA\partial_z-\partial_zA^*e=[e,A]\partial_z+(A-A^*)\partial_ze-A(\partial_ze)-[\partial_z,A^*]e\,, \]
where~$(\partial_ze)$ is the derivative of~$e$. By~\eqref{eq:commute-smooth} and Lemma~\ref{lem:wave-test} the operators~$[e,A]\partial_z$ and~$(A-A^*)\partial_z$ are bounded with norms at most~$C_N\iota$ and~$C_N$. Indeed, $A-A^*=[\Pi_\varsigma^2,\mathcal Q]$ or zero, and in~$[e,A]\partial_z$ we commute~$\partial_z$ through~$\mathcal Q$ and~$\Pi_\varsigma$ to the factor~$[e,\cdot\,]$. This proves~\eqref{eq:principal-small}. If~$P=\partial_ze\partial_z$, only~$Y_1F=\partial_zF$ occurs.
\end{proof}

\begin{proposition}[Order zero]\label{prop:order-zero}
Let~$\Upsilon_1,E,N,N_0,\eps$ be as in part~\textup{(i)} or~\textup{(ii)} of Proposition~\ref{prop:linear}. Let~$0\le\varsigma\le\frac{1}{100}$, let~$0\le j_0\le n$ be an integer, and let~$f$ be smooth on~$\mathcal T\times\mathbb B$ with~$f=0$ on~$z=z_-$, rapidly decreasing in~$\tau$ on the line. Define~$r$ by~$r=\mathcal P_\varsigma f$ in the ball and
\begin{equation} \label{eq:order-zero-source}
 r^\sharp=(\mathcal P_\varsigma f)^\sharp+j_0\,\Pi_\varsigma(\partial_z\Upsilon_1)U_\varsigma
\end{equation}
on the outer interval. Then the quantity~$\mathcal E(f)$ in~\eqref{eq:outer-bulk} satisfies
\begin{equation} \label{eq:basic-B}
 \eps\,\mathcal E(f)\le C\|r^\sharp\|_{L^2(\varpi_+dz\,d\omega\,d\Theta)}+\eps^{-C'}\|r\|_{L^2(\varpi\,d\mathrm{vol}\,d\Theta)}\,,
\end{equation}
where the norms are taken over the outer interval and over the ball. In particular~$\mathcal X_0(f)\le\eps^{-C'}\mathcal Y_0(r)$.
\end{proposition}

The term with~$j_0$ will appear when we differentiate the equation~$j_0$ times in~$z$, and then the constant~$C$ in front of~$r^\sharp$ must not be a power of~$\eps^{-1}$.

\begin{proof}
We pair~$r$ with~$\mathfrak mf$ and add on the outer interval the pairing of~$r^\sharp$ with
\begin{equation} \label{eq:additional}
 \eps\Big(j_0+\frac{1}{2}\Big)\varpi_+^{\frac{1}{2}}\,\Pi_\varsigma\mathcal Q\Pi_\varsigma\big(\varpi_+^{\frac{1}{2}}U\big)\,,
\end{equation}
where~$\mathcal Q$ is the operator of Lemma~\ref{lem:wave-test}. The first pairing contains~$-c\eps\mathcal E(f)^2$ and a term with~$\partial_z\Upsilon_1$ of the same size, and the second pairing cancels this term up to~$O(N^{-\frac{1}{2}})$ (Steps~2 and~3). A term is called negligible if it is at most~$o(1)\,\eps\,\mathcal E(f)^2$ as~$\eps\to0$. Since~$\mathcal X_0(f)^2\le\eps^{-C'}\mathcal E(f)^2$ with~$C'$ independent of~$N_0$, terms of size~$\eps^{N_0-C'}\mathcal X_0(f)^2$ and~$\eps^{B_n-C'}\mathcal X_0(f)^2$ are negligible if~$N_0$ and~$B_n$ are large.

\emph{Step 1: The weight.} We have~$|X_j\log\varpi_+|+|X_iX_j\log\varpi_+|\le C\eps^{N_0}$, and~$\varpi_+$ does not depend on~$z,\Theta$. By Lemma~\ref{lem:averages}(iii) the operator~$\varpi_+^{1/2}\Pi_\varsigma\varpi_+^{-1/2}-\Pi_\varsigma$ and its commutators with the~$Y_i$ are~$O(\eps^{N_0})$ even after composition with one derivative~$Y_i$ on either side. Therefore, if we conjugate~$L_z$ or~$\Pi_\varsigma(\partial_z\Upsilon_1\partial_z+\chi_2E^\sharp)\Pi_\varsigma$ with~$\varpi_+^{1/2}$, the difference applied to~$\varpi_+^{1/2}F$ has norm at most~$C\eps^{N_0-C'}\mathcal X_0(f)$. In all pairings except~$\av{L_bf,\mathfrak mf}$ we may thus replace~$F$ by~$\varpi_+^{1/2}F$ and omit the weight, up to negligible terms. From now on~$F$ and~$U$ stand for~$\varpi_+^{1/2}F$ and~$\varpi_+^{1/2}U$ in these pairings. With the norm~$\|\cdot\|$ of~$L^2(dz\,d\omega\,d\Theta)$ on the outer interval we have, by~\eqref{eq:outer-bulk} and~\eqref{eq:from-the-left},
\[ \|U\|^2+\frac{\eps_1}{\kappa_+}\|\partial_\Omega F\|^2\le\mathcal E(f)^2,\qquad \|F\|\le\frac{3\kappa_+}{\eps}\|U\|\,. \]

\emph{Step 2: The waves and~$\mathfrak m$.} The first term of~$\mathfrak m$ gives
\[ \big(\Pi_\varsigma\partial_z(\Upsilon_1U_\varsigma)+j_0\Pi_\varsigma(\partial_z\Upsilon_1)U_\varsigma,U\big)=\Big(j_0+\frac{1}{2}\Big)\big((\partial_z\Upsilon_1)U_\varsigma,U_\varsigma\big)\,. \]
The other two terms of~$\mathfrak m$ give negligible contributions. Indeed
\[ (\partial_z(\Upsilon_1U_\varsigma),\Pi_\varsigma(\vartheta\partial_\Omega F))=\frac{1}{2}\int(\partial_\Omega\Upsilon_1)\vartheta U_\varsigma^2-(\Upsilon_1U_\varsigma,\partial_z[\Pi_\varsigma,\vartheta]\partial_\Omega F)-\int\Upsilon_1(\partial_z\vartheta)U_\varsigma\,\partial_\Omega F_\varsigma\,, \]
and this is at most~$C\eps\eps_1\|U\|^2+C\eps\frac{\eps\eps_1}{\kappa_+}\|U\|\|\partial_\Omega F\|$ in absolute value by~\eqref{eq:commute-smooth}. The pairing of~$\partial_z(\Upsilon_1U_\varsigma)$ with~$\eps\eps_1F_\varsigma$ is~$-\eps\eps_1\int\Upsilon_1U_\varsigma^2=O(\eps^2\eps_1)\|U\|^2$. The term with~$j_0$ contributes at most~$C\eps\eps_1\|U\|(\|\partial_\Omega F\|+\eps\|F\|)\le C\eps(\eps_1\kappa_+)^{\frac{1}{2}}\mathcal E(f)^2$.

\emph{Step 3: The additional multiplier.} In this step only the values of~$F$ away from~$z_\pm$ enter, and we extend~$F$ beyond~$z_\pm$ by its values at~$z_\pm$. Then~$U$ is extended by zero, so that~$\|U_\varsigma\|\le\|U\|$ with the norm of the outer interval on the right. Since~$\Pi_\varsigma$ commutes with~$\partial_z,\partial_\Omega,\Delta_\omega$, Lemma~\ref{lem:wave-test} applied to~$F_\varsigma$ gives
\[ \eps\Big(\partial_\Omega U+\frac{\eps^2}{4}\Delta_\omega F,\Pi_\varsigma\mathcal QU_\varsigma\Big)\le-\big((\partial_z\Upsilon_1)U_\varsigma,U_\varsigma\big)+\eps\left(\frac{C}{\sqrt N}+o(1)\right)\|U\|^2\,. \]
Multiplied by~$j_0+\frac{1}{2}$, the first term on the right cancels the main term of Step~2. The other terms of~$r^\sharp$ paired with~$\eps\Pi_\varsigma\mathcal QU_\varsigma$ are negligible. This is clear for the terms with~$B_b$, $Q_b$ and~$j_0$, which are~$O(\eps)\|U\|$. For~$(\sqrt\ell-1)\partial_\Omega U+\frac{b_J-1}{4}\eps^2\Delta_\omega F$ we use the bound for~$(PF,A\partial_zF)$ in Lemma~\ref{lem:second-order} with~$A=\Pi_\varsigma\mathcal Q\Pi_\varsigma$ and~$\iota=O(\eps^\infty)$. As~$\mathcal Q$ is cut off near~$z_\pm$, we may do the same with the coefficients. For~$\partial_z\Upsilon_b\partial_z$ we use the last statement of the lemma with~$\iota=o(\eps)$, since~$\Upsilon_b\le C\eps^2\kappa_+^2$ on the whole outer interval and~$\partial_z\Upsilon_b=o(\eps)$ with derivatives by~\eqref{eq:outer-coefficients}, and for~$\Pi_\varsigma\partial_z\Upsilon_1\partial_z\Pi_\varsigma$ the same statement for~$F_\varsigma$ with~$A=\Pi_\varsigma^2\mathcal Q$ and~$\iota=C\eps$. Together with the factor~$\eps$ in~\eqref{eq:additional} this gives~$O(\eps^2)\|U\|^2$.

\emph{Step 4: The operator~$E$.} By~\eqref{eq:multiplier-extended} the coefficients of~$\mathfrak m$ are Lipschitz continuous across~$\kappa=\kappa_+$ and at most~$\eps^{-C'}$ with their first derivatives. By the Sobolev inequality in dimension five the coefficients of~$\chi_2E^\sharp$ satisfy the hypothesis of Lemma~\ref{lem:second-order} with~$\iota=\eps^{B_n-C'}$, in part~(ii) directly by assumption. The lemma bounds the pairings of~$\Pi_\varsigma\chi_2E^\sharp F_\varsigma$ with~$\mathfrak m$ and with~\eqref{eq:additional} by~$\eps^{B_n-C'}\mathcal X_0(f)^2$. The function~$\Pi_\varsigma^{\HH}(1-\chi_2)E\,\Pi_\varsigma^{\HH}f$ vanishes for~$\kappa\le1.05\,\kappa_+$, since a hyperbolic distance~$\varsigma\le\frac{1}{100}$ changes~$\kappa$ by a factor of at most~$e^{\frac{1}{50}}$. On its support~$\mathfrak mf=-\mathfrak w(\partial_\tau f-f)$. The average commutes with~$\partial_\tau$, and~$\nabla[\Pi_\varsigma^{\HH},\mathfrak w]$ is bounded by~$\eps^{-C'}$ relative to the weight by Lemma~\ref{lem:averages}(iv). The first part of the proof of Lemma~\ref{lem:second-order}, with~$\partial_\tau$ in place of~$c^kY_k$ and orthonormal frames on hyperbolic unit balls, gives the bound~$\eps^{B_n-C'}\mathcal X_0(f)^2$ again. All these terms are negligible.

\emph{Step 5: Conclusion.} By~\eqref{eq:energy-radial} and Steps~1 to~4 the sum of~$\av{r,\mathfrak mf}$ and of the pairing with~\eqref{eq:additional} is at most
\[ -c\,\eps\,\mathcal E(f)^2+\eps\left(\frac{C(n+1)}{\sqrt N}+o(1)\right)\mathcal E(f)^2\le-\frac{c}{2}\,\eps\,\mathcal E(f)^2\,, \]
if~$N$ is large depending on~$n$ and~$C_W$ and then~$\eps$ is small. On the other hand, the outer multipliers divided by~$\varpi_+^{1/2}$ have norms at most
\[ \|U\|+5\eps_1\|\partial_\Omega F\|+\eps\eps_1\|F\|+C_N\eps\|U\|\le\big(1+5(\eps_1\kappa_+)^{\frac{1}{2}}+3\eps_1\kappa_++C_N\eps\big)\mathcal E(f)\le2\mathcal E(f)\,, \]
and the pairing over the ball is at most~$\eps^{-C'}\|r\|_{L^2(\varpi)}\mathcal E(f)$ by~\eqref{eq:physical-ball}. This proves~\eqref{eq:basic-B}.
\end{proof}

\subsection{Higher derivatives}\label{sec:interior-higher}

\begin{proposition}\label{prop:higher}
Under the hypotheses of Proposition~\ref{prop:linear} let~$0\le\varsigma\le\frac{1}{100}$, let~$f$ be smooth on~$\mathcal T\times\mathbb B$ with~$f=0$ on~$z=z_-$, rapidly decreasing in~$\tau$ on the line, and let~$r=\mathcal P_\varsigma f$. Then~$\mathcal X_n(f)\le\eps^{-C_n'}\mathcal Y_n(r)$. In part~\textup{(ii)} the weight is constant.
\end{proposition}

We differentiate the equation. A derivative in~$z$ which falls on~$\Upsilon_1$ produces a term of the size of the damping, which Proposition~\ref{prop:order-zero} contains. The derivatives~$\partial_\Theta$ and the rotations commute with~$L_b$. If one of them falls on~$\Upsilon_1$, it produces a term of the same size with one more derivative in~$z$ and one less in the other directions. We remove it by a small factor for each derivative of the second kind.

Let~$Z^b$ denote a product of~$|b|$ derivatives from the list~$\partial_{\Theta_1},\partial_{\Theta_2},X_1,X_2,X_3$ in part~(i) and from~$\partial_\Omega,X_1,X_2,X_3$ in part~(ii). In the ball the~$X_j$ are the same rotations, and there they are bounded vector fields because~$\frac{\eps}{J}\sinh\rho\le1$. All~$Z^b$ commute with~$L_b,L_z,\Pi_\varsigma,\Pi_\varsigma^{\HH}$ and with the change of representation. Let~$0\le\chi\le1$ now be a smooth function of~$\kappa$ with~$\chi=1$ for~$-\kappa_+\le\kappa\le0.65\kappa_+$, with~$\chi=0$ for~$\kappa\le-2\kappa_+$ and for~$\kappa\ge0.8\kappa_+$, and with derivatives of order~$j$ in~$z$ at most~$C_j(\frac{\eps}{\kappa_+})^j$. We use the functions
\begin{equation} \label{eq:commuted}
 F_{l,b}=\chi^l\,\partial_z^lZ^bF,\qquad l+|b|\le n\,.
\end{equation}
For~$l=0$ this is the outer representation of~$Z^bf$. For~$l>0$ we extend it by zero to the ball. All~$F_{l,b}$ vanish at~$z_-$. Let~$\mathcal E(F_{l,b})$ be the quantity~\eqref{eq:outer-bulk} for this function and~$\mathcal E_j=\sum_{l+|b|\le j}\mathcal E(F_{l,b})$.

\begin{proof}[Proof of Proposition~\ref{prop:higher}]
\emph{Step 1: Products.} For derivatives~$\partial^\beta$ of the kind which occurs in the norms we have
\begin{equation} \label{eq:products}
 \sum_{|\beta|\le n-1}\|\partial^\beta(Ef)\|+\sum_{|\beta|\le n}\|[\partial^\beta,E]f\|\le\eps^{B_n-C'}\mathcal X_n(f)
\end{equation}
with the weighted norms of~$\mathcal Y_0$. Indeed, all terms are products of a derivative of order~$k\le n$ of a coefficient and a derivative of~$f$ of order at most~$\min(n+2-k,n+1)$, which contains a factor~$\partial_\tau$ or a spatial derivative if its order is~$n+1$. In part~(ii) the coefficients are bounded with these derivatives. In part~(i) we work on unit balls times~$\T^2$, a domain of dimension five, where~$H^3\subset L^\infty$. If~$k\le n-3$, the derivative of the coefficient is bounded by~$\eps^{B_n-C'}$. If~$k\ge n-2$, the derivative of~$f$ has order at most four and is bounded by the local~$H^7$ norm. We sum the squares over a covering of bounded overlap, on whose members the weight is comparable to a constant. The estimates also hold with averages next to~$E$, since these commute with~$\partial_z,Z^b$, and in the ball with the infinitesimal isometries of hyperbolic space, which span all directions.

\emph{Step 2: Recovery of all derivatives.} We claim
\begin{equation} \label{eq:all-directions}
 \mathcal X_n(f)\le\eps^{-C'}\left(\mathcal E_n+\mathcal Y_{n-1}(r)\right)+\eps^{B_n-C'}\mathcal X_n(f)\,.
\end{equation}
For~$-\kappa_+\le\kappa\le0.65\kappa_+$ this follows from the definition of~$\mathcal E_n$ and from~\eqref{eq:from-the-left} for~$l=0$. For~$\kappa\le-\kappa_+$ the coefficients of~$L_z$ are constant in~$z$, and~$\Upsilon_1=E^\sharp=0$. We solve the equation for~$F_{zz}$ and divide by~$\Upsilon_b\ge c\eps^2$. This replaces every derivative~$\partial_z^{l+1}Z^bF$ with~$l\ge1$ by~$\partial_z^{l-1}Z^br^\sharp$ and by terms with fewer derivatives in~$z$, of at most the same total order, until only~$\partial_zZ^bF$ and~$Z^bF$ occur, which~$\mathcal E_n$ controls.

For~$\kappa\ge0.55\kappa_+$ we have~$\Upsilon_1=0$, also in the average. We write the equation in the ball as
\[ \partial_\rho(A_bf_\rho)+2\coth\rho\,f_\rho+\frac{J^2}{\sinh^2\!\rho}\Delta_\omega f=r-(\mathcal P_\varsigma-L_b)f+2\ell v_b\partial_\tau f_\rho+\ell(1-v_b^2)\partial_\tau^2f\,. \]
The left side is an elliptic operator in space. In orthonormal frames its principal part is~$I+(A_b-1)\partial_\rho\otimes\partial_\rho$, with least eigenvalue~$A_b\ge c\eps^2\kappa_+$, and its coefficients are bounded with all derivatives by powers of~$\eps^{-1}$ (Lemma~\ref{lem:radial-bounds}). Interior elliptic estimates on balls of radius~$c\eps^{C'}$, on which the coefficients are nearly constant, therefore hold with polynomial losses. We apply them to~$\partial_\Theta^\beta f$, with~$\partial_\Omega$ alone in part~(ii). For~$|\beta|\le n-1$ the terms~$\partial_\tau\partial_\rho\partial_\Theta^\beta f$ and~$\partial_\tau^2\partial_\Theta^\beta f$ are controlled by~$\mathcal E_n$, and we obtain two spatial derivatives of~$\partial_\Theta^\beta f$. Each further spatial derivative uses one time derivative less, on a slightly smaller domain. After~$n$ steps we reach~$\kappa\ge0.65\kappa_+$ and have all derivatives in~$\mathcal X_n(f)$. By~\eqref{eq:products} the contribution of~$E$ is at most~$\eps^{B_n-C'}\mathcal X_n(f)$. On the overlap of the two representations the norms are comparable up to factors~$\eps^{-C'}$, since~$\frac{dz}{d\rho}=-\frac{2\kappa}{\eps}$, $\frac{J}{\eps\sinh\rho}=\frac{\sqrt{\kappa b_J}}{\eps}$ and~\eqref{eq:outer-coefficients} holds. This proves~\eqref{eq:all-directions}.

\emph{Step 3: The equation for~$F_{l,b}$.} We claim that Proposition~\ref{prop:order-zero} with~$j_0=l$ applies to~$F_{l,b}$, $l+|b|=j\le n$, with a source which is the sum of~$\chi^l\partial_z^lZ^br$ and of the following terms on the outer interval, where all norms are weighted:
\begin{equation} \label{eq:commuted-source}
 C\eps\sum_{|b'|=|b|-1}\mathcal E(F_{l+1,b'})+o(\eps)\,\mathcal E_j+\eps^{-C'}\mathcal E_{j-1}+\eps^{-C'}\mathcal Y_{j-1}(r)+\eps^{B_n-C'}\mathcal X_n(f)\,.
\end{equation}
For~$l=0$ there is in addition a source of size~$\eps^{B_n-C'}\mathcal X_n(f)$ in the ball.

\emph{The operator~$L_z$ without the cutoff.} If one derivative~$\partial_z$ falls on~$\Upsilon_b$, we get~$l(\partial_z\Upsilon_b)\partial_z^{l+1}Z^bF$ with~$\partial_z\Upsilon_b=o(\eps)$. Derivatives of~$b_J$ and~$\frac{Q_b}{\Upsilon_b}$ are~$O(\eps^\infty)$ and multiply at most~$n+1$ derivatives of~$F$. The remaining terms have lower order. For~$l=0$ there is no commutator.

\emph{The waves.} We have~$\chi=1$ near the support of~$\Upsilon_1$. If one~$\partial_z$ falls on~$\Upsilon_1$ in~$\partial_z\Pi_\varsigma\Upsilon_1\Pi_\varsigma F_z$, the term of highest order is~$l\,\Pi_\varsigma(\partial_z\Upsilon_1)\Pi_\varsigma\partial_zF_{l,b}$. This is the term with~$j_0=l$ in~\eqref{eq:order-zero-source}, so it does not belong to the source~\eqref{eq:commuted-source}. If one derivative~$Z$ falls on~$\Upsilon_1$, the term of highest order is~$\Pi_\varsigma(Z\Upsilon_1)\Pi_\varsigma\,\partial_z^{l+2}Z^{b'}F$ with~$|b'|=|b|-1$ and~$|Z\Upsilon_1|\le C\eps$. This is the first term in~\eqref{eq:commuted-source}. If at least two derivatives fall on~$\Upsilon_1$, the order of~$F$ is at most~$j$, and we use~$\eps^{-C'}\mathcal E_{j-1}$.

\emph{The operator~$E$.} By~\eqref{eq:products} the commutator with~$\partial_z^lZ^b$ is at most~$\eps^{B_n-C'}\mathcal X_n(f)$. There remains~$[\chi^l,\Pi_\varsigma\chi_2E^\sharp\Pi_\varsigma]$, applied to~$\partial_z^lZ^bF$, for~$l\ge1$. We commute~$\chi^l$ with the three factors one after the other. In~$[\chi^l,\Pi_\varsigma]\chi_2E^\sharp\Pi_\varsigma$ and in~$\Pi_\varsigma\chi_2E^\sharp[\chi^l,\Pi_\varsigma]$ one derivative of~$E^\sharp$ is moved to the commutator~$[\chi^l,\Pi_\varsigma]$, and in the second operator the other derivative is commuted to~$\partial_z^lZ^bF$. By~\eqref{eq:commute-smooth} only first derivatives of~$\partial_z^lZ^bF$ remain, and we obtain again~$\eps^{B_n-C'}\mathcal X_n(f)$.

\emph{The cutoff in~$L_z$.} For~$l\ge1$ the commutator of~$L_z$ with~$\chi^l$, applied to~$\partial_z^lZ^bF$, is
\begin{equation} \label{eq:theta}
 (\partial_z\chi^l)\left(2\Upsilon_b\partial_z+\sqrt\ell\,\partial_\Omega\right)\partial_z^lZ^bF+\left(\partial_z(\Upsilon_b\partial_z\chi^l)-\eps B_b\partial_z\chi^l\right)\partial_z^lZ^bF\,.
\end{equation}
We have~$|\partial_z\chi^l|\le C\frac{\eps}{\kappa_+}\chi^{l-1}$ and~$|\partial_z^2\chi^l|\le C\frac{\eps^2}{\kappa_+^2}\chi^{l-1}$, because~$(\partial_z\chi)^2\le2\sup|\partial_z^2\chi|\,\chi$. The second term in~\eqref{eq:theta} thus has lower order. Next~$\chi^{l-1}\partial_\Omega\partial_z^lZ^bF$ is, up to lower order, $\partial_zF_{l-1,b''}$ with~$|b''|=|b|+1$, and contributes~$C\frac{\eps}{\kappa_+}\mathcal E_j$. For the term with~$2\Upsilon_b\partial_z$ we use the equation. On the support of~$\partial_z\chi$ we have~$\Upsilon_1=0$, also in the average, so~$\partial_z^{l-1}Z^b$ applied to the equation expresses~$\Upsilon_b\partial_z^{l+1}Z^bF$ by~$\partial_z^{l-1}Z^br^\sharp$, $\partial_\Omega\partial_z^lZ^bF$ and~$\eps^2\Delta_\omega\partial_z^{l-1}Z^bF$, by terms of lower order and by~$\eps^{B_n-C'}\mathcal X_n(f)$. The second function has been estimated. For~$l\ge2$ the third one is the sum of the functions~$\partial_z(\partial_z^{l-2}X_i^2Z^bF)$, which~$\mathcal E_j$ controls. For~$l=1$ it is a sum of~$X_i(X_iZ^bF)$, which~$\eps_1^{-1/2}\mathcal E_j$ controls by~\eqref{eq:outer-bulk}. Together~\eqref{eq:theta} contributes at most
\[ \frac{C\eps}{\kappa_+\sqrt{\eps_1}}\,\mathcal E_j+\eps^{-C'}\mathcal E_{j-1}+\eps^{-C'}\mathcal Y_{j-1}(r)+\eps^{B_n-C'}\mathcal X_n(f),\qquad \kappa_+\sqrt{\eps_1}=\eps^{-\frac{1}{128}}\to\infty\,. \]
This proves~\eqref{eq:commuted-source}.

\emph{Step 4: Summation.} Let~$0<\iota\le1$. By~\eqref{eq:basic-B} and~\eqref{eq:commuted-source} we have for~$l+|b|=j$
\[ \iota^{|b|}\mathcal E(F_{l,b})\le C\iota\sum_{|b'|=|b|-1}\iota^{|b'|}\mathcal E(F_{l+1,b'})+o(1)\,\mathcal E_j+\eps^{-C'}\left(\mathcal E_{j-1}+\mathcal Y_j(r)\right)+\eps^{B_n-C'}\mathcal X_n(f)\,. \]
We sum over~$l+|b|=j$, first choose~$\iota$ small in terms of~$C$ and then~$\eps$ small in terms of~$\iota$. The first two terms on the right are absorbed, up to~$\eps^{-C'}\mathcal E_{j-1}$. Induction on~$j$, which starts with Proposition~\ref{prop:order-zero}, gives~$\mathcal E_n\le\eps^{-C'}\mathcal Y_n(r)+\eps^{B_n-C'}\mathcal X_n(f)$. We insert this into~\eqref{eq:all-directions} and take~$B_n$ larger than the exponent~$C'$ which results. The exponents depend only on~$n$. The directions of the waves and~$N$ influence only the constants~$C$ and the bound for~$\eps$.
\end{proof}

\subsection{Existence}\label{sec:interior-existence}

\begin{proof}[Proof of Proposition~\ref{prop:linear}]
We fix~$\eps$ and invert first~$L_b$, by separation of the time variable, then~$\mathcal P_\varsigma$ for~$\varsigma>0$, by continuation from~$L_b$, and let~$\varsigma\to0$. Spaces and norms are those of part~(i) or~(ii). On~$\mathcal T\times\mathbb B$ all weights are bounded above and below by positive numbers which depend on~$\eps$, so the spaces with finite norms do not depend on the weight. We use that~$t\Upsilon_1$ and~$tE$ satisfy the hypotheses with the same constants for all~$0\le t\le1$.

\emph{Step 1: The radial operator.} Let~$\Upsilon_1=E=0$. We claim that~$L_b$ with the condition~$f=0$ on~$z=z_-$ has a bounded inverse from~$\{\mathcal Y_j<\infty\}$ to~$\{\mathcal X_j<\infty\}$ for~$0\le j\le n$, and that the inverse of a smooth function (rapidly decreasing in~$\tau$ on the line) is of the same kind if its frequencies in time are bounded. On functions~$e^{i\mu \tau}f(y)$ with a real number~$\mu$ the operator~$L_b$ is a differential operator~$L_b(\mu)$ in~$y\in\mathbb B$. It is elliptic with smooth coefficients, because~$\Upsilon_b,b_J,A_b$ and the factor in~\eqref{eq:transition} are positive and the principal part is smooth at the axis. If~$\mu=\frac{k\cdot\Omega}{\eps}$ with~$k\in\mathbb Z^2$, Proposition~\ref{prop:joined} on the torus, applied to the real and the imaginary part of~$e^{ik\cdot\Theta}f(y)$, gives
\[ \|f\|_{H^1(\mathbb B)}\le C_\eps\,\|L_b(\mu)f\|_{L^2(\mathbb B)}\qquad\text{for smooth }f\text{ with }f=0\text{ on }\partial\mathbb B\,. \]
Since~$\Omega$ is a multiple of~$(1,\sqrt2)$, these~$\mu$ are dense in~$\R$, and by continuity the inequality holds for all real~$\mu$. The principal part of~$L_b(\mu)$ is real and elliptic, so the Dirichlet problem for~$L_b(\mu)-C$ is coercive in~$H^1_0(\mathbb B)$ for a large constant~$C$. By the last inequality and elliptic regularity the problem for~$L_b(\mu)$ has no kernel. By the Fredholm alternative it has a unique solution for every right side, which is smooth if the right side is smooth. The solution depends smoothly on~$\mu$.

On the torus let~$r$ be a finite sum of functions~$e^{ik\cdot\Theta}r_k(y)$ with smooth~$r_k$, and on the line let~$r=\int e^{i\mu \tau}\widehat r(\mu,y)\,d\mu$ with~$\widehat r$ smooth on~$\R\times\mathbb B$ and of compact support in~$\mu$. Such~$r$ are dense in all spaces~$\{\mathcal Y_j<\infty\}$. Solving at each frequency we obtain a smooth solution~$f$, rapidly decreasing in~$\tau$ on the line. Proposition~\ref{prop:joined} bounds~$\mathcal X_0(f)$ by~$\mathcal Y_0(r)$, and for~$\Upsilon_1=E=0$ the proof of Proposition~\ref{prop:higher} bounds~$\mathcal X_j(f)$ by~$\mathcal Y_j(r)$ for all~$1\le j\le n$. The inverse extends by continuity to~$\{\mathcal Y_j<\infty\}$. It is the only inverse. Indeed, if~$\mathcal X_0(f)<\infty$, $L_bf=0$ and~$f=0$ on~$z=z_-$, then for almost every frequency the Fourier transform of~$f$ in time is a weak solution in~$H^1_0(\mathbb B)$ of the homogeneous problem and hence zero.

\emph{Step 2: Positive~$\varsigma$.} Fix~$0<\varsigma\le\frac{1}{100}$ and~$j\in\{0,n\}$. Since~$\Upsilon_1$ and~$E$ differentiate only in the directions in which we average, both of their derivatives can be put on the averages. Hence~$R_\varsigma=\mathcal P_\varsigma-L_b$ is bounded from~$\{\mathcal X_j<\infty\}$ to~$\{\mathcal Y_j<\infty\}$, for~$j=n$ as in Step~1 of the proof of Proposition~\ref{prop:higher}, with a norm which depends on~$\varsigma$. With~$f=L_b^{-1}\tilde r$ the equation~$\mathcal P_\varsigma f=r$ becomes~$(1+R_\varsigma L_b^{-1})\tilde r=r$ on the space~$\{\mathcal Y_j<\infty\}$. If~$\tilde r$ is one of the sources of Step~1, then~$L_b^{-1}\tilde r$ is smooth and on the line rapidly decreasing in~$\tau$, and Propositions~\ref{prop:order-zero} and~\ref{prop:higher} for~$t\Upsilon_1,tE$ give
\begin{equation} \label{eq:uniform-in-t}
 \mathcal X_j(L_b^{-1}\tilde r)\le\eps^{-C_n'}\,\mathcal Y_j\big((1+tR_\varsigma L_b^{-1})\tilde r\big),\qquad 0\le t\le1\,.
\end{equation}
By density this holds for all~$\tilde r$ with~$\mathcal Y_j(\tilde r)<\infty$. Since~$\tilde r=(1+tR_\varsigma L_b^{-1})\tilde r-tR_\varsigma L_b^{-1}\tilde r$, it follows that~$\mathcal Y_j(\tilde r)\le C_{\eps,\varsigma}\,\mathcal Y_j((1+tR_\varsigma L_b^{-1})\tilde r)$ with a constant independent of~$t$. Hence if~$1+tR_\varsigma L_b^{-1}$ is invertible for some~$t$, then by the Neumann series it is invertible for all~$t'\in[0,1]$ with~$|t'-t|$ less than a number which does not depend on~$t$. Starting with~$t=0$ we reach~$t=1$ in finitely many steps. The solutions for~$j=n$ and~$j=0$ agree, since the operator for~$j=0$ is injective.

\emph{Step 3: The limit~$\varsigma\to0$.} Let~$\mathcal Y_n(r)<\infty$ and let~$f^\varsigma$ be the solution of~$\mathcal P_\varsigma f^\varsigma=r$ for~$0<\varsigma\le\frac{1}{100}$, with the outer representation~$F^\varsigma$. By~\eqref{eq:uniform-in-t} at~$t=1$, for each weight, $\mathcal X_j(f^\varsigma)\le\eps^{-C_n'}\mathcal Y_j(r)$ for~$j=0,n$. A subsequence converges weakly to a function~$f$ with~$f=0$ on~$z=z_-$, and~$f$ satisfies the same bounds. For every test function~$\phi$, that is, a smooth function with compact support in the interior of~$\mathcal T\times\mathbb B$, we have
\[ \big(\Pi_\varsigma\partial_z\Upsilon_1\partial_z\Pi_\varsigma F^\varsigma,\phi\big)=\big(F^\varsigma,\Pi_\varsigma\partial_z\Upsilon_1\partial_z\Pi_\varsigma\phi\big)\longrightarrow\big(F,\partial_z\Upsilon_1\partial_z\phi\big)\,, \]
because~$\Pi_\varsigma\partial_z\Upsilon_1\partial_z\Pi_\varsigma\phi$ converges in~$L^2$. The same argument applies to~$E$, whose coefficients have bounded derivatives of order two. Hence~$\mathcal Pf=r$, and this proves the existence and~\eqref{eq:linear-bound}.

\emph{Step 4: Uniqueness and conclusion.} Let~$\mathcal X_n(f)<\infty$ and~$f=0$ on~$z=z_-$. Then~$\mathcal Y_{n-1}(L_bf)<\infty$, and we approximate~$L_bf$ in this norm by functions~$r_k$ as in Step~1. The functions~$L_b^{-1}r_k$ are smooth and converge to~$f$ in the norm~$\mathcal X_{n-1}$, so~$\mathcal PL_b^{-1}r_k\to\mathcal Pf$ in the norm~$\mathcal Y_0$. Proposition~\ref{prop:order-zero} with~$\varsigma=j_0=0$ therefore gives~$\mathcal X_0(f)\le\eps^{-C'}\mathcal Y_0(\mathcal Pf)$. This proves uniqueness, and hence the solution depends linearly on~$r$.

In part~(ii) the norm~$\mathcal X_j(f)$ is at fixed~$\eps$ equivalent to the~$H^{j+1}(\R\times\mathbb B)$ norm of~$f$, and~$\mathcal Y_j(r)$ to the~$H^j(\R\times\mathbb B)$ norm of~$r$, since~$H_b$ is smooth. This gives~\eqref{eq:directional}.
\end{proof}
\section{The exact phase and the approximate wave}\label{sec:phase-wave}

This section proves Theorems~\ref{prop:phase-geometry} and~\ref{prop:line} and Proposition~\ref{prop:approx-wave}. Sections~\ref{sec:waves} and~\ref{sec:transition} give approximate solutions of the phase equation, and Section~\ref{sec:interior} inverts its linearization from the axis to the beginning of the transition layer. There a contraction yields the exact phase (Section~\ref{sec:seed}). From this point on the phase equation is an evolution equation in a variable~$s$ which increases outward. One energy estimate (Section~\ref{sec:continuation}) bounds the difference between the exact and an approximate solution in the layer, on the charts and between the packets (Section~\ref{sec:references}), and Theorem~\ref{prop:phase-geometry} follows (Section~\ref{sec:signs}). The same two steps for linear equations give Theorem~\ref{prop:line} (Section~\ref{sec:acoustic}). The construction of the approximate wave in Section~\ref{sec:trial} uses only~(P1) and Theorem~\ref{prop:line}(i) and can be read independently of the rest. The proofs of Lemma~\ref{lem:interior-operators} and Proposition~\ref{prop:comparison} can be skipped on a first reading.

Constants depend on rows~$1$ to~$5$ of Table~\ref{tab:constants} and on orders of differentiation, but not on the accuracies in row~$6$, on~$\eps$ or on~$\delta$, unless we say so. The bound~$\delta_*$ is chosen after~$\eps$. Terms with a factor~$\delta$ are therefore as small as we like, and we treat all~$0\le\delta\le\delta_*$ at once. A bound is polynomial if it has the form~$C\eps^{-C}$, and~$\alpha$ is smaller than every power of~$\eps$.

\subsection{The exact phase inside the cone}\label{sec:seed}

Let~$G^{\rm app}$ be the approximation of Corollary~\ref{cor:interior-approximation} and put~$R^{\rm app}=2G^{\rm app}_\kappa$, $g^{\rm app}=\rho+\alpha G^{\rm app}$. We have~$g^{\rm app}=g_b$ for~$\kappa\ge\frac{\kappa_+}{2}$. Near the surface~$\kappa=B(s)$ of~\eqref{eq:graphs} with~$\hat s=\hat s_1=-M_1\log\frac{1}{\eps}$ the function~$G^{\rm app}$ is the approximation~$G^{\rm lay}$ in the transition layer. Let~$\mathcal U_1$ be the set of all~$(\Theta,y)$ inside the surface~$\kappa=B(s)$ with~$\hat s=\hat s_1+\frac{1}{4}$.

\begin{proposition}\label{prop:seed}
Let~$n\ge3$, and let~$N$ be sufficiently large depending on~$n$ and~$\Lambda$. We can choose~$M_1$ such that the following holds for every~$K$, provided that the accuracy of~$G^{\rm app}$ is sufficiently high, $\eps$ is sufficiently small and then~$\delta_*>0$ is sufficiently small. For~$0\le\delta\le\delta_*$ there is a real solution~$\psi_\delta$ of~$\mathcal B_\delta(\psi_\delta)=0$ on~$\mathcal U_1$ with~$\hat t_\tau,W>0$ such that
\[ g_\delta-g^{\rm app}=O(\alpha\eps^K)\ \text{ for }\kappa\ge\kappa_+,\qquad G_\delta-G^{\rm app}=O(\eps^K)\ \text{ for }\kappa\le\kappa_+ \]
with all derivatives of order at most~$n$ in~$\tau$, $\Theta$ and space. The spatial derivatives refer to the hyperbolic metric for~$\kappa\ge\kappa_+$, and to~$\kappa$ and the metric of~$S_J$ for~$\kappa\le\kappa_+$. Moreover~$\psi_\delta\to\psi_0$ in~$C^n(\mathcal U_1)$ as~$\delta\to0$.
\end{proposition}

As in Lemma~\ref{lem:interior-form} let~$\mathfrak F_\delta(g)=\frac{W}{\hat t_\tau}\mathcal B_\delta$ be the right side of~\eqref{eq:inverse}. We seek~$g_\delta=g^{\rm app}+\alpha\eps f$, that is,
\[ G_\delta=G^{\rm app}+\eps f,\qquad R_\delta=R^{\rm app}+2f_z,\qquad z=\frac{\kappa-1}{\eps}\,. \]
An iteration with the nonlinear remainder as a source would need two derivatives of~$f$ in every step, while the inverse of Section~\ref{sec:interior} controls only one. We therefore put the iterate into the coefficients. Write~$\partial f=(f_\tau,\nabla f)$ and~$\partial^2f=(f_{\tau \tau},\nabla f_\tau,\nabla^2f)$ with the hyperbolic Hessian~$\nabla^2$. By~\eqref{eq:inverse}
\[ \mathfrak F_\delta(g)=\Delta g-\frac{2\alpha}{W}\nabla^2g(\nabla g,\nabla g)-\frac{2\ell}{\hat t_\tau}\nabla g\cdot\nabla g_\tau-\frac{\ell W}{\hat t_\tau^2}g_{\tau \tau}+\frac{\ell\delta W}{\hat t_\tau}-2(1-\alpha)\,. \]
This is a function~$\mathfrak F_\delta(\partial g,\partial^2g)$ which is affine in~$\partial^2g$. Let~$\partial_1\mathfrak F_\delta$ and~$\partial_2\mathfrak F_\delta$ be its derivatives in the two arguments. The second one depends only on~$\partial g$. For a given function~$\tilde f$ let~$g^t=g^{\rm app}+t\alpha\eps\tilde f$ and
\begin{equation} \label{eq:iteration}
 \mathfrak L[\tilde f]f=\partial_2\mathfrak F_\delta(\partial g^1)[\partial^2f]+\int_0^1\partial_1\mathfrak F_\delta(\partial g^t,\partial^2g^{\rm app})[\partial f]\,dt\,.
\end{equation}
The coefficients depend only on the first derivatives of~$\tilde f$. By the fundamental theorem of calculus
\[ \mathfrak L[f]f=\frac{1}{\alpha\eps}\Big(\mathfrak F_\delta(g^{\rm app}+\alpha\eps f)-\mathfrak F_\delta(g^{\rm app})\Big)\,. \]
Hence~$f$ gives an exact solution if~$\mathfrak L[f]f=-\frac{1}{\alpha\eps}\mathfrak F_\delta(g^{\rm app})$. We also need the linearization~$\mathfrak L'[\tilde f]=\mathfrak F_\delta'(g^1)$. The next lemma covers both. In it~$\Upsilon_1$ and~$E$ are formed as in Lemma~\ref{lem:interior-form} with~$\Upsilon_0=\frac{1}{R_b}-\frac{1}{R^{\rm app}}$.

\begin{lemma}\label{lem:interior-operators}
Let~$n\ge32$, let~$N$ be sufficiently large depending on~$n$ and~$\Lambda$, and let~$M_1$ be sufficiently large. Then~$\Upsilon_1$ satisfies~\eqref{eq:slow-wave} and~\eqref{eq:P-one} for the order~$n$. There is~$C'$, depending only on~$n$ and on rows~$1$ to~$5$, such that the following holds for~$K>C'$, small~$\eps$ and then small~$\delta$. Suppose that the uniformly local~$H^n$ norms of~$\tilde f$ and~$\partial\tilde f$ are at most~$\eps^K$. Then the coefficients of the operator~$E$ for~$\mathfrak L[\tilde f]$ have uniformly local~$H^n$ norms at most~$\eps^{K-C'}$. The same holds for~$\mathfrak L'[\tilde f]$ if also the norm of~$\partial^2\tilde f$ is at most~$\eps^K$. The coefficients of~$\mathfrak L[\tilde f_1]-\mathfrak L[\tilde f_2]$ are at most~$\eps^{-C'}|\partial(\tilde f_1-\tilde f_2)|$ at every point.
\end{lemma}
\begin{proof}
The terms with~$\delta$ are smooth functions of~$\partial\tilde f$ whose bounds depend on~$\eps$. They satisfy the claims for small~$\delta$, and we take~$\delta=0$. For~$\tilde f=0$ both operators are the linearization at~$g^{\rm app}$.

\emph{The region~$\kappa\ge\frac{\kappa_+}{2}$.} Here~$g^{\rm app}=g_b$ and~$\mathfrak L[0]=L_b$, see~\eqref{eq:Lb}. The only danger is the factor~$\frac{1}{W}$, since~$W_b$ can be as small as~$\alpha$. By Lemma~\ref{lem:center} we have~$\alpha<1-v_b\le W_b$, and~$W^t=1-|\nabla g^t|^2$ satisfies
\[ \frac{W^t}{W_b}=1-\frac{\alpha}{W_b}\left(2t\eps\nabla g_b\cdot\nabla\tilde f+t^2\alpha\eps^2|\nabla\tilde f|^2\right)=1+O(\eps|\partial\tilde f|)\,. \]
Thus~$\frac{\alpha}{W^t}$ is bounded and differs from~$\frac{\alpha}{W_b}$ by~$O(\eps|\partial\tilde f|)$. The derivative~$\partial_1\mathfrak F_0(\partial g^t,\partial^2g_b)[\partial f]$ contains the square of~$\frac{1}{W^t}$ in the term~$-4\alpha(W^t)^{-2}(\nabla g^t\cdot\nabla f)\nabla^2g_b(\nabla g^t,\nabla g^t)$, where
\[ \nabla^2g_b(\nabla g^t,\nabla g^t)=v_b'\big(v_b+t\alpha\eps\,\partial_\rho\tilde f\big)^2+v_b\coth\rho\;t^2\alpha^2\eps^2\big(|\nabla\tilde f|^2-(\partial_\rho\tilde f)^2\big)\,. \]
Since~$v_b'\le2(1-v_b)\le2W_b$, the quotient of this expression by~$W^t$ is bounded and differs from its value at~$t=0$ by~$O(\eps|\partial\tilde f|)$. The other terms contain at most one factor~$\frac{\alpha}{W^t}$. In~$\mathfrak L'[\tilde f]$ the additional Hessian~$\alpha\eps\nabla^2\tilde f$ is multiplied at most by~$\frac{\alpha}{(W^t)^2}$ and contributes~$O(\eps|\partial^2\tilde f|)$. The derivatives of~$\frac{\alpha}{W_b}$ and~$\frac{v_b'}{W_b}$ have polynomial bounds by Lemma~\ref{lem:radial-bounds}, and near the axis~$W_b\ge c$ and all functions are smooth in Cartesian coordinates. By the product rule the coefficients of~$\mathfrak L[\tilde f]-L_b$ and~$\mathfrak L'[\tilde f]-L_b$ are at most~$\eps^{K-C'}$, and the same formulas give the last assertion.

\emph{The region~$\kappa_-\le\kappa\le2\kappa_+$.} Here we use~$G$ and~$R$. By~\eqref{eq:scaled} the coefficients of~$\frac{1}{2\alpha\kappa}\mathfrak F_0$ are polynomially bounded smooth functions of~$\kappa,\alpha,R,\nabla_\omega G,G_\tau$, since~$\hat W\ge\frac{c}{\kappa}$ and~$\hat t_\tau\ge\frac{1}{2}$ along the segment~$g^t$. The two terms of~\eqref{eq:iteration} also have such coefficients. Indeed, the factor~$\frac{\alpha}{W^2}=\frac{1}{\alpha\kappa^2\hat W^2}$ occurs only with~$\nabla^2g^{\rm app}(\nabla g^t,\nabla g^t)$. This is~$O(\alpha\eps^{-C})$, since the Hessian of~$\rho$ is tangential and the tangential part of~$\nabla g^t$ is~$O(\alpha\eps^{-C})$. The passage from~$g^{\rm app}$ to~$g^t$ changes the coefficients by~$O(\eps^{K-C'})$, and this again includes the last assertion.

It remains to identify~$\mathfrak L[0]$. In the normalization~\eqref{eq:transition} of Section~\ref{sec:interior} we consider~$\frac{\eps^2d_b}{4\kappa}\mathfrak L[0]f$. This is~$\eps d_b$ times the linearization of~\eqref{eq:scaled} at~$G^{\rm app}$ for the variation~$\frac{\eps}{2}f$ of~$G$, which changes~$R$ by~$f_z$. By~\eqref{eq:model} it is, up to an operator with coefficients~$O(\alpha\eps^{-C})$,
\[ \partial_\Omega f_z+\Big(\kappa-\frac{1}{R^{\rm app}}\Big)f_{zz}+\frac{R^{\rm app}_z}{(R^{\rm app})^2}f_z+\frac{\eps^2}{4}\Delta_\omega f=\partial_\Omega f_z+\partial_z\Big(\Big(\kappa-\frac{1}{R^{\rm app}}\Big)f_z\Big)-\eps f_z+\frac{\eps^2}{4}\Delta_\omega f\,, \]
because~$\kappa_z=\eps$. By~\eqref{eq:outer-L} and~\eqref{eq:outer-coefficients} this is~$L_z+\partial_z(\Upsilon_0\partial_z)$ up to an operator of the same small size. Indeed, $\kappa-\frac{1}{R_b}$ and~$\Upsilon_b$ differ by~$O(\alpha\eps^{-C})$, and the change of the unknown in~\eqref{eq:transition} alters the coefficients by the same amount. Hence~$E$ has the asserted size. The cutoff in Lemma~\ref{lem:interior-form} multiplies this difference from outside and is not differentiated.

\emph{The large coefficient.} We have~$\Upsilon_0=\frac{R^{\rm app}-R_b}{R_bR^{\rm app}}$, where~$R_b,R^{\rm app}\asymp\frac{1}{\kappa}$ and~$R_b^{-1}=\kappa(1+O(L\kappa))$. Let~$\chi_+$ and~$\chi_{\rm c}$ be the cutoffs in Proposition~\ref{prop:incident}. By~\eqref{eq:inner-leading}, by~\eqref{eq:inward-bounds} for~$\kappa\ge\frac{\kappa_+}{4}$ and by~\eqref{eq:interior-approximation} with~$l=2$, for which~$M_1$ is large in terms of~$n$ and~$\sup\Gamma$ but not of the accuracy, we have~$R^{\rm app}-R_b=\eps\chi_+q^{\rm in}+O(\eps^2)$. Therefore
\[ \Upsilon_0=\eps\chi_+\kappa^2q^{\rm in}+O\big(\eps^2\kappa_+^2+\eps^2\kappa_+^3+\eps L\kappa_+^3\big)=\eps\sum_i\chi_+\chi_{\rm c}\kappa^2q_i^{\rm in}+o(\eps)\,. \]
All this holds with derivatives in~$z,\Theta$ and~$\frac{\omega}{\eps}$, since the fast phases are~$\mathbf m_i\cdot\Theta+\frac{\eta_i\cdot\omega}{\eps}-\lambda_iz$ up to constants. This is~\eqref{eq:P-one} with~$p_i=\chi\chi_+\chi_{\rm c}\kappa^2q_i^{\rm in}$. Derivatives of the amplitudes in~$z$ and~$\frac{\omega}{\eps}$ gain a factor~$\eps$, or~$\eps^{\frac{7}{8}}$ if they fall on~$\chi$. The Fourier coefficients in the phase decrease rapidly by smoothness, and~\eqref{eq:damping} absorbs the powers of~$\kappa$. Finally~$W_i=-\lambda_i\partial_\vartheta p_i$, and~\eqref{eq:damping} and~$\lambda_i\le C\Lambda^2$ hold with absolute constants. Hence
\[ |W_i|\le C\lambda_i\frac{\kappa^2}{\Lambda^2N}e^{-c\Lambda^2\max(\kappa-1,0)}\le\frac{C_W}{N}\,, \]
since~$\kappa^2e^{-c\Lambda^2(\kappa-1)}\le1$ for~$\kappa\ge1$ and large~$\Lambda$. The constant~$C_W$ is absolute, so~$N$ can be chosen in terms of it. This proves~\eqref{eq:slow-wave}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:seed}]
We solve~$\mathfrak L[f]f=r$ with~$r=-\frac{1}{\alpha\eps}\mathfrak F_\delta(g^{\rm app})$ by iterating the linear problem of Section~\ref{sec:interior}. Let~$n_1=n+40$, and choose~$N$ and~$M_1$ so that Lemma~\ref{lem:interior-operators} and Proposition~\ref{prop:linear}(i) apply for the orders~$n_1$ and~$n_1-1$. Denote by~$\mathcal X_j^*,\mathcal Y_j^*$ the suprema of the norms~$\mathcal X_j,\mathcal Y_j$ over all weights~$\varpi\ne1$ of Lemma~\ref{lem:weights}. They bound the uniformly local norms with a polynomial loss. The weight one is excluded since the area of~$S_J$ is exponentially large.

\emph{The source.} Let~$\chi_{\rm s}$ be a smooth cutoff which is one for~$\hat s\le\hat s_1+\frac{1}{2}$ and vanishes for~$\hat s\ge\hat s_1+1$. For~$\delta=0$ the function~$r$ is~$-\frac{2\kappa}{\eps}$ times the expression~\eqref{eq:scaled}, so the factor~$\frac{1}{\alpha}$ does no harm. By Corollary~\ref{cor:interior-approximation} it is as small as we like on the support of~$\chi_{\rm s}$, and it vanishes for~$\kappa\ge\frac{\kappa_+}{2}$. For~$\delta>0$ there is an additional term of size~$C_\eps\delta$. The integral of~$\varpi$ is polynomial by Lemma~\ref{lem:weights}. Hence~$\mathcal Y_{n_1}^*(\chi_{\rm s}r)$ is at most any prescribed power of~$\eps$ if the accuracy is high, $\eps$ is small and then~$\delta_*$ is small.

\emph{The contraction.} For~$\mathcal X_{n_1}^*(\tilde f)\le\eps^K$ let~$\mathcal P[\tilde f]$ be the operator~\eqref{eq:joint-operator} which belongs to~$\mathfrak L[\tilde f]$, and let~$f$ be the solution of~$\mathcal P[\tilde f]f=\chi_{\rm s}r$ in Proposition~\ref{prop:linear}(i). For large~$K$ the operator~$E$ is admissible in this proposition by Lemma~\ref{lem:interior-operators}. If the source is then sufficiently small in terms of~$K$, \eqref{eq:linear-bound} gives~$\mathcal X_{n_1}^*(f)\le\eps^K$. Let~$f_1,f_2$ be the solutions which belong to~$\tilde f_1,\tilde f_2$. Then
\[ \mathcal P[\tilde f_1](f_1-f_2)=-\big(\mathcal P[\tilde f_1]-\mathcal P[\tilde f_2]\big)f_2\,. \]
By local Sobolev embedding the derivatives of~$f_2$ of order at most two are at most~$\eps^{K-C}$. With the last assertion of Lemma~\ref{lem:interior-operators} the right side has~$\mathcal Y_0^*$ norm at most~$\eps^{K-C}\mathcal X_0^*(\tilde f_1-\tilde f_2)$. It belongs to~$H^{n_1-1}$, so~\eqref{eq:linear-bound} for the orders~$0$ and~$n_1-1$ yields
\begin{equation} \label{eq:contraction}
 \mathcal X_0^*(f_1-f_2)\le\eps^{K-C}\mathcal X_0^*(\tilde f_1-\tilde f_2)\le\frac{1}{2}\mathcal X_0^*(\tilde f_1-\tilde f_2)
\end{equation}
for large~$K$. For fixed~$\eps$ all weights are bounded above and below. By weak compactness and lower semicontinuity the set of all~$f$ with~$\mathcal X_{n_1}^*(f)\le\eps^K$ and~$f=0$ at~$z_-$ is therefore complete in the norm~$\mathcal X_0^*$. Hence the map~$\tilde f\mapsto f$ has a fixed point~$f_\delta$. By Lemma~\ref{lem:interior-form}(i) it solves~$\mathfrak L[f_\delta]f_\delta=r$ on~$\mathcal U_1$, so~$g_\delta=g^{\rm app}+\alpha\eps f_\delta$ is a solution.

\emph{The bounds and the limit~$\delta\to0$.} Sobolev embedding in dimension five bounds the derivatives of~$f_\delta$ of order at most~$n$ by~$\eps^{K-C}$, also with~$\partial_\tau=\eps^{-1}\partial_\Omega$. Since~$K$ is arbitrary, this proves the two estimates. By the proof of Lemma~\ref{lem:interior-operators}, $W\ge\frac{1}{2}W_b$ for~$\kappa\ge\kappa_+$, $\hat W\ge\frac{c}{\kappa}$ below, and~$\hat t_\tau=1+O(\eps)$. Now subtract the equations for~$f_\delta$ and~$f_0$, whose coefficients and sources differ in addition by~$C_\eps\delta$. As in~\eqref{eq:contraction} we find~$\mathcal X_0^*(f_\delta-f_0)\le C_\eps\delta$. Interpolation with the bound in~$\mathcal X_{n_1}^*$ gives convergence in~$C^n$.
\end{proof}

\subsection{A comparison estimate}\label{sec:continuation}

We continue~$\psi_\delta$ outward from~$\hat s=\hat s_1$ along the surfaces~$\kappa=B(s)$ of~\eqref{eq:graphs}, with~$s$ as the evolution variable. Put~$s_1=\eps^2\hat s_1<0$ and recall~$s_0=\eps^2R_0$. The phase equation contains the term~$G_{\tau \tau}$ with a coefficient close to~$-\alpha R$. It is tiny, but its sign is the wrong one for an energy. We therefore add a small multiple of~$G_\tau$ to the unknown~$R$. The large derivative~$\partial_\tau$ in the equation for~$R$ then produces a positive multiple of~$|G_\tau|^2$ in the energy.

\subsubsection*{A symmetric system}
All derivatives~$\partial_\tau,\nabla_\omega,\partial_\Theta$ are now taken at fixed~$s$, and~$R=-\frac{2}{d_B}\partial_sG$ with~$d_B=-\partial_sB$. Let~$X_0=\eps\partial_\tau$, and let~$X_1,X_2,X_3$ be the rotation fields~\eqref{eq:rotation-frame} for the sphere of radius~$\frac{J}{\eps}$. Then~$\sum_{i\ge1}|X_if|^2=\eps^2|\nabla_\omega f|^2$ and~$\sum_{i\ge1}X_i^2=\eps^2\Delta_\omega$. The field~$X_0$ commutes with the others, and~$[X_i,X_j]=\pm\frac{\eps}{J}X_k$ for~$i,j,k$ different in~$\{1,2,3\}$. Let~$G$ be a solution of~$\mathcal B_\delta=0$ and~$G^{\rm ref}$ any other function with~$R^{\rm ref}=-\frac{2}{d_B}\partial_sG^{\rm ref}>0$. As in Section~\ref{sec:seed} we put
\[ U=R-R^{\rm ref},\qquad f=\frac{1}{\eps}(G-G^{\rm ref}),\qquad b_1=\frac{d_B}{2\eps},\qquad\text{so that}\quad\partial_sf=-b_1U\,. \]

We multiply~\eqref{eq:scaled} by~$d_B$ and subtract its value for~$G^{\rm ref}$. The leading part of this difference is given by Lemma~\ref{lem:difference}. In the remaining terms, which have the factor~$\alpha$, the derivative~$X_i$ at fixed~$\kappa$ is~$X_i+\frac{X_iB}{d_B}\partial_s$ and~$\partial_\kappa=-\frac{1}{d_B}\partial_s$. Together with~$\partial_sf=-b_1U$ this expresses all second derivatives of~$f$ by~$\partial_sU,X_iU,X_iX_jf$ and terms of first order. Hence
\begin{equation} \label{eq:finite-graph}
 \mathcal A\,\partial_sU+\sum_{i=0}^3Y_iX_iU+b_1\sum_{i,j=0}^3\mathcal M^0_{ij}X_iX_jf+cU+\sum_{i=0}^3c_iX_if=F,\qquad\mathcal M^0_{ij}=\mathcal M^0_{ji}\,,
\end{equation}
where~$-F$ is~$d_B$ times the expression~\eqref{eq:scaled} for~$G^{\rm ref}$, including its term with~$\delta$. Up to errors~$O(\alpha\eps^{-C})$, and~$O(\delta\eps^{-C})$ in~$c$ and~$c_i$, the coefficients are~$\mathcal A=\mathcal A(R)$ from~\eqref{eq:time-coefficient} and
\begin{equation} \label{eq:finite-coefficients}
\begin{aligned}
 Y_0&=\frac{d_B}{\eps}=2b_1,\quad Y_i=-\frac{d_B}{2\eps^2}X_iB\ (i\ge1),\quad(\mathcal M^0_{ij})=\operatorname{diag}(0,1,1,1),\\
 c&=d_B\left(-\frac{1}{4}\Delta_\omega B+\frac{R^{\rm ref}_\kappa}{R^{\rm ref}R}\right),\quad c_i=0\,.
\end{aligned}
\end{equation}
The errors are smooth functions of~$U,X_if$ with polynomially bounded derivatives in all variables, as long as~$R,\hat W,\hat t_\tau$ are bounded below. The functions~$\mathcal A,Y_i,\mathcal M^0_{ij}$ depend on~$B$ and on the first derivatives of~$G$, but not on~$G^{\rm ref}$. The function~$f$ itself does not occur.

Let~$\mathsf w_0=\eps^2$, $\mathsf w_1=\mathsf w_2=\mathsf w_3=1$ and
\begin{equation} \label{eq:modified}
 \varphi=U-\eps^4X_0f,\qquad e_i=\mathsf w_iX_if\quad(0\le i\le3),\qquad e=(e_0,\dots,e_3)\,.
\end{equation}
We insert~$U=\varphi+\eps^2e_0$ into~\eqref{eq:finite-graph} and apply~$\mathsf w_iX_i$ to~$\partial_sf=-b_1U$. This gives the system
\begin{equation} \label{eq:finite-system}
\begin{aligned}
 \mathcal A\,(\partial_s-\eps^4b_1X_0)\varphi+\sum_{i=0}^3Y_iX_i\varphi+b_1\sum_{i,j=0}^3\mathsf w_i\mathcal M_{ij}X_ie_j&=F-(c-\eps^4\mathcal AX_0b_1)U-\sum_{i=0}^3c_iX_if,\\
 (\partial_s+\eps^4b_1X_0)e_i+b_1\mathsf w_iX_i\varphi&=-\mathsf w_i(X_ib_1)U
\end{aligned}
\end{equation}
with~$U=\varphi+\eps^2e_0$ and~$X_if=\mathsf w_i^{-1}e_i$ on the right side and with the symmetric matrix
\[ \mathcal M_{ij}=\frac{1}{\mathsf w_i\mathsf w_j}\left(\mathcal M^0_{ij}+\frac{\eps^4}{2b_1}(Y_i\delta_{j0}+Y_j\delta_{i0})-\eps^8\mathcal A\delta_{i0}\delta_{j0}\right)\,. \]
Now~$e_0$ has a positive coefficient, because~$Y_0=2b_1$. Up to~$O(\alpha\eps^{-C})$,
\begin{equation} \label{eq:positive-matrix}
 \mathcal M_{00}=2-\eps^4\mathcal A,\qquad\mathcal M_{0i}=-\frac{\eps}{2}X_iB,\qquad\mathcal M_{ij}=\delta_{ij}\quad(i,j\ge1)\,.
\end{equation}
If the second line of~\eqref{eq:finite-system} is multiplied by~$\mathcal M$, the system is symmetric with the time matrix~$\operatorname{diag}(\mathcal A,\mathcal M)$.

Conversely, let~$(\varphi,e)$ solve~\eqref{eq:finite-system} with~$U=\varphi+\eps^2e_0$, $X_if=\mathsf w_i^{-1}e_i$ also in the coefficients, and let~$\partial_sf=-b_1U$. If~$e_i=\mathsf w_iX_if$ holds for one value of~$s$, it holds for all. Indeed, the second line gives
\[ \partial_s\tilde e_i=-\eps^4b_1(X_0\tilde e_i-X_i\tilde e_0)\qquad\text{for}\quad\tilde e_i=\mathsf w_i^{-1}e_i-X_if\,. \]
The right side vanishes for~$i=0$. Hence~$\tilde e_0=0$, and then~$\tilde e_i=0$ for~$i\ge1$ by uniqueness for this transport equation. Therefore~\eqref{eq:finite-system} and~$\partial_sf=-b_1U$ are equivalent to the phase equation.

\subsubsection*{The estimate}
Fix an integer~$l\ge14$. We measure derivatives by words~$I$ of length~$|I|\le l$ in the six letters
\begin{equation} \label{eq:letters}
 \eps^{\frac{1}{2}}\partial_{\Theta_1},\quad\eps^{\frac{1}{2}}\partial_{\Theta_2},\quad\eps^{\frac{1}{2}}X_1,\quad\eps^{\frac{1}{2}}X_2,\quad\eps^{\frac{1}{2}}X_3,\quad\eps^{\frac{9}{4}}\partial_s\,.
\end{equation}
The size of~$\mathcal A$ is~$\bar s=\max(\eps^2,s)$. Let~$\mathbb D_s$ be either the whole sphere~$S_J$, for~$s$ in a subinterval of~$[s_1,\frac{3}{2}]$, or a ball of~$S_J$ with a fixed center whose radius is at least one and equal to a constant minus~$d_{\rm prop}(s)$ in~\eqref{eq:reach}, for~$s$ in a subinterval of~$[s_0,\frac{3}{2}]$. We call~$G^{\rm ref}$ a \emph{reference with constant~$C_{\rm ref}$} if on these sets its derivatives of order at most~$l+3$ are polynomially bounded, $\frac{1}{2}\le R^{\rm ref}\le2$, and
\begin{equation} \label{eq:coef-estimates}
\begin{aligned}
 \frac{\bar s}{C_{\rm ref}}\le\mathcal A(R^{\rm ref})&\le C_{\rm ref}\bar s,&\quad|\partial_s\mathcal A(R^{\rm ref})|&\le C_{\rm ref},\\
 |I\mathcal A(R^{\rm ref})|&\le C_{\rm ref}\eps^{\frac{9}{4}}\quad(1\le|I|\le l),&|Ic^{\rm ref}|&\le C_{\rm ref}\quad(|I|\le l)\,,
\end{aligned}
\end{equation}
where~$c^{\rm ref}=d_B\big(-\frac{1}{4}\Delta_\omega B+R^{\rm ref}_\kappa(R^{\rm ref})^{-2}\big)$ is the value of~$c$ at~$R=R^{\rm ref}$. If~$\mathbb D_s$ is a ball, we require~$\frac{s}{2}\le\mathcal A(R^{\rm ref})\le2s$. Let~$\|F\|=\sup_{|I|\le l}\sup|IF|$ and
\[ \mathbf E(s)=\sup_{\omega_*\in S_J}\sum_{|I|\le l}\int_{\mathbb D_s}\int_{\T^2}e^{-\dist(\omega,\omega_*)}\big(\bar s\,|I\varphi|^2+|Ie|^2\big)\,d\Theta\,d\omega\,. \]

\begin{proposition}\label{prop:comparison}
Let~$G^{\rm ref}$ be a reference with constant~$C_{\rm ref}$ for~$s_a\le s\le s_b$. There are~$C_{\rm gr}$, depending only on~$l,C_{\rm ref},R_0,M_1$ and on rows~$1$ to~$4$ of Table~\ref{tab:constants}, and~$K_0$, depending also on the exponents of the polynomial bounds, such that the following holds for every~$K\ge K_0$, all sufficiently small~$\eps$ and~$0\le\delta\le\eps^K$. Let~$G$ be a solution of~$\mathcal B_\delta=0$ for~$s_a\le s\le s_b$, $\omega\in\mathbb D_s$ with bounded derivatives of order at most~$l+2$. If~$\mathbf E(s_a)^{\frac{1}{2}}+\|F\|\le\eps^{K+C_{\rm gr}}$, then
\[ \mathbf E(s)^{\frac{1}{2}}\le\eps^{-C_{\rm gr}}\big(\mathbf E(s_a)^{\frac{1}{2}}+\|F\|\big)\qquad(s_a\le s\le s_b)\,. \]
\end{proposition}

\begin{proof}
We prove an energy inequality with growth rate~$\frac{C}{\bar s}$. Its integral is logarithmic in~$\eps$, so the loss is a fixed power of~$\frac{1}{\eps}$. The first equation of~\eqref{eq:finite-system} contains the large term~$\frac{1}{\eps}X_0\varphi$. We do not divide this equation by the small coefficient~$\mathcal A$, so that this term commutes with all letters. The powers of~$\eps$ in~\eqref{eq:letters} are chosen such that a letter which falls on a coefficient pays for the remaining derivative. The constants~$C$ depend only on~$l$, $C_{\rm ref}$ and rows~$1$ to~$4$. The exponents in~$\eps^{K-C}$ may also depend on those of the polynomial bounds.

\emph{Step 1: The coefficients at the reference.} Terms with a factor~$\alpha$ or~$\delta$ are negligible. Up to such terms~\eqref{eq:finite-coefficients} and~\eqref{eq:positive-matrix} hold at~$\varphi=0,e=0$ with~$\mathcal A=\mathcal A(R^{\rm ref})$ and~$c=c^{\rm ref}$. By Lemma~\ref{lem:graphs} the functions~$\eps^{-1}(d_B-1)$ and~$\eps^{-2}X_iB$ for~$i\ge1$ have bounded derivatives in~$\partial_\Theta,X_i$ and~$\eps\partial_s$. A word~$I$ with~$|I|\ge1$ applied to them is~$O(\eps^{\frac{1}{2}})$. In particular~$Y_0-\frac{1}{\eps}$ and~$Y_i$ for~$i\ge1$ are bounded, and~$\mathcal M_{0i}=O(\eps^3)$. With~\eqref{eq:coef-estimates} it follows that the first derivatives~$X_iY_i$, $X_i(b_1\mathsf w_i\mathcal M_{ij})$, $\partial_s\mathcal A$, $\partial_s\mathcal M$ and, for~$|I|\le l$, the functions~$Ic$, $I(\mathsf w_i^{-1}c_i)$, $I(X_ib_1)$ are bounded. For~$1\le|I|\le l$ we have
\begin{equation} \label{eq:word-bounds}
 I\mathcal A=O(\eps^{\frac{9}{4}}),\qquad IY_i,\ Ib_1,\ I(b_1\mathsf w_i\mathcal M_{ij})=O(\eps^{\frac{1}{2}})\,.
\end{equation}
The coefficients with the factor~$\eps^4$ in~\eqref{eq:finite-system} are~$O(\eps^3)$ with all words.

\emph{Step 2: Small differences.} Let~$s_*$ be maximal such that~$\mathbf E^{\frac{1}{2}}\le\eps^K$ on~$[s_a,s_*]$. On this interval, Sobolev embedding in the four variables~$\Theta,\omega$ gives
\begin{equation} \label{eq:small-words}
 |I\varphi|+|Ie|\le\eps^{K-C}\qquad(|I|\le l-3)\,,
\end{equation}
since the weight is bounded below on the unit ball about~$\omega_*$ and~$\bar s\ge\eps^2$. If~$\mathbb D_s$ is a ball, its radius is at least one, and we use the embedding on the intersection with the unit ball about~$\omega_*\in\mathbb D_s$, which contains a ball of radius~$\frac{1}{3}$ and satisfies a cone condition with fixed constants. Hence all coefficients in~\eqref{eq:finite-system} and their first derivatives differ from their values at the reference by at most~$\eps^{K-C}$. If~$K_0$ is large, then~$\frac{1}{2}\mathcal A(R^{\rm ref})\le\mathcal A\le2\mathcal A(R^{\rm ref})$, and the eigenvalues of~$\mathcal M$ lie in~$[\frac{1}{2},3]$.

\emph{Step 3: The commuted equations.} Write~$\varphi_I=I\varphi$, $e_I=Ie$ for a word~$I$, fix~$\omega_*\in S_J$ and let
\[ E(s)=\sum_{|I|\le l}\int_{\mathbb D_s}\int_{\T^2}e^{-\dist(\omega,\omega_*)}\big(\mathcal A\varphi_I^2+e_I\cdot\mathcal Me_I\big)\,d\Theta\,d\omega\,. \]
All~$L^2$ norms contain the weight~$e^{-\dist(\omega,\omega_*)}$. By Step~2 and since~$\bar s\le\frac{3}{2}$, those of~$\varphi_I$ and~$e_I$ are at most~$C(E/\bar s)^{\frac{1}{2}}$. Apply~$I$ to both equations of~\eqref{eq:finite-system} and keep on the left the terms in which all of~$I$ falls on the differentiated unknown. We claim that the~$L^2$ norms of the other terms are at most~$C(E/\bar s)^{\frac{1}{2}}+C\|F\|$. For the right sides, with the coefficients at the reference, this is Step~1.

First let at least one letter fall on a coefficient at the reference. In~$(I'\mathcal A)I''\partial_s\varphi$ the factor~$\eps^{\frac{9}{4}}$ from~\eqref{eq:word-bounds} turns~$\partial_s$ into a letter of~\eqref{eq:letters}. In the terms with~$Y_i,b_1,b_1\mathsf w_i\mathcal M_{ij}$ the factor~$\eps^{\frac{1}{2}}$ does the same for~$X_i$. What remains is a word of length at most~$l$. The commutators~$[I,X_i]$ are combinations of words of the same length with coefficients~$O(\frac{\eps}{J})$, which is much smaller than~$\frac{1}{b_1}$. Second, consider the terms which contain the difference between a coefficient and its value at the reference, on the right sides also without a letter on it. They are sums of products of at least two factors~$I'\varphi,I'e$ of length at most~$l$ and of total length at most~$l+1$, with polynomially bounded coefficients. All factors except one have length at most~$\frac{l+1}{2}\le l-3$. By~\eqref{eq:small-words} these terms are at most~$\eps^{K-C}(E/\bar s)^{\frac{1}{2}}$.

\emph{Step 4: The energy.} Multiply the second commuted equation by~$\mathcal M$ and use the energy identity~\eqref{eq:moving-energy} for this symmetric system. By symmetry the principal terms are derivatives~$X_i(\cdot)$, up to terms in which~$X_i$ or~$\partial_s$ falls on a coefficient. The latter are at most~$\frac{C}{\bar s}E$ by Steps~1 and~2. The derivatives of the weight cost no more, because~$X_0$ annihilates it and~$|X_ie^{-\dist(\omega,\omega_*)}|\le\eps e^{-\dist(\omega,\omega_*)}$ compensates for the factor~$\frac{1}{\eps}$ in~$b_1$. If~$\mathbb D_s$ is a ball, there is a boundary term. The normal component of~$X_i$ vanishes for~$i=0$, and those for~$i\ge1$ have square sum~$\eps^2$. By Lemma~\ref{lem:graphs} we have~$|Y_i|\le C$ for~$i\ge1$ with an absolute constant. With another absolute constant the flux is at most
\[ C\big(\eps\varphi_I^2+|\varphi_I||e_I|\big)\le C\left(\frac{\eps}{s}+\frac{1}{\sqrt s}\right)\big(\mathcal A\varphi_I^2+e_I\cdot\mathcal Me_I\big)\,. \]
By the choice of~$C_{\rm prop}$ in~\eqref{eq:reach} this is at most~$d_{\rm prop}'(s)$ times the energy density, which is what the shrinking domain loses. The boundary term is thus nonpositive. Altogether
\[ E'\le\frac{C}{\bar s}E+C\|F\|^2,\qquad\int_{s_1}^{\frac{3}{2}}\frac{ds}{\bar s}=1+M_1\log\frac{1}{\eps}+\log\frac{3}{2\eps^2}\,. \]

\emph{Step 5: Conclusion.} The energy~$E$ is comparable to the sum in the definition of~$\mathbf E$. Gronwall's inequality and the supremum over~$\omega_*$ give the asserted bound for~$\mathbf E(s)^{\frac{1}{2}}$ on~$[s_a,s_*]$ if~$C_{\rm gr}$ is sufficiently large. We can take~$C_{\rm gr}$ so large that the hypothesis even gives~$\mathbf E^{\frac{1}{2}}\le\frac{1}{2}\eps^K$. By continuity~$s_*=s_b$.
\end{proof}

The function~$f$ itself follows by integrating~$\partial_sf=-b_1U$ from~$s_a$, since the sets~$\mathbb D_s$ do not grow with~$s$. In particular all derivatives of~$G-G^{\rm ref}$ and~$R-R^{\rm ref}$ in~$s,\Theta,\omega$ of order at most~$l-3$ are at most~$\eps^{-C}$ times the sum of~$\mathbf E(s_a)^{\frac{1}{2}}$, $\|F\|$ and the supremum of these derivatives of~$f(s_a)$ in~$\Theta,\omega$.

\subsection{The phase across the light cone}\label{sec:references}

We verify~\eqref{eq:coef-estimates} for the three approximate solutions of Section~\ref{sec:transition} and every~$l$, where~$R_0$ is large in terms of~$l$, with~$C_{\rm ref}$ depending on~$l$ and on rows~$3$ to~$5$ of Table~\ref{tab:constants}. Recall~$\hat s=\frac{s}{\eps^2}$ and~$L_s=1+\log\frac{s}{s_0}$. Let~$\partial$ be the derivatives in the independent variables~$\Theta,\omega$ of a chart, with the translated angle~\eqref{eq:chart}. The fields~$X_i$ are combinations of them with bounded coefficients.

\emph{The layer.} For~$s_1\le s\le s_0$ and~$\mathbb D_s=S_J$ take~$G^{\rm lay}$ from Proposition~\ref{lem:layer}. There
\[ \mathcal A(R^{\rm lay})=\eps^2\big(\Gamma+\hat R_0+O(\eps(1+|\hat s|)^C)\big),\qquad c^{\rm ref}=-1+2q_z+\partial_{\hat s}\hat R_0+O(\eps(1+|\hat s|)^C) \]
with derivatives in~$\hat s$ and~$\partial$, where~$q_z=-\frac{1}{4}\mathcal K^2Q$, see~\eqref{eq:trace}. The second formula follows from~$-\frac{1}{4}\Delta_\omega B=q_z+O(\eps(1+|\hat s|))$ and~$R^{\rm lay}_\kappa=-1+q_z+\partial_{\hat s}\hat R_0+O(\eps(1+|\hat s|)^C)$. By~\eqref{eq:logarithmic} the function~$\Gamma+\hat R_0$ is comparable with~$\max(1,\hat s)$, and~$0<\partial_{\hat s}\hat R_0<1$. This gives the first line of~\eqref{eq:coef-estimates}.

The functions~$\Gamma,\hat R_0$ do not depend on~$\Theta$, and their derivatives in~$\omega$ carry a factor~$\eps$ in~$X_i$. A word on~$\mathcal A(R^{\rm lay})$ with a letter~$\eps^{\frac{1}{2}}\partial_\Theta$ or~$\eps^{\frac{1}{2}}X_i$ is therefore~$O(\eps^{\frac{7}{2}}(1+|\hat s|)^C)$, and each letter~$\eps^{\frac{9}{4}}\partial_s=\eps^{\frac{1}{4}}\partial_{\hat s}$ gains~$\eps^{\frac{1}{4}}$. We need only~$O(\eps^{\frac{9}{4}})$. Since~$|\hat s|\le R_0+M_1\log\frac{1}{\eps}$ and every power of~$1+|\hat s|$ is accompanied by a positive power of~$\eps$, this proves~\eqref{eq:coef-estimates} for small~$\eps$ on the whole interval, including~$\hat s<0$, with a constant which does not depend on~$M_1$ or on the accuracies.

\emph{The charts.} For~$s_0\le s\le\frac{3}{2}$ take~$G^{\rm ch}$ from Proposition~\ref{prop:outgoing} on the balls of radius~$2d_1-d_{\rm prop}(s)$ about the centers of the charts. By~\eqref{eq:out-coeff}, with~$w_1=R^{\rm ch}-R^{\rm out}$,
\[ \mathcal A(R^{\rm ch})=s-\frac{w_1}{R^{\rm out}R^{\rm ch}}+O(\eps^2),\qquad\frac{s}{2}\le\mathcal A(R^{\rm ch})\le2s\,. \]
The term~$O(\eps^2)$ has this size with derivatives in~$\partial,\eps\partial_s$, and these derivatives of~$R^{\rm out}$ are bounded. By~\eqref{eq:out-control} we have~$w_1=O(\eps^2L_s^C)$ with derivatives in~$\partial$, and every derivative~$\eps^{\frac{9}{4}}\partial_s=\eps^{\frac{1}{4}}(\eps^2\partial_s)$ of it is at most
\[ C\eps^{\frac{1}{4}}\,\frac{\eps^3L_s^C}{\sqrt s}\le C\eps^{\frac{9}{4}},\qquad\text{since}\quad\frac{\eps}{\sqrt s}=R_0^{-\frac{1}{2}}e^{-\frac{L_s-1}{2}}\,. \]
A word without~$\partial_s$ gains~$\eps^{\frac{1}{2}}$, which absorbs the logarithms. This gives the bounds for~$\mathcal A(R^{\rm ch})$. In the same way~$\partial_sR^{\rm ch}=O(1)$ with all words applied to it, and this gives the bound for~$c^{\rm ref}$.

\emph{Between the packets.} For~$s_0\le s\le\frac{3}{2}$ take~$G^{\rm sl}$ from Lemma~\ref{lem:slow} on the balls of radius~$D_{\rm prop}+2-d_{\rm prop}(s)$ about all points of~$\mathcal O$. We keep its values as a function of~$s,\omega$ and define~$R^{\rm sl}$ by~$-\frac{2}{d_B}\partial_sG^{\rm sl}$. By Lemma~\ref{lem:graphs}(iii) this changes the function~$R$ of that lemma by~$O(\eps^\infty)$, and~$\mathcal A(R^{\rm sl})=\frac{1}{R^{\rm sl}}-1+s-\eps^2c_0+O(\eps^\infty)$. Since~$|\partial_s^jR^{\rm sl}|\le C\eps^2s^{-j}$ for~$j\ge1$ and~$s\ge\eps^2R_0$, the word~$(\eps^{\frac{9}{4}}\partial_s)^j$ of~$R^{\rm sl}$ is at most~$C\eps^{2+\frac{j}{4}}$. The derivatives~$X_iR^{\rm sl}$ are~$O(\eps^3)$. This implies~\eqref{eq:coef-estimates} as before.

\begin{corollary}[Closeness to the references]\label{cor:references}
Let~$R_0$ and~$M_1$ be sufficiently large in terms of~$n$ and rows~$2$ to~$4$ of Table~\ref{tab:constants}. For every~$K$ the following holds if the accuracies are sufficiently high, $\eps$ is sufficiently small and then~$\delta_*>0$ is sufficiently small. For~$0\le\delta\le\delta_*$ the solution~$\psi_\delta$ of Proposition~\ref{prop:seed} extends to a solution of~$\mathcal B_\delta(\psi_\delta)=0$ up to~$s=\frac{3}{2}$ with~$R_\delta,\hat W,\hat t_\tau,\mathcal A(R_\delta)>0$. All derivatives of order at most~$n$ in~$s,\Theta,\omega$ of~$G_\delta-G^{\rm ref}$ and~$R_\delta-R^{\rm ref}$ are at most~$\eps^K$, where
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.2em]
\item $G^{\rm ref}=G^{\rm lay}$ on~$S_J$ for~$s_1\le s\le s_0$,
\item $G^{\rm ref}=G^{\rm ch}$ on the balls of radius~$2d_1-d_{\rm prop}(s)$ about the centers of the charts for~$s_0\le s\le\frac{3}{2}$,
\item $G^{\rm ref}=G^{\rm sl}$ on the balls of radius~$D_{\rm prop}+2-d_{\rm prop}(s)$ about the points of~$\mathcal O$ for~$s_0\le s\le\frac{3}{2}$.
\end{enumerate}
For every~$s\ge s_0$ the balls in~\textup{(ii)} and~\textup{(iii)} cover~$S_J$. Moreover~$\psi_\delta\to\psi_0$ in~$C^n(\T^2\times\{\kappa\ge-\frac{1}{4}\})$ as~$\delta\to0$.
\end{corollary}
\begin{proof}
For small~$\eps$ we have~$2d_1-d_{\rm prop}(s)>d_1+d_0$, so the balls in~(ii) contain all points at distance less than~$\frac{d_0}{4}$ from a packet center. All other points belong to~$\mathcal O$. This proves the covering.

Fix~$l\ge n+4$, $l\ge14$, and then the constant~$C_{\rm gr}$ of Proposition~\ref{prop:comparison} for the three references. The residuals~$F$ contain the residual of~$G^{\rm lay}$ in~\eqref{eq:flat}, the terms with the factor~$\alpha$, the errors~$O(\eps^\infty)$ from the metric in the charts and from~$R^{\rm sl}$, and the terms~$O(\delta\eps^{-C})$. Hence~$\|F\|$ is smaller than any prescribed power of~$\eps$ if the accuracy of~$G^{\rm lay}$ is high.

\emph{Up to~$s_0$.} Near~$s=s_1$ the phase is given by Proposition~\ref{prop:seed}, and~$G^{\rm app}=G^{\rm lay}$ there. So~$U,f$ and their derivatives in~$\Theta,\omega$ are smaller than any prescribed power of~$\eps$ at~$s=s_1$. By~\eqref{eq:finite-system} and~$\mathcal A\ge c\eps^2$ each derivative in~$s$ costs a fixed power of~$\frac{1}{\eps}$, so the same is true for~$\mathbf E(s_1)$. By Lemma~\ref{lem:symmetric-systems}(ii) the system~\eqref{eq:finite-system} has a local solution with these data. By uniqueness it agrees with~$\psi_\delta$ for~$s\le s_1+\frac{\eps^2}{4}$. It extends with all derivatives as long as those of low order remain bounded and~$R,\hat W,\hat t_\tau,\mathcal A,\mathcal M$ remain bounded below. Proposition~\ref{prop:comparison} provides these bounds up to~$s_0$ and proves~(i).

\emph{Beyond~$s_0$.} For~$s\ge s_0$ we solve~\eqref{eq:finite-system} on~$S_J$ with the reference~$\frac{1}{2}B$, for which~$R^{\rm ref}=1$. The matrices~$\mathcal A,Y_i,\mathcal M$ do not depend on the reference, and between~$\frac{1}{2}B$ and~$G_\delta$ the functions~$R,\hat W,\hat t_\tau$ stay positive. So the solution can be continued under the same conditions, and we may verify them locally with other references. At~$s=s_0$ the references~$G^{\rm ch},R^{\rm ch}$ coincide with~$G^{\rm lay},R^{\rm lay}$, and~$G^{\rm sl},R^{\rm sl}$ differ from them by a prescribed power of~$\eps$, by Lemma~\ref{lem:slow}(i), all with derivatives in~$\Theta,\omega$. So the part of~$\mathbf E(s_0)$ with words in~$\Theta,\omega$ alone, which is small for~$G^{\rm lay}$ by Proposition~\ref{prop:comparison}, is small for the new references. The words with derivatives in~$s$, for~$s\downarrow s_0$, follow by induction from~\eqref{eq:finite-system}, since~$\mathcal A\ge c\eps^2$ and the residuals~$F$ of the new references are small. This does not make the words longer, because~\eqref{eq:finite-system} replaces~$\partial_s$ by at most one derivative in~$\Theta,\omega$. Thus~$\mathbf E(s_0)$ is again small for each ball in~(ii) and~(iii). Proposition~\ref{prop:comparison} on these balls, which cover the sphere, extends the solution to~$s=\frac{3}{2}$ and proves~(ii) and~(iii). There~$\kappa=B(\frac{3}{2})<-\frac{1}{4}$.

\emph{The limit~$\delta\to0$.} By~(i) to~(iii) the exact solution~$G_0$ for~$\delta=0$ is itself a reference on~$S_J$ for~$s_1\le s\le\frac{3}{2}$, with a constant~$2C_{\rm ref}$ and a smaller~$l$. With this reference the residual of~\eqref{eq:scaled} for~$\delta>0$ is~$\|F\|\le C_\eps\delta$, and~$\mathbf E(s_1)\to0$ as~$\delta\to0$ by Proposition~\ref{prop:seed}. Proposition~\ref{prop:comparison} gives~$G_\delta\to G_0$ with~$n$ derivatives if~$n$ was increased at the beginning.
\end{proof}

\subsection{Signs and bounds}\label{sec:signs}

\begin{proof}[Proof of Theorem~\ref{prop:phase-geometry}]
Let~$\psi_\delta$ be the solution of Corollary~\ref{cor:references}. The constants are chosen in the order of Table~\ref{tab:constants}. In particular~$R_0$ is large in terms of~$\eta_*$. We write~$o(1)$ for quantities which tend to zero as~$\eps\to0$ when rows~$1$ to~$6$ are fixed. In this proof~$C$ is absolute unless an index shows a dependence.

\emph{Property~\textup{(P1)}.} The equation and the convergence are contained in Corollary~\ref{cor:references}. By~\eqref{eq:m-interior} and~\eqref{eq:m-outer},
\[ (tm)^2=\frac{W\cosh^2\!\rho}{\hat t_\tau^2}\quad(\kappa>0),\qquad(tm)^2=\frac{\hat W}{L(1+|y|)^2\hat t_\tau^2}\quad(|y|>0)\,. \]
The functions~$\hat t_\tau,W$ and~$\hat W$ are bounded above and below on the compact regions where we use them, uniformly in~$\delta$. Hence~$[\tau,\tau]=m^2>0$ and~$\tau_t\ne0$. Differentiating~$\hat t=\tau+\psi(\tau,y)$ at fixed~$x$ gives~$-\hat t_\tau t\tau_t=1-y\cdot\nabla_y\psi$, which equals one at~$y=0$. Therefore~$\tau_t<0$ everywhere.

\emph{Property~\textup{(P2)}} is Proposition~\ref{prop:seed} with~$K=B_*+1$, since~$g^{\rm app}=g_b$ for~$\kappa\ge\kappa_+$.

\emph{Property~\textup{(P3)}.} In each of four regions we replace~$G_\delta$ by its approximation. By Proposition~\ref{prop:seed} and Corollary~\ref{cor:references} this changes all derivatives below by at most~$\eps^K$, also after the passage from the variables~$(s,\Theta,\omega)$ to~$(\tau,\kappa,\omega)$, which costs powers of~$\frac{1}{\eps}$. The polynomial bounds for the derivatives of~$G$ hold for the approximations and hence for~$G_\delta$.

(a) \emph{The inner region}, from~$\kappa_+$ to the surface~$\hat s=\hat s_1$, where~$\kappa>1$. By~\eqref{eq:inner-leading} and~\eqref{eq:inward-bounds}
\[ R=R_b+\eps q^{\rm in}+O(\eps^2),\qquad G=G_b+\eps^2(\bar G_0+\tilde G_0)+O(\eps^3d_1^{20}) \]
for~$\kappa\le\frac{\kappa_+}{4}$, and a derivative~$\partial_\kappa,\partial_\tau$ or~$\nabla_\omega$ of the error terms costs at most~$\eps^{-1}$. For~$\kappa\ge\frac{\kappa_+}{4}$ the differences~$R-R_b$ and~$G-G_b$ are~$O(\eps^\infty)$.

The derivative of~$R_b$ is~$-\kappa^{-2}(1+o(1))$ by~\eqref{eq:radial-expansion}. On the wave~$q_i^{\rm in}$ the derivatives~$\partial_\kappa,\partial_\tau,\nabla_\omega$ give the factors~$\frac{\lambda_i}{\eps},\frac{n_i}{\eps},\frac{|\eta_i|}{\eps}$, where~$\lambda_i\le C\Lambda^2$, $n_i\le C$ and~$|\eta_i|\le C\Lambda$. The derivatives of the amplitudes contribute~$O(\eps\kappa^{-2})$, since they decrease rapidly in~$\kappa$. With~\eqref{eq:damping} and~$4N-1$ waves we obtain
\begin{equation} \label{eq:wave-derivatives}
 |\partial_\kappa(\eps q^{\rm in})|+\Lambda^2|\partial_\tau(\eps q^{\rm in})|+\Lambda|\nabla_\omega(\eps q^{\rm in})|\le Ce^{-c\Lambda^2(\kappa-1)}+o(\kappa^{-2})\,.
\end{equation}
The error term in~$R$ contributes~$O(\eps)=o(\kappa^{-2})$ to these derivatives, because~$\eps\kappa_+^2=\eps^{\frac{15}{16}}$. For large~$\Lambda$ the exponential is smaller than any fixed multiple of~$\kappa^{-2}$ if~$\kappa\ge2$. This proves~\eqref{eq:phase-near} and~\eqref{eq:phase-far} and the last bound in~\eqref{eq:phase-G}.

For~$G$ we use~$2\partial_z\tilde G_0=q^{\rm in}$. Since~$\partial_z=-\lambda_i\partial_\vartheta$ on the~$i$th wave, the derivatives in~$\vartheta$ of order at most two of the corresponding part of~$\tilde G_0$ are at most~$\frac{C}{\Lambda^4N}$. Hence the first derivatives~$\partial_\tau,\nabla_\omega$ of~$\eps^2\tilde G_0$ are at most~$\frac{C\eps}{\Lambda^4},\frac{C\eps}{\Lambda^3}$, and the second derivatives~$\partial_\tau^2,\nabla_\omega\partial_\tau,\nabla_\omega^2$ at most~$\frac{C}{\Lambda^4},\frac{C}{\Lambda^3},\frac{C}{\Lambda^2}$. The slowly varying function~$\bar G_0$ contributes~$O(\eps^2d_1^4)$. This is stronger than~\eqref{eq:phase-G}.

(b) \emph{The layer}, $\hat s_1\le\hat s\le R_0$. Here~$R=R^{\rm in}-\eps^2\hat R^{\rm lay}$ and~$G=G^{\rm in}+\eps^4\hat G^{\rm lay}$ by Proposition~\ref{lem:layer}, and~(a) applies to~$G^{\rm in}$ near~$\kappa=1$. At fixed~$\kappa$ the first and second derivatives of~$\hat s$ in~$\tau,\omega$ are~$O(\eps^{-1})$ and~$O(\eps^{-2})$ by~\eqref{eq:graphs}. The additional terms in the first derivatives of~$R$ and in the first and second derivatives of~$G$ in~$\tau,\omega$ are therefore~$O(\eps)$, $O(\eps^3)$ and~$O(\eps^2)$, up to powers of~$\log\frac{1}{\eps}$. By~\eqref{eq:logarithmic}
\begin{equation} \label{eq:layer-slope}
 R_\kappa=R^{\rm in}_\kappa+\partial_{\hat s}\hat R_0+o(1)=-1+q_z+\partial_{\hat s}\hat R_0+o(1),\qquad\partial_{\hat s}\hat R_0=\frac{\hat R_0}{\Gamma+\hat R_0}\in(0,1)\,.
\end{equation}

(c) \emph{The charts}, $s\ge s_0$ and~$\omega$ at distance less than~$\frac{d_0}{4}$ from a packet center. Here we replace~$G$ by~$G^{\rm ch}=G^{\rm out}+V$, where~$G^{\rm out}$ is the outgoing profile of Lemma~\ref{lem:out-profile}. Proposition~\ref{prop:outgoing} controls~$w_1=2V_\kappa$ and~$p_1=\nabla_\omega V$, where~$\nabla_\omega$ is taken at fixed~$s$. We have
\[ R=1+\eps q^{\rm out}+O(\eps^2)+w_1,\qquad|\partial_sw_1|\le C_\Lambda R_0^{-\frac{3}{8}}\,, \]
where~$C_\Lambda$ depends on rows~$2$ to~$4$ but not on~$R_0$. By~\eqref{eq:outgoing-size} the left side of~\eqref{eq:wave-derivatives} with~$q^{\rm out}$ in place of~$q^{\rm in}$ is at most~$C+o(1)$. At fixed~$\kappa$ we have~$\partial_\kappa w_1=-\frac{\partial_sw_1}{d_B}$, and~$\partial_\tau w_1,\nabla_\omega w_1$ are at most~$C\eps^{-1}\eps^2L_s^C+C\eps|\partial_sw_1|=o(1)$ by~\eqref{eq:out-control}. For~$R_0$ large this proves~\eqref{eq:phase-near}.

\emph{The profile.} It remains to prove~\eqref{eq:phase-G}. The~$i$th wave in~$G^{\rm out}$ is~$\eps^2\tilde G_{0,i}^{\rm out}$, where~$-2\lambda_i\partial_\vartheta\tilde G^{\rm out}_{0,i}=q_i^{\rm out}$. Here~$\lambda_i=\frac{2n_i|v_i|^2}{1+\varsigma_i}$ and~$1\le\varsigma_i\le C\Lambda$, so by~\eqref{eq:outgoing-size} the derivatives in~$\vartheta$ of~$\tilde G_{0,i}^{\rm out}$ of order at most two are bounded by
\[ C\,\frac{1+\varsigma_i}{\Lambda^2}\cdot\frac{1}{\Lambda^2N\varsigma_i^{\frac{1}{2}}}\le\frac{C}{\Lambda^{\frac{7}{2}}N}\,. \]
As in~(a) this gives exactly the powers of~$\Lambda$ in~\eqref{eq:phase-G}. The other terms of~$G^{\rm out}$ are smaller, since~$\eps^3\tilde G_1^{\rm out}$ contributes~$O(\eps^2)$ to first and~$O(\eps)$ to second derivatives, and~$\av{G^{\rm in}(1)}_\Theta$ contributes~$O(\eps^2d_1^4)$.

\emph{The remaining part~$V$} must contribute~$o(\eps)$ to the first and~$o(1)$ to the second derivatives of~$G$. Here the constants may depend on~$R_0$. Since~$V=O(\eps^4)$ at~$s_0$ by Lemma~\ref{lem:out-profile}, integration of~$\partial_sV=-\frac{d_B}{2}w_1$ gives~$V=O(\eps^2L_s^C)$ with derivatives in~$\partial$. The derivatives in~$\Theta$ are smaller. Indeed, $\mathcal KV=\eps p_1-\eps\partial_\omega V=O(\eps^3L_s^C)$ by~\eqref{eq:chart} and~\eqref{eq:out-control}. Since~$\mathcal K=\frac{\Lambda}{10N}\partial_\Theta$, all derivatives of~$V$ with at least one~$\partial_\Theta$ have this size. At fixed~$s$ the first derivatives~$\partial_\tau,\nabla_\omega$ of~$V$ are therefore~$O(\eps^2L_s^C)$ and the second~$O(\eps L_s^C)$. At fixed~$\kappa$ the first derivatives of~$s$ are~$O(\eps)$ and the second bounded, so by the bounds for~$\partial_sV$ and~$\partial_s^2V$ the additional terms are~$O(\eps^2L_s^C)$. This proves~\eqref{eq:phase-G}.

(d) \emph{Between the packets}, $s\ge s_0$ and~$\omega\in\mathcal O$. By Lemma~\ref{lem:slow}
\begin{equation} \label{eq:slow-slope}
 -\frac{C_\Lambda}{R_0}\le R_\kappa=-\frac{\partial_sR^{\rm sl}}{d_B}\le-c\,\eps^2,\qquad R=1+o(1)\,,
\end{equation}
where~$c$ depends on rows~$3$ and~$4$, and the derivatives of~$R,G$ in~$\tau,\omega$ of order one and two are~$O(\eps^2d_1^4)$. This completes the proof of~(P3).

\emph{Property~\textup{(P4)}.} Let~$\omega\in\mathcal O$ and~$-\frac{1}{4}\le\kappa\le2$. For~$s\ge s_0$ the claim is~\eqref{eq:slow-slope}. In the layer the waves are absent near~$\omega$ by Proposition~\ref{prop:incident}(iii), so~$q_z$ is negligible and~\eqref{eq:layer-slope} becomes~$R_\kappa=-\frac{\Gamma}{\Gamma+\hat R_0}+o(1)$. This is negative and bounded away from zero in terms of~$R_0$. In the inner region the support of~$q_i^{\rm in}(\kappa,\cdot)$ is the support of~$\chi_{\rm p}$ translated by~$v_i(\kappa-1)$. A wave reaches~$\mathcal O$ only if~$|v_i|(\kappa-1)\ge\frac{d_0}{4}-\frac{d_0}{10}\ge1$. Then~$\Lambda^2(\kappa-1)\ge c\Lambda$, and~\eqref{eq:wave-derivatives} gives~$R_\kappa\le-\frac{1}{4}+Ce^{-c\Lambda}+o(1)\le-\frac{1}{8}$ for large~$\Lambda$.

\emph{Property~\textup{(P5)}.} We write the oscillating part of~$\frac{\kappa R_\kappa}{R}$ as a derivative~$\partial_\tau$. On the~$i$th wave~$\partial_\tau$ gives the factor~$\frac{n_i}{\eps}$ and~$\partial_\kappa$ the factor~$-\frac{\lambda_i}{\eps}$. Hence the functions
\[ Z^{\rm in}=-\eps\chi_+\chi_{\rm c}\kappa^2\sum_i\frac{\lambda_i(1)}{n_i}q_i^{\rm in}\quad(\kappa\ge\kappa_-),\qquad Z^{\rm out}=-\eps\kappa\sum_i\frac{\lambda_i}{n_i}q_i^{\rm out}\quad(\kappa\le1)\,, \]
with the phases inserted, satisfy
\[ \partial_\tau Z^{\rm in}=\eps\chi_+\kappa^2\partial_\kappa q^{\rm in}+o(1),\qquad\partial_\tau Z^{\rm out}=\eps\kappa\,\partial_\kappa q^{\rm out}+o(1)\,. \]
The two functions agree at~$\kappa=1$. Let~$Z_*$ be equal to~$Z^{\rm in}$ for~$\kappa\ge1$ and to~$Z^{\rm out}$ for~$\kappa\le1-\eps^2$, and interpolate in between with a smooth cutoff of~$\frac{\kappa-1}{\eps^2}$. It is independent of~$\delta$ and vanishes for~$\kappa\ge\frac{\kappa_+}{2}$. Since~$\frac{\lambda_i}{n_i}\le C\Lambda^2$, \eqref{eq:damping} and~\eqref{eq:outgoing-size} imply~$|Z_*|\le C\eps$. The derivatives of~$Z^{\rm in},Z^{\rm out}$ in~$\kappa,\omega$ are bounded, and the interpolation costs~$\eps^{-2}$ times a difference of size~$O(\eps^2)$. This gives the last bound in~\eqref{eq:phase-Z}.

For the second bound we need~$\frac{\kappa R_\kappa}{R}$. In the inner region~$\frac{1}{R}=\kappa(1+o(1))$, and the radial part of~$\frac{\kappa R_\kappa}{R}$ is~$-1+o(1)$. In the layer~$\kappa=1+o(1)$, $R=1+o(1)$ and~$\partial_\tau Z_*=q_z+o(1)$, because~$\partial_\tau Z^{\rm in}=q_z$ at~$\kappa=1$ and the derivatives of~$\partial_\tau Z^{\rm in},\partial_\tau Z^{\rm out}$ in~$\kappa$ are~$O(\eps^{-1})$, while~$|\kappa-1|\le C\eps^2\log\frac{1}{\eps}$. With~(a), \eqref{eq:layer-slope}, (c) and~\eqref{eq:slow-slope} we obtain
\[ 1+\frac{\kappa R_\kappa}{R}=\begin{cases}\partial_\tau Z_*+o(1)&\text{in the inner region,}\\ \partial_\tau Z_*+\partial_{\hat s}\hat R_0+o(1)&\text{in the layer,}\\ 1+\partial_\tau Z_*+O(C_\Lambda R_0^{-\frac{3}{8}})+o(1)&\text{for }s\ge s_0\,.\end{cases} \]
On~$\mathcal O$ we have~$Z^{\rm out}=0$, since the outgoing waves move by at most~$\sqrt{1-\kappa}$ from~$\supp\chi_{\rm p}$. As~$\partial_{\hat s}\hat R_0>0$ and~$R_0$ is large in terms of~$\eta_*$, the second bound in~\eqref{eq:phase-Z} follows.

For the first bound we have~$\kappa-\frac{1}{R_b}=O(L\kappa_+^2)=o(\eps)$ in the inner region, and~$\frac{1}{R_b}-\frac{1}{R}=\eps\chi_+\kappa^2q^{\rm in}+o(\eps)=O(\eps)$ as in the proof of Lemma~\ref{lem:interior-operators}. In the layer and beyond, $R=1+O(\eps)$ and~$\kappa\le1+O(\eps^2\log\frac{1}{\eps})$.
\end{proof}

\emph{Remark.} The sign in~(P4) cannot hold on the whole sphere. For~$\delta=0$ and~$\kappa=0$ the mean of~\eqref{eq:model} over~$\T^2\times S_J$ gives the value~$2L+O(\alpha\eps^{-C})>0$ for the mean of~$\frac{R_\kappa}{R}$. Between the packets~$\Delta_\omega G=-2A_*\eps^2+o(\eps^2)$ and~$\frac{R_\kappa}{R}=-(A_*-2L_0)\eps^2+o(\eps^2)$ at~$\kappa=0$, by Lemma~\ref{lem:slow} and~\eqref{eq:model}. On the unit sphere the displacement~$\alpha G$ has a small gradient, but its Laplacian is~$\alpha J^2\Delta_\omega G=-\frac{A_*}{2L_0}+o(1)$. So a small change of the normal reverses the sign.

\subsection{The linearized phase equation}\label{sec:acoustic}

We prove Theorem~\ref{prop:line} in the same two steps, with the interior problem of Section~\ref{sec:interior} and a Cauchy problem from~$s_1$ to~$\frac{3}{2}$. Constants may now depend on~$\eps$. Let~$\mathcal Z$ be either~$\T^2\times S_J$, or~$\R\times S_J$ with~$\Theta=\frac{\Omega \tau}{\eps}$, and for a function~$f$ on~$[s_1,\frac{3}{2}]\times\mathcal Z$ let~$\|f(s)\|_{(j)}$ be the sum of the~$H^j(\mathcal Z)$ norms of~$f,\partial_sf,X_0f,\dots,X_3f$ at~$s$.

\begin{lemma}[Linear continuation]\label{lem:linear-continuation}
Let~$j\ge1$ and let the phases~$\psi_\delta$ of Corollary~\ref{cor:references} be constructed for a sufficiently large order~$n$. There are~$\iota,C>0$ such that the following holds for~$0\le\delta\le\delta_*$, $|\gamma|\le1$ and every graph~$\psi$ over~$[s_1,\frac{3}{2}]\times\mathcal Z$ with~$\|\psi-\psi_\delta\|_{C^{j+3}}\le\iota$. For~$s_a\in[s_1,s_1+\frac{\eps^2}{4}]$, a source~$F\in L^1([s_a,\frac{3}{2}];H^j(\mathcal Z))$ and data at~$s_a$ with~$\|f(s_a)\|_{(j)}<\infty$ the equation~$\mathcal B_{\delta,\gamma}'(\psi)f=F$ has a unique solution on~$[s_a,\frac{3}{2}]\times\mathcal Z$ with
\begin{equation} \label{eq:linear-continuation}
 \sup_{s_a\le s\le\frac{3}{2}}\|f(s)\|_{(j)}\le C\left(\|f(s_a)\|_{(j)}+\int_{s_a}^{\frac{3}{2}}\|F(s)\|_{H^j(\mathcal Z)}\,ds\right)\,.
\end{equation}
\end{lemma}

\begin{proof}
First let~$\gamma=0$. Differentiating the phase equation as in Section~\ref{sec:continuation}, we find that~$U=-b_1^{-1}\partial_sf$ and~$X_if$ satisfy~\eqref{eq:finite-graph} with the coefficients~$\mathcal A,Y_i,\mathcal M^0_{ij}$ of the graph~$\psi$, with bounded~$c,c_i$, and with~$F$ multiplied by a smooth function. If~$\psi$ is not an exact solution, $c$ and~$c_i$ also contain the derivative of the factor~$\frac{2\hat t_\tau}{\hat W}$ times the expression~\eqref{eq:scaled}. The shift replaces~$\partial_\tau^2f$ by~$\partial_\tau^2f-2\gamma\partial_\tau f+\gamma^2f$, and~$\partial_\tau\partial_sf$, $\partial_\tau\nabla_\omega f$ similarly. This adds only terms which are linear in~$U,X_if,f$. With the definitions~\eqref{eq:modified}, which do not contain~$\gamma$, the second line of~\eqref{eq:finite-system} is unchanged, and with~$\partial_sf=-b_1(\varphi+\eps^2e_0)$ we obtain a linear symmetric system for~$(\varphi,e,f)$. The time matrix~$\operatorname{diag}(\mathcal A,\mathcal M,1)$ is bounded below for~$\psi_\delta$ by Corollary~\ref{cor:references} and hence for~$\psi$ if~$\iota$ is small. The constraint~$e_i=\mathsf w_iX_if$ is preserved as in Section~\ref{sec:continuation}. Lemma~\ref{lem:symmetric-systems}(i) gives the solution and the estimate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{prop:line}\textup{(i)}]
Let~$n_1=n'+40$ and let~$\psi_\delta$ be constructed for an order~$n$ which is large in terms of~$n_1$. By Lemma~\ref{lem:extension} we extend~$F$ to~$s\le\frac{3}{2}$ in the class~$C^{n'+60}$. By Lemma~\ref{lem:interior-form}(ii) with~$\mathcal B_\delta(\psi_\delta)=0$ the equation on~$\mathcal U_1$ is
\[ e^{\gamma \tau}\,\mathfrak F_\delta'(g_\delta)\big(e^{-\gamma \tau}f\big)=\frac{W}{\hat t_\tau}F\,. \]
For~$\gamma=0$ the operator on the left is~$\mathfrak L'[f_\delta]$ in the notation of Section~\ref{sec:seed}, where~$g_\delta=g^{\rm app}+\alpha\eps f_\delta$, and~$f_\delta$ is as small as we like with~$n_1+2$ derivatives. The shift changes the coefficients of order at most one by~$O(\gamma)$, and~$\gamma\le199\delta_*$ is small in terms of~$\eps$. Hence Lemma~\ref{lem:interior-operators} and Proposition~\ref{prop:linear}(i) apply for the order~$n_1$. With the source~$\chi_{\rm s}\frac{W}{\hat t_\tau}F$ they give a real function~$f$ which solves the equation on~$\mathcal U_1$. The function and its first derivatives belong to~$H^{n_1}$, so~$\|f(s_1)\|_{(n_1-1)}<\infty$ by the trace theorem. Lemma~\ref{lem:linear-continuation} with~$\mathcal Z=\T^2\times S_J$, $s_a=s_1$ and~$j=n_1-1$ continues~$f$ to~$s=\frac{3}{2}$. By uniqueness both solutions agree for~$s_1\le s\le s_1+\frac{\eps^2}{4}$. Since~$\mathcal A>0$, the equation expresses~$\partial_s^2f$ by the other second derivatives. Hence~$f\in H^{n_1-1}$, and Sobolev embedding in dimension five gives~$f\in C^{n'}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{prop:line}\textup{(ii)}]
By Lemma~\ref{lem:extension} we extend~$F$ in~$H^{40}$ and~$\psi-\psi_\delta$ in~$C^{48}$ from~$\kappa>-\frac{1}{8}$ to~$s\le\frac{3}{2}$, with norms increased by a constant factor. For~$\kappa>\kappa_-$ let~$\psi_*$ be the graph which belongs to~$g^{\rm app}+\alpha\eps f_\delta$, as in the proof of~(i). It is equal to~$\psi_\delta$ on~$\mathcal U_1$ but not on the remaining part of~$\kappa>\kappa_-$. Let~$\psi'=\psi_*+\psi-\psi_\delta$, and let~$g',W,\hat t_\tau$ belong to~$\psi'$. On~$\mathcal U_1$ we have~$\psi'=\psi$ and~$\mathcal B_\delta(\psi_*)=0$. By Lemma~\ref{lem:interior-form}(ii) the equation there is~$\mathfrak Lf=\frac{W}{\hat t_\tau}F$ with
\[ \mathfrak Lf=e^{\gamma \tau}\,\mathfrak F_\delta'(g')(e^{-\gamma \tau}f)-\big(\mathcal B_\delta(\psi')-\mathcal B_\delta(\psi_*)\big)\,e^{\gamma \tau}\Big(\frac{W}{\hat t_\tau}\Big)'(e^{-\gamma \tau}f)\,. \]
The coefficients of~$\mathfrak L$ differ from those of~$\mathfrak L'[f_\delta]$ by the difference of the graphs, the shift and the last term. These changes and their derivatives of order at most~$44$ in~$\tau$ and space are~$O(\iota+|\gamma|)$. The operator~$\mathfrak L'[f_\delta]$ satisfies the hypotheses of Proposition~\ref{prop:linear}(ii) with room, as in the proof of~(i), since~$\partial_\tau=\eps^{-1}\partial_\Omega$ costs only powers of~$\frac{1}{\eps}$. Thus for small~$\iota,\gamma_*$ this proposition applies with~$n=40$ and gives a function~$f$ with
\[ \mathcal B_{\delta,\gamma}'(\psi)f=F\quad\text{for }\hat s\le\hat s_1+\tfrac{1}{4},\qquad\|f\|_{H^{41}}\le C\|F\|_{H^{40}}\,. \]

The continuation must not lose a derivative at the beginning. The integral of~$\|f(s)\|_{(40)}^2$ over~$[s_1,s_1+\frac{\eps^2}{4}]$ is at most~$C\|F\|_{H^{40}}^2$. Hence there is~$s_a$ in this interval with~$\|f(s_a)\|_{(40)}\le C\|F\|_{H^{40}}$. We solve the equation from~$s=s_a$ by Lemma~\ref{lem:linear-continuation} with~$\mathcal Z=\R\times S_J$ and~$j=40$. By uniqueness the result agrees with~$f$ for~$s_a\le s\le s_1+\frac{\eps^2}{4}$, so it does not depend on the choice of~$s_a$, and~$F\mapsto f$ is linear. By~\eqref{eq:linear-continuation} we have~$\|f(s)\|_{(40)}\le C\|F\|_{H^{40}}$ for~$s_a\le s\le\frac{3}{2}$. The equation expresses~$\partial_s^2f$ by~$F$ and by derivatives of~$\partial_sf,X_if,f$ along~$\mathcal Z$ of order at most one. By induction on~$i$ the derivatives~$\partial_s^i$ of~$\partial_sf,X_if,f$ are bounded in~$L^2_sH^{40-i}(\mathcal Z)$ for~$i\le40$. This proves~\eqref{eq:line}.
\end{proof}

\subsection{A smooth approximate wave}\label{sec:trial}

The linearized oscillator~$\partial_\theta^2+\mathcal V$ annihilates~$P'$. At each power of~$h$ we remove the component of the error along~$P'$ by a correction of the phase (Theorem~\ref{prop:line}(i)), and the rest by a correction of the profile. After finitely many steps we smooth at the scale~$\sqrt h$.

For a graph~$\psi(h,\Theta,y)$ and a function~$V(h,\Theta,y,\theta)$ of period~$2\pi$ in~$\theta$ let~$\mathcal E(\psi,V)$ be the right side of~\eqref{eq:scalar}, with independent variables~$h,\theta$ and~$\partial_\tau=\frac{1}{\eps}\Omega\cdot\partial_\Theta-\delta h\partial_h$. In the coordinates~$(\hat t,y)$ we have~$t\partial_t=-\partial_{\hat t}-y\cdot\nabla_y$ and~$t\partial_{x_i}=\partial_{y_i}$, and~$\log A=\alpha(\hat t+\log(tm)-\log h)$. The powers of~$t$ cancel. As long as~$\hat t_\tau,tm>0$, the coefficients of~$\mathcal E$ are therefore smooth functions of~$h,y$ and of the derivatives of~$\psi$ of order at most three. They contain no negative power of~$h$.

\begin{lemma}[Finite corrections]\label{lem:trial}
Let~$n$ be larger than an absolute constant, and let~$\eps$ and then~$\delta>0$ be sufficiently small. There are real functions~$f_i(\Theta,y)$ for~$2\le i\le199$ and~$V_i(\Theta,y,\theta)$ for~$2\le i\le200$ on~$\kappa\ge-\frac{1}{4}$, of period~$2\pi$ in~$\theta$ and with bounded derivatives of order at most~$2000$, such that
\[ \psi=\psi_\delta+\sum_{i=2}^{199}h^if_i,\qquad V=P+\sum_{i=2}^{200}h^iV_i \]
satisfy, with all derivatives of order at most~$1000$ in~$\Theta,y,\theta$ and~$h\partial_h$ and for small~$h>0$,
\begin{equation} \label{eq:corrections}
 \mathcal E(\psi,V)=O(h^{201})\,.
\end{equation}
\end{lemma}

\begin{proof}
On~$h^if_i$ the derivative~$\partial_\tau$ acts as~$h^i(\partial_\tau-i\delta)f_i$. The linear part of~$\mathcal B_\delta(\psi)$ in~$h^if_i$ is therefore~$h^i\mathcal B_{\delta,i\delta}'(\psi_\delta)f_i$, see~\eqref{eq:shifted-acoustic}. Since~$P''+P^p=0$, $\mathcal B_\delta(\psi_\delta)=0$ and~$\mathcal DP'=0$, the coefficient of~$h^i$ in~$\mathcal E(\psi,V)$ vanishes for~$i=0,1$. For~$2\le i\le200$ it is
\[ (\partial_\theta^2+\mathcal V)V_i+P'\,\mathcal B_{\delta,(i-1)\delta}'(\psi_\delta)f_{i-1}+S_i\,, \]
where~$f_1=0$ and~$S_i$ contains only~$f_j$ with~$j\le i-2$ and~$V_j$ with~$j\le i-1$. We have~$S_2=P\,\frac{\Box A}{m^2A}$ at~$\psi_\delta$, which is orthogonal to~$P'$ in~$\theta$. For~$i\ge3$ we solve
\[ \mathcal B_{\delta,(i-1)\delta}'(\psi_\delta)f_{i-1}=-\frac{\langle S_iP'\rangle_\theta}{\langle(P')^2\rangle_\theta} \]
by Theorem~\ref{prop:line}(i), with the shifts~$2\delta,\dots,199\delta$. The remaining equation for~$V_i$ has a right side orthogonal to~$P'$. By Lemma~\ref{lem:second-solution} the solutions of~$X''+\mathcal VX=0$ are spanned by~$P'$ and~$\alpha P+\theta P'$, and the second one is not periodic. So the periodic self-adjoint problem has the kernel~$P'$, and there is a unique real periodic solution~$V_i$ with~$\langle V_iP'\rangle_\theta=0$. It depends linearly on the right side, with bounds in every~$C^j$, also for derivatives in the parameters~$\Theta,y$.

We count derivatives. If the functions~$f_{j-1},V_j$ with~$j<i$ are of class~$C^r$, then~$S_i\in C^{r-3}$, hence~$f_{i-1}\in C^{r-63}$ and~$V_i\in C^{r-65}$. So each of the finitely many steps costs at most~$65$ derivatives, and~$2000$ remain at the end if~$\psi_\delta$ has sufficiently many. Only finitely many orders occur in Theorem~\ref{prop:line}(i), so one~$\delta$ serves for all steps. Finally~$\mathcal E(\psi,V)$ is a smooth function of~$h$ near~$h=0$ whose coefficients through order~$200$ vanish, and Taylor's formula proves~\eqref{eq:corrections}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:approx-wave}]
\emph{Smoothing.} By Lemma~\ref{lem:extension} we extend~$\psi_\delta,f_i,V_i$ a short distance beyond~$\kappa=-\frac{1}{4}$ with~$2000$ bounded derivatives. We convolve them in all variables~$\Theta,y,\theta$ with a real kernel which is rescaled to the length~$\sqrt h$. The kernel is smooth with compact support, integral one and vanishing moments of orders~$1$ to~$800$. A linear combination of~$801$ dilations of one bump function has these properties. The function~$P$ is not changed. Let~$\psi_h$ and~$V$ be the sums in Lemma~\ref{lem:trial} with the smoothed coefficients. By Taylor's formula the smoothing changes each coefficient by~$O(h^{400})$ with derivatives of order at most~$300$ in its variables and in~$h\partial_h$, because~$h\partial_h$ acts on the kernel as a dilation and preserves the vanishing moments. On the other hand, for every~$j\ge0$ the derivatives in~$y$ of order~$j$ of the smoothed coefficients are at most~$C_jh^{-\frac{j}{2}}$, also after~$200$ further derivatives in~$\Theta,y,\theta$ and~$h\partial_h$.

\emph{Part~\textup{(i)}.} The first two bounds in~\eqref{eq:trial} hold because the sums start with~$h^2$ and the smoothing changes~$\psi_\delta$ by~$O(h^{400})$. Since~$\mathcal E(\psi_h,V)$ depends smoothly on the derivatives of~$\psi_h,V$ of order at most three, it differs from~\eqref{eq:corrections} by~$O(h^{400})$ with derivatives of order at most~$150$. All derivatives in~$y$ of order~$j$ of~$\mathcal E(\psi_h,V)$, $\psi_h$, $V$ and~$h^{-2}(V-P)$ are at most~$C_jh^{-\frac{j}{2}}$ by the chain rule.

\emph{Part~\textup{(ii)}.} Insert~$h=h_0e^{-\delta\tau}$, $\Theta=\frac{\Omega \tau}{\eps}$, $\theta=\frac{1}{\delta h}$ for~$\tau\ge0$. For functions which do not contain~$\theta$, such as~$\psi_h$, the total derivative~$\partial_\tau$ is then the one used in~$\mathcal E$. The dependence on~$\theta$ is taken into account in~\eqref{eq:scalar}. By~(i) and~(P1) the bounds for~$\hat t_\tau$ and~$tm$ and the sign of~$\tau_t$ carry over from~$\psi_\delta$ to~$\psi_h$ if~$\overline h$ is small.

\emph{Part~\textup{(iii)}.} At fixed~$\tau$ the angle~$\theta$ does not depend on~$y$. By~\eqref{eq:scalar} the left side of~\eqref{eq:residual} is~$h^{-2}\mathcal E(\psi_h,V)$, and the claims follow from~(i).

\emph{Part~\textup{(iv)}.} The operator~$\Box$ is symmetric in~$L^2(dt\,dx)$. Since~$dt\,dx=e^{-4\hat t}\hat t_\tau\,d\tau\,dy$ and~$\hat t=\tau+\psi_h$, the operator~$f\mapsto\frac{1}{m^2A}\Box(Af)$ is symmetric with respect to the density
\[ m^2A^2e^{-4\hat t}\hat t_\tau=h^{-2\alpha}e^{-2(1-\alpha)\hat t}(tm)^{2+2\alpha}\hat t_\tau=h_0^{-2\alpha}e^{-2c_\delta\tau}\sigma \]
in~$d\tau\,dy$. Conjugation with the square root of this density gives a real symmetric operator in~$L^2(d\tau\,dy)$, namely~$e^{-c_\delta\tau}\mathcal Le^{c_\delta\tau}$ without its potential term. By~\eqref{eq:metric} its principal part is that of~$D^2+M$. As~$D^2+M$ is also real and symmetric, the difference is symmetric of order at most one, hence it is multiplication by a real function. Let~$\mathcal V_1$ be the sum of this function and of~$ph^{-2}(V^{p-1}-P^{p-1})$. Since~$\frac{pu_{\rm app}^{p-1}}{m^2}=ph^{-2}V^{p-1}$, we have
\[ e^{-c_\delta\tau}\mathcal Le^{c_\delta\tau}=D^2+M+h^{-2}\mathcal V+\mathcal V_1\,. \]
For~$c=c_\delta+\gamma$ we obtain~$\mathcal L_c=e^{c\tau}(D^2+M+h^{-2}\mathcal V+\mathcal V_1)e^{-c\tau}=(D-c)^2+M+h^{-2}\mathcal V+\mathcal V_1$, and~$D^*=-D$ gives~\eqref{eq:adjoint}.

The covectors~$dy_i-\mathbf b^id\tau$ and~$d\tau$ are independent for~$\psi_\delta$, uniformly on the compact set~$\T^2\times\{\kappa\ge-\frac{1}{4}\}$. Hence~$b^{ij}$ is uniformly positive for~$\psi_\delta$ and, for small~$\overline h$, for~$\psi_h$. The functions~$\mathbf b,b^{ij},\sigma^{\pm\frac{1}{2}}$ depend smoothly on~$y$ and the derivatives of~$\psi_h$ of order at most one, and the first part of~$\mathcal V_1$ on derivatives of order at most three. With~(i) this gives the bounds for these functions and their derivatives, and the bounds for~$h^{-2}(V-P)$ give those for the second part of~$\mathcal V_1$. The derivatives of~$\mathcal V_1$ in~$\tau$, which contain~$\frac{d\theta}{d\tau}=\frac{1}{h}$, are not claimed to be bounded.
\end{proof}

We collect the properties of the coefficients which the following sections use.

\begin{corollary}[Coefficients]\label{cor:wave-coefficients}
After decreasing~$\overline h$ the following holds for~$0<h_0\le \overline h$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item Parts~\textup{(ii)} to~\textup{(iv)} of Proposition~\textup{\ref{prop:approx-wave}} hold with the same constants if we insert~$\Theta=\frac{\Omega \tau}{\eps}+\Theta_0$ and~$\theta=\frac{1}{\delta h}+\theta_0$ with arbitrary constants~$\Theta_0,\theta_0$.
\item The functions~$\mathbf b,b^{ij},\sigma^{\pm\frac{1}{2}}$ formed with~$\psi_h$ differ from those formed with~$\psi_\delta$ by~$O(h^2)$, with all derivatives of order at most~$100$ in~$(\tau,y)$.
\item Let~$\chi$ be a smooth function of~$\tau$ with~$\chi=0$ for~$\tau\le-1$ and~$\chi=1$ for~$\tau\ge0$. The graph~$\psi_\delta+\chi(\psi_h-\psi_\delta)$ over~$\R\times\{\kappa>-\frac{1}{8}\}$ equals~$\psi_h$ for~$\tau\ge0$ and satisfies the hypothesis of Theorem~\textup{\ref{prop:line}(ii)}. The functions~$\sigma^{\pm\frac{1}{2}}$ formed with this graph have bounded derivatives of order at most~$100$ in~$(\tau,y)$.
\item Let~$\chi$ be a smooth function of~$y$ with values in~$[0,1]$, with compact support in~$\kappa>-\frac{1}{4}$ and with~$\chi=1$ for~$\kappa\ge-\frac{1}{8}$. The functions
\begin{equation} \label{eq:extended-coefficients}
 \chi\mathbf b,\qquad\chi b^{ij}+(1-\chi)\delta^{ij},\qquad\chi\mathcal V_1
\end{equation}
extend the coefficients of~\eqref{eq:adjoint} from~$\kappa\ge-\frac{1}{8}$ to~$y\in\R^3$. They satisfy the same bounds, and the extended matrix is uniformly positive.
\end{enumerate}
\end{corollary}

\begin{proof}
The bounds in Proposition~\ref{prop:approx-wave}(i) are uniform in~$\Theta,\theta$, and only the derivatives~$\frac{d\theta}{d\tau}=\frac{1}{h}$, $\partial_\tau\Theta=\frac{\Omega}{\eps}$ were used. This proves~(i). Part~(ii) follows from~$\psi_h-\psi_\delta=O(h^2)$, since the functions depend smoothly on~$y$ and on the first derivatives of the graph. If~$h_0$ is so small that~$h_0e^\delta$ is admissible in Proposition~\ref{prop:approx-wave}(i), then~$\psi_h$ is defined for~$\tau\ge-1$, and~$\chi(\psi_h-\psi_\delta)=O(h_0^2)$ in~$C^{48}$. This proves~(iii). Part~(iv) is clear, because the potential~$h^{-2}\mathcal V$ does not depend on~$y$ and a convex combination of positive matrices is positive.
\end{proof}
\section{Trajectories and invariant measures}\label{sec:trajectories}

If~\eqref{eq:basic-adjoint} fails for arbitrarily small~$h_0$, then there are functions~$w$ whose gradients do not tend to zero in~$L^2$ although~$\mathcal L_{c_*}^*w$ does. Section~\ref{sec:transport} describes the limit of~$|\nabla_yw|^2$ by a finite measure on positions and frequencies. It is transported along certain curves, the trajectories, and the present section studies only these curves.

A trajectory follows a localized solution of~$\mathcal L_c^*w=0$ along the phase surfaces and across them. At a fixed frequency~$k$ this solution is, up to smaller terms, a solution~$X$ of Hill's equation~\eqref{eq:hill} in the fast variable. After averaging, the derivatives along the phase surfaces fall on the mean of~$|X|^2$, and the normal derivative~$\mathcal D$ falls on the current~$\frac{1}{k}\operatorname{Im}(\overline XX')$. So the phase alone determines the motion along the surfaces, while the velocity across them is, up to its sign, the quotient~$v$ of the current and the mean of~$|X|^2$. For the solutions~$\Psi_\pm$ in Theorem~\ref{prop:gaps}, which travel in one direction, $v$ is determined by~$k$. For a superposition of the two it can have every value in between, including zero, and nothing tells us in what proportion the two occur at a given point. At small and at large frequencies the two directions are transported separately, each with a known value of~$v$. Otherwise we know only a bound for~$v$. We therefore call~$v$ the \emph{control} and admit every bounded measurable function.

Trajectories transport no finite measure (Corollary~\ref{cor:ray-measure}), because each of them moves, toward one of its ends, in one direction of time on average (Proposition~\ref{prop:paths}). The reason is geometric. Consider a trajectory which never leaves the ball~$\kappa\ge-\frac{1}{8}$. Near the cone it is never nearly tangent to a sphere~$|x|=\mathrm{const.}$, and farther inside the radial component of its covector can change only from inward to outward. If we follow the trajectory in a suitable direction, this component therefore points outward from some moment on. Since the trajectory stays in the ball, the drift, which is proportional to~$v$, must compensate for the outward motion, and this gives the mean of~$v$ a sign. This is the only place where we use the properties~(P2) to~(P5) of Theorem~\ref{prop:phase-geometry}.

The statements are in Section~\ref{sec:rays}. Sections~\ref{sec:null-lines} to~\ref{sec:rate} prove Proposition~\ref{prop:paths} and can be skipped on a first reading. Section~\ref{sec:measure-curve} deduces the corollary.

In this section~$C,c>0$ are absolute constants, which may depend on the absolute constants~$C_0,k_+$ below. We write~$o(1)$ for quantities which tend to zero as~$\eps\to0$ for fixed constants in rows~1 to~6 of Table~\ref{tab:constants}, uniformly on all trajectories, and~$B$ for exponents which do not depend on~$\eps$ and may increase from one formula to the next. By~\eqref{eq:scale} we have~$\alpha=L^{-1}e^{-\frac{1}{\eps}}$, so~$\eps^{-B}\alpha^c=o(1)$ for all~$c>0$.

\subsection{The trajectories}\label{sec:rays}

Let~$\mathbf b$ and~$b^{ij}$ be the coefficients~\eqref{eq:metric} of the graph~$\psi_\delta$ from Theorem~\ref{prop:phase-geometry}. They are functions of~$\Theta\in\T^2$ and of the point~$y$ in the ball~$\kappa\ge-\frac{1}{4}$, and~$\partial_\tau=\frac{1}{\eps}\Omega\cdot\partial_\Theta$. For a covector~$\zeta\ne0$ dual to~$y$ put
\[ k=(b^{ij}\zeta_i\zeta_j)^{\frac{1}{2}},\qquad \{f,g\}=\partial_\zeta f\cdot\partial_yg-\partial_yf\cdot\partial_\zeta g,\qquad \mathfrak e=\frac{\{k,\mathbf b\cdot\zeta\}-\partial_\tau k}{k}\,. \]
The covector~$\zeta$ stands for~$h\xi$, where~$\xi$ is the Fourier variable, and~$\partial_\tau h=-\delta h$. The derivative in the slow time is therefore
\begin{equation} \label{eq:slow-flow}
 \mathcal T=\partial_\tau+\{\mathbf b\cdot\zeta,\cdot\}-\delta\zeta\cdot\partial_\zeta,\qquad \mathcal Tk=-(\mathfrak e+\delta)k\,.
\end{equation}
For a real number~$v$ we consider the vector field
\begin{equation} \label{eq:ray}
 Z_v=\{k,\cdot\}-v\mathcal T,\qquad Z_v\log k=(\delta+\mathfrak e)v\,.
\end{equation}
The second formula holds because~$\{k,k\}=0$. The first term of~$Z_v$ is the motion at a fixed slow time and does not contain the control~$v$.

The functions~$k$ and~$\mathbf b\cdot\zeta$ are homogeneous of degree one in~$\zeta$, and~$\mathfrak e$ is homogeneous of degree zero. We use the direction~$\frac{\zeta}{|\zeta|}$ and~$k$ as coordinates for~$\zeta$. The components of~$Z_v$ in the variables~$\Theta,y,\frac{\zeta}{|\zeta|}$ do not depend on~$k$, so by~\eqref{eq:ray} the field extends to~$k=0$ and~$k=\infty$ and is tangent there. A \emph{trajectory} is a locally absolutely continuous curve
\[ \varsigma\longmapsto\Big(\Theta,y,\frac{\zeta}{|\zeta|},k\Big),\qquad \kappa(y)\ge-\frac{1}{8}\,, \]
whose derivative is~$Z_v$ for almost every~$\varsigma$, with a measurable control~$v=v(\varsigma)$ and~$|v|\le C_0$. It is \emph{complete} if it is defined for all~$\varsigma\in\R$. A dot denotes~$\frac{d}{d\varsigma}$. Along a trajectory we can write~$\Theta=\frac{\Omega \tau}{\eps}+\Theta_0$ with a constant~$\Theta_0\in\T^2$ and a function~$\tau$ with~$\dot \tau=-v$. The graph~$\psi_\delta(\frac{\Omega \tau}{\eps}+\Theta_0,y)$ satisfies~(P1) to~(P5) for every~$\Theta_0$, with the same constants. If the parameter~$\varsigma$, the covector~$\zeta$ and the control~$v$ change their signs at the same time, a trajectory is mapped to a trajectory, since~$k$ is even and~$\mathbf b\cdot\zeta$ is odd in~$\zeta$. We call this the \emph{reversal} of the trajectory. The rate~$\mathfrak e$ does not change.

\begin{proposition}\label{prop:paths}
Let~$C_0,k_+>2$ be absolute constants, let~$k_-=\frac{1}{8}$, and let~$0<\eta_*\le1$ with~$C_0\eta_*<\frac{1}{4}$. In Theorem~\ref{prop:phase-geometry} let~$B_*\ge3$, let~$d_0$ be sufficiently large, and let~$\Lambda$ be sufficiently large in terms of~$C_0,k_+,d_0$. Let~$\eps$ be sufficiently small in terms of rows~$1$ to~$6$ of Table~\ref{tab:constants}, and let~$0<\delta\le\delta_*$ and~$\delta<\frac{1}{4}$. Consider a complete trajectory of one of the following classes, where the conditions on~$v$ hold for almost every~$\varsigma$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item We have~$k\ge1$, and~$k$ is bounded. On every interval on which~$k>k_+$ the control is constant, equal to~$1$ or to~$-1$.
\item We have~$0\le k\le k_+$. On every interval on which~$k<k_-$ there is a sign~$\pm$ such that~$|v\mp\sqrt\ell|$ is at most~$C_0\alpha$ and at most a fixed function of~$k$ which tends to zero as~$k\to0$, and~$v=\pm\sqrt\ell$ if~$k=0$.
\end{enumerate}
Then the trajectory or its reversal satisfies
\begin{equation} \label{eq:path-average}
 \liminf_{r\to\infty}\frac{1}{r}\int_0^rv\,d\varsigma>0
\end{equation}
and, for every~$c\ge\frac{3}{4}$,
\begin{equation} \label{eq:path-weight}
 \limsup_{r\to\infty}\frac{1}{r}\int_0^r(2c+\mathfrak e)v\,d\varsigma>0\,.
\end{equation}
Moreover there is a constant~$C_p$, depending on rows~$1$ to~$8$ of Table~\ref{tab:constants}, with the following property. If the control of a trajectory is constant on an interval~$I$, equal to~$1$ or to~$-1$, then
\begin{equation} \label{eq:null-growth}
 \int_I\mathfrak e\,d\varsigma\ge|I|-C_p\,.
\end{equation}
Here the trajectory need not be complete, and~$k=0$ and~$k=\infty$ are allowed.
\end{proposition}

In Section~\ref{sec:transport} we use the following numbers. By Theorem~\ref{prop:gaps}(iii) we can choose~$C_0>2$ such that~$|\frac{1}{\nu'(k)}-\sqrt\ell|\le C_0\alpha$ for~$0<k<k_-$, and such that~$C_0$ is at least~$2\pi$ times the constant in the bound~\eqref{eq:current-bound} for the current. We take~$k_+>\max(2C_{\rm gap},10^9)$.

The next statement concerns measures on the set of states~$(\Theta,y,\frac{\zeta}{|\zeta|},k)$ with~$\kappa\ge-\frac{1}{8}$ and~$0\le k<\infty$. A test function is a smooth function of these variables, defined also for~$y$ in a neighborhood of the ball~$\kappa\ge-\frac{1}{8}$.

\begin{corollary}\label{cor:ray-measure}
Let the constants be as in Proposition~\ref{prop:paths} and let~$c\ge\frac{3}{4}$. Let~$\mu$ be a finite positive measure on the set of states whose support is contained in~$1\le k\le C$ for some~$C$ \textup{(class (i))} or in~$0\le k\le k_+$ \textup{(class (ii))}. Let~$v$ be a measurable function with~$|v|\le C_0$ and
\begin{equation} \label{eq:measure-ray}
 \int(Z_vf+qf)\,d\mu=0,\qquad q=(2c+\mathfrak e)v\,,
\end{equation}
for all test functions~$f$. In the set~$\{k>k_+\}$ in class~\textup{(i)} and in the set~$\{k<k_-\}$ in class~\textup{(ii)} the measure is a sum~$\mu=\mu_++\mu_-$ of two positive measures with separate controls~$v_\pm$. In class~\textup{(i)} we have~$v_\pm=\pm1$. In class~\textup{(ii)} $|v_\pm\mp\sqrt\ell|$ is at most~$C_0\alpha$ and at most a function of~$k$ which tends to zero as~$k\to0$, and~$v_\pm=\pm\sqrt\ell$ at~$k=0$. In this set the integral in~\eqref{eq:measure-ray} is the sum of the integrals for~$\mu_+$ and~$\mu_-$, and for functions~$f$ with support in this set each of the two integrals vanishes. Then~$\mu=0$.
\end{corollary}

The test functions need not vanish at the boundary~$\kappa=-\frac{1}{8}$, so~\eqref{eq:measure-ray} allows no flux through it.

\subsection{Null lines}\label{sec:null-lines}

If~$v=\pm1$, the trajectories are the null lines of the wave equation, and we can compute~$k$. This gives~\eqref{eq:null-growth} and a bound for~$k$ near the cone in class~(i).

Let~$v\in\{1,-1\}$ be constant on an interval, and let~$0<k<\infty$. Since~$\dot \tau=-v$, we can use~$\tau$ as a parameter, and by~\eqref{eq:ray} the curve~$(y,e^{\delta\tau}\zeta)$ solves Hamilton's equations for the function~$\mathbf b\cdot\zeta-vk$. We compare with the wave operator. For~$\beta=\zeta_\tau\,d\tau+\zeta\cdot dy$ the definition~\eqref{eq:metric} gives
\[ \frac{[\beta,\beta]}{m^2}=(\zeta_\tau+\mathbf b\cdot\zeta)^2-k^2=(\zeta_\tau+\mathbf b\cdot\zeta-vk)(\zeta_\tau+\mathbf b\cdot\zeta+vk)\,. \]
On the set~$\zeta_\tau+\mathbf b\cdot\zeta=vk$ the second factor is~$2vk\ne0$. Hence our curve, with~$\zeta_\tau=vk-\mathbf b\cdot\zeta$, is an integral curve of the Hamilton field of~$[\beta,\beta]$ up to its parametrization. In the coordinates~$(t,x)$ this function has constant coefficients. The curve is therefore a straight line, and~$e^{\delta\tau}\beta$ is constant along it. There are a unit vector~$e\in\R^3$ and a number~$\varkappa>0$ such that~$x$ is an affine function of~$t$ with~$\frac{dx}{dt}=e$ and~$e^{\delta\tau}\beta=\pm\varkappa(-dt+e\cdot dx)$. The value of~$\beta$ on the vector field~$\mathcal D=m^{-2}(\tau_t\partial_t-\nabla_x\tau\cdot\nabla_x)$ is~$\zeta_\tau+\mathbf b\cdot\zeta=vk$. This gives
\begin{equation} \label{eq:null-frequency}
 k=\varkappa e^{-\delta\tau}\,\frac{|\tau_t|-e\cdot\nabla_x\tau}{[\tau,\tau]}\,.
\end{equation}
The numerator is positive, since~$\tau_t<0$ and~$|\tau_t|>|\nabla_x\tau|$. It is~$-\frac{d\tau}{dt}$ along the line, so~$\tau$ decreases when~$t$ increases.

\begin{proof}[Proof of~\eqref{eq:null-growth}]
The motion of~$(\Theta,y,\frac{\zeta}{|\zeta|})$ and the rate~$\mathfrak e$ do not depend on~$k$. We may therefore assume~$0<k<\infty$. From~$\hat t=\tau+\psi_\delta(\tau,y)$ we compute~$t|\tau_t|=\frac{1-y\cdot\nabla_y\psi_\delta}{\hat t_\tau}$ and~$t\nabla_x\tau=-\frac{\nabla_y\psi_\delta}{\hat t_\tau}$. By~(P1) these functions are bounded, and~$t^2[\tau,\tau]=(tm)^2$ is bounded below. The quotient in~\eqref{eq:null-frequency} lies between~$(|\tau_t|+|\nabla_x\tau|)^{-1}$ and~$(|\tau_t|-|\nabla_x\tau|)^{-1}$, so it is comparable to~$t=e^{-\tau-\psi_\delta}$. Consequently~$\log k+(1+\delta)\tau$ changes by at most~$C_p$ on the interval. Since~$\dot \tau=-v$, the left side of the second formula in~\eqref{eq:ray} has the integral~$(1+\delta)v|I|+O(C_p)$ over~$I$, and the right side has the integral~$v\delta|I|+v\int_I\mathfrak e\,d\varsigma$.
\end{proof}

In class~(i) the bound for~$k$ is not absolute. Near the cone there is an absolute one.

\begin{lemma}\label{lem:light}
There is an absolute constant~$C_*\ge1$ with the following property. For every~$A\ge2$ and all sufficiently small~$\eps$, depending also on~$A$, every complete trajectory of class~\textup{(i)} satisfies~$k\le C_*k_+$ at all points with~$\kappa\le A$.
\end{lemma}

\begin{proof}
As long as~$k>k_+$, the trajectory follows a null line, along which we can compute~$k$. If~$k>C_*k_+$ at a point with~$\kappa\le A$, we follow this line in a suitable direction and find that~$k$ stays above~$k_+$ until the trajectory leaves the ball or~$k$ tends to infinity. Both are impossible. The constants in this proof do not depend on~$C_0$, $k_+$ or~$A$. Put
\[ t_\pm=t\pm|x|,\qquad \tilde\kappa=1+\max(\kappa,0),\qquad z=1-e\cdot\frac{x}{|x|}\in[0,2]\,, \]
so that~$\kappa=\frac{t_-}{\alpha Lt_+}$. In the ball we have~$t\le t_+\le3t$.

\emph{Step 1: The frequency along a null line.} We claim
\begin{equation} \label{eq:null-bounds}
\begin{aligned}
 \frac{1}{C}\,\varkappa e^{-\delta\tau}t(z+L\tilde\kappa)&\le k\le C\varkappa e^{-\delta\tau}t(z+L\tilde\kappa)&&\text{for }-\frac{1}{8}\le\kappa\le\kappa_+\,,\\
 k&\ge\frac{1}{C}\,\varkappa e^{-\delta\tau}tL\kappa_+&&\text{for }\kappa\ge\kappa_+\,.
\end{aligned}
\end{equation}
Let~$\kappa\le\kappa_+$. We differentiate~$-\log t_+=\tau+\alpha G$ from~\eqref{eq:graph}. With~$R=2G_\kappa$ and~$|\nabla_x\omega|=\frac{J}{|x|}$ this gives
\[ \hat t_\tau t_+|\tau_t|=1+\frac{(1-\alpha L\kappa)R}{2L},\qquad \hat t_\tau t_+\frac{x}{|x|}\cdot\nabla_x\tau=-1+\frac{(1+\alpha L\kappa)R}{2L}\,, \]
and the part of~$\hat t_\tau t_+\nabla_x\tau$ orthogonal to~$x$ has length~$\frac{2\alpha J|\nabla_\omega G|}{1-\alpha L\kappa}\le C(\frac{\alpha}{L})^{\frac{1}{2}}$. The component of~$e$ orthogonal to~$x$ has length at most~$(2z)^{\frac{1}{2}}$. Hence
\[ \hat t_\tau t_+(|\tau_t|-e\cdot\nabla_x\tau)=2-z+\frac{Rz}{2L}-\frac{\alpha\kappa R}{2}(2-z)+O\Big(\Big(\frac{\alpha z}{L}\Big)^{\frac{1}{2}}\Big)\,. \]
By~(P3) the product~$R\tilde\kappa$ lies between two positive absolute constants, and~$\frac{L}{R}\le CL\kappa_+=o(1)$. Therefore~$2-z+\frac{Rz}{2L}$ is comparable to~$1+\frac{Rz}{L}$. The other two terms are~$o(1)(1+\frac{Rz}{L})$, since~$\kappa R\le C$ and~$\frac{\alpha z}{L}=\frac{\alpha}{R}\cdot\frac{Rz}{L}$. By~\eqref{eq:m-outer} we have~$[\tau,\tau]=\frac{\hat W}{L\hat t_\tau^2t_+^2}$ with~$\hat W=(2+o(1))R$. Inserting this in~\eqref{eq:null-frequency} proves the first line of~\eqref{eq:null-bounds}.

Let~$\kappa\ge\kappa_+$. The quotient in~\eqref{eq:null-frequency} is at least~$(|\tau_t|+|\nabla_x\tau|)^{-1}$. For the radial graph~$g_b$ we have~$\tau=-\frac{1}{2}\log(t_+t_-)-g_b(\rho)$ with~$\rho=\frac{1}{2}\log\frac{t_+}{t_-}$. The two quantities~$|\tau_t|\pm\frac{x}{|x|}\cdot\nabla_x\tau$ are then~$\frac{1-v_b}{t_-}=\frac{R_b}{Lt_+}$ and~$\frac{1+v_b}{t_+}$. By Lemma~\ref{lem:radial-bounds} we have~$R_b\le\frac{2}{\kappa_+}$, so both are at most~$\frac{2}{L\kappa_+t}$. In the coordinates~$(t,x)$ the unit vectors have length at most~$\frac{1}{t_-}$ in the metric~$d\hat t_{\HH}^2+d\rho^2+\sinh^2\!\rho\,\frac{d\omega^2}{J^2}$, where~$\hat t_{\HH}=-\frac{1}{2}\log(t_+t_-)$. Replacing~$g_b$ by~$g$ therefore changes the derivatives of~$\tau$ by at most~$\frac{C\alpha\eps^{B_*}}{t_-}\le\frac{C\eps^{B_*}}{L\kappa_+t}$, by~(P2) and~$t_-=\alpha L\kappa t_+$. This proves the second line.

We also need that
\begin{equation} \label{eq:a-log}
 |\tau+\log t|\le C
\end{equation}
in the whole ball. For~$\kappa\le\kappa_+$ the left side is~$|\alpha G+\log(1+|y|)|$, where~$\alpha G=o(1)$ by~(P3). For~$\kappa\ge\kappa_+$ it is~$|\log\cosh\rho-g|$. Here~$|g_b-\rho|\le C$ by~\eqref{eq:radial-primitive}, and~$g-g_b=o(1)$ by~(P2). Since~$\delta<\frac{1}{4}$, it follows that~$e^{-\delta\tau}$ is comparable to~$t^\delta$ with absolute constants.

\emph{Step 2: Large frequencies leave the ball or grow without bound.} Suppose that~$k>C_*k_+$ at a point of the trajectory with~$\kappa\le A$. We denote the quantities at this point by the index~$1$. As long as~$k>k_+$, the trajectory follows a null line. Along this line~$|x|$ is a convex function of~$t$, so~$z=1-\frac{d|x|}{dt}$ is nonincreasing in~$t$. Moreover
\[ \frac{dt_-}{dt}=z\ge0,\qquad \frac{d\kappa}{dt}=\frac{z-\alpha L\kappa(2-z)}{\alpha Lt_+}\,. \]

If~$z_1\ge L\tilde\kappa_1$, we follow the line in the direction of decreasing~$t$. Then~$z\ge z_1$, and as long as~$\kappa\le\kappa_1$ we have~$\alpha L\kappa(2-z)\le2\alpha L\tilde\kappa_1\le2\alpha z$ and thus~$\frac{d\kappa}{dt}\ge\frac{\tilde\kappa_1}{2\alpha t_+}$. So~$\kappa$ decreases and reaches~$-\frac{1}{8}$ while~$t$ changes by a factor~$1+O(\alpha)$. By~\eqref{eq:null-bounds} and~\eqref{eq:a-log} we have~$k\ge\frac{1}{C}\varkappa e^{-\delta\tau}tz\ge\frac{k_1}{C}$ on this part. If~$C_*>C$, the frequency stays above~$k_+$, and the trajectory leaves the ball. This is impossible for a complete trajectory.

If~$z_1<L\tilde\kappa_1$, we follow the line in the direction of increasing~$t$. Then~$t_-$ is nondecreasing, and~$t\tilde\kappa$ is comparable to~$t+\frac{1}{\alpha L}\max(t_-,0)$. Hence~$t\tilde\kappa\ge\frac{1}{C}t_1\tilde\kappa_1$ along the line. For small~$\eps$ we also have~$\kappa_+\ge1+A\ge \tilde\kappa_1$. In both regions of~\eqref{eq:null-bounds} we obtain~$k\ge\frac{1}{C}\varkappa e^{-\delta\tau}Lt_1\tilde\kappa_1\ge\frac{k_1}{C}$, and also~$k\ge\frac{1}{C}\varkappa e^{-\delta\tau}Lt$. If~$C_*>C$, the frequency stays above~$k_+$ as long as the trajectory is in the ball. A complete trajectory stays in the ball, so~$\tau\to-\infty$ by~$\dot \tau=-v$ and~$t\to\infty$ by~\eqref{eq:a-log}. Then~$k\to\infty$, which contradicts the boundedness of~$k$.
\end{proof}

\subsection{Equations of motion near the cone}\label{sec:cone-motion}

For~$-\frac{1}{4}\le\kappa\le\kappa_+$ we use on the surfaces~$\tau={\rm const}$ the coordinates
\[ r_+=2\big(\tau+\log(t+|x|)\big)=-2\alpha G(\tau,\kappa,\omega),\qquad \omega\in S_J\,, \]
and write~$\zeta=\zeta_+\,dr_++\sqrt\alpha\,\zeta_\omega\cdot d\omega$. Norms, duals and derivatives in~$\omega$ refer to the metric of~$S_J$. Since~$\partial_\kappa r_+=-\alpha R<0$, these are coordinates. Let~$\mathbf b_r=\mathcal Dr_+$ and~$\mathbf b_\omega=\mathcal D\omega$ be the components of the drift. These coordinates depend on~$\tau$, but~\eqref{eq:slow-flow} and~\eqref{eq:ray} keep their form if~$\partial_\tau$ is taken at fixed~$r_+,\omega$ and at fixed components of~$\zeta$. Indeed, $\partial_\tau+\{\mathbf b\cdot\zeta,\cdot\}$ is the lift of the field~$\mathcal D$ to the covectors of the surfaces~$\tau={\rm const}$, and~$\{k,\cdot\}$ is the Hamilton field of~$k$ on each surface.

\begin{lemma}\label{lem:cone-symbols}
Put~$\vartheta=\frac{b_J\hat t_\tau^2}{\hat W}$, with~$b_J,\hat W$ from~\eqref{eq:W-hat}. Then
\begin{equation} \label{eq:ray-symbols}
\begin{gathered}
 2-\mathbf b_r=\frac{2\hat t_\tau R}{\hat W},\qquad \mathbf b_\omega=\frac{\vartheta\nabla_\omega G}{\hat t_\tau},\qquad k_r=(2-\mathbf b_r)\zeta_+-\sqrt\alpha\,\mathbf b_\omega\cdot\zeta_\omega\,,\\
 k^2=k_r^2+\vartheta|\zeta_\omega|^2,\qquad \mathbf b\cdot\zeta=2\zeta_+-k_r\,.
\end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Put~$[f,g]_m=m^{-2}[f,g]$. By~\eqref{eq:metric} we have~$\mathcal Df=[\tau,f]_m$, and the matrix~$b$ takes the value~$\mathcal Df\,\mathcal Dg-[f,g]_m$ on the differentials of~$f$ and~$g$ along the surface. The function~$\hat t_+=-\log(t+|x|)=\tau+\alpha G$ is null, and
\[ [\hat t_+,\omega]=[\kappa,\omega]=0,\qquad [\kappa,\hat t_+]_m=-\frac{2}{\alpha Lm^2(t+|x|)^2}=-\frac{2\hat t_\tau^2}{\alpha\hat W}\,. \]
Here we used~\eqref{eq:m-outer}. The matrix~$[\omega_i,\omega_j]_m$ is~$-\frac{J^2}{m^2|x|^2}$ times the inverse metric of~$S_J$, and this factor is~$-\frac{\vartheta}{\alpha}$, since~$|x|=\frac{1}{2}(1-\alpha L\kappa)(t+|x|)$ and~$4J^2=\frac{(1-\alpha L)^2}{\alpha L}$. We take the products of~$d\hat t_+=\hat t_\tau\,d\tau+\frac{\alpha R}{2}\,d\kappa+\alpha\nabla_\omega G\cdot d\omega$ with~$d\hat t_+$ and with~$d\omega$. This gives~$[\tau,\hat t_+]_m=\frac{\hat t_\tau R}{\hat W}$ and the formula for~$\mathbf b_\omega$. As~$r_+=2(\tau-\hat t_+)$, we obtain~$\mathbf b_r=2-2[\tau,\hat t_+]_m$, $[r_+,r_+]_m=4(\mathbf b_r-1)$ and~$[r_+,\omega]_m=2\mathbf b_\omega$. Hence the entries of~$b$ are
\[ (2-\mathbf b_r)^2,\qquad -(2-\mathbf b_r)\mathbf b_\omega,\qquad \mathbf b_\omega\otimes\mathbf b_\omega+\frac{\vartheta}{\alpha}\,(\text{inverse metric of }S_J)\,, \]
and this is the formula for~$k^2$. The last formula follows from~$\mathbf b\cdot\zeta=\mathbf b_r\zeta_++\sqrt\alpha\,\mathbf b_\omega\cdot\zeta_\omega$.
\end{proof}

Let
\[ n=\frac{k_r}{k}\in[-1,1]\,. \]
This is the cosine of the angle between~$\zeta$ and~$dr_+$ in the metric~$b$, since the product of~$\zeta$ and~$dr_+$ is~$(2-\mathbf b_r)k_r$ and~$dr_+$ has length~$2-\mathbf b_r$. We denote by~$\partial_{r_+},\nabla_\omega,\partial_\tau$ the derivatives of~$\vartheta,\mathbf b_r,\mathbf b_\omega$ in the variables~$(\tau,r_+,\omega)$, and of~$\mathbf b\cdot\zeta$ also at fixed components~$\zeta_+,\zeta_\omega$. Derivatives of~$G$ and~$R$ refer to~$(\tau,\kappa,\omega)$ as before. From~\eqref{eq:ray-symbols} we have, for~$i=\tau,r_+,\omega$,
\begin{equation} \label{eq:k-derivative}
 \partial_ik=-n\,\partial_i(\mathbf b\cdot\zeta)+\frac{|\zeta_\omega|^2}{2k}\,\partial_i\vartheta\,.
\end{equation}
Inserting this in~\eqref{eq:ray} we obtain the equations of motion
\begin{equation} \label{eq:ray-motion}
 \dot r_+=(2-\mathbf b_r)n-v\mathbf b_r,\qquad \dot\omega=\frac{\vartheta\zeta_\omega}{\sqrt\alpha\,k}-(n+v)\mathbf b_\omega\,,
\end{equation}
\begin{equation} \label{eq:ray-mom}
\begin{aligned}
 \dot\zeta_+&=-\frac{|\zeta_\omega|^2}{2k}\,\partial_{r_+}\vartheta+(n+v)\,\partial_{r_+}(\mathbf b\cdot\zeta)+\delta v\zeta_+\,,\\
 \sqrt\alpha\,\dot\zeta_\omega&=-\frac{|\zeta_\omega|^2}{2k}\,\nabla_\omega\vartheta+(n+v)\nabla_\omega(\mathbf b\cdot\zeta)+\sqrt\alpha\,\delta v\zeta_\omega\,,
\end{aligned}
\end{equation}
with the covariant derivative of~$\zeta_\omega$ along the curve. We write~$\zeta_\omega$ also for the dual vector. For the rate, the two terms with~$n\mathbf b_\omega\cdot\nabla_\omega(\mathbf b\cdot\zeta)$ cancel, and with~$\frac{\vartheta|\zeta_\omega|^2}{k^2}=1-n^2$ we get
\begin{equation} \label{eq:rate-outer}
 \mathfrak e=\frac{n}{k}(2\partial_{r_+}+\partial_\tau)(\mathbf b\cdot\zeta)+\frac{\vartheta\zeta_\omega\cdot\nabla_\omega(\mathbf b\cdot\zeta)}{\sqrt\alpha\,k^2}-\frac{1-n^2}{2}(\partial_\tau+\mathbf b_r\partial_{r_+}+\mathbf b_\omega\cdot\nabla_\omega)\log\vartheta\,.
\end{equation}
We also need the derivative of~$n$. By~\eqref{eq:ray-symbols} and~\eqref{eq:k-derivative},
\[ \dot k_r=-(2-\mathbf b_r)\frac{|\zeta_\omega|^2}{2k}\,\partial_{r_+}\vartheta+\frac{|\zeta_\omega|^2}{2k}\,\mathbf b_\omega\cdot\nabla_\omega\vartheta-\frac{\vartheta\zeta_\omega\cdot\nabla_\omega(\mathbf b\cdot\zeta)}{\sqrt\alpha\,k}+v(2\partial_{r_+}+\partial_\tau)(\mathbf b\cdot\zeta)+\delta vk_r\,. \]
Since~$\dot n=\frac{\dot k_r}{k}-n(\delta+\mathfrak e)v$, the terms with~$\delta$ cancel and
\begin{equation} \label{eq:n-dot}
\begin{aligned}
 \dot n={}&\frac{1-n^2}{2}\big(-(2-\mathbf b_r-nv\mathbf b_r)\partial_{r_+}+nv\,\partial_\tau+(1+nv)\mathbf b_\omega\cdot\nabla_\omega\big)\log\vartheta\\
 &+\frac{(1-n^2)v}{k}(2\partial_{r_+}+\partial_\tau)(\mathbf b\cdot\zeta)-(1+nv)\frac{\vartheta\zeta_\omega\cdot\nabla_\omega(\mathbf b\cdot\zeta)}{\sqrt\alpha\,k^2}\,.
\end{aligned}
\end{equation}
The main term is the one with~$\partial_{r_+}\log\vartheta$, which is of size~$\frac{1}{\alpha}$. For small~$|n|$ its coefficient is close to~$-\frac{1}{2}$ for every control.

It remains to bound the coefficients. The change of variables is given by
\begin{equation} \label{eq:chart-change}
 \partial_{r_+}=-\frac{1}{\alpha R}\,\partial_\kappa,\qquad \nabla_\omega\to\nabla_\omega-\frac{2\nabla_\omega G}{R}\,\partial_\kappa,\qquad \partial_\tau\to\partial_\tau-\frac{2G_\tau}{R}\,\partial_\kappa\,,
\end{equation}
where on the right~$\kappa$ is an independent variable. By~\eqref{eq:ray-symbols}, (P3) and~$b_J=1+O(\alpha\eps^{-B})$ we have
\begin{equation} \label{eq:b-expansion}
 \vartheta=\frac{1}{2R}+O(\alpha\eps^{-B}),\qquad \mathbf b_r=1-\alpha\left(G_\tau+\frac{\kappa R}{2}+\frac{|\nabla_\omega G|^2}{2R}\right)+O(\alpha^2\eps^{-B})
\end{equation}
on~$-\frac{1}{4}\le\kappa\le\kappa_+$, and the same bounds hold for the first derivatives of the errors in~$(\tau,\kappa,\omega)$. Hence on~$-\frac{1}{8}\le\kappa\le A$, for fixed~$A\ge2$ and with constants~$C_A$ depending on~$A$,
\begin{equation} \label{eq:outer-coeff}
\begin{gathered}
 \partial_{r_+}\vartheta=\frac{R_\kappa}{2\alpha R^3}+O_A(1),\qquad |\nabla_\omega\vartheta|\le\frac{C_A}{\Lambda},\qquad |\partial_\tau\vartheta|\le C_A,\qquad |\mathbf b_r-1|\le C_A\alpha\,,\\
 |\partial_{r_+}(\mathbf b\cdot\zeta)|\le\frac{C_Ak}{\sqrt\alpha},\qquad |\nabla_\omega(\mathbf b\cdot\zeta)|\le C_A\sqrt\alpha\,k,\qquad |\partial_\tau(\mathbf b\cdot\zeta)|\le C_Ak,\qquad |\mathbf b_\omega|\le C_A\eps\,.
\end{gathered}
\end{equation}
Indeed, $|\zeta_+|+|\zeta_\omega|\le C_Ak$ by~\eqref{eq:ray-symbols}. The derivatives of~$\mathbf b_r$ are~$O_A(1)$ in~$r_+$ and~$O_A(\alpha)$ in~$\tau,\omega$, those of~$\mathbf b_\omega$ are~$O_A(\frac{1}{\alpha})$ in~$r_+$ and~$O_A(1)$ in~$\tau,\omega$, and the latter carry the factor~$\sqrt\alpha$ in~$\mathbf b\cdot\zeta$. All second derivatives of~$G$ which enter are bounded by~(P3). On~$2\le\kappa\le\kappa_+$ the same bounds hold with~$\eps^{-B}$ in place of~$C_A$. Moreover, on~$-\frac{1}{8}\le\kappa\le\kappa_+$,
\begin{equation} \label{eq:outer-absolute}
 \frac{\tilde\kappa}{C}\le\vartheta\le C\tilde\kappa,\qquad |\partial_{r_+}\log\vartheta|\le\frac{C}{\alpha},\qquad \alpha R\,|\partial_{r_+}\mathbf b_\omega|\le C,\qquad |\mathbf b_\omega|+\frac{|\nabla_\omega G|}{R}=o(1)\,,
\end{equation}
with~$\tilde\kappa=1+\max(\kappa,0)$ as before. The second bound uses~$\alpha\partial_{r_+}\log\vartheta=\frac{R_\kappa}{R^2}+o(1)$, the third~$\alpha R\,\partial_{r_+}\mathbf b_\omega=-\partial_\kappa\mathbf b_\omega$ and~$2\nabla_\omega G_\kappa=\nabla_\omega R$, and the last~$\kappa_+\eps=o(1)$.

\subsection{Trajectories tangent to a sphere}\label{sec:tangency}

We show that~$n$ stays away from zero in the region~$\kappa\le2$, where~$R_\kappa$ can change its sign. This is where the separation of the wave packets enters a second time. We fix the number~$n_0$ in row~$1$ of Table~\ref{tab:constants} by
\begin{equation} \label{eq:n-zero}
 n_0=\frac{1}{40\,C_0}\,.
\end{equation}

\begin{lemma}\label{lem:tangency}
Every complete trajectory of the classes~\textup{(i)} and~\textup{(ii)} satisfies~$|n|>n_0$ at all points with~$\kappa\le2$.
\end{lemma}

\begin{proof}
Suppose that~$|n|\le n_0$ and~$\kappa\le2$ at the parameter~$\varsigma=0$. If~$k(0)$ is small, the control is nearly constant and the trajectory leaves the ball. Otherwise the angular component of the covector is bounded below. The trajectory then follows a long arc on~$S_J$, and where this arc lies in~$\mathcal O$, the component~$\zeta_+$ changes by more than its possible size. The assumption is invariant under reversal.

\emph{Step 1: Small frequencies.} We show that~$k(0)\ge c_2$ with an absolute constant~$c_2\in(0,k_-]$. Let~$k(0)<c_2$, so that the trajectory is of class~(ii). After a reversal we have~$v=-1+O(\alpha)$ as long as~$k<k_-$. We use~\eqref{eq:outer-coeff} with~$A=3$. In~\eqref{eq:n-dot} we have~$2-\mathbf b_r-nv\mathbf b_r=1+n+O(\alpha)$, and all terms without~$\partial_{r_+}\log\vartheta$ are~$O(\alpha^{-\frac{1}{2}})$. In~\eqref{eq:ray-motion} we have~$\dot r_+=1+n+O(\alpha)$ and~$\dot\omega=O(\alpha^{-\frac{1}{2}})$. We differentiate~$r_+=-2\alpha G(\tau,\kappa,\omega)$ along the trajectory. As long as~$k<k_-$ and~$\kappa\le3$ this gives
\begin{equation} \label{eq:tangent-motion}
 \dot n=-\frac{(1-n)(1+n)^2}{2}\,\partial_{r_+}\log\vartheta+O(\alpha^{-\frac{1}{2}}),\qquad -\alpha R\dot\kappa=1+n+O(\alpha^{\frac{1}{2}})\,.
\end{equation}
Hence there is an absolute constant~$C_2\ge1$ with
\[ \dot n\ge-\frac{C_2}{\alpha}(1+n)^2-\frac{C_2}{\sqrt\alpha},\qquad -\dot\kappa\ge\frac{1+n}{C_2\alpha}-\frac{C_2}{\sqrt\alpha}\,. \]
The square is essential. As long as~$1+n\ge c_3=\frac{1}{4}e^{-3C_2^2}$, it follows that~$\kappa$ decreases with~$-\dot\kappa\ge\frac{c_3}{2C_2\alpha}$ and that
\[ \frac{d}{d\varsigma}\log(1+n)\ge-\frac{C_2}{\alpha}(1+n)-\frac{C_2}{c_3\sqrt\alpha}\ge C_2^2\dot\kappa-\frac{C}{\sqrt\alpha}\,. \]
In the ball~$\kappa$ can decrease by at most~$\frac{17}{8}$, and this takes at most the parameter time~$\frac{5C_2\alpha}{c_3}$. In this time~$\log(1+n)$ decreases by at most~$\frac{17}{8}C_2^2+O(\alpha^{\frac{1}{2}})$. Since~$1+n\ge\frac{1}{2}$ at the beginning, the bound~$1+n\ge c_3$ is not lost. By~\eqref{eq:rate-outer} we have~$|\mathfrak e|\le\frac{C}{\alpha}$ for~$\kappa\le3$, so~$k$ increases in this time by at most an absolute factor. If~$c_2$ is sufficiently small, $k<k_-$ is not lost either, and the trajectory leaves the ball, a contradiction. The case~$k=0$ is included, since~\eqref{eq:tangent-motion} does not contain~$k$.

\emph{Step 2: A long arc on the sphere.} Now let~$k(0)\ge c_2$. From~$\vartheta|\zeta_\omega|^2=(1-n^2)k^2$ and the bound for~$\vartheta$ we get~$|\zeta_\omega(0)|\ge2c_1$ with an absolute constant~$c_1>0$. We follow the trajectory for~$\varsigma\ge0$ as long as~$|\zeta_\omega|\ge c_1$ and~$\kappa\le A$. There~$k\le C_*k_+$, by Lemma~\ref{lem:light} in class~(i) and by definition in class~(ii). Since~$\frac{\tilde\kappa}{C}\le\vartheta\le\frac{k^2}{|\zeta_\omega|^2}$, we have~$\tilde\kappa\le C(\frac{C_*k_+}{c_1})^2$. The constant~$C_*$ does not depend on~$A$, so we can fix~$A$ such that this excludes~$\kappa=A$. In the rest of the proof constants may depend on~$A$.

By~\eqref{eq:ray-motion} the angular speed satisfies~$\frac{1}{C\sqrt\alpha}\le|\dot\omega|\le\frac{C}{\sqrt\alpha}$. By the second line of~\eqref{eq:ray-mom} and~\eqref{eq:outer-coeff} we have~$|\dot\zeta_\omega|\le C(\frac{1}{\Lambda\sqrt\alpha}+1)$. Over an arc of length at most~$2d_0$ the vector~$\zeta_\omega$ changes, up to parallel transport, by at most~$Cd_0(\frac{1}{\Lambda}+\sqrt\alpha)$. If~$\Lambda$ is large in terms of~$d_0$ and~$\eps$ is small, this is less than~$\frac{c_1}{100}$. So~$|\zeta_\omega|\ge c_1$ holds along an arc of length~$2d_0$ (Figure~\ref{fig:gaps}, right), and its unit tangent is close to the parallel transport of~$\frac{\zeta_\omega(0)}{|\zeta_\omega(0)|}$. In normal coordinates on a ball of radius~$3d_0$ the metric of~$S_J$ differs from the Euclidean metric by~$O(\frac{d_0^2}{J^2})$. The coordinate in the direction of~$\zeta_\omega(0)$ increases along the arc with a derivative of at least~$0.95$ with respect to the length.

The points of the arc in one ball of radius~$\frac{d_0}{4}$ therefore lie in a part of length at most~$0.6\,d_0$. Two different balls in the definition of~$\mathcal O$ have distance at least~$\frac{d_0}{2}$. If the arc meets two of them, it has a part of length at least~$\frac{d_0}{2}$ in~$\mathcal O$ between them. If it meets at most one, one of its two ends of length~$0.7\,d_0$ lies in~$\mathcal O$.

\emph{Step 3: The radial component.} On this part of the arc we have~$\kappa\le A$ and~$\omega\in\mathcal O$, so~$R_\kappa\le-c\eps^2$ by~\eqref{eq:phase-between} and~\eqref{eq:phase-far}, where~$c$ now depends also on~$c_{\mathcal O}$. By~\eqref{eq:outer-coeff} this gives~$\partial_{r_+}\vartheta\le-c\frac{\eps^2}{\alpha}$. The other terms in the first line of~\eqref{eq:ray-mom} are~$O(\alpha^{-\frac{1}{2}})$, and~$|\zeta_\omega|\ge c_1$. Hence~$\dot\zeta_+\ge c\frac{\eps^2}{\alpha}$ for small~$\eps$. The part has length at least~$\frac{d_0}{2}$ and lasts for a time of at least~$c\sqrt\alpha$. Therefore~$\zeta_+$ increases by at least~$c\,\eps^2\alpha^{-\frac{1}{2}}$, which tends to infinity as~$\eps\to0$. But~$|\zeta_+|\le Ck\le C$ by~\eqref{eq:ray-symbols}, a contradiction.
\end{proof}

\subsection{Motion through the center}\label{sec:center-motion}

For~$\kappa\ge2$ we show that the radial direction can change only from inward to outward. Up to~$\kappa_+$ this follows from~$R_\kappa<0$. Farther inside we compare with the radial graph. Its spheres~$\rho={\rm const}$ have positive mean curvature, so a trajectory which is tangent to a sphere turns outward. Since~$r_+,\omega$ are not coordinates near the axis, we need a function other than~$n$ there.

\begin{lemma}\label{lem:direction}
For all sufficiently small~$\eps$ there is a function~$\overline n(\Theta,y,\frac{\zeta}{|\zeta|})$ on the set~$\rho>0$, odd in~$\zeta$ and equal to~$n$ for~$\kappa\le\kappa_+$, such that the following holds along every trajectory. Where~$\rho>0$, the function~$\overline n$ is locally absolutely continuous, and
\begin{equation} \label{eq:direction-growth}
 \dot{\overline n}\ge\frac{1}{16}\qquad\text{for almost every }\varsigma\text{ with }\kappa\ge2\text{ and }|\overline n|\le n_0\,.
\end{equation}
If the trajectory passes through the axis~$\rho=0$ at~$\varsigma=\varsigma_1$, then~$\overline n<-n_0$ immediately before and~$\overline n>n_0$ immediately after~$\varsigma_1$.
\end{lemma}

\begin{proof}
\emph{Step 1: $2\le\kappa\le\kappa_+$.} Let~$|n|\le2n_0$. Then~$|nv|\le\frac{1}{20}$, so~$2-\mathbf b_r-nv\mathbf b_r\ge\frac{9}{10}-o(1)$. By~(P3) we have~$-\alpha\,\partial_{r_+}\log\vartheta=-\frac{R_\kappa}{R^2}+o(1)\ge c$. All other terms in~\eqref{eq:n-dot} are at most~$\eps^{-B}\alpha^{-\frac{1}{2}}$ in absolute value, so~$\dot n\ge\frac{c}{\alpha}$.

\emph{Step 2: The radial graph for~$\kappa\ge\kappa_+$.} Here we use the coordinates~$(\tau,\rho,\omega)$ and~$\hat t_{\HH}=\tau+g$. From~$\hat t_\tau\,d\tau=d\hat t_{\HH}-\nabla g\cdot dy$ and~\eqref{eq:m-interior} we obtain, in the hyperbolic metric~$d\rho^2+\sinh^2\!\rho\,\frac{d\omega^2}{J^2}$,
\begin{equation} \label{eq:core-symbols}
 \mathbf b\cdot\zeta=\frac{\hat t_\tau}{W}\nabla g\cdot\zeta,\qquad k^2=\hat t_\tau^2\left(\frac{|\zeta|^2}{W}+\frac{(\nabla g\cdot\zeta)^2}{W^2}\right),\qquad W=1-|\nabla g|^2\,.
\end{equation}
For the radial graph~$g_b$ this is the metric~$W_b^2d\rho^2+W_b\sinh^2\!\rho\,\frac{d\omega^2}{J^2}$ with~$W_b=1-v_b^2$. We write~$\zeta_\rho$ and~$\zeta_\omega$ for the components of~$\zeta$ with respect to the orthonormal coframe of this metric,
\[ \zeta=\zeta_\rho\,W_b\,d\rho+\zeta_\omega\cdot W_b^{\frac{1}{2}}\sinh\rho\,\frac{d\omega}{J},\qquad k_b=(\zeta_\rho^2+|\zeta_\omega|^2)^{\frac{1}{2}},\qquad n_c=\frac{\zeta_\rho}{k_b}\,. \]
So~$k_b$ and~$v_b\zeta_\rho$ are the functions~$k$ and~$\mathbf b\cdot\zeta$ of the radial graph. Let
\[ \mathfrak h=\frac{1}{W_b}\,\partial_\rho\log\big(W_b^{\frac{1}{2}}\sinh\rho\big)=\frac{1}{W_b}\left(\coth\rho-\frac{v_b\,\partial_\rho v_b}{W_b}\right) \]
be the mean curvature of the spheres~$\rho={\rm const}$. By~\eqref{eq:radial-frame}, by~$0<\partial_\rho v_b\le2(1-v_b)$ from Lemma~\ref{lem:center}, and by~$A_b\le1$ and~$e^{-2\rho}=\alpha L\kappa$ we have
\begin{equation} \label{eq:ray-core-lower}
 \mathfrak h\ge\frac{1}{(1+v_b)^2}\ge\frac{1}{4},\qquad \frac{\partial_\rho v_b}{W_b}\le\frac{2}{1+v_b}\le4\mathfrak h,\qquad W_b^2\mathfrak h\ge2e^{-2\rho}\ge2\alpha L\kappa_+\,.
\end{equation}

\emph{Step 3: Hamilton's equations in the frame.} Let~$F=k-v\,\mathbf b\cdot\zeta$ with~$v$ held fixed. Then~$Z_v=\{F,\cdot\}-v\partial_\tau+\delta v\,\zeta\cdot\partial_\zeta$, and in the coframe, which does not depend on~$\Theta$, we get
\[ \begin{gathered}
 W_b\,\dot\rho=\partial_{\zeta_\rho}F,\qquad \dot\zeta_\rho=-\frac{1}{W_b}\partial_\rho F+\mathfrak h\,\zeta_\omega\cdot\partial_{\zeta_\omega}F+\delta v\zeta_\rho\,,\\
 \dot\zeta_\omega=-\frac{J}{W_b^{\frac{1}{2}}\sinh\rho}\nabla_\omega F-\mathfrak h\,(\partial_{\zeta_\rho}F)\,\zeta_\omega+\delta v\zeta_\omega\,.
\end{gathered} \]
The terms with~$\mathfrak h$ come from the derivative of the coframe in~$\rho$. For the radial graph~$F=k_b-vv_b\zeta_\rho$. By~(P2) the function~$g-g_b$ and its derivatives are at most~$\alpha\eps^{B_*}$. Moreover~$W_b\ge\alpha$, so~$W=W_b(1+O(\eps^{B_*}))$, and
\[ |\zeta|^2=W_b^2\zeta_\rho^2+W_b|\zeta_\omega|^2,\qquad \nabla g\cdot\zeta=\big(v_b+O(\alpha\eps^{B_*})\big)W_b\zeta_\rho+O(\alpha\eps^{B_*}W_b^{\frac{1}{2}})\cdot\zeta_\omega\,. \]
Inserting this in~\eqref{eq:core-symbols} we find that the coefficients of~$k^2$ and~$\mathbf b\cdot\zeta$ in the components~$(\zeta_\rho,\zeta_\omega)$ differ from those of the radial graph by~$O(\alpha\eps^{B_*}W_b^{-1})$. For~$\rho\ge\frac{1}{4}$ the same bound holds for their first derivatives in the hyperbolic metric, because~$|\partial_\rho W_b|\le4W_b$. Comparing the two systems we get for~$\rho\ge\frac{1}{4}$
\begin{equation} \label{eq:ray-core}
\begin{aligned}
 W_b\,\dot\rho&=n_c-vv_b+o(1)\,,\\
 \dot n_c&=(1-n_c^2)\left((1-vv_bn_c)\mathfrak h+v\,\frac{\partial_\rho v_b}{W_b}\,n_c\right)+o(1)\,\mathfrak h\,.
\end{aligned}
\end{equation}
The error in the second line is at most~$C(\alpha\eps^{B_*}W_b^{-2}+\eps^{B_*}\mathfrak h)$, since~$\partial_\rho$ costs the factor~$W_b^{-1}$ in the frame. By the last bound in~\eqref{eq:ray-core-lower} we have~$\alpha\eps^{B_*}W_b^{-2}\le\frac{\eps^{B_*}}{2L\kappa_+}\mathfrak h$, and~$B_*\ge3$. For~$\rho\le\frac{1}{4}$ we use normal coordinates of the hyperbolic space at~$\rho=0$. There~$W_b\ge c$ by Lemma~\ref{lem:radial-bounds}(iii), and the functions~$k,\mathbf b\cdot\zeta$ and their first derivatives differ by~$O(\alpha\eps^{B_*})$ from those of the radial graph on~$|\zeta|=1$. The derivatives of~$n_c$ are~$O(\frac{1}{\rho})$ and~$\mathfrak h\ge\frac{c}{\rho}$, so~\eqref{eq:ray-core} holds there too.

If~$|n_c|\le2n_0$, then~$|vv_bn_c|\le\frac{1}{20}$ and~$|v\frac{\partial_\rho v_b}{W_b}n_c|\le\frac{1}{5}\mathfrak h$ by~\eqref{eq:n-zero} and~\eqref{eq:ray-core-lower}. Hence~$\dot n_c\ge\frac{1}{2}\mathfrak h\ge\frac{1}{8}$.

\emph{Step 4: Joining the two functions.} Let~$\chi$ be a smooth function of~$\frac{\kappa}{\kappa_+}$ which vanishes for~$\kappa\le\kappa_+$ and is equal to one for~$\kappa\ge\frac{11}{10}\kappa_+$. We set~$\overline n=\chi n_c+(1-\chi)n$. On~$\kappa_+\le\kappa\le\frac{11}{10}\kappa_+$ the coordinates~$(r_+,\omega)$ are still valid, $r_+=2(\rho-g)$, and~$W_b$ is comparable to~$\alpha$ by Lemma~\ref{lem:radial-expansion}. The number~$n$ is the cosine of the angle between~$\zeta$ and~$dr_+$ in the metric~$b$, and~$n_c$ is the cosine of the angle between~$\zeta$ and~$d\rho$ in the metric of the radial graph. In the coframe above, the differential~$\frac{1}{2}dr_+=(1-g_\rho)d\rho-\nabla_\omega g\cdot d\omega$ at fixed~$\tau$ has the components~$\frac{1}{1+v_b}+O(\eps^{B_*})$ and~$O(\alpha^{\frac{1}{2}}\eps^{B_*})$. Therefore~$n-n_c$ and its first derivatives in~$\tau$, in the hyperbolic metric and in the components of~$\frac{\zeta}{k_b}$ are~$O(\alpha\eps^{B_*}W_b^{-1})$. Along a trajectory the derivatives of~$\tau$, of~$\log\kappa$, of the point in the hyperbolic metric and of the components of~$\frac{\zeta}{k_b}$ are at most~$CW_b^{-1}$. Hence
\[ \dot{\overline n}=\dot n_c+(1-\chi)\frac{d}{d\varsigma}(n-n_c)+\dot\chi(n_c-n)=\dot n_c+O(\alpha\eps^{B_*}W_b^{-2})=\dot n_c+o(1)\,\mathfrak h\,. \]
If~$|\overline n|\le n_0$, then~$|n_c|\le2n_0$, and~\eqref{eq:direction-growth} follows for all~$\kappa\ge2$.

\emph{Step 5: The axis.} At~$\rho=0$ the drift of the radial graph vanishes and its metric is the Euclidean metric in normal coordinates~$y'$. So~$\dot y'=\frac{\zeta}{|\zeta|}+O(\rho+\alpha\eps^{B_*})$, for every control. The direction of~$\zeta$ is continuous at~$\varsigma_1$. Integration gives~$y'=(\varsigma-\varsigma_1)(\frac{\zeta}{|\zeta|}+O(\alpha\eps^{B_*})+o(1))$ as~$\varsigma\to\varsigma_1$. For small~$\eps$ the function~$n_c$ is thus close to~$-1$ immediately before and to~$1$ immediately after~$\varsigma_1$.
\end{proof}

\subsection{The direction of time}\label{sec:time-direction}

\begin{proof}[Proof of~\eqref{eq:path-average}]
By Lemmas~\ref{lem:tangency} and~\ref{lem:direction} the function~$\overline n$ of a complete trajectory of the classes~(i) and~(ii) takes values in~$[-n_0,n_0]$ only at points with~$\kappa>2$, and there it increases with a derivative of at least~$\frac{1}{16}$. At the axis it jumps from below~$-n_0$ to above~$n_0$. If~$\overline n>-n_0$ at some parameter, then~$\overline n$ increases until it reaches~$n_0$, and it cannot return below~$n_0$ afterwards. Hence either~$\overline n\le-n_0$ for all~$\varsigma$, or~$\overline n\ge n_0$ from some parameter on. In the first case the reversal has the second property. We assume~$\overline n\ge n_0$ for~$\varsigma\ge\varsigma_1$ and construct a bounded function~$F$ on~$\T^2$ times the ball such that
\begin{equation} \label{eq:F-growth}
 \dot F+v\ge\frac{n_0}{2}
\end{equation}
for almost all sufficiently large~$\varsigma$. Integration then gives~\eqref{eq:path-average}.

For~$\kappa\le\kappa_+$ let~$F=r_+=-2\alpha G$. By~\eqref{eq:ray-motion} and~\eqref{eq:b-expansion} we have~$\dot F=n-v+o(1)$, and~$n\ge n_0$.

For~$\kappa\ge\frac{11}{10}\kappa_+$ let~$F=F_c(\rho)$ with~$\partial_\rho F_c=W_b\max(v_b,\frac{n_0}{4C_0})^{-1}$. For~$\varsigma>\varsigma_1$ the trajectory does not meet the axis, since~$\overline n<-n_0$ immediately before the axis. If~$v_b\ge\frac{n_0}{4C_0}$, then~\eqref{eq:ray-core} gives~$\dot F=\frac{n_c}{v_b}-v+o(1)$, which implies~\eqref{eq:F-growth} because~$n_c\ge n_0$ and~$0<v_b<1$. If~$v_b\le\frac{n_0}{4C_0}$, then~$|vv_b|\le\frac{n_0}{4}$ and~$\dot F\ge\frac{4C_0}{n_0}\big(n_0-\frac{n_0}{4}-o(1)\big)\ge2C_0$. This also implies~\eqref{eq:F-growth}, because~$|v|\le C_0$ and~$n_0<C_0$.

On~$\kappa_+\le\kappa\le\frac{11}{10}\kappa_+$ let~$F=\chi F_c+(1-\chi)r_+$ with the function~$\chi$ of the preceding proof. Here~$r_+=2(\rho-g)$. We choose the constant in~$F_c$ such that~$F_c=2(\rho-g_b)$ at~$\kappa=\kappa_+$. Since~$1-v_b=O(\alpha)$ and
\[ \frac{W_b}{v_b}-2(1-v_b)=\frac{(1-v_b)^2}{v_b}=O(\alpha^2)\,, \]
we have~$F_c-r_+=O(\alpha^2+\alpha\eps^{B_*})$. The derivatives of~$\chi$ and of the point along the trajectory are~$O(\frac{1}{\alpha})$. Hence~$\dot\chi(F_c-r_+)=o(1)$, and~$\frac{d}{d\varsigma}r_+=2(1-v_b)\dot\rho+O(\eps^{B_*})=n_c-v+o(1)$ by~\eqref{eq:ray-core}. The same holds for~$F_c$, and~\eqref{eq:F-growth} follows.
\end{proof}

\subsection{The expansion rate}\label{sec:rate}

We prove~\eqref{eq:path-weight}. For~$0<k<\infty$ equation~\eqref{eq:ray} gives
\begin{equation} \label{eq:weight-identity}
 \int_{\varsigma_1}^{\varsigma_2}(2c+\mathfrak e)v\,d\varsigma=\log\frac{k(\varsigma_2)}{k(\varsigma_1)}+(2c-\delta)\int_{\varsigma_1}^{\varsigma_2}v\,d\varsigma\,,
\end{equation}
and~$2c-\delta>0$. In class~(i) the logarithm is bounded, and~\eqref{eq:path-weight} follows from~\eqref{eq:path-average}. In class~(ii) we orient the trajectory such that~\eqref{eq:path-average} holds. If~$k$ does not tend to zero as~$\varsigma\to\infty$, it is bounded below by a positive number on a sequence~$r_j\to\infty$, and~\eqref{eq:weight-identity} and~\eqref{eq:path-average} give~\eqref{eq:path-weight} on this sequence.

It remains to consider trajectories of class~(ii) with~$k\to0$ or~$k=0$. For these~$v$ has a fixed sign for large~$\varsigma$, which is positive by~\eqref{eq:path-average}, and~$v\to\sqrt\ell$ as~$\varsigma\to\infty$. We show that
\begin{equation} \label{eq:rate-average}
 \liminf_{r\to\infty}\frac{1}{r}\int_0^rv\,\mathfrak e\,d\varsigma>-\frac{1}{2}\,.
\end{equation}
Since~$2c\sqrt\ell\ge\frac{3}{2}$, this implies~\eqref{eq:path-weight}. In the core the rate~$\mathfrak e$ is almost nonnegative. Near the cone the trajectory is on average radial and close to the points with~$\kappa=\frac{1}{R}$. There~$\mathfrak e$ is close to~$1+\frac{\kappa R_\kappa}{R}$, and~(P5) bounds this from below by a derivative along the trajectory and a small constant.

\subsubsection*{The core} We claim that~$\mathfrak e\ge-C'\eps$ for~$\kappa\ge\kappa_+$, where~$C'$ depends on rows~1 to~6. A comparison with the radial graph as in~\eqref{eq:ray-core} would give errors of size~$\alpha\eps^{B_*}W_b^{-2}$, which can be large when~$\zeta$ is radial. We use instead a formula for~$\mathfrak e$ in terms of the graph. The matrix~$b$ defines a metric on the surfaces~$\tau={\rm const}$. Let~$U$ be the vector dual to~$\frac{\zeta}{k}$, a unit vector in this metric. By definition~$\mathfrak e=-\frac{1}{2k^2}(\partial_\tau+\{\mathbf b\cdot\zeta,\cdot\})k^2$. This is one half of the Lie derivative of the metric along~$\mathcal D$, evaluated at~$(U,U)$, since~$\mathcal D\tau=1$ and the flow of~$\mathcal D$ preserves the family of surfaces. By~\eqref{eq:m-interior} the spacetime metric with the inverse~$m^{-2}[\cdot,\cdot]$ is~$\frac{W}{\hat t_\tau^2}\,\overline g$, where~$\overline g$ is the difference of~$d\hat t_{\HH}^2$ and the hyperbolic metric. Its restriction to the surfaces is minus our metric, and~$\mathcal D=\frac{\hat t_\tau^2}{W}\nabla_{\overline g}\,\tau$. Therefore
\[ \mathfrak e=\mathcal D\log\frac{W^{\frac{1}{2}}}{\hat t_\tau}-\nabla^2_{\overline g}\tau(U,U)\,, \]
where~$U$ in the last term is the vector~$(dg(U),U)$ tangent to the surface.
We differentiate~$\tau(\tau_0+g(\tau_0,y),y)=\tau_0$ twice along a hyperbolic geodesic with velocity~$U$. As~$\partial_{\hat t_{\HH}}\tau=\frac{1}{\hat t_\tau}$, the Hessian of~$\tau$ is~$-\frac{1}{\hat t_\tau}\nabla^2g(U,U)$. With~$\mathcal D=\partial_\tau+\frac{\hat t_\tau}{W}\nabla g\cdot\nabla$ and~$\partial_\tau W=-2\nabla g\cdot\nabla\hat t_\tau$ we obtain
\begin{equation} \label{eq:core-rate}
 \mathfrak e=-\frac{\partial_\tau\hat t_\tau}{\hat t_\tau}-\frac{2\nabla g\cdot\nabla\hat t_\tau}{W}-\frac{\hat t_\tau}{W^2}\nabla^2g(\nabla g,\nabla g)+\frac{1}{\hat t_\tau}\nabla^2g(U,U)
\end{equation}
with hyperbolic derivatives on the right. The first two terms are~$O(\alpha\eps^{B_*}W_b^{-1})=O(\eps^{B_*})$ by~(P2).

Let~$\rho\ge\frac{1}{4}$. Then~$v_b\ge c$, and the unit vector~$e=\frac{\nabla g}{|\nabla g|}$ differs from~$\partial_\rho$ by~$O(\alpha\eps^{B_*})$. The length of~$U$ in the metric~$b$ is one, that is, $|U|^2-(\nabla g\cdot U)^2=\frac{\hat t_\tau^2}{W}$. We write
\[ U=\frac{\hat t_\tau}{W}\,s\,e+\frac{\hat t_\tau}{W^{\frac{1}{2}}}\,e',\qquad e'\perp e,\qquad s^2+|e'|^2=1\,. \]
Then the last two terms of~\eqref{eq:core-rate} are
\[ \frac{\hat t_\tau}{W}\left(s^2\,\nabla^2g(e,e)+\frac{2s}{W^{\frac{1}{2}}}\nabla^2g(e,e')+\nabla^2g(e',e')-\frac{1-W}{W}|e'|^2\,\nabla^2g(e,e)\right)\,. \]
For the radial graph~$e=\partial_\rho$, $\nabla^2g_b(e,e)=\partial_\rho v_b\ge0$, $\nabla^2g_b(e,e')=0$ and~$\nabla^2g_b(e',e')=v_b\coth\rho\,|e'|^2$, and the bracket is~$s^2\partial_\rho v_b+v_bW_b\mathfrak h|e'|^2$. For~$g$ we use~$\partial_\rho v_b\le2W_b$ and find that the bracket is at least
\[ -C\alpha\eps^{B_*}s^2-\frac{C\alpha\eps^{B_*}}{W_b^{\frac{1}{2}}}|s||e'|+\left(v_bW_b\mathfrak h-\frac{C\alpha\eps^{B_*}}{W_b}\right)|e'|^2\,. \]
By Lemma~\ref{lem:center} we have~$W_b\le C(\alpha+(1+\rho)e^{-2\rho})$, and~$\alpha\le\frac{e^{-2\rho}}{L\kappa_+}$, $\rho\le\frac{1}{2\eps}$ in the core. So~$W_b\le\frac{C'}{\eps^2}e^{-2\rho}$, and~\eqref{eq:ray-core-lower} gives~$W_b\mathfrak h\ge\frac{\eps^2}{C'}$. Since~$\alpha\eps^{B_*}W_b^{-1}\le\eps^{3}$, half of the coefficient of~$|e'|^2$ remains and absorbs the mixed term, up to~$C'\eps^{-2}\alpha^2\eps^{2B_*}W_b^{-1}$. After multiplication by~$\frac{\hat t_\tau}{W}$ this and the term with~$s^2$ are at least~$-C'\eps^{2B_*-2}-C'\eps^{B_*}$. For~$\rho\le\frac{1}{4}$ we have~$W_b\ge c$, and by~\eqref{eq:core-rate} in normal coordinates~$\mathfrak e$ differs by~$O(\alpha\eps^{B_*})$ from the rate of the radial graph, which is nonnegative by the same formula. This proves the claim.

\subsubsection*{The region near the cone} Let~$\kappa\le\kappa_+$ and put
\[ Y=\frac{1-n}{\alpha R}\ge0,\qquad \Upsilon=\kappa-\frac{1}{R}\,. \]
In the following estimates we replace~$v$ by~$\sqrt\ell$. This gives errors which tend to zero as~$\varsigma\to\infty$ at fixed parameters. We do not write them, because they do not change the averages below. We claim
\begin{equation} \label{eq:small-motion}
 \dot\kappa\ge\frac{1}{2}Y-\Upsilon-o(1),\qquad |\dot\kappa|\le2Y+|\Upsilon|+o(1),\qquad |\dot\omega|\le CY^{\frac{1}{2}}+o(1)\,.
\end{equation}
By~\eqref{eq:ray-symbols} we have~$\vartheta\frac{|\zeta_\omega|^2}{k^2}=1-n^2\le2\alpha RY$, and~$\vartheta R\le C$. This and~\eqref{eq:ray-motion} give the bound for~$\dot\omega$. The derivative of~$r_+=-2\alpha G$ along the trajectory is, by~$\dot \tau=-\sqrt\ell$,
\[ -\alpha R\dot\kappa+2\alpha\sqrt\ell\,G_\tau-2\alpha\nabla_\omega G\cdot\dot\omega=(2-\mathbf b_r)n-\sqrt\ell\,\mathbf b_r\,. \]
We insert~\eqref{eq:b-expansion}, $\sqrt\ell=1+\alpha+O(\alpha^2)$ and~$n=1-\alpha RY$. The terms with~$G_\tau$ cancel, and
\begin{equation} \label{eq:kappa-dot}
 \dot\kappa=(2-\mathbf b_r)Y-\Upsilon-\frac{|\nabla_\omega G|^2}{R^2}-\frac{2\nabla_\omega G\cdot\dot\omega}{R}+O(\alpha\eps^{-B})\,.
\end{equation}
Since~$\frac{|\nabla_\omega G|}{R}=o(1)$, this proves~\eqref{eq:small-motion}.

We denote by~$\langle f\rangle_\varsigma=\limsup_{r\to\infty}\frac{1}{r}\int_0^rf\,d\varsigma$ the upper average of a function along the trajectory, and by~${\bf1}_{\rm out}$ the indicator function of~$\kappa<\kappa_+$. The function~$\min(\kappa,\kappa_+)$ is bounded, and its derivative is~${\bf1}_{\rm out}\dot\kappa$ almost everywhere. By~\eqref{eq:phase-Z} we have~$-\Upsilon\ge|\Upsilon|-2C_1\eps$. Hence the first bound in~\eqref{eq:small-motion} gives
\[ \Big\langle{\bf1}_{\rm out}\Big(\frac{1}{2}Y+|\Upsilon|\Big)\Big\rangle_{\!\varsigma}=o(1)\,, \]
and by the Cauchy--Schwarz inequality and the other two bounds
\begin{equation} \label{eq:small-average}
 \big\langle{\bf1}_{\rm out}(Y+Y^{\frac{1}{2}}+|\dot\kappa|+|\dot\omega|)\big\rangle_\varsigma=o(1)\,.
\end{equation}

Now we compute the rate up to such terms. We claim
\begin{equation} \label{eq:rate-bound}
 \left|\mathfrak e-\left(1+\frac{\kappa R_\kappa}{R}+\frac{R_\tau}{R}\right)\right|\le C(Y+Y^{\frac{1}{2}})+o(1)\qquad\text{for }\kappa\le\kappa_+\,.
\end{equation}
We go through~\eqref{eq:rate-outer} from the end and use~$1-n^2\le2\alpha RY$, $\frac{|\zeta_\omega|}{k}\le C(\alpha R)^{\frac{1}{2}}(\frac{Y}{\vartheta})^{\frac{1}{2}}$ and~\eqref{eq:outer-absolute}. The third term is~$O(Y)$. In the second term the derivatives of~$\mathbf b_\omega$ contribute at most~$\eps^{-B}(1-n^2)\le CY$, and those of~$\mathbf b_r$, which are~$O(\alpha\eps^{-B})$, at most~$\eps^{-B}\alpha Y^{\frac{1}{2}}\le CY^{\frac{1}{2}}$. In the first term the derivatives of~$\mathbf b_\omega$ contribute at most
\[ C\sqrt\alpha\,\frac{|\zeta_\omega|}{k}\big(|\partial_{r_+}\mathbf b_\omega|+\eps^{-B}\big)\le C\alpha\Big(\frac{RY}{\vartheta}\Big)^{\frac{1}{2}}\Big(\frac{1}{\alpha R}+\eps^{-B}\Big)\le CY^{\frac{1}{2}}\,, \]
because~$R\vartheta\ge\frac{1}{C}$. There remains~$\frac{n\zeta_+}{k}(2\partial_{r_+}+\partial_\tau)\mathbf b_r$. By~\eqref{eq:ray-symbols} the factor~$\frac{n\zeta_+}{k}$ differs from~$\frac{1}{2-\mathbf b_r}$ by~$O(\alpha(Y+Y^{\frac{1}{2}}))$, and~\eqref{eq:b-expansion} with~$2\partial_{r_+}=-\frac{2}{\alpha R}\partial_\kappa$ gives
\[ \frac{(2\partial_{r_+}+\partial_\tau)\mathbf b_r}{2-\mathbf b_r}=1+\frac{\kappa R_\kappa}{R}+\frac{R_\tau}{R}+\frac{1}{R}\,\partial_\kappa\frac{|\nabla_\omega G|^2}{R}+O(\alpha\eps^{-B})\,. \]
The last derivative is~$\frac{\nabla_\omega G\cdot\nabla_\omega R}{R}-\frac{|\nabla_\omega G|^2R_\kappa}{R^2}$. By~(P3) the quotients~$\frac{|\nabla_\omega R|}{R^2}$ and~$\frac{|R_\kappa|}{R^2}$ are bounded and~$|\nabla_\omega G|+\frac{|\nabla_\omega G|}{R}=o(1)$, so this term is~$o(1)$. This proves~\eqref{eq:rate-bound}.

\begin{proof}[Proof of~\eqref{eq:rate-average}]
We extend the function~$Z_*$ of~(P5) by zero to~$\kappa\ge\kappa_+$. Along the trajectory~$\dot \tau=-v$, hence
\[ v\,\partial_\tau Z_*=-\dot Z_*+\partial_\kappa Z_*\,\dot\kappa+\nabla_\omega Z_*\cdot\dot\omega\,. \]
For large~$\varsigma$ we have~$0<v\le2$. For~$\kappa<\kappa_+$ we combine~\eqref{eq:rate-bound} with the second inequality in~\eqref{eq:phase-Z} and with~$|R_\tau|\le\frac{C}{\Lambda^2}R$ and obtain
\[ v\,\mathfrak e\ge-\dot Z_*-2\eta_*-\frac{C}{\Lambda^2}-C_1(|\dot\kappa|+|\dot\omega|)-C(Y+Y^{\frac{1}{2}})-o(1)\,. \]
For~$\kappa\ge\kappa_+$ we have~$v\mathfrak e\ge-o(1)$ and~$\dot Z_*=0$. The function~$Z_*$ is bounded, so the average of~$\dot Z_*$ is zero. By~\eqref{eq:small-average} the lower average of~$v\mathfrak e$ is therefore at least~$-2\eta_*-\frac{C}{\Lambda^2}-o(1)$. Since~$2\eta_*\le C_0\eta_*<\frac{1}{4}$, this is larger than~$-\frac{1}{2}$ if~$\Lambda$ is larger than an absolute constant and~$\eps$ is sufficiently small.
\end{proof}

This completes the proof of Proposition~\ref{prop:paths}.

\subsection{Measures and trajectories}\label{sec:measure-curve}

Corollary~\ref{cor:ray-measure} concerns a control which is a function of the state. To apply Proposition~\ref{prop:paths} we need a single curve on which the integral of~$q$ does not grow linearly. The following lemma provides it. The idea is that the flow of a smooth field with~$\diver(\mu Z)=q\mu$ satisfies~$\int e^{I(t,z)}\,d\mu(z)=\int d\mu$, where~$I$ is the integral of~$q$ along the curve starting at~$z$. Hence~$I$ is at most logarithmic along most curves.

\begin{lemma}\label{lem:measure-curve}
Let~$\mu\ne0$ be a finite positive measure on~$\R^d$ with compact support~$S$. For every~$z\in S$ let~$F(z)\subset\R^d\times\R$ be a nonempty compact convex set such that~$\{(z,f):z\in S,\ f\in F(z)\}$ is compact. Let~$(Z,q)$ be a measurable map with~$(Z(z),q(z))\in F(z)$ for~$\mu$-almost every~$z$ and
\begin{equation} \label{eq:curve-identity}
 \int(Z\cdot\nabla f+qf)\,d\mu=0\qquad\text{for all }f\in C_c^\infty(\R^d)\,.
\end{equation}
Then there are a constant~$C$ and Lipschitz functions~$X:\R\to S$ and~$I:\R\to\R$ with~$I(0)=0$ such that
\[ (\dot X(t),\dot I(t))\in F(X(t))\ \text{ for almost every }t,\qquad I(t)\le2\log(1+|t|)+C\ \text{ for all }t\,. \]
\end{lemma}

\begin{proof}
We may assume~$\mu(\R^d)=1$. Constants~$C$ do not depend on~$j$.

\emph{Step 1: Smooth fields.} Let~$e\ge0$ be a smooth function with compact support and integral one which is positive on a neighborhood of~$S$, and let~$\varphi_j\ge0$ be smooth functions of integral one whose supports shrink to the origin and are so small that~$\mu_j=\mu*\varphi_j$ has compact support in~$\{e>0\}$. For numbers~$\iota_j\in(0,1)$ which we choose below, put
\[ E_j=\mu_j+\iota_je,\qquad \chi_j=\frac{\mu_j}{E_j}\in[0,1],\qquad (Z_j,q_j)=\frac{((Z\mu)*\varphi_j,(q\mu)*\varphi_j)}{E_j}\,, \]
extended by zero to~$\{e=0\}$. These functions are smooth. At a point~$z$ with~$\mu_j(z)>0$ the vector~$(Z_j,q_j)(z)$ is~$\chi_j(z)$ times an average of~$(Z,q)$ over~$z-\supp\varphi_j$, so~$|Z_j|+|q_j|\le C$. Equation~\eqref{eq:curve-identity} gives~$\diver(E_jZ_j)=E_jq_j$.

Let~$X_j(t,z)$ be the flow of~$Z_j$ and~$I_j(t,z)=\int_0^tq_j(X_j(\varsigma,z))\,d\varsigma$. The operators~$f\mapsto e^{I_j(t,\cdot)}f(X_j(t,\cdot))$ form a group in~$t$ with the generator~$f\mapsto Z_j\cdot\nabla f+q_jf$, and the integral of~$E_j(Z_j\cdot\nabla f+q_jf)$ is zero for every smooth~$f$. Therefore
\begin{equation} \label{eq:flow-identity}
 \int e^{I_j(t,z)}f(X_j(t,z))E_j(z)\,dz=\int fE_j\,dz\qquad\text{for all }t\in\R\,.
\end{equation}

\emph{Step 2: A good starting point.} We choose~$z$ at random with the density~$\frac{E_j}{1+\iota_j}$. By~\eqref{eq:flow-identity} with~$f=1$ the mean of~$e^{I_j(t,z)}$ is one. Hence the probability that~$I_j(i,z)>\log(16(1+|i|)^2)$ for some integer~$i$ is at most~$\sum_{i\in\mathbb Z}\frac{1}{16(1+|i|)^2}<\frac{1}{4}$. We apply~\eqref{eq:flow-identity} also to~$f=1-\chi_j$, for which~$fE_j=\iota_je$. Since~$I_j(t,z)\ge-C|t|$, the mean of
\[ \int_{-j}^j(1-\chi_j)(X_j(\varsigma,z))\,d\varsigma \]
is at most~$2je^{Cj}\iota_j$. We choose~$\iota_j$ such that this is less than~$\frac{1}{4j}$. Then the integral exceeds~$\frac{1}{j}$ with probability less than~$\frac{1}{4}$. So there is a point~$z_j\in\supp E_j$ such that the functions~$X_j(t)=X_j(t,z_j)$ and~$I_j(t)=I_j(t,z_j)$ satisfy
\begin{equation} \label{eq:good-point}
 I_j(i)\le\log\big(16(1+|i|)^2\big)\ \text{ for all }i\in\mathbb Z,\qquad \int_{-j}^j(1-\chi_j)(X_j(\varsigma))\,d\varsigma\le\frac{1}{j}\,.
\end{equation}

\emph{Step 3: The limit.} The functions~$X_j,I_j$ are uniformly Lipschitz, $I_j(0)=0$, and the points~$z_j$ lie in a compact set. A subsequence converges locally uniformly to Lipschitz functions~$X,I$. The first bound in~\eqref{eq:good-point} gives the bound for~$I$. If~$X(t)\notin S$ for some~$t$, then~$\chi_j(X_j)=0$ on a fixed interval around~$t$ for all large~$j$, which contradicts the second bound. So~$X$ has values in~$S$.

Let~$(X,I)$ be differentiable at~$t_0$, let~$U\in\R^{d+1}$ and~$s=\max\{U\cdot f:f\in F(X(t_0))\}$. Let~$s'>s$. Since the set of all~$(z,f)$ with~$f\in F(z)$ is compact, $U\cdot f\le s'$ for all~$f\in F(z)$ if~$z\in S$ is sufficiently close to~$X(t_0)$. For~$t$ close to~$t_0$ and large~$j$ the vector~$(\dot X_j,\dot I_j)(t)$ is~$\chi_j(X_j(t))$ times an average of~$(Z,q)$ over such points. Hence
\[ U\cdot(\dot X_j,\dot I_j)\le\chi_j(X_j)s'\le s'+|s'|(1-\chi_j)(X_j)\,. \]
We integrate over~$[t_0,t_0+r]$ and let~$j\to\infty$. By~\eqref{eq:good-point} the last term disappears. We divide by~$r$, let~$r\to0$ and then~$s'\to s$, and obtain~$U\cdot(\dot X,\dot I)(t_0)\le s$. Since this holds for all~$U$ and~$F(X(t_0))$ is closed and convex, $(\dot X,\dot I)(t_0)\in F(X(t_0))$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ray-measure}]
Suppose that~$\mu\ne0$. Let~$\chi\ge0$ be a smooth function of~$k\in[0,\infty)$ which is positive exactly for~$k>k_+$ in class~(i) and exactly for~$k<k_-$ in class~(ii).

\emph{Step 1: Separation of the signs.} We map the states to~$\R^d$ by the sines and cosines of the two angles in~$\Theta$, by~$y$, $\frac{\zeta}{|\zeta|}\in\R^3$, $k$ and one more coordinate~$s$. On the set~$\{\chi>0\}$ we put~$s=\pm\chi(k)$ for~$\mu_\pm$, elsewhere~$s=0$. Let~$\widetilde\mu$ be the image of~$\mu$. Its support is compact. For a real number~$v$ the field~$Z_v$ becomes a vector in~$\R^d$ whose last component is~$\pm\chi'(k)(\delta+\mathfrak e)vk$. It is affine in~$v$ and continuous in the state, also at~$k=0$ and at the points where~$\chi$ begins to be positive, because all derivatives of~$\chi$ vanish there.

The measure~$\widetilde\mu$ satisfies~\eqref{eq:curve-identity}. For~$f\in C_c^\infty(\R^d)$ let~$f_0$ be the restriction of~$f$ to~$s=0$. This is a test function in~\eqref{eq:measure-ray}. The differences~$f(\cdot,\pm\chi(k))-f_0$ on~$\{\chi>0\}$ vanish with all derivatives at the end of this set. We multiply them by a cutoff in~$k$ which is zero at distance less than~$r$ from the end and one at distance more than~$2r$. The products are admissible for~$\mu_+$ and~$\mu_-$ separately. The derivative of the cutoff is~$O(\frac{1}{r})$ and the differences are~$O(r^2)$ where it does not vanish, so we can let~$r\to0$.

\emph{Step 2: The controls.} In class~(ii) let~$\iota(k)$, $0\le k<k_-$, be the limit for~$k'\downarrow k$ of the supremum over~$(0,k']$ of the smaller of the two given bounds. This function is nondecreasing and continuous from the right, hence upper semicontinuous. Moreover~$\iota\le C_0\alpha$, $\iota(0)=0$, and~$|v_\pm\mp\sqrt\ell|\le\iota(k)$ for~$\mu_\pm$-almost all states. At a point of~$\supp\widetilde\mu$ let~$\sigma=\pm1$ be the sign of~$s$, if~$s\ne0$, and let~$K$ be the following interval of controls. In class~(i) we take~$K=\{\sigma\}$ for~$k>k_+$, and in class~(ii)~$K=[\sigma\sqrt\ell-\iota(k),\sigma\sqrt\ell+\iota(k)]$ for~$k<k_-$. For all other~$k$ we take~$K=[-C_0,C_0]$. The coordinate~$s$ separates the signs, $\iota$ is upper semicontinuous, and where~$s=0$ the interval~$K$ contains all other ones, since~$\sqrt\ell+C_0\alpha\le C_0$. Hence the set of all pairs of a point in~$\supp\widetilde\mu$ and a control in~$K$ is compact. Let~$F$ be the image of~$K$ under~$v\mapsto(Z_v,(2c+\mathfrak e)v)$. This map is affine in~$v$ and continuous, and at~$\widetilde\mu$-almost every point the control of~$\mu$, or of~$\mu_\pm$ where~$\chi>0$, lies in~$K$. So Lemma~\ref{lem:measure-curve} applies to~$\widetilde\mu$.

\emph{Step 3: The contradiction.} Let~$X,I$ be the functions of the lemma. For almost every~$t$ there is~$v(t)\in K$ with~$\dot X=Z_{v(t)}$ and~$\dot I=(2c+\mathfrak e)v(t)$. By~$\dot\Theta=-\frac{v}{\eps}\Omega$ it is determined by~$\dot X$ and hence measurable. So~$X$ describes a complete trajectory. On an interval with~$k>k_+$, respectively~$k<k_-$, the coordinate~$s$ is continuous and does not vanish, so~$\sigma$ is constant there. The trajectory belongs to class~(i), respectively~(ii), and~$I(t)=\int_0^t(2c+\mathfrak e)v\,d\varsigma$. For the reversed trajectory this integral is~$I(-t)$. By~\eqref{eq:path-weight} one of the numbers~$\limsup_{t\to\infty}\frac{I(t)}{t}$ and~$\limsup_{t\to\infty}\frac{I(-t)}{t}$ is positive. This contradicts the logarithmic bound for~$I$.
\end{proof}
\section{Transport of the measure and the adjoint inequalities}\label{sec:transport}

We prove Theorem~\ref{prop:scalar} by contradiction. Fix a constant~$c\ge\frac{3}{4}$, numbers~$h_0=h_{0,j}\to0$ and starting angles~$\Theta_j\in\T^2$. We insert~$h=h_0e^{-\delta\tau}$, $\theta=\frac{1}{\delta h}$ and~$\Theta=\frac{\Omega \tau}{\eps}+\Theta_j$ in the functions~$\psi_h$ and~$V$ of Proposition~\ref{prop:approx-wave}. By Corollary~\ref{cor:wave-coefficients}(i) all bounds are uniform in~$\Theta_j$. We consider complex functions~$w=w_j$ with
\begin{equation} \label{eq:adj-tests}
\begin{gathered}
 w\in C_c^\infty\big(\{\tau>0,\ \kappa>-\tfrac{1}{8}\}\big),\qquad \|w\|_2+\|\nabla_yw\|_2\le C\,,\\
 f=\mathcal L_c^*w,\qquad \|f\|_2\longrightarrow0\,,
\end{gathered}
\end{equation}
and omit the index~$j$. No condition is imposed on the length of the support in~$\tau$. We need arbitrary angles~$\Theta_j$ for~\eqref{eq:large-shift}, where we translate the time. The main step is the following statement.

\begin{proposition}\label{prop:high}
Let~$c\ge\frac{3}{4}$ be fixed. If~$w$ satisfies~\eqref{eq:adj-tests} and
\begin{equation} \label{eq:small-w}
 \|w\|_2\longrightarrow0\,,
\end{equation}
then~$\|\nabla_yw\|_2\to0$.
\end{proposition}

For~$c=c_*$ and~$\Theta_j=0$ the hypothesis~\eqref{eq:small-w} follows from~\eqref{eq:adj-tests}. This is Corollary~\ref{cor:low}(i), which we prove in Sections~\ref{sec:scalar} and~\ref{sec:moving} by Theorem~\ref{prop:line}(ii). Theorem~\ref{prop:scalar} then follows in Section~\ref{sec:estimates}.

To prove the proposition we describe the limit of~$|\nabla_yw|^2$ by a defect measure~$\mu$ (Section~\ref{sec:low-signs}). By Proposition~\ref{prop:transport} it satisfies the transport equation~\eqref{eq:measure-ray} of Section~\ref{sec:trajectories} at every frequency, where the control~$v$ is the quotient of the limits of the current and of~$|\nabla_yw|^2$. At small and at large frequencies~$\mu$ is the sum of two parts which satisfy this equation separately, with known controls. Otherwise we know only a bound for~$v$. In the instability intervals~$\mu$ vanishes. In Section~\ref{sec:vanish} we exclude the rest by Corollary~\ref{cor:ray-measure} in three steps (Figure~\ref{fig:frequencies}), first for bounded frequencies~$k$ in Hill's equation, then for~$k\to\infty$ up to a small multiple of~$\frac{|\log h|}{a_p}$, and finally above it. Sections~\ref{sec:bands} to~\ref{sec:growing} prove Proposition~\ref{prop:transport} and can be skipped on a first reading.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  >={Stealth[length=4.5pt]},
  tick/.style={line width=0.4pt},
  axis/.style={line width=0.5pt},
  every node/.style={font=\small}]
  \fill[black!13] (0,0.5) rectangle (8.75,1.45);
  \fill[black!13] (9.75,0.5) rectangle (12.8,1.45);
  \fill[black!13] (12.9,0.5) rectangle (15.65,1.45);
  \node[align=center] at (4.375,0.975) {Step 1\\interval by interval};
  \node[align=center] at (11.275,0.975) {Step 2\\all intervals at once};
  \node[align=center] at (14.275,0.975) {Step 3\\no intervals used};
  \draw[axis] (0,0)--(8.3,0);
  \node at (8.62,0) {$\cdots$};
  \foreach \X/\l in {0/0,1.75/k_-} {\draw[tick] (\X,-0.1)--(\X,0.1); \node[below] at (\X,-0.2) {\strut$\l$};}
\draw[line width=1.526pt] (5.525,-0.28)--(5.525,0.28);
\draw[line width=0.808pt] (6.644,-0.28)--(6.644,0.28);
\draw[line width=0.316pt] (7.283,-0.28)--(7.283,0.28);
\draw[line width=0.200pt] (7.731,-0.28)--(7.731,0.28);
\draw[line width=0.200pt] (8.076,-0.28)--(8.076,0.28);
  \foreach \X/\l in {5.525/k_1,6.644/k_2,7.283/k_3,7.731/k_4} \node[below] at (\X,-0.2) {\strut$\l$};
  \node[left] at (0,0) {$k$};
  \foreach \X in {9.85,9.95,...,12.8} \draw[line width=0.2pt] (\X,-0.28)--(\X,0.28);
  \draw[axis] (9.75,0)--(15.65,0);
  \foreach \X/\l in {9.75/0,12.85/l_0,14.35/10,15.65/\infty} {\draw[tick] (\X,-0.1)--(\X,0.1); \node[below] at (\X,-0.2) {\strut$\l$};}
  \node[left] at (9.7,0) {$\hat k$};
  \begin{scope}[yshift=-1.02cm]
  \foreach \A/\B in {0/1.75,1.75/8.75,9.75/14.35,14.35/15.65} \draw[|-|,tick] (\A,0)--(\B,0);
  \node[below] at (0.875,0) {\strut$v=\pm\frac{1}{\nu'(k)}$};
  \node[below] at (5.25,0) {\strut$|v|\le C_0$};
  \node[below] at (12.05,0) {\strut$|v|\le1$};
  \node[below] at (15.0,0) {\strut$v=\pm1$};
  \end{scope}
\end{tikzpicture}
\caption{Why no defect measure remains at any frequency. Left: the frequency~$k$, for~$k\ge k_-$ on a logarithmic scale. The vertical bars show the first instability intervals for~$p=9$, computed as an illustration (the last two are drawn too wide). In the intervals~$|k-k_j|<4w_j$ of Theorem~\ref{prop:gaps} the form~$S(\theta,k)$ excludes the measure. Between them the measure is transported along trajectories, with the control~$v$ given below the axis, and Corollary~\ref{cor:ray-measure} excludes it. Right (not to scale): the limit~$k=\infty$, described by the relative frequency~$\hat k=\frac{a_pk}{|\log h|}$. For~$\hat k\le l_0$ the lower bound~$c_pe^{-2a_pk_j}$ of the widths is larger than a small power of~$h$, and we can use all intervals simultaneously. For~$\hat k\ge l_0$ we use only trajectories.}\label{fig:frequencies}
\end{figure}

Constants~$C$ may depend on~$c$ and on rows~1 to~8 of Table~\ref{tab:constants}, but not on~$h_0$, $\Theta_j$ or the support of~$w$. We write~$C_p$ if the dependence on~$p$ matters. We put~$\langle f,g\rangle=\int f\overline g\,d\tau\,dy$, and extend~$w$ by zero and the coefficients of~$\mathcal L_c^*$ by~\eqref{eq:extended-coefficients} to all~$y\in\R^3$, which does not change~$\mathcal L_c^*w$.

\subsection{The amplitudes}\label{sec:scalar}

We write~$w$ and~$Dw$ in terms of two functions~$u_1,u_2$, the amplitudes, whose equations do not contain the large term~$h^{-2}\mathcal V$. For the estimates we use the Weyl calculus in~$y$ from Appendix~\ref{sec:weyl}. By~\eqref{eq:weyl-operators} we have~$D=\partial_\tau+i\Op(\mathbf b\cdot\xi)$. By the criterion for functions of~$h\lambda$ in that appendix, cutoffs in~$h\lambda$ and the function~$h\lambda(1+h^2\lambda^2)^{-\frac{1}{2}}$ are uniform symbols of order zero, and so are their derivatives in~$\tau$. Orders of products and commutators are given by Corollary~\ref{cor:weyl-rules}. The potential~$\mathcal V(\theta)$ depends only on~$\tau$ and commutes with every operator in~$y$.

The construction uses the two solutions~$P'$ and~$\alpha P+\theta P'$ of~$X''+\mathcal VX=0$ (Lemma~\ref{lem:second-solution}). By that lemma~$E=(1+\alpha)(P')^2+\alpha P^{p+1}$ is a positive constant. It is the determinant of the matrix in the following definition of~$u_1,u_2$, where~$D_\pm=D+c\pm\frac{\delta}{2}$,
\begin{equation} \label{eq:carrier}
 \binom{w}{hD_+w}=\begin{pmatrix}P'&\alpha P\\P''&(1+\alpha)P'\end{pmatrix}\binom{u_1}{hu_2}\,.
\end{equation}
By~$[D,h]=-\delta h$ we have~$(hD_+)^2=h^2D_-D_+=h^2\big((D+c)^2-\frac{\delta^2}{4}\big)$. With~$\tilde f=f-(\mathcal V_1+\frac{\delta^2}{4})w$, which is bounded in~$L^2$, it follows that~$(hD_+)^2w=-\mathcal Vw-h^2(Mw-\tilde f)$. We insert~\eqref{eq:carrier} and use~$P'''=-\mathcal VP'$ and~$\mathcal V\alpha P=-(2+\alpha)P''$. This gives
\[ P'(D_+u_1-u_2)+\alpha PhD_-u_2=0,\qquad P''(D_+u_1-u_2)+(1+\alpha)P'hD_-u_2=-h(Mw-\tilde f)\,, \]
and therefore
\begin{equation} \label{eq:carrier-system}
 D_+u_1=u_2+\frac{h\alpha P}{E}(Mw-\tilde f),\qquad D_-u_2=-\frac{P'}{E}(Mw-\tilde f)\,.
\end{equation}

\begin{lemma}\label{lem:carrier}
Let~$q_0=\lambda(1+h^2\lambda^2)^{-\frac{1}{2}}$, and let~$\Pi_0$ be the multiplier with a smooth real function of~$h\lambda$ which is one for~$h\lambda\le K_0$ and zero for~$h\lambda\ge2K_0$, where~$K_0\ge1$ is fixed. Under~\eqref{eq:adj-tests} we have
\begin{equation} \label{eq:carrier-bound}
 \|hDw\|_2+\|q_0hDw\|_2+\|q_0u_1\|_2+\|u_2\|_2+\|\Pi_0u_1\|_{H^1(d\tau\,dy)}\le C,\qquad \|w-P'\Pi_0u_1\|_2\le Ch_0\,.
\end{equation}
\end{lemma}

\begin{proof}
We take the real part of the product of~$\mathcal L_c^*w$ and~$h^2w$. Since~$D^*=-D$, the term~$(D+c)^2$ contributes~$-\|hDw\|_2^2$ and terms bounded by~$C\|hw\|_2(\|hDw\|_2+\|hw\|_2)$. The other terms are at most~$C(\|h\nabla_yw\|_2^2+\|w\|_2^2+\|f\|_2\|w\|_2)$. This bounds~$\|hDw\|_2$.

We repeat this for~$q_0w$. Since~$q_0\le\lambda$ and~$hq_0\le1$, we have~$\|q_0w\|_2+\|h\nabla_yq_0w\|_2\le C$. It suffices to show~$\|h^2\mathcal L_c^*q_0w\|_2\le C$. Now~$h^2q_0f$ is bounded, and~$\mathcal V$ commutes with~$q_0$. The symbol~$hq_0$ has order zero. Hence~$h[M,q_0]$ has order one, and~$h[\mathcal V_1,q_0]$, $h[D,q_0]=[D,hq_0]+\delta hq_0$ and~$h[D,[D,q_0]]$ have order zero. In~$h^2[(D+c)^2,q_0]w$ the only term with a derivative of~$w$ in~$\tau$ is~$2h[D,q_0]\,hDw$, which is bounded by the first step. So~$\|hDq_0w\|_2\le C$, and~$q_0hDw$ is bounded as well. Solving~\eqref{eq:carrier} for the amplitudes gives~$\|q_0u_1\|_2+\|q_0hu_2\|_2+\|u_1\|_2\le C$. For~$h\lambda\ge K_0$ we have~$q_0\ge\frac{1}{2h}$, and for~$h\lambda\le2K_0$ we have~$\lambda\le Cq_0$. Consequently
\[ \|(1-\Pi_0)u_2\|_2\le C,\qquad \|(1-\Pi_0)u_1\|_2\le Ch_0,\qquad \|\Pi_0u_1\|_{L^2_\tau H^1_y}\le C\,. \]

To bound~$\Pi_0u_2$ we take the product of the second equation in~\eqref{eq:carrier-system} and~$\Pi_0^2u_1$. On the right we integrate by parts in~$y$ and find a bounded quantity. On the left we use~$D_-^*=-D_++2c$ and the first equation. This gives
\[ \|\Pi_0u_2\|_2^2\le C+\Big|\Big\langle u_2,\Pi_0^2\frac{h\alpha P}{E}(Mw-\tilde f)\Big\rangle\Big|+|\langle u_2,[D,\Pi_0^2]u_1\rangle|+2c\,|\langle u_2,\Pi_0^2u_1\rangle|\le C(1+\|u_2\|_2)\,, \]
because~$h\Pi_0^2$ is bounded from~$H^{-1}_y$ to~$L^2_y$ and~$[D,\Pi_0^2]$ has order zero. Together with the bound for~$(1-\Pi_0)u_2$ this proves~$\|u_2\|_2\le C$. We apply~$\Pi_0$ to the first equation and see that~$D_+\Pi_0u_1$ is bounded in~$L^2$. Since~$\Pi_0u_1$ is bounded in~$L^2_\tau H^1_y$, so is~$\partial_\tau\Pi_0u_1$ in~$L^2$. Finally~$w-P'\Pi_0u_1=P'(1-\Pi_0)u_1+\alpha Phu_2$.
\end{proof}

\subsection{Moving the phase surfaces}\label{sec:moving}

For~$c=c_*$ and~$\Theta_j=0$ we show that~$w\to0$. By Lemma~\ref{lem:carrier} the function~$w$ is close to~$P'\Pi_0u_1$, and~$\Pi_0u_1$ is bounded in~$H^1$. So it suffices to show that~$w$ is almost orthogonal to~$P'F$ for smooth~$F$. Now~$P'F$ is, up to a small error, the image under~$\mathcal L_{c_*}$ of a function which we obtain by moving the phase surfaces of the approximate wave. This uses the precise form of~$\mathcal V_1$. A bounded change of~$\mathcal V_1$ would change the equation for~$u_1$ at bounded frequencies in~$y$ by a term of order one.

\begin{lemma}\label{lem:projection}
Let~$c=c_*$ and~$\Theta_j=0$ in~\eqref{eq:adj-tests}. For all sufficiently small~$h_0$ and every~$F$ on~$\R\times\{\kappa>-\frac{1}{8}\}$ with~$\|F\|_{H^{40}(d\tau\,dy)}\le1$ we have
\[ |\langle w,P'F\rangle|\le C(\|f\|_2+h_0)\,. \]
\end{lemma}

\begin{proof}
\emph{Step 1: Variation of the graph.} Let~$\varphi(\tau,y)$ be a real function with three continuous derivatives. On a given compact set and for small~$s$ let~$u_s=AV$ be formed with the graph~$\psi_h+sh\varphi$ in place of~$\psi_h$ and with the same function~$V(h,\Theta,y,\theta)$. Let~$\partial_s$ be the derivative at~$s=0$ at a fixed point~$(t,x)$ and put~$Y=\sigma^{\frac{1}{2}}A^{-1}\partial_su_s$. From~$\hat t=\tau+\psi_h+sh\varphi$ we obtain
\[ \partial_s\tau=-\frac{h\varphi}{\hat t_\tau},\qquad \partial_s\theta=\frac{\partial_s\tau}{h}=-\frac{\varphi}{\hat t_\tau}\,. \]
Hence~$Y$ is a differential expression of first order in~$\varphi$ with bounded coefficients. We claim that
\begin{equation} \label{eq:phase-test}
 \mathcal LY=\sigma^{\frac{1}{2}}P'\,\mathcal B'_{\delta,\delta}(\psi_h)\varphi+O\Big(h\sum_{i\le3}|\partial_{\tau,y}^i\varphi|\Big)\,.
\end{equation}
By~\eqref{eq:scalar} we have~$\Box u_s+u_s^p=\frac{m^2A}{h^2}\,\mathcal E$, where~$m,A$ and the function~$\mathcal E$ belong to the graph with parameter~$s$ and~$\mathcal E$ is evaluated at the slow time of this graph. We differentiate in~$s$ and divide by~$m^2A$. The left side becomes~$\frac{1}{m^2A}(\Box+pu_{\rm app}^{p-1})\partial_su_s=\sigma^{-\frac{1}{2}}\mathcal LY$. On the right the derivatives of the factor~$\frac{m^2A}{h^2}$ and of the arguments~$\tau,\theta$ of~$\mathcal E$ give terms bounded by~$Ch^{199}\sum_{i\le1}|\partial^i\varphi|$, by~\eqref{eq:trial}. There remains~$h^{-2}$ times the derivative of~$\mathcal E$ at fixed~$(\tau,y,\theta)$, and we go through the terms of~\eqref{eq:scalar}. The terms~$V_{\theta\theta}+V^p$ do not change. The term~$h\mathcal B_\delta V_\theta$ changes by~$hV_\theta\,\mathcal B'_\delta(\psi_h)(h\varphi)=h^2V_\theta\,\mathcal B'_{\delta,\delta}(\psi_h)\varphi$, by~\eqref{eq:shifted-acoustic} and~$h=h_0e^{-\delta\tau}$, and here~$V_\theta=P'+O(h^2)$. In~$2h\mathcal DV_\theta$ only the drift changes, by~$O(h)$ times derivatives of~$\varphi$ of order at most one, and~$\nabla_yV_\theta=O(h^2)$. The last term of~\eqref{eq:scalar} contains~$h^2$ and at most three derivatives of the graph, so it changes by~$O(h^3)$ times derivatives of~$\varphi$ of order at most three. This proves~\eqref{eq:phase-test}, and by linearity it holds for complex~$\varphi$.

\emph{Step 2: Solution of the linearized phase equation.} Let~$\psi$ be the graph over~$\R\times\{\kappa>-\frac{1}{8}\}$ from Corollary~\ref{cor:wave-coefficients}(iii), which equals~$\psi_h$ for~$\tau\ge0$, and form~$\sigma$ with this graph. By Theorem~\ref{prop:line}(ii) with~$\gamma=101\delta\le\gamma_*$ there is a function~$\varphi$ on~$\R\times\{\kappa>-\frac{1}{8}\}$ with
\[ \mathcal B'_{\delta,101\delta}(\psi)(e^{100\delta\tau}\varphi)=\sigma^{-\frac{1}{2}}F,\qquad \|e^{100\delta\tau}\varphi\|_{H^{41}(d\tau\,dy)}\le C\,. \]
For~$\tau>0$ this means~$\mathcal B'_{\delta,\delta}(\psi_h)\varphi=e^{-100\delta\tau}\sigma^{-\frac{1}{2}}F$, by~\eqref{eq:shifted-acoustic}. As~$\mathcal L_{c_*}=e^{100\delta\tau}\mathcal Le^{-100\delta\tau}$, equation~\eqref{eq:phase-test} gives
\[ \|\mathcal L_{c_*}(e^{100\delta\tau}Y)-P'F\|_{L^2(\tau>0)}\le Ch_0,\qquad \|e^{100\delta\tau}Y\|_{L^2(\tau>0)}\le C\,. \]
The functions~$\varphi$ and~$Y$ have continuous derivatives of the orders which occur. Since~$w$ has compact support in~$\{\tau>0,\kappa>-\frac{1}{8}\}$, no boundary condition for~$Y$ is needed in
\[ \langle w,P'F\rangle=\langle w,\mathcal L_{c_*}(e^{100\delta\tau}Y)\rangle+O(h_0)=\langle\mathcal L_{c_*}^*w,e^{100\delta\tau}Y\rangle+O(h_0)\,, \]
and the lemma follows.
\end{proof}

\begin{corollary}\label{cor:low}
Assume~\eqref{eq:adj-tests}.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item If~$c=c_*$ and~$\Theta_j=0$, then~$\|w\|_2\to0$.
\item If~$\|w\|_2\to0$, then~$\|u_1\|_2\to0$, and~$u_2$ vanishes at bounded frequencies in the sense of Corollary~\textup{\ref{cor:weyl-rules}(iii)}. Here~$c\ge\frac{3}{4}$ and~$\Theta_j$ are arbitrary.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) For~$r\ge1$ let~$U$ be the part of~$\Pi_0u_1$ with frequencies at most~$r$ in~$(\tau,y)$. By~\eqref{eq:carrier-bound} we have~$\|\Pi_0u_1-U\|_2\le\frac{C}{r}$ and~$\|U\|_{H^{40}}\le Cr^{39}$. Since~$w=P'\Pi_0u_1+O(h_0)$ in~$L^2$, Lemma~\ref{lem:projection} with a multiple of~$U$ gives
\[ \|w\|_2^2\le|\langle w,P'U\rangle|+C\Big(\frac{1}{r}+h_0\Big)\le C\Big(r^{39}(\|f\|_2+h_0)+\frac{1}{r}+h_0\Big)\,. \]
We take~$r=(\|f\|_2+h_0)^{-\frac{1}{40}}$.

(ii) Now~$\|P'\Pi_0u_1\|_2\to0$. The function~$(P')^2-\langle(P')^2\rangle_\theta$ is the derivative of a periodic function of~$\theta$. After inserting~$\theta=\frac{1}{\delta h}$ it is~$h$ times the derivative in~$\tau$ of a bounded function. An integration by parts in~$\tau$ and~\eqref{eq:carrier-bound} give
\[ \langle(P')^2\rangle_\theta\,\|\Pi_0u_1\|_2^2=\|P'\Pi_0u_1\|_2^2+O(h_0)\|\Pi_0u_1\|_{H^1(d\tau\,dy)}^2\longrightarrow0\,. \]
Since~$\|(1-\Pi_0)u_1\|_2\le Ch_0$, this proves~$\|u_1\|_2\to0$. Let~$Q$ be the multiplier with a smooth real function of~$\xi$ with compact support. We take the product of the second equation in~\eqref{eq:carrier-system} and~$Q^2u_1$, as in the proof of Lemma~\ref{lem:carrier}. On the right the derivatives in~$Mw$ can be moved to~$Q^2u_1$, which tends to zero in~$H^2_y$. On the left the terms~$[D,Q^2]u_1$ and~$Q^2u_1$ tend to zero, and~$hQ^2(Mw-\tilde f)$ is~$O(h_0)$. Hence~$\|Qu_2\|_2\to0$.
\end{proof}

\subsection{The defect measure of the gradients}\label{sec:low-signs}

Up to Section~\ref{sec:vanish} we assume~\eqref{eq:adj-tests} and~\eqref{eq:small-w}. Let~$b^{ij}$ be the coefficients of the graph~$\psi_h$ and put
\begin{equation} \label{eq:lambda-b}
\begin{gathered}
 \lambda_b=(1+b^{ij}\xi_i\xi_j)^{\frac{1}{2}},\qquad k=h\lambda_b,\qquad \hat k=\frac{a_pk}{|\log h|}\,,\\
 \mathcal T_\xi=\partial_\tau+\{\mathbf b\cdot\xi,\cdot\},\qquad \mathfrak l=\mathcal T_\xi\log\lambda_b\,.
\end{gathered}
\end{equation}
Here~$\partial_\tau$ keeps~$y$, $\xi$ and the fast angle~$\theta$ fixed, and the bracket is that of Section~\ref{sec:rays} in the variables~$(y,\xi)$. The variable~$k$ is the frequency in Hill's equation. The variable~$\hat k$ compares the lower bound~$e^{-2a_pk}$ for the width of the instability intervals in~\eqref{eq:gaps} with powers of~$h$.

As in Appendix~\ref{sec:defect} the test functions are the smooth functions
\begin{equation} \label{eq:measure-variables}
 \phi(\Theta,y,\widehat\xi,k,\hat k),\qquad \Theta\in\T^2,\quad y\in\R^3,\quad \widehat\xi=\frac{\xi}{|\xi|}\in S^2,\quad k,\hat k\in[0,\infty]\,,
\end{equation}
which do not depend on~$y$ outside a compact set, where~$[0,\infty]$ has the coordinate~$\frac{k}{1+k}$. We insert~$\Theta=\frac{\Omega \tau}{\eps}+\Theta_j$ and~\eqref{eq:lambda-b} and multiply by a cutoff near~$\xi=0$ as in~\eqref{eq:evaluated-test}. This gives a uniform symbol of order zero, and we write~$\Op(\phi)$ for its quantization.

The fields~$\{k,\cdot\}$ and~$\mathcal T$ of Section~\ref{sec:rays} act on the test functions as follows. On functions of~$\Theta,y$ and the direction they act as before, with~$\widehat\xi$ as the direction of the covector and with the coefficients of~$\psi_\delta$, and
\begin{equation} \label{eq:fields-k}
 \{k,k\}=\{k,\hat k\}=0,\qquad \mathcal Tk=-(\mathfrak e+\delta)k,\qquad \mathcal T\hat k=-(\mathfrak e+\delta)\hat k\,.
\end{equation}
Both fields are tangent to the sets where~$k$ or~$\hat k$ is~$0$ or~$\infty$.

\begin{lemma}\label{lem:gradient-measure}
Assume~\eqref{eq:adj-tests} and~\eqref{eq:small-w}. The sequence~$\Op(\lambda_b)w$ is bounded in~$L^2$ and vanishes at bounded frequencies \textup{(Corollary~\ref{cor:weyl-rules}(iii))}. For a subsequence there is a finite positive measure~$\mu$ on the set of all~$(\Theta,y,\widehat\xi,k,\hat k)$ with~$\kappa(y)\ge-\frac{1}{8}$ and~$k,\hat k\in[0,\infty]$ such that
\begin{equation} \label{eq:mu-limit}
 \langle\Op(\phi)\Op(\lambda_b)w,\Op(\lambda_b)w\rangle\longrightarrow\int\phi\,d\mu
\end{equation}
for all test functions~$\phi$. Its support is contained in~$\{\hat k=0\}\cup\{k=\infty\}$, and its total mass is
\begin{equation} \label{eq:gradient-mass}
 \mu(1)=\lim\|\Op(\lambda_b)w\|_2^2=\lim\int b^{ij}\,\partial_iw\,\overline{\partial_jw}\,d\tau\,dy\,.
\end{equation}
Moreover, for~$|\xi|\ge1$ the functions
\begin{equation} \label{eq:limit-fields}
 \{\lambda_b,\phi\}-\{k,\phi\},\qquad \mathcal T_\xi\phi-\mathcal T\phi,\qquad \mathfrak l+\mathfrak e
\end{equation}
are sums of~$h^2$ and~$|\log h|^{-1}$ times symbols of order zero and of symbols of order~$-2$. Here~$\{\lambda_b,\phi\}$, $\mathcal T_\xi\phi$ and~$\mathfrak l$ are computed with~\eqref{eq:lambda-b}, while~$\{k,\phi\}$ and~$\mathcal T\phi$ are the functions of the variables~\eqref{eq:measure-variables} given by~\eqref{eq:fields-k}, and~$\mathfrak e$ is the rate of~$\psi_\delta$. In particular the quantizations of the functions~\eqref{eq:limit-fields} tend to zero in~$L^2$ on every sequence which vanishes at bounded frequencies.
\end{lemma}

\begin{proof}
The symbol~$\lambda_b$ has order one, so~$\Op(\lambda_b)w$ is bounded. For every~$r$ the operator~${\bf1}_{\lambda\le r}\Op(\lambda_b)$ is bounded on~$L^2$, and~${\bf1}_{\lambda\le r}\Op(\lambda_b)w\to0$ by~\eqref{eq:small-w}. If a bounded smooth function~$\phi(y)$ with bounded derivatives vanishes on the ball~$\kappa\ge-\frac{1}{8}$, then~$\phi\Op(\lambda_b)w=[\phi,\Op(\lambda_b)]w\to0$, because the commutator has order zero. So Lemma~\ref{lem:defect-measure} applies to~$\Op(\lambda_b)w$. It gives the subsequence, the measure~$\mu$ with the asserted support, and the first equality in~\eqref{eq:gradient-mass}. Since~$\{\lambda_b,\lambda_b\}=0$, the operators~$\Op(\lambda_b)^2$ and~$M$ differ by an operator of order zero, which proves the second one.

For~\eqref{eq:limit-fields} let~$|\xi|_b=(b^{ij}\xi_i\xi_j)^{\frac{1}{2}}$. Since~$\lambda_b=(1+|\xi|_b^2)^{\frac{1}{2}}$,
\[ \{\lambda_b,\cdot\}=\frac{|\xi|_b}{\lambda_b}\,\{|\xi|_b,\cdot\},\qquad \mathfrak l=\frac{|\xi|_b^2}{\lambda_b^2}\,\mathcal T_\xi\log|\xi|_b\,. \]
The factors differ from one by symbols of order~$-2$. The functions~$\{|\xi|_b,\cdot\}$ of~$\Theta,y,\widehat\xi$ and~$\mathcal T_\xi\log|\xi|_b$ are homogeneous of degree zero in~$\xi$, and they are the expressions of Section~\ref{sec:rays} for the graph~$\psi_h$. By Corollary~\ref{cor:wave-coefficients}(ii) their difference from those for~$\psi_\delta$ is~$h^2$ times a symbol of order zero. The field~$\{\lambda_b,\cdot\}$ annihilates~$k$ and~$\hat k$. Finally~$\partial_\tau h=-\delta h$ and~$\partial_\tau|\log h|=\delta$ give
\[ \mathcal T_\xi k=(\mathfrak l-\delta)k,\qquad \mathcal T_\xi\hat k=\Big(\mathfrak l-\delta-\frac{\delta}{|\log h|}\Big)\hat k\,.\qedhere \]
\end{proof}

In~\eqref{eq:limit-fields} the coefficients of~$\psi_\delta$ are also extended to~$y\in\R^3$ by~\eqref{eq:extended-coefficients}. They have only finitely many derivatives. By~\eqref{eq:test-bound} and approximation, \eqref{eq:mu-limit} holds for all functions~$\phi$ with a fixed finite number of continuous derivatives, and in particular for~$\{k,\phi\}$, $\mathcal T\phi$ and~$\mathfrak e\phi$, if the order~$n$ in Theorem~\ref{prop:phase-geometry} is larger than an absolute constant.

\subsection{The transport identity}\label{sec:transport-identity}

\begin{proposition}[Transport of the defect measure]\label{prop:transport}
Let~$w$ be as in Proposition~\ref{prop:high} and let~$\mu$ be the measure of Lemma~\ref{lem:gradient-measure}. After passing to a subsequence there is a real Borel function~$v$ with~$|v|\le C_0$ such that~$\mu$ and~$\mu_{\mathsf J}=v\mu$ satisfy
\begin{equation} \label{eq:two-measures}
 \int\{k,\phi\}\,d\mu=\int\big(\mathcal T\phi-(2c+\mathfrak e)\phi\big)\,d\mu_{\mathsf J}
\end{equation}
for all test functions~$\phi$. Moreover, the following holds.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item On~$\{k<k_-\}$ we have~$\mu=\mu_++\mu_-$ with positive measures~$\mu_\pm$. For test functions supported there~\eqref{eq:two-measures} holds for each of the two pairs~$\mu_\pm$, $\pm\frac{1}{\nu'(k)}\mu_\pm$ in place of~$\mu$, $\mu_{\mathsf J}$.
\item We have~$\mu=0$ on~$\{|k-k_j|<4w_j\}$ for every~$j\ge1$.
\item On~$\{k=\infty\}$ we have~$|v|\le1$. On~$\{\hat k>10\}$ we have~$\mu=\mu_++\mu_-$ with positive measures~$\mu_\pm$, and for test functions supported there~\eqref{eq:two-measures} holds for each of the two pairs~$\mu_\pm$, $\pm\mu_\pm$.
\item Let~$\chi_0$ be a smooth function with~$0\le\chi_0\le1$, equal to one on~$[0,l_0]$ and to zero on~$[2l_0,\infty)$. For every smooth function~$\phi(\Theta,y,\zeta)$ with compact support in~$\{\zeta\ne0\}$, and with~$|\zeta|_b=(b^{ij}\zeta_i\zeta_j)^{\frac{1}{2}}$ formed with~$\psi_\delta$,
\begin{equation} \label{eq:band-transport}
 \int_{\{k=\infty\}}\chi_0(\hat k)\,\Big[\{|\zeta|_b,\phi\}-v\big(\mathcal T\phi-(2c+\mathfrak e)\phi\big)\Big]_{\zeta=\widehat\xi/|\widehat\xi|_b}\,d\mu=0\,.
\end{equation}
\end{enumerate}
\end{proposition}

Equation~\eqref{eq:two-measures} is~\eqref{eq:measure-ray} for the field~$Z_v=\{k,\cdot\}-v\mathcal T$ of~\eqref{eq:ray} and~$q=(2c+\mathfrak e)v$. The measure~$\mu_{\mathsf J}$ is the limit of the current of~$w$. In~(iv) the size of the covector is a variable of~$\phi$, and the brackets differentiate in it. A test function in~\eqref{eq:two-measures} does not see this variable at~$k=\infty$. There~(iv) contains more information: the measure is transported on the set~$|\zeta|_b=1$, so its trajectories have constant~$|\zeta|_b$.

In Section~\ref{sec:bands} we write~$\mathcal L_c^*w=f$ as a first-order system for~$u_1,u_2$ and as one for~$w,Dw$. We pair the first with symbols for small~$k$ and obtain~(i) (Lemma~\ref{lem:small-signs}). The second gives~\eqref{eq:two-measures} for the other frequencies, (ii) and the bounds for~$v$ (Lemma~\ref{lem:positive-measure}), the signs in~(iii) (Lemma~\ref{lem:large-signs}) and~(iv) (Section~\ref{sec:growing}).

\subsection{Two first-order systems}\label{sec:bands}

Both systems are of first order in~$\partial_\tau$, and their main part is Hill's equation. By Lemma~\ref{lem:carrier} the functions~$hDw$, $hq_0Dw$, $q_0u_1$ and~$u_2$ are bounded in~$L^2$. By Corollary~\ref{cor:low}(ii) we have~$\|u_1\|_2\to0$, and~$u_2$ vanishes at bounded frequencies. An operator of order~$-1$ takes a bounded sequence with this property to a sequence which tends to zero in~$L^2$ (Corollary~\ref{cor:weyl-rules}(iii)).

Each system needs a cutoff~$\Pi=\varphi(h\lambda)$, where~$\varphi$ is a smooth function on~$[0,\infty)$ which is constant near zero and near infinity. Let~$\widetilde\Pi=\widetilde\varphi(h\lambda)$ with a function~$\widetilde\varphi\in C_c^\infty((0,\infty))$ equal to one near the smallest interval which contains~$\supp\varphi'$. For~$n\le10$ we have
\begin{equation} \label{eq:cutoff-commutator}
 [D,\Pi]=\widetilde\Pi\,[D,\Pi]\,\widetilde\Pi+O(h^n),\qquad [M,\Pi]=\widetilde\Pi\,[M,\Pi]\,\widetilde\Pi+O(h^n)\,,
\end{equation}
where the error is measured from~$H^{-n}_y$ to~$H^n_y$. Indeed, below~$\supp\varphi'$ we may subtract the constant~$\varphi(0)$ from~$\varphi$, and above it the constant~$\varphi(\infty)$. Then every product in the difference of the two sides either contains two neighboring multipliers with disjoint supports or connects two ranges of~$h\lambda$ at a positive distance, and Lemma~\ref{lem:separated}(i) applies. The derivative of~$\Pi$ in~$\tau$ is supported in~$\supp\varphi'$. On the support of~$\widetilde\varphi(h\lambda)$ the quantities~$\lambda$, $q_0$ and~$\frac{1}{h}$ are comparable, so~$\widetilde\Pi Dw$ is bounded in~$L^2$ and~$\widetilde\Pi u_1$ in~$L^2_\tau H^1_y$. The commutators in~\eqref{eq:cutoff-commutator} have order zero for~$D$ and one for~$M$. Hence the functions
\begin{equation} \label{eq:commutator-bounds}
 [D,\Pi]Dw,\quad [M,\Pi]w,\quad [D,\Pi]u_2,\qquad\text{and}\qquad [D,\Pi]w,\quad [D,\Pi]u_1
\end{equation}
are bounded, the first three in~$L^2$ and the last two in~$L^2_\tau H^1_y$. If we apply~$\Op(\phi)$, or~$\Op(\phi)\Op(\lambda_b)$, from the left, where~$\phi$ is a uniform symbol of order zero whose support has a positive distance in~$k$ from the support of~$\widetilde\varphi(h\lambda)$, then they tend to zero in~$L^2$ by the same lemma.

\subsubsection*{Small frequencies}
Put
\[ \mathsf A_0(\theta,k)=\frac{1}{E}\begin{pmatrix}k\alpha PP'&E+k^2\alpha^2P^2\\-(P')^2&-k\alpha PP'\end{pmatrix}\,. \]
In the cutoff~$\Pi_0$ of Lemma~\ref{lem:carrier} we choose~$K_0$ so large that~$k\ge1$ for~$h\lambda\ge\frac{K_0}{2}$. Let
\[ \mathbf u=\binom{\Op(\lambda_b)\Pi_0u_1}{\Pi_0u_2}\,. \]
The amplitudes give a system which is regular at~$k=0$, whereas the pair~$w,Dw$ would produce the factor~$\frac{1}{k}$. We need the exact dependence of~$\mathsf A_0$ on~$k$, since~$h\lambda_b^2$ need not be small where~$k=h\lambda_b$ is small.

\begin{lemma}\label{lem:low-system}
The vector~$\mathbf u$ is bounded in~$L^2$, vanishes at bounded frequencies and satisfies
\begin{equation} \label{eq:low-system}
 D\mathbf u=\Op(\lambda_b\mathsf A_0(\theta,k))\mathbf u+\Op(\mathsf C)\mathbf u+F,\qquad \mathsf C=\operatorname{diag}\Big(\mathfrak l-c-\frac{\delta}{2},-c+\frac{\delta}{2}\Big)\,.
\end{equation}
Here~$F$ is bounded in~$L^2$, and~$\Op(\phi)F\to0$ in~$L^2$ for every uniform symbol~$\phi$ of order zero with support in~$\{k\le k_-\}$. We may multiply~$\lambda_b\mathsf A_0$ by a cutoff which is one for~$k\le K$, if the constant~$K$ is sufficiently large.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:carrier} the function~$\Pi_0u_1$ is bounded in~$L^2_\tau H^1_y$, and it tends to zero in~$L^2$. The function~$u_2$ is bounded and vanishes at bounded frequencies by Corollary~\ref{cor:low}(ii). Hence the same holds for~$\mathbf u$. We solve the equations~\eqref{eq:carrier-system}, in which~$\tilde f\to0$ in~$L^2$, for~$Du_1$ and~$Du_2$ and apply~$\Pi_0$, and then~$\Op(\lambda_b)$ to the first one. The commutators contribute
\[ \Op(\lambda_b)[D,\Pi_0]u_1+\frac{\alpha P}{E}h\Op(\lambda_b)[\Pi_0,M]w,\qquad [D,\Pi_0]u_2-\frac{P'}{E}[\Pi_0,M]w \]
to the two components of~$F$. By~\eqref{eq:commutator-bounds} with~$\Pi=\Pi_0$ they are bounded, since~$h\lambda$ is bounded on the support of a suitable~$\widetilde\varphi(h\lambda)$, and they have the asserted localization, since~$k\ge1$ there. All other errors tend to zero in~$L^2$. The terms with~$\tilde f$ do, because~$h\Op(\lambda_b)\Pi_0$ is bounded. By~\eqref{eq:weyl} we have
\[ [D,\Op(\lambda_b)]\Pi_0u_1=\Op(\mathfrak l)\Op(\lambda_b)\Pi_0u_1+o(1),\qquad M\Pi_0u_1=\Op(\lambda_b)^2\Pi_0u_1+o(1)\,, \]
because the errors have order zero and~$\Pi_0u_1\to0$. In the terms which contain a power of~$h$ we replace~$M$ and the powers of~$\Op(\lambda_b)$ by the operators with the corresponding powers of~$\lambda_b$ as symbols. Since~$\{\lambda_b,\lambda_b\}=0$, the errors have two orders less than the products. They are~$O(h)$, because~$h\lambda$ is bounded on the support of~$\Pi_0$ and~$\Pi_0u_1$ is bounded in~$L^2_\tau H^1_y$. Now insert~$\Pi_0w=P'\Pi_0u_1+h\alpha P\Pi_0u_2$ and use~$h\lambda_b=k$. The remaining terms in the two components are
\[ \Op\Big(\frac{k\alpha PP'}{E}\lambda_b\Big)\mathbf u_1+\Op\Big(\Big(1+\frac{k^2\alpha^2P^2}{E}\Big)\lambda_b\Big)\mathbf u_2,\qquad -\Op\Big(\frac{(P')^2}{E}\lambda_b\Big)\mathbf u_1-\Op\Big(\frac{k\alpha PP'}{E}\lambda_b\Big)\mathbf u_2\,, \]
which are the components of~$\Op(\lambda_b\mathsf A_0)\mathbf u$. The last assertion follows from Lemma~\ref{lem:separated}(i), since~$k$ is bounded on the support of~$\Pi_0$ and~$\lambda_b\mathsf A_0$ is uniform of order three.
\end{proof}

\subsubsection*{Positive frequencies}
Fix~$k_0>0$ and let~$\Pi_1$ be a cutoff in~$h\lambda$ which vanishes near zero and equals one for~$k\ge\frac{k_0}{3}$. This is possible, since the quotient of~$k$ and~$h\lambda$ is bounded above and below. We multiply the term~$\frac{\mathcal V}{k}$ of~$\mathsf A$ by a cutoff in~$k$ which vanishes near zero and equals one near the support of~$\Pi_1$. Put
\[ \mathbf w=\binom{\Op(\lambda_b)\Pi_1w}{\Pi_1Dw}\,. \]

\begin{lemma}\label{lem:positive-system}
The vector~$\mathbf w$ vanishes at bounded frequencies and satisfies
\begin{equation} \label{eq:positive-system}
 D\mathbf w=h^{-1}\Op(\mathsf A(\theta,k))\mathbf w+\Op(\mathsf C)\mathbf w+F,\qquad \mathsf C=\operatorname{diag}(\mathfrak l,-2c),\qquad \|\mathbf w\|_2+\|F\|_2\le C\,.
\end{equation}
Moreover, $\Op(\phi)F\to0$ in~$L^2$ for every uniform symbol~$\phi$ of order zero with support in~$\{k\ge k_0\}$. This includes symbols which are equal to one for all large~$k$.
\end{lemma}

\begin{proof}
The vector is bounded by Lemma~\ref{lem:carrier}, since~$hq_0$ is bounded below on the support of~$\Pi_1$, and it vanishes at bounded frequencies by Lemma~\ref{lem:separated}(i). For the first component,
\[ D\mathbf w_1=\Op(\lambda_b)\Pi_1Dw+[D,\Op(\lambda_b)]\Pi_1w+\Op(\lambda_b)[D,\Pi_1]w\,, \]
where the first term is~$h^{-1}\Op(k)\mathbf w_2$ and the second is~$\Op(\mathfrak l)\mathbf w_1+o(1)$, as in the proof of Lemma~\ref{lem:low-system}. For the second component we use~$\mathcal L_c^*w=f$ in the form~$D^2w=f-2cDw-c^2w-Mw-h^{-2}\mathcal Vw-\mathcal V_1w$ and obtain
\[ D\mathbf w_2=-M\Pi_1w-h^{-2}\mathcal V\Pi_1w-2c\mathbf w_2+[D,\Pi_1]Dw+[M,\Pi_1]w+\Pi_1(f-c^2w-\mathcal V_1w)\,. \]
The last term tends to zero in~$L^2$, and~$M\Pi_1w=\Op(\lambda_b)\mathbf w_1+o(1)$. For the potential we claim
\[ h^{-1}\Op\Big(\frac{\mathcal V}{k}\Big)\mathbf w_1=h^{-2}\mathcal V\Pi_1w+o(1)\,. \]
The product of the symbols~$\frac{\mathcal V}{k}$ and~$\lambda_b$ is~$\frac{\mathcal V}{h}$ near the support of~$\Pi_1$, and their bracket vanishes, because at a fixed time both depend only on~$\lambda_b$. Since~$\frac{1}{k}$ is~$\frac{1}{h}$ times a symbol of order~$-1$, the remainder in~\eqref{eq:weyl} is~$\frac{1}{h}$ times an operator of order~$-2$. It is~$O(h)$ on frequencies of size at least~$\frac{c}{h}$. After division by~$h$ it is bounded and acts on~$\Pi_1w\to0$. This proves the claim, and~\eqref{eq:positive-system} holds with
\[ F=\binom{\Op(\lambda_b)[D,\Pi_1]w}{[D,\Pi_1]Dw+[M,\Pi_1]w}+o(1)\quad\text{in }L^2\,. \]
The assertions on~$F$ follow from~\eqref{eq:commutator-bounds} with~$\Pi=\Pi_1$, since~$k<\frac{k_0}{2}$ on the support of a suitable~$\widetilde\varphi(h\lambda)$.
\end{proof}

From now on we fix~$k_0=\frac{1}{16}<k_-$. Let~$\chi(y)$ be a smooth function, constant for large~$|y|$, which vanishes near~$\{\kappa\ge-\frac{1}{8}\}$. Then~$\chi\mathbf u$ and~$\chi\mathbf w$ tend to zero in~$L^2$. Indeed, $w,Dw,u_1,u_2$ are supported in this ball, the kernels of~$\Pi_0$ and~$\Pi_1-1$ decrease faster than every power of~$\frac{|y-y'|}{h}$, and the commutator of~$\chi$ with~$\Op(\lambda_b)$ has order zero. By Lemma~\ref{lem:defect-measure} we may therefore pass to a subsequence for which there are positive matrix measures~$\Sigma_{\mathbf u}$ on~$\{k<k_-\}$ and~$\Sigma_{\mathbf w}$ on~$\{k>k_0\}$ with
\[ \lim\langle\Op(\boldsymbol\phi)\mathbf u,\mathbf u\rangle=\int\operatorname{tr}(\boldsymbol\phi\,d\Sigma_{\mathbf u}),\qquad \lim\langle\Op(\boldsymbol\phi)\mathbf w,\mathbf w\rangle=\int\operatorname{tr}(\boldsymbol\phi\,d\Sigma_{\mathbf w})\,. \]
Here~$\boldsymbol\phi$ is a matrix of test functions with support in~$\{k<k_-\}$ and~$\{k>k_0\}$, respectively, which may also depend smoothly and periodically on the fast angle~$\theta$. The set~$\{k>k_0\}$ contains~$k=\infty$. The measures are supported on~$\kappa\ge-\frac{1}{8}$.

\subsection{Pairing with a symbol}\label{sec:testing}

All identities for the defect measure come from one computation. Both systems have the form
\begin{equation} \label{eq:general-system}
 D\mathbf z=h^{-1}\Op(\mathsf L(\theta,k))\mathbf z+\Op(\mathsf C)\mathbf z+F\,,
\end{equation}
with~$\mathbf z=\mathbf u$, $\mathsf L=k\mathsf A_0$ or~$\mathbf z=\mathbf w$, $\mathsf L=\mathsf A$, where~$\mathsf A_0$ is cut off for large~$k$ and~$\frac{\mathcal V}{k}$ for small~$k$. The symbol~$h^{-1}\mathsf L$ is uniform of order one. A real matrix~$\mathsf X$ satisfies~$\mathsf X^*\mathsf J+\mathsf J\mathsf X=(\operatorname{tr}\mathsf X)\mathsf J$. Since~$\operatorname{tr}\mathsf L=0$ and~$\operatorname{tr}\mathsf C=\mathfrak l-2c$ in both systems,
\begin{equation} \label{eq:traces}
 \mathsf L^*\mathsf J+\mathsf J\mathsf L=0,\qquad \mathsf C^*\mathsf J+\mathsf J\mathsf C=(\mathfrak l-2c)\mathsf J\,.
\end{equation}
We call a symbol admissible if it is supported in~$\{k\le k'\}$ with some~$k'<k_-$ in the case of~$\mathbf u$, and in~$\{k\ge k'\}$ with some~$k'>k_0$ in the case of~$\mathbf w$.

\begin{lemma}\label{lem:testing}
Let~$n\in\{-1,0\}$, and let~$\boldsymbol\phi$ be an admissible matrix symbol which may depend on~$\theta$. Suppose that~$\boldsymbol\phi$ and its derivative~$\partial_\tau\boldsymbol\phi$ at fixed~$\xi$ and~$\theta$ are uniform of order~$n$ and that
\[ \boldsymbol\phi^\flat=h^{-1}\big(\boldsymbol\phi_\theta+\mathsf L^*\boldsymbol\phi+\boldsymbol\phi\mathsf L\big) \]
is uniform of order~$n+1$. If~$n=-1$, then~$\langle\Op(\boldsymbol\phi^\flat)\mathbf z,\mathbf z\rangle\to0$. If~$n=0$, then
\begin{equation} \label{eq:testing}
 \Big\langle\Op\Big(\boldsymbol\phi^\flat+\mathcal T_\xi\boldsymbol\phi+\mathsf C^*\boldsymbol\phi+\boldsymbol\phi\mathsf C+\frac{1}{2i}\big(\{\boldsymbol\phi,h^{-1}\mathsf L\}+\{h^{-1}\mathsf L^*,\boldsymbol\phi\}\big)\Big)\mathbf z,\mathbf z\Big\rangle\longrightarrow0\,.
\end{equation}
In particular, let~$\boldsymbol\phi=\phi\,\mathsf M(\theta,k)$ with a test function~$\phi$ and a matrix~$\mathsf M$ which satisfies~$\mathsf M_\theta+\mathsf L^*\mathsf M+\mathsf M\mathsf L=0$ on the support of~$\phi$. Then
\begin{equation} \label{eq:testing-form}
 \Big\langle\Op\Big(\mathsf M\,\mathcal T_\xi\phi+\phi\big((\mathfrak l-\delta)k\mathsf M_k+\mathsf C^*\mathsf M+\mathsf M\mathsf C\big)-\{\lambda_b,\phi\}\,\frac{\mathsf M\mathsf L_k-\mathsf L_k^*\mathsf M}{2i}\Big)\mathbf z,\mathbf z\Big\rangle\longrightarrow0\,.
\end{equation}
\end{lemma}

\begin{proof}
The operator~$D$ is skew in~$L^2(d\tau\,dy)$ and~$\mathbf z$ has compact support in time. Hence
\[ \langle[D,\Op(\boldsymbol\phi)]\mathbf z,\mathbf z\rangle+\langle\Op(\boldsymbol\phi)D\mathbf z,\mathbf z\rangle+\langle\Op(\boldsymbol\phi)\mathbf z,D\mathbf z\rangle=0\,. \]
Since~$D=\partial_\tau+i\Op(\mathbf b\cdot\xi)$ and~$\frac{d\theta}{d\tau}=\frac{1}{h}$, \eqref{eq:weyl} gives~$[D,\Op(\boldsymbol\phi)]=\Op(h^{-1}\boldsymbol\phi_\theta+\mathcal T_\xi\boldsymbol\phi)$ up to order~$n-1$. In the other two terms we insert~\eqref{eq:general-system}. The products of~$\Op(\boldsymbol\phi)$ with~$h^{-1}\Op(\mathsf L)$ and its adjoint give the symbols
\[ h^{-1}\boldsymbol\phi\mathsf L+\frac{1}{2i}\{\boldsymbol\phi,h^{-1}\mathsf L\},\qquad h^{-1}\mathsf L^*\boldsymbol\phi+\frac{1}{2i}\{h^{-1}\mathsf L^*,\boldsymbol\phi\} \]
up to order~$n+1-2$, and those with~$\Op(\mathsf C)$ and its adjoint give~$\boldsymbol\phi\mathsf C$ and~$\mathsf C^*\boldsymbol\phi$ up to order~$n-1$. All remainders have order at most~$-1$, and~$\mathbf z$ vanishes at bounded frequencies. Therefore their contributions tend to zero. For~$n=-1$ the same is true for all terms except the one with~$\boldsymbol\phi^\flat$.

It remains to see that the pairings with~$F$ tend to zero. These are~$\langle F,\Op(\boldsymbol\phi^*)\mathbf z\rangle$ and~$\langle\Op(\boldsymbol\phi)\mathbf z,F\rangle$. If~$n=-1$, then~$\Op(\boldsymbol\phi)\mathbf z\to0$ and~$F$ is bounded. If~$n=0$, choose an admissible real symbol~$\tilde\phi$ of order zero which equals one near the support of~$\boldsymbol\phi$. Then
\[ \langle\Op(\boldsymbol\phi)\mathbf z,F\rangle=\langle\Op(\boldsymbol\phi)\mathbf z,\Op(\tilde\phi)F\rangle+\langle(1-\Op(\tilde\phi))\Op(\boldsymbol\phi)\mathbf z,F\rangle\,. \]
By Lemmas~\ref{lem:low-system} and~\ref{lem:positive-system}, $\Op(\tilde\phi)F\to0$. The operator in the last term has order~$-1$, because~$(1-\tilde\phi)\boldsymbol\phi=0$, and~$F$ is bounded. So both terms tend to zero. The other pairing is treated in the same way. This proves~\eqref{eq:testing}.

For~\eqref{eq:testing-form} we have~$\boldsymbol\phi^\flat=0$. At a fixed time~$\mathsf M$ and~$h^{-1}\mathsf L$ depend on~$(y,\xi)$ only through~$\lambda_b$, and~$\partial_{\lambda_b}(h^{-1}\mathsf L)=\mathsf L_k$. Therefore~$\{\phi\mathsf M,h^{-1}\mathsf L\}=-\{\lambda_b,\phi\}\mathsf M\mathsf L_k$ and~$\{h^{-1}\mathsf L^*,\phi\mathsf M\}=\{\lambda_b,\phi\}\mathsf L_k^*\mathsf M$. Finally~$\mathcal T_\xi k=(\mathfrak l-\delta)k$, since~$\partial_\tau h=-\delta h$.
\end{proof}

\subsection{Transport at positive frequencies}\label{sec:positive}

We write~$\int_\theta$ for the image of a measure under the projection which forgets the angle~$\theta$. If a test function~$\phi$ is supported in~$\{k>k_0\}$, then~$\Op(\phi)\Op(\lambda_b)(1-\Pi_1)w\to0$ by Lemma~\ref{lem:separated}(i). Hence
\[ \mu=\int_\theta d(\Sigma_{\mathbf w})_{11}\quad\text{on }\{k>k_0\},\qquad\text{and we define}\quad \mu_{\mathsf J}=\int_\theta\operatorname{tr}(\mathsf J\,d\Sigma_{\mathbf w})=\int_\theta\operatorname{Im}d(\Sigma_{\mathbf w})_{21}\,. \]

\begin{lemma}\label{lem:positive-measure}
The measures~$\mu$ and~$\mu_{\mathsf J}$ satisfy~\eqref{eq:two-measures} for all test functions~$\phi$ with support in~$\{k>k_0\}$, including~$k=\infty$. They vanish on~$\{|k-k_j|<4w_j\}$ for every~$j\ge1$. We have~$|\mu_{\mathsf J}|\le C_0\mu$ on~$\{k_-\le k<\infty\}$ and~$|\mu_{\mathsf J}|\le\mu$ on~$\{k=\infty\}$. Moreover, on~$\{k>k_0\}$,
\begin{equation} \label{eq:diagonals}
 \int_\theta\operatorname{Re}d(\Sigma_{\mathbf w})_{21}=0,\qquad \int_\theta d(\Sigma_{\mathbf w})_{22}=\int_\theta\Big(1+\frac{\mathcal V}{k^2}\Big)d(\Sigma_{\mathbf w})_{11}\,.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: Symbols of order~$-1$.} Let~$\mathsf X(\theta)$ be a smooth periodic matrix, and use Lemma~\ref{lem:testing} with~$\boldsymbol\phi=\lambda_b^{-1}\phi\,\mathsf X$. Since~$h\lambda_b=k$, we have~$\boldsymbol\phi^\flat=\frac{\phi}{k}(\mathsf X_\theta+\mathsf A^*\mathsf X+\mathsf X\mathsf A)$. This symbol is uniform of order zero, because~$k>k_0$ on the support of~$\phi$. It follows that
\begin{equation} \label{eq:order-minus-one}
 \int\frac{\phi}{k}\operatorname{tr}\big((\mathsf X_\theta+\mathsf A^*\mathsf X+\mathsf X\mathsf A)\,d\Sigma_{\mathbf w}\big)=0\,.
\end{equation}
For the two constant matrices
\[ \mathsf X=\begin{pmatrix}1&0\\0&0\end{pmatrix}\ \text{ and }\ \mathsf X=\frac{1}{2}\begin{pmatrix}0&1\\1&0\end{pmatrix}\quad\text{we have}\quad \frac{\mathsf A^*\mathsf X+\mathsf X\mathsf A}{k}=\begin{pmatrix}0&1\\1&0\end{pmatrix}\ \text{ and }\ \begin{pmatrix}-1-\frac{\mathcal V}{k^2}&0\\0&1\end{pmatrix}\,. \]
This proves~\eqref{eq:diagonals}.

\emph{Step 2: Transport.} By~\eqref{eq:traces} the matrix~$\mathsf J$ satisfies~$\mathsf J_\theta+\mathsf A^*\mathsf J+\mathsf J\mathsf A=0$, and
\[ \frac{\mathsf J\mathsf A_k-\mathsf A_k^*\mathsf J}{2i}=\frac{\mathsf J\mathsf A_k}{i}=\frac{1}{2}\begin{pmatrix}1-\frac{\mathcal V}{k^2}&0\\0&1\end{pmatrix}\,. \]
We use~\eqref{eq:testing-form} with~$\mathsf M=\mathsf J$ and pass to the limit. By~\eqref{eq:limit-fields} we obtain
\[ \int\big(\mathcal T\phi-(\mathfrak e+2c)\phi\big)\,d\mu_{\mathsf J}=\int\{k,\phi\}\,\frac{1}{2}\Big(\Big(1-\frac{\mathcal V}{k^2}\Big)d(\Sigma_{\mathbf w})_{11}+d(\Sigma_{\mathbf w})_{22}\Big)\,. \]
By~\eqref{eq:diagonals} the right side is~$\int\{k,\phi\}\,d\mu$. This is~\eqref{eq:two-measures}.

\emph{Step 3: Instability intervals.} The set~$\{|k-k_j|<4w_j\}$ is contained in~$\{k\ge k_-\}$, because for~$0<k<k_-$ all solutions of~\eqref{eq:hill} are bounded by Theorem~\ref{prop:gaps}(iii). Let~$\phi\ge0$ be a test function with compact support in this set. We use Lemma~\ref{lem:testing} with~$\boldsymbol\phi=h\phi S(\theta,k)$, which has order~$-1$ because~$h=\frac{k}{\lambda_b}$ and~$k$ is bounded. By~\eqref{eq:gap-form},
\[ 0=\int\phi\operatorname{tr}\big((S_\theta+\mathsf A^*S+S\mathsf A)\,d\Sigma_{\mathbf w}\big)\ge c_pw_j\int\phi\operatorname{tr}d\Sigma_{\mathbf w}\,. \]
Hence~$\Sigma_{\mathbf w}=0$ on this set.

\emph{Step 4: Bounds for~$\mu_{\mathsf J}$.} For~$k=\infty$, \eqref{eq:diagonals} shows that both diagonal entries of~$\int_\theta d\Sigma_{\mathbf w}$ are~$\mu$, and positivity gives~$|\mu_{\mathsf J}|\le\mu$. Now let~$k_-\le k<\infty$. Denote by~$x$ all variables except~$\theta$. We disintegrate~$\Sigma_{\mathbf w}$ with respect to the image of~$\operatorname{tr}\Sigma_{\mathbf w}$ under the projection to~$x$ and obtain positive matrix measures~$\Sigma_x$ on the circle. Since~$\phi$ in~\eqref{eq:order-minus-one} is arbitrary, it follows for a countable dense set of matrices~$\mathsf X(\theta)$ and then for all of them that
\[ \partial_\theta\Sigma_x=\mathsf A\Sigma_x+\Sigma_x\mathsf A^* \]
for almost every~$x$. Hence~$\Sigma_x$ has a smooth density, which we also denote by~$\Sigma_x(\theta)$. Write~$\Sigma_x(0)$ as a sum of two matrices~$\mathbf x\mathbf x^*$. By uniqueness for the differential equation~$\Sigma_x(\theta)$ is on~$[0,2\pi]$ the sum of the two matrices~$\mathbf x(\theta)\mathbf x(\theta)^*$ with~$\mathbf x=(X,\frac{X'}{k})^t$, where~$X$ solves Hill's equation~\eqref{eq:hill}. The function
\[ \operatorname{tr}(\mathsf J\Sigma_x(\theta))=\sum\frac{1}{k}\operatorname{Im}(\overline XX') \]
is constant, and Lemma~\ref{lem:current}(ii) bounds it by~$C\sum\int_0^{2\pi}|X|^2\,d\theta=C\int_0^{2\pi}(\Sigma_x)_{11}\,d\theta$ with an absolute constant~$C$. We integrate over~$[0,2\pi]$ and in~$x$ and obtain~$|\mu_{\mathsf J}|\le2\pi C\mu$ on~$\{k_-\le k<\infty\}$. The constant~$C_0$ in row~1 of Table~\ref{tab:constants} is chosen with~$C_0\ge2\pi C$.
\end{proof}

\subsection{The two signs of the current}\label{sec:high}

For small~$k$ and for large~$\hat k$ the solutions of Hill's equation have two directions of propagation, and the measure splits accordingly. In both cases we pair with~$\phi\,\mathsf M_\pm$, where~$\mathsf M_\pm$ is a quadratic form which is constant along the solutions of~$\mathbf x'=\mathsf L\mathbf x$, exactly for small~$k$ and up to a small error for large~$\hat k$.

\subsubsection*{Small frequencies}
Let~$\Psi_0(\theta,k)$, $0\le k\le k_-$, be the matrix of Lemma~\ref{lem:regular-frame}. It is smooth, periodic in~$\theta$ and invertible, also at~$k=0$. With~$\mathsf D=\operatorname{diag}(1,-1)$, \eqref{eq:frame-zero} says that
\[ \partial_\theta\Psi_0=k\mathsf A_0\Psi_0-i\nu\Psi_0\mathsf D,\qquad E\,\Psi_0^*\mathsf J\Psi_0=\mathsf D\,. \]
For~$0<k<k_-$ the matrix~$\Psi$ of Theorem~\ref{prop:gaps}(iii) is
\begin{equation} \label{eq:change-of-frame}
 \Psi=\mathsf Q\Psi_0,\qquad \mathsf Q(\theta,k)=\begin{pmatrix}P'&k\alpha P\\\frac{P''}{k}&(1+\alpha)P'\end{pmatrix},\qquad \mathsf Q^*\mathsf J\mathsf Q=E\mathsf J\,.
\end{equation}

\begin{lemma}\label{lem:small-signs}
Assertion~\textup{(i)} of Proposition~\ref{prop:transport} holds, with~$\mu_{\mathsf J}=\frac{1}{\nu'(k)}(\mu_+-\mu_-)$ on~$\{k_0<k<k_-\}$.
\end{lemma}

\begin{proof}
We show that~$\Sigma_{\mathbf u}$ is diagonal in the frame~$\Psi_0$. Its two diagonal entries are multiples of~$\mu_+$ and~$\mu_-$, and a pairing which sees only one of them gives the transport of this one.

\emph{Step 1: The structure of~$\Sigma_{\mathbf u}$.} Put~$\Sigma=\Psi_0^{-1}\Sigma_{\mathbf u}(\Psi_0^{-1})^*$ and index the entries of matrices by two signs~$j,l=\pm1$. We claim that~$\Sigma$ is diagonal and does not depend on~$\theta$. By~\eqref{eq:frame-zero}, for a matrix~$\mathsf X$,
\[ \boldsymbol\phi=\lambda_b^{-1}(\Psi_0^{-1})^*\mathsf X\Psi_0^{-1}\quad\text{has}\quad \boldsymbol\phi^\flat=(\Psi_0^{-1})^*\,\frac{\mathsf X_\theta+i\nu(\mathsf X\mathsf D-\mathsf D\mathsf X)}{k}\,\Psi_0^{-1}\,. \]
Let~$\phi$ be a test function with support in~$\{k<k_-\}$, and let~$\mathsf X$ have a single nonzero entry, at the place~$(j,l)$. For the entry~$ke^{in\theta}\phi$ with an integer~$n\ne0$, and for the entry~$\phi$ in the case~$j\ne l$, the quotient in~$\boldsymbol\phi^\flat$ has at this place the entry
\[ i\big(n+(l-j)\nu(k)\big)e^{in\theta}\phi\qquad\text{and}\qquad i(l-j)\frac{\nu(k)}{k}\,\phi\,, \]
respectively. Both symbols~$\boldsymbol\phi^\flat$ have order zero, so their pairings tend to zero by Lemma~\ref{lem:testing}. By Theorem~\ref{prop:gaps}(iii) we have~$2|\nu|<1$, and~$\frac{\nu(k)}{k}$ is smooth and positive on~$[0,k_-]$. Since~$\phi$ is arbitrary, all Fourier coefficients of~$\Sigma$ in~$\theta$ with~$n\ne0$ vanish, and so do the means of the two entries off the diagonal. This holds up to and including~$k=0$ and proves the claim. Let~$\mu_+$ and~$\mu_-$ be~$\nu'(k)$ times the diagonal entries of~$\int_\theta d\Sigma$. These are positive measures.

\emph{Step 2: The measure~$\mu$.} For test functions with support in~$\{k<k_-\}$ we may replace~$w$ by~$\Pi_0w$ in~\eqref{eq:mu-limit}. Since~$h\lambda_b=k$, the first row of~\eqref{eq:carrier} gives
\[ \Op(\lambda_b)\Pi_0w=P'\mathbf u_1+\alpha P\Op(k)\mathbf u_2\,. \]
The coefficients form the first row of~$\mathsf Q$. Thus on~$\{k<k_-\}$ we have~$\mu=\int_\theta(\mathsf Q\,d\Sigma_{\mathbf u}\,\mathsf Q^*)_{11}$, where only this row enters. By~\eqref{eq:change-of-frame} we have~$\mathsf Q\Psi_0=\Psi$ for~$k>0$, and by~\eqref{eq:frame} the mean squares of the two entries in the first row of~$\Psi$ are~$\nu'(k)$. By continuity this holds also for~$k=0$. Hence~$\mu=\mu_++\mu_-$.

\emph{Step 3: Transport.} Let~$\mathsf E_+=\operatorname{diag}(1,0)$ and~$\mathsf M_+=(\Psi_0^{-1})^*\mathsf E_+\Psi_0^{-1}$. By~\eqref{eq:frame-zero} we have~$\partial_\theta\mathsf M_++\mathsf L^*\mathsf M_++\mathsf M_+\mathsf L=(\Psi_0^{-1})^*i\nu(\mathsf E_+\mathsf D-\mathsf D\mathsf E_+)\Psi_0^{-1}=0$ for~$\mathsf L=k\mathsf A_0$. So~\eqref{eq:testing-form} applies. In the limit the symbol there is integrated against~$\Sigma_{\mathbf u}=\Psi_0\Sigma\Psi_0^*$, and by Step~1 only the means over~$\theta$ of the diagonal entries of~$\Psi_0^*(\,\cdot\,)\Psi_0$ matter. We compute them for the four matrices in~\eqref{eq:testing-form}. Put~$\mathsf K=\Psi_0^{-1}\partial_k\Psi_0$, $\mathsf C_\Psi=\Psi_0^{-1}\mathsf C\Psi_0$ and~$\mathsf L_\Psi=\Psi_0^{-1}\mathsf L_k\Psi_0$. For
\[ \mathsf M_+,\qquad \partial_k\mathsf M_+,\qquad \mathsf C^*\mathsf M_++\mathsf M_+\mathsf C,\qquad \frac{\mathsf M_+\mathsf L_k-\mathsf L_k^*\mathsf M_+}{2i} \]
the products~$\Psi_0^*(\,\cdot\,)\Psi_0$ are~$\mathsf E_+$, $-\mathsf K^*\mathsf E_+-\mathsf E_+\mathsf K$, $\mathsf C_\Psi^*\mathsf E_++\mathsf E_+\mathsf C_\Psi$ and~$\frac{1}{2i}(\mathsf E_+\mathsf L_\Psi-\mathsf L_\Psi^*\mathsf E_+)$. The second diagonal entries of these matrices vanish. The first ones are~$1$, $-2\operatorname{Re}\mathsf K_{++}$, $2\operatorname{Re}(\mathsf C_\Psi)_{++}$ and~$\operatorname{Im}(\mathsf L_\Psi)_{++}$. Now~$E\mathsf J=(\Psi_0^{-1})^*\mathsf D\Psi_0^{-1}$ does not depend on~$k$, which gives~$\mathsf K^*\mathsf D+\mathsf D\mathsf K=0$ and~$\operatorname{Re}\mathsf K_{++}=0$. By~\eqref{eq:traces}, $\mathsf C_\Psi^*\mathsf D+\mathsf D\mathsf C_\Psi=(\mathfrak l-2c)\mathsf D$ and therefore~$2\operatorname{Re}(\mathsf C_\Psi)_{++}=\mathfrak l-2c$. Finally we differentiate~\eqref{eq:frame-zero} in~$k$ and obtain
\[ \partial_\theta\mathsf K=i\nu(\mathsf D\mathsf K-\mathsf K\mathsf D)+\mathsf L_\Psi-i\nu'\mathsf D\,. \]
The commutator~$\mathsf D\mathsf K-\mathsf K\mathsf D$ has no diagonal entries, since~$\mathsf D$ is diagonal. The mean of the first diagonal entry over a period gives~$\langle(\mathsf L_\Psi)_{++}\rangle_\theta=i\nu'(k)$. Thus the limit of~\eqref{eq:testing-form} is
\[ \int\big(\mathcal T\phi-(\mathfrak e+2c)\phi-\nu'(k)\{k,\phi\}\big)\,\frac{d\mu_+}{\nu'(k)}=0\,. \]
For~$\mathsf M_-$, formed with~$\operatorname{diag}(0,1)$, the same computation gives~$\mu_-$ and~$+\nu'(k)$, because~$\langle(\mathsf L_\Psi)_{--}\rangle_\theta=-i\nu'(k)$. These are the two identities in~(i).

\emph{Step 4: The two systems on~$\{k_0<k<k_-\}$.} Let~$\phi$ be a test function with compact support in this set. We claim that
\begin{equation} \label{eq:overlap}
 \Op(\phi)\mathbf w=\Op(\phi\,\mathsf Q)\mathbf u+o(1)\quad\text{in }L^2\,.
\end{equation}
On the support of~$\phi$ the cutoffs~$\Pi_0$ and~$\Pi_1$ are one, and by Lemma~\ref{lem:separated}(i) we may insert or omit them. For the first component the claim is the identity in Step~2. By the second row of~\eqref{eq:carrier},
\[ Dw=\frac{P''}{h}u_1+(1+\alpha)P'u_2-\Big(c+\frac{\delta}{2}\Big)w\,. \]
The last term tends to zero. By~\eqref{eq:weyl} the operator~$\frac{1}{h}\Op(\phi)$ differs from~$\Op(\frac{\phi}{k})\Op(\lambda_b)$ by an operator of order zero, and~$\Pi_0u_1\to0$. Hence~$\frac{P''}{h}\Op(\phi)\Pi_0u_1=\Op(\phi\frac{P''}{k})\mathbf u_1+o(1)$, which proves~\eqref{eq:overlap}. It follows that~$\Sigma_{\mathbf w}=\mathsf Q\Sigma_{\mathbf u}\mathsf Q^*=\mathsf Q\Psi_0\Sigma\Psi_0^*\mathsf Q^*$, and by~\eqref{eq:frame-zero} and~\eqref{eq:change-of-frame}
\[ \operatorname{tr}(\mathsf J\,\Sigma_{\mathbf w})=\operatorname{tr}(E\,\Psi_0^*\mathsf J\Psi_0\,\Sigma)=\operatorname{tr}(\mathsf D\Sigma)\,. \]
Therefore~$\mu_{\mathsf J}=\frac{1}{\nu'(k)}(\mu_+-\mu_-)$ on this set.
\end{proof}

Before we turn to large~$\hat k$ we define~$\mu_{\mathsf J}$ on all of~$\{k<k_-\}$ by the formula in Lemma~\ref{lem:small-signs}. A test function~$\phi$ is the sum of one with support in~$\{k<k_-\}$ and one with support in~$\{k>k_0\}$. So Lemmas~\ref{lem:positive-measure} and~\ref{lem:small-signs} prove~\eqref{eq:two-measures} for all~$\phi$. On~$\{k<k_-\}$ we have~$|\mu_{\mathsf J}|\le\frac{1}{\nu'(k)}\mu\le C_0\mu$, since~$|\nu'-1|\le C\alpha$ and~$C_0>2$. This proves~\eqref{eq:two-measures} with~$v=\frac{d\mu_{\mathsf J}}{d\mu}$ and~$|v|\le C_0$, the assertions~(i) and~(ii), and the first assertion of~(iii).

\subsubsection*{Large relative frequencies}
For~$k\to\infty$ the forms of the two signs are~$\mathsf P_\pm=\frac{1}{4}\pm\frac{1}{2}\mathsf J$, that is,
\[ \mathbf x^*\mathsf P_\pm\mathbf x=|Y_\pm|^2,\qquad Y_\pm=\frac{1}{2}(\mathbf x_1\mp i\mathbf x_2),\qquad |Y_+|^2-|Y_-|^2=\mathbf x^*\mathsf J\mathbf x\,. \]
They satisfy the equation~$\mathsf M_\theta+\mathsf A^*\mathsf M+\mathsf M\mathsf A=0$ only up to an error of size~$\frac{1}{k}$, which is much larger than~$h$ unless~$k$ is at least comparable to~$\frac{1}{h}$. A period of~$\theta$ corresponds to a time of length~$2\pi h$. To separate the signs we therefore need forms whose error is small even after division by~$h$. We obtain them from the holomorphy of~$\mathcal V$.

\begin{lemma}\label{lem:forms}
For all sufficiently large~$k$ there are Hermitian matrices~$\mathsf M_\pm(\theta,k)$, smooth and of period~$\pi$ in~$\theta$, with~$\mathsf M_+-\mathsf M_-=\mathsf J$ and
\begin{equation} \label{eq:forms}
 |(k\partial_k)^n(\mathsf M_\pm-\mathsf P_\pm)|\le\frac{C_{p,n}}{k^2},\qquad \big|(k\partial_k)^n\big(\partial_\theta\mathsf M_\pm+\mathsf A^*\mathsf M_\pm+\mathsf M_\pm\mathsf A\big)\big|\le C_{p,n}\,e^{-\frac{a_pk}{2}}
\end{equation}
for every~$n\ge0$.
\end{lemma}

\begin{proof}
In the coordinates~$(Y_-,Y_+)$ the matrix~$\mathsf A$ and the form~$-\mathsf J$ become
\[ \mathsf A_{\rm c}=\begin{pmatrix}-i(k+d)&-id\\id&i(k+d)\end{pmatrix},\qquad \mathsf D=\operatorname{diag}(1,-1),\qquad d=\frac{\mathcal V(\theta)}{2k}\,, \]
with~$\mathsf A_{\rm c}^*\mathsf D+\mathsf D\mathsf A_{\rm c}=0$. We look for a solution of~$\mathbf x'=\mathsf A_{\rm c}\mathbf x$ which is a multiple of~$(1,g)^t$ with a periodic function~$g$. This requires
\[ (\partial_\theta-2ik)g=id(1+g)^2\,. \]
The divisor~$i(j-2k)$ of the Fourier mode~$e^{ij\theta}$ is small for~$j$ close to~$2k$. We solve the equation for~$|j|\le k$ and treat the remaining modes as an error, which is small because~$\mathcal V$ is holomorphic.

Consider functions~$g=\sum_{j\in2\mathbb Z}g_je^{ij\theta}$ with the norm~$\|g\|=\sum_je^{\frac{a_p|j|}{2}}|g_j|$. The norm of a product is at most the product of the norms, and~$\|\mathcal V\|<\infty$, since~$\mathcal V$ is bounded on~$|\operatorname{Im}\theta|\le\frac{3a_p}{4}$. Let~$\chi$ be a smooth cutoff which is one on~$[-1,1]$ and zero for~$|t|\ge\frac{3}{2}$. Since~$|j-2k|\ge\frac{k}{2}$ on the support of~$\chi(\frac{j}{k})$, the Fourier multiplier~$\frac{\chi(j/k)}{i(j-2k)}$ and its derivatives~$(k\partial_k)^n$ have norm~$O(\frac{1}{k})$. For large~$k$ the map which takes~$g$ to the image of~$id(1+g)^2$ under this multiplier is a contraction on a ball of radius~$C_pk^{-2}$, because~$\|d\|\le\frac{C_p}{k}$. Its fixed point~$g$ is smooth in~$k$ with~$\|(k\partial_k)^ng\|\le C_{p,n}k^{-2}$, by differentiation of the fixed point equation. It satisfies
\[ \partial_\theta g=2ikg+id(1+g)^2-f\,, \]
where the remainder~$f$ consists of the modes of~$id(1+g)^2$, each multiplied by~$1-\chi(\frac{j}{k})$. Only~$|j|\ge k$ occur, so the maximum of~$f$ is at most~$e^{-\frac{a_pk}{2}}\|d(1+g)^2\|\le\frac{C_p}{k}e^{-\frac{a_pk}{2}}$. The same argument applies to~$(k\partial_k)^nf$.

Let~$\mathbf x=(1,g)^t$ and define~$\mathsf M_-$ in the coordinates~$(Y_-,Y_+)$ by
\[ \mathsf M_-=\frac{\mathsf D\mathbf x\,\mathbf x^*\mathsf D}{\mathbf x^*\mathsf D\mathbf x}=\frac{1}{1-|g|^2}\begin{pmatrix}1&-\overline g\\-g&|g|^2\end{pmatrix},\qquad \mathsf M_+=\mathsf M_--\mathsf D\,. \]
This is the square of the current between a vector and~$\mathbf x$, normalized by the current of~$\mathbf x$. The first bound in~\eqref{eq:forms} follows from the bounds for~$g$. For the second we put~$s=(\mathsf A_{\rm c}\mathbf x)_1$ and~$\mathbf e=(0,1)^t$. Then~$\partial_\theta\mathbf x=\mathsf A_{\rm c}\mathbf x-s\mathbf x-f\mathbf e$, and therefore
\[ \partial_\theta(\mathsf D\mathbf x)=-\mathsf A_{\rm c}^*\mathsf D\mathbf x-s\,\mathsf D\mathbf x+f\mathbf e,\qquad \partial_\theta(\mathbf x^*\mathsf D\mathbf x)=-2\operatorname{Re}s\;\mathbf x^*\mathsf D\mathbf x+2\operatorname{Re}(f\overline g)\,. \]
In the derivative of~$\mathsf M_-$ the terms with~$\operatorname{Re}s$ cancel, and
\[ \partial_\theta\mathsf M_-+\mathsf A_{\rm c}^*\mathsf M_-+\mathsf M_-\mathsf A_{\rm c}=\frac{f\mathbf e\,\mathbf x^*\mathsf D+\overline f\,\mathsf D\mathbf x\,\mathbf e^*-2\operatorname{Re}(f\overline g)\,\mathsf M_-}{1-|g|^2}\,. \]
The right side is linear in~$(f,\overline f)$, with coefficients which are bounded together with their derivatives~$(k\partial_k)^n$. This gives the second bound. Since~$\mathsf D$ is constant and~$\mathsf A_{\rm c}^*\mathsf D+\mathsf D\mathsf A_{\rm c}=0$, the bounds hold for~$\mathsf M_+$ too.
\end{proof}

\begin{lemma}\label{lem:large-signs}
On~$\{\hat k>10\}$ let~$\mu_\pm=\frac{1}{2}(\mu\pm\mu_{\mathsf J})$. These measures are positive, and for test functions supported there~\eqref{eq:two-measures} holds for each of the pairs~$\mu_\pm$, $\pm\mu_\pm$.
\end{lemma}

\begin{proof}
The measures are positive, since~$|\mu_{\mathsf J}|\le\mu$ on~$\{k=\infty\}$. By~\eqref{eq:diagonals} we have there
\begin{equation} \label{eq:sigma-infinity}
 \int_\theta d\Sigma_{\mathbf w}=\begin{pmatrix}d\mu&-i\,d\mu_{\mathsf J}\\i\,d\mu_{\mathsf J}&d\mu\end{pmatrix}\,.
\end{equation}
Let~$\phi$ be a test function with support in~$\{\hat k>10\}$. On its support~$a_pk\ge10|\log h|$, so~$k$ tends to infinity uniformly and the matrices~$\mathsf M_\pm$ of Lemma~\ref{lem:forms} are defined for small~$h_0$. We use~\eqref{eq:testing} with~$\boldsymbol\phi=\phi\,\mathsf M_\pm$. By~\eqref{eq:forms} the symbol~$\boldsymbol\phi^\flat$ and its derivatives in the calculus of order zero are bounded by~$C_ph^{-1}e^{-\frac{a_pk}{2}}\le C_ph^4$. Hence its pairing tends to zero, and we obtain~\eqref{eq:testing-form}. There~$\mathsf M_\pm$ and~$\mathsf A_k$ differ from~$\mathsf P_\pm$ and~$2i\mathsf J$ by~$O_p(k^{-2})$, and~$k\partial_k\mathsf M_\pm=O_p(k^{-2})$. Since~$4\mathsf J^2=1$, we have~$2\mathsf P_\pm\mathsf J=2\mathsf J\mathsf P_\pm=\pm\mathsf P_\pm$ and
\[ \frac{\mathsf P_\pm(2i\mathsf J)-(2i\mathsf J)^*\mathsf P_\pm}{2i}=\pm\mathsf P_\pm\,. \]
So in the limit only~$\mathsf P_\pm$ and~$\mathsf C=\operatorname{diag}(-\mathfrak e,-2c)$ remain in~\eqref{eq:testing-form}. By~\eqref{eq:sigma-infinity},
\[ \int_\theta\operatorname{tr}(\mathsf P_\pm\,d\Sigma_{\mathbf w})=d\mu_\pm,\qquad \int_\theta\operatorname{tr}\big((\mathsf C^*\mathsf P_\pm+\mathsf P_\pm\mathsf C)\,d\Sigma_{\mathbf w}\big)=-(\mathfrak e+2c)\,d\mu_\pm\,. \]
The limit is~$\int\big(\mathcal T\phi-(\mathfrak e+2c)\phi\mp\{k,\phi\}\big)\,d\mu_\pm=0$, which is the assertion.
\end{proof}

\subsection{Between successive instability intervals}\label{sec:growing}

We prove~(iv) of Proposition~\ref{prop:transport}. For~$k=\infty$ and~$\hat k\le2l_0$ the measure~$\mu$ no longer shows the position of the frequency relative to the instability intervals. Before the limit, however, these intervals are still wide enough to cut off inside all of them at once, because~$e^{-2a_pk}$ is larger than a small power of~$h$. We use this to divide the covector by~$k_j$ between the intervals~$j$ and~$j+1$.

Recall~$l_0=10^{-7}$. If~$a_pk_j\le10\,l_0|\log h|$, then by~\eqref{eq:gaps}
\begin{equation} \label{eq:width-bound}
 \frac{1}{w_j}\le C_pe^{2a_pk_j}\le C_ph^{-20l_0},\qquad \frac{1}{w_j^{50}}\le C_ph^{-10^{-4}}\,.
\end{equation}
Fix~$m_0$ so large that~$3w_j\le1$, $k_{j+1}\le2k_j$ and~$k_j\ge K$ for~$j\ge m_0$, where~$K\ge2$ is large in terms of the bounds for~$b^{ij}$. We write~$\zeta=h\xi$, use brackets in~$(y,\zeta)$ in this subsection, and put~$\Op_h(\phi)=\Op(\phi(\cdot,h\xi))$. In these variables~$\mathcal T_\xi=\partial_\tau-\delta\zeta\cdot\partial_\zeta+\{\mathbf b\cdot\zeta,\cdot\}$, where~$\partial_\tau$ now keeps~$\zeta$ fixed. All symbols below which contain the cutoffs of width~$w_j$ are narrow symbols in the sense of Lemma~\ref{lem:narrow-calculus}: they are supported in~$\{K-1\le k\le C_p|\log h|\}$, and their derivatives of order at most~$30$ in~$(y,\zeta)$ are at most~$C_ph^{-\frac{1}{100}}$. This follows from~\eqref{eq:width-bound}, since each derivative costs at most~$\frac{1}{w_j}$ and a power of~$1+|\log h|$, and each symbol contains at most~$w_j^{-5}$ in addition.

For a narrow matrix symbol~$\boldsymbol\phi$ for which~$\boldsymbol\phi_\theta$ and~$\mathcal T_\xi\boldsymbol\phi$ are also narrow, the proof of Lemma~\ref{lem:testing} with Lemma~\ref{lem:narrow-calculus} in place of~\eqref{eq:weyl} gives, for~$\mathbf z=\mathbf w$, $\mathsf L=\mathsf A$ and with~$\mathsf C$ and~$F$ from Lemma~\ref{lem:positive-system},
\begin{multline} \label{eq:testing-narrow}
 \Big\langle\Op_h\Big(\frac{\boldsymbol\phi_\theta+\mathsf A^*\boldsymbol\phi+\boldsymbol\phi\mathsf A}{h}+\mathcal T_\xi\boldsymbol\phi+\mathsf C^*\boldsymbol\phi+\boldsymbol\phi\mathsf C+\frac{\{\boldsymbol\phi,\mathsf A\}+\{\mathsf A^*,\boldsymbol\phi\}}{2i}\Big)\mathbf w,\mathbf w\Big\rangle\\
 =-\langle\Op_h(\boldsymbol\phi)F,\mathbf w\rangle-\langle\Op_h(\boldsymbol\phi)\mathbf w,F\rangle+O_p(h_0^{1-\frac{1}{50}})\,.
\end{multline}
Indeed, the products with~$\frac{1}{h}\Op_h(\mathsf A)$ and~$\frac{1}{h}\Op_h(\mathbf b\cdot\zeta)$ have the error~$O_p(h^{2-\frac{1}{50}})$ after the bracket and before the division by~$h$, and the products with~$\mathsf C$ have the error~$O_p(h^{1-\frac{1}{50}})$. These are bounds in~$L^2_y$ at each time, and~$h\le h_0$, so the length of the time interval does not enter.

\subsubsection*{All instability intervals at once}
Let~$\chi_j$ be a smooth function of~$\frac{k-k_j}{w_j}$, the same for all~$j$, with values in~$[0,1]$, equal to one on~$[-2,2]$ and to zero off~$(-3,3)$. Let~$\vartheta_j$ be a smooth function of~$\frac{a_pk_j}{|\log h|}$, also the same for all~$j$, with values in~$[0,1]$, equal to one on~$[0,5l_0]$ and to zero on~$[10l_0,\infty)$. The supports of the~$\chi_j$ are disjoint. Put
\[ Q_*=\sum_{j\ge m_0}\frac{\vartheta_j\chi_j}{w_j^2}\,. \]

\begin{lemma}\label{lem:narrow}
We have
\begin{equation} \label{eq:narrow}
 \|\Op_h(Q_*)\mathbf w\|_2^2\le C_ph_0^{\frac{1}{2}}\,.
\end{equation}
\end{lemma}

\begin{proof}
Let~$S_j$ be the matrix~$S$ of Theorem~\ref{prop:gaps}(ii) on~$|k-k_j|\le4w_j$. Take~$\boldsymbol\phi=hS_*$ in~\eqref{eq:testing-narrow}, where
\[ S_*=\sum_{j\ge m_0}\vartheta_j^2w_j^{-5}\chi_j^2S_j,\qquad G_*=\partial_\theta S_*+\mathsf A^*S_*+S_*\mathsf A\,. \]
The first term in~\eqref{eq:testing-narrow} is~$\Op_h(G_*)$. All others contain the factor~$h$ and are~$O_p(h^{1-\frac{1}{50}})$ in norm, and~$F$ is bounded. Hence~$|\langle\Op_h(G_*)\mathbf w,\mathbf w\rangle|\le C_ph_0^{\frac{1}{2}}$. By~\eqref{eq:gap-form} and the disjoint supports, $G_*\ge c_p\sum_j\vartheta_j^2w_j^{-4}\chi_j^2=c_pQ_*^2$. The lower bound in Lemma~\ref{lem:narrow-calculus}(i) for~$G_*-c_pQ_*^2$ and~$\Op_h(Q_*)^2=\Op_h(Q_*^2)+O_p(h^{1-\frac{1}{50}})$ give~\eqref{eq:narrow}.
\end{proof}

Let~$t_j$ be smooth functions with support in~$\{|k-k_j|\le w_j\}$ and~$|t_j|\le C_p\frac{k_j}{w_j}$ which vanish unless~$a_pk_j\le5l_0|\log h|$, and suppose that each derivative costs at most~$\frac{1}{w_j}$ and a power of~$1+|\log h|$. Then
\begin{equation} \label{eq:transitions}
 \Op_h\Big(\sum_{j\ge m_0}t_j\Big)\mathbf w\longrightarrow0\quad\text{in }L^2\,.
\end{equation}
Indeed, $\sum t_j=gQ_*$ with~$g=\sum w_j^2t_j$, since~$\vartheta_j\chi_j=1$ on the support of~$t_j$. By~\eqref{eq:gaps} we have~$|g|\le C_p\sup_jk_jw_j\le C_p$. So~$\Op_h(g)$ is bounded by~\eqref{eq:gap-norm}, and~\eqref{eq:transitions} follows from~\eqref{eq:narrow} and the product formula.

\subsubsection*{The rescaled test function}
Let~$\chi_j^+$ be a smooth nondecreasing function of~$\frac{k-k_j}{w_j}$, the same for all~$j$, which is zero on~$(-\infty,-1]$ and one on~$[1,\infty)$, and put~$\omega_j=\chi_j^+-\chi_{j+1}^+$. Then~$\omega_j\ge0$, $\sum_{j\ge m}\omega_j=\chi_m^+$, and~$k_j-w_j\le k\le k_{j+1}+w_{j+1}$ on the support of~$\omega_j$. For a smooth function~$\phi(\Theta,y,\zeta)$ with compact support in~$\{\zeta\ne0\}$ and~$m\ge m_0$ let
\begin{equation} \label{eq:band-sum}
 \phi_m=\sum_{j\ge m}\chi_0\Big(\frac{a_pk_j}{|\log h|}\Big)\,\omega_j(k)\,\phi\Big(\Theta,y,\frac{\zeta}{k_j}\Big)\,.
\end{equation}
If the summand~$j$ is not zero, then~$a_pk_{j+1}\le4l_0|\log h|$. Hence~$\phi_m$ is a narrow symbol, and all transitions of the~$\omega_j$ which occur satisfy the condition on~$j$ in~\eqref{eq:transitions}. We first let~$h_0\to0$ and then~$m\to\infty$. We claim that for matrices~$\boldsymbol\phi$ of such functions
\begin{equation} \label{eq:band-limit}
 \lim_{m\to\infty}\limsup_{h_0\to0}\bigg|\langle\Op_h(\boldsymbol\phi_m)\mathbf w,\mathbf w\rangle-\int_{\{k=\infty\}}\chi_0(\hat k)\operatorname{tr}\Big(\boldsymbol\phi\Big(\Theta,y,\frac{\widehat\xi}{|\widehat\xi|_b}\Big)\,d\Sigma_{\mathbf w}\Big)\bigg|=0\,.
\end{equation}
To see this, compare~$\boldsymbol\phi_m$ with~$\chi_m^+(k)\chi_0(\hat k)\boldsymbol\phi(\Theta,y,\frac{\zeta}{|\zeta|_b})$, where~$|\zeta|_b$ is formed with~$\psi_h$. Replacing~$\psi_h$ by~$\psi_\delta$ changes this symbol by~$O_p(h_0^2)$. On the support of~$\omega_j$ the quotient~$\frac{k}{k_j}$ differs from one by at most
\[ d_m=\sup_{j\ge m}\Big(\frac{k_{j+1}}{k_j}-1+\frac{w_j+w_{j+1}}{k_j}\Big)\,, \]
and~$d_m\to0$ by Theorem~\ref{prop:gaps}(i). Since~$|\zeta|_b^2=k^2-h^2$, the arguments of~$\boldsymbol\phi$ differ by at most~$C_p(d_m+h_0^2)$, and those of~$\chi_0$ by at most~$C_pd_m$. The~$\omega_j$ are nonnegative with sum~$\chi_m^+$. So the two symbols differ by at most~$C_p(d_m+h_0^2)$, and by~\eqref{eq:gap-norm} the operators differ by at most~$C_p(d_m+h_0^2)+o(1)$ as~$h_0\to0$. The comparison symbol is a matrix of test functions. Its pairing converges to the integral of~$\chi_m^+(k)\chi_0(\hat k)\operatorname{tr}(\boldsymbol\phi\,d\Sigma_{\mathbf w})$, and since~$\chi_m^+\to0$ for every finite~$k$ and~$\chi_m^+(\infty)=1$, dominated convergence proves~\eqref{eq:band-limit}.

\begin{proof}[Proof of~\eqref{eq:band-transport}]
We use~\eqref{eq:testing-narrow} with~$\boldsymbol\phi=\phi_m\,\mathsf J$. As in the proof of Lemma~\ref{lem:positive-measure}, the first term on the left vanishes, and the symbol is
\begin{equation} \label{eq:band-symbol}
 \mathsf J\big(\mathcal T_\xi\phi_m+(\mathfrak l-2c)\phi_m\big)-\{k,\phi_m\}\,\frac{1}{2}\operatorname{diag}\Big(1-\frac{\mathcal V}{k^2},1\Big)\,.
\end{equation}
The pairings with~$F$ tend to zero for fixed~$m$. To see this, let~$\tilde\phi(\zeta)$ be a smooth function with support in~$\{k\ge k_0\}$ which equals one for~$k\ge K-1$. It exists, since~$K$ is large. By Lemma~\ref{lem:positive-system}, $\Op_h(\tilde\phi)F\to0$. The operators~$\Op_h(\phi_m)$ are uniformly bounded by~\eqref{eq:gap-norm}, since~$|\phi_m|\le\sup|\phi|$. By Lemma~\ref{lem:narrow-calculus} the operator~$(1-\Op_h(\tilde\phi))\Op_h(\phi_m)$ is~$O_p(h^{1-\frac{1}{50}})$, because the product of the symbols is zero.

We compute~\eqref{eq:band-symbol}. The derivatives fall on three factors.

The factor~$\omega_j(k)$. We have~$\{k,\omega_j(k)\}=0$ and~$\mathcal T_\xi\omega_j(k)=(\mathfrak l-\delta)k\,\omega_j'(k)$. The two terms with the derivative of~$\chi_j^+$, from the summands~$j-1$ and~$j$, are supported in~$\{|k-k_j|\le w_j\}$ and bounded by~$C_p\frac{k_j}{w_j}$. By~\eqref{eq:transitions} the pairing with their sum tends to zero. The lower end~$j=m$ is of the same form.

The factor~$\chi_0(\frac{a_pk_j}{|\log h|})$ depends only on time. Since~$\partial_\tau|\log h|=\delta$, its derivative is~$O(\frac{1}{|\log h|})$, and the pairing with this term tends to zero by~\eqref{eq:gap-norm}.

The factor~$\phi(\Theta,y,\frac{\zeta}{k_j})$. The functions~$\mathbf b\cdot\zeta$ and~$|\zeta|_b$ are homogeneous of degree one, so the fields~$\{\mathbf b\cdot\zeta,\cdot\}$, $\{|\zeta|_b,\cdot\}$ and~$\zeta\cdot\partial_\zeta$ keep their form if we divide~$\zeta$ by~$k_j$. If we replace~$k$ by~$|\zeta|_b$, the metric of~$\psi_h$ by that of~$\psi_\delta$, $\mathfrak l$ by~$-\mathfrak e$ and~$\frac{\mathcal V}{k^2}$ by zero, the change is~$O_p(h_0^2+k_m^{-2})$. Thus these terms and those without a derivative form, up to this error, the sum~\eqref{eq:band-sum} for the matrix function
\[ \boldsymbol\phi=\mathsf J\big(\mathcal T\phi-(\mathfrak e+2c)\phi\big)-\frac{1}{2}\{|\zeta|_b,\phi\}\,I\,. \]
By~\eqref{eq:gap-norm} the errors contribute at most~$C_pk_m^{-2}+o(1)$. We let~$h_0\to0$ and~$m\to\infty$ and use~\eqref{eq:band-limit}. By~\eqref{eq:sigma-infinity} the trace with~$\int_\theta d\Sigma_{\mathbf w}$ is
\[ \big(\mathcal T\phi-(\mathfrak e+2c)\phi\big)\,d\mu_{\mathsf J}-\{|\zeta|_b,\phi\}\,d\mu\,, \]
and~$\mu_{\mathsf J}=v\mu$. This proves~\eqref{eq:band-transport}, and with it Proposition~\ref{prop:transport}.
\end{proof}

\subsection{The measure vanishes}\label{sec:vanish}

\begin{proof}[Proof of Proposition~\ref{prop:high}]
It suffices to show~$\mu=0$ for every subsequence as in Proposition~\ref{prop:transport}. Then by~\eqref{eq:gradient-mass} and the ellipticity of~$b^{ij}$ every subsequence of~$w$ has a further one with~$\|\nabla_yw\|_2\to0$. In each step below we restrict~$\mu$ to a range of frequencies and multiply the test functions by a cutoff whose derivative is supported where~$\mu=0$, and hence also~$\mu_{\mathsf J}=0$. So the restricted measure satisfies the same identities for all test functions. All measures are supported in~$\{\kappa\ge-\frac{1}{8}\}$.

\emph{Step 1: Finite~$k$.} There~$\hat k=0$, and we can describe the limit by the covector~$\zeta=h\xi$, since~$k^2=h^2+b^{ij}\zeta_i\zeta_j$. So~$\mu$ becomes a measure on the set of states of Corollary~\ref{cor:ray-measure} with~$|\zeta|_b=k$, where the direction is kept for~$k=0$, and~$\{k,\cdot\}$ and~$\mathcal T$ are the fields of Section~\ref{sec:rays} also in the variable~$k$. We first restrict to~$0\le k\le k_1$. By~(ii) the cutoff in~$k$ can be chosen in~$|k-k_1|<4w_1$, and this set lies in~$\{k\ge k_-\}$. By~(i) and~\eqref{eq:two-measures}, $\mu$ satisfies the hypotheses of Corollary~\ref{cor:ray-measure} in class~(ii). For~$k<k_-$ the controls on the two measures~$\mu_\pm$ are~$\pm\frac{1}{\nu'(k)}$. They differ from~$\pm\sqrt\ell$ by at most~$C_0\alpha$, continuously in~$k$, and agree with it at~$k=0$, by Theorem~\ref{prop:gaps}(iii) and the choice of~$C_0$. For~$k\ge k_-$ we have~$|v|\le C_0$, and~$k_1\le2<k_+$. Hence~$\mu=0$ for~$k\le k_1$.

Now let~$j\ge1$ and restrict to~$k_j\le k\le k_{j+1}$, with cutoffs in the two instability intervals. In the covector~$\frac{\zeta}{k_j}$ the fields have the same form, since they are homogeneous of degree zero, and~$1\le|\frac{\zeta}{k_j}|_b\le C_{\rm gap}<k_+$ by~\eqref{eq:gaps}. Class~(i) of Corollary~\ref{cor:ray-measure} applies with~$|v|\le C_0$ and gives~$\mu=0$. Thus~$\mu=0$ on~$\{k<\infty\}$.

\emph{Step 2: $k=\infty$ and~$\hat k\le l_0$.} By~\eqref{eq:band-transport} the image of~$\chi_0(\hat k)\,\mu$ on~$\{k=\infty\}$ under the map~$(\Theta,y,\widehat\xi,\hat k)\mapsto(\Theta,y,\frac{\widehat\xi}{|\widehat\xi|_b})$ satisfies~\eqref{eq:measure-ray} for all smooth~$\phi(\Theta,y,\zeta)$, where the control at a point is the mean of~$v$ over its preimage, so its modulus is at most one. The image is supported on~$|\zeta|_b=1$, and by class~(i) of Corollary~\ref{cor:ray-measure} it is zero. Since~$\chi_0=1$ on~$[0,l_0]$, we have~$\mu=0$ on~$\{k=\infty,\ \hat k\le l_0\}$.

\emph{Step 3: $\hat k>l_0$.} We first show that there is~$K_p<\infty$ with~$\mu=0$ on~$\{\hat k>K_p\}$, including~$\hat k=\infty$. We fix one of the two signs and the corresponding measure~$\mu_\pm$ in~(iii). On the set~$U$ of all points~$(\Theta,y,\widehat\xi,\hat k)$ with~$y\in\R^3$ and~$10<\hat k\le\infty$ consider
\[ Z=\pm\{k,\cdot\}-\mathcal T\,. \]
By~(iii), $\int(Z\phi+(2c+\mathfrak e)\phi)\,d\mu_\pm=0$ for all~$\phi\in C_c^1(U)$. Since~$\psi_\delta$ has at least three derivatives, the extended coefficients have two, and in the coordinate~$\frac{1}{\hat k}$ the field~$Z$ is of class~$C^1$ up to~$\hat k=\infty$. By~\eqref{eq:fields-k} it is tangent to this set. It is~$\pm1$ times the field~\eqref{eq:ray} for the constant control~$v=\pm1$, and~$Z\tau=-1$. Let~$\Phi_s$ be its flow. As long as the curve~$\Phi_r(x)$, $0\le r\le s$, stays in~$\{\kappa\ge-\frac{1}{8}\}$, the growth along null lines~\eqref{eq:null-growth} gives
\begin{equation} \label{eq:null-mass}
 \log\frac{\hat k(\Phi_s(x))}{\hat k(x)}\ge(1+\delta)s-C_p,\qquad I_s(x)=\int_0^s(2c+\mathfrak e)(\Phi_r(x))\,dr\ge(2c+1)s-C_p\,,
\end{equation}
where the first inequality is for~$\hat k(x)<\infty$. If~$B$ is a relatively compact open subset of~$U$ with~$\Phi_r(\overline B)\subset U$ for~$0\le r\le s$ and~$g\in C_c^1(\Phi_s(B))$, then the functions~$g_r=e^{I_r}\,g\circ\Phi_r$ on~$\Phi_{s-r}(B)$ satisfy~$\partial_rg_r=Zg_r+(2c+\mathfrak e)g_r$. So~$\int g_r\,d\mu_\pm$ does not depend on~$r$, and
\begin{equation} \label{eq:moved-mass}
 \int g\,d\mu_\pm=\int_Be^{I_s}\,g\circ\Phi_s\,d\mu_\pm\,.
\end{equation}
In particular, a curve~$\Phi_r(x)$ which starts in~$\supp\mu_\pm$ stays in~$\supp\mu_\pm$ as long as it stays in~$U$, and then it stays in~$\{\kappa\ge-\frac{1}{8}\}$. Let~$K_p=10e^{C_p}$ and let~$x\in\supp\mu_\pm$ with~$\hat k(x)>K_p$. By~\eqref{eq:null-mass} the curve satisfies~$\hat k(\Phi_r(x))\ge e^{-C_p}\hat k(x)>10$, so it never leaves~$U$ and exists for all~$r\ge0$. Let~$S$ be the set of these points~$x$. For fixed~$s$ we divide~$S$ into countably many disjoint Borel sets, each contained in a set~$B$ as above. Since~$\Phi_s$ is injective, \eqref{eq:moved-mass} and~\eqref{eq:null-mass} give
\[ \mu_\pm(U)\ge\mu_\pm(\Phi_s(S))=\int_Se^{I_s}\,d\mu_\pm\ge e^{(2c+1)s-C_p}\mu_\pm(S)\,. \]
As~$s\to\infty$, we obtain~$\mu_\pm(S)=0$, that is, $\mu=0$ on~$\{\hat k>K_p\}$.

The remaining measure is supported on~$l_0\le\hat k\le K_p$. The identity holds for all test functions by Step~2, with a cutoff in~$\hat k$ below~$l_0$. We use the covector~$\zeta$ with the direction~$\widehat\xi$ and~$|\zeta|_b=\frac{\hat k}{l_0}$, which is the limit of~$\frac{a_ph\xi}{l_0|\log h|}$. Then~$1\le|\zeta|_b\le\frac{K_p}{l_0}$, and~$|v|\le1$. For~$|\zeta|_b>\frac{10}{l_0}=10^8$, and in particular for~$|\zeta|_b>k_+$, the two signs satisfy separate identities with~$v=\pm1$ by~(iii). This is class~(i) of Corollary~\ref{cor:ray-measure}, and hence~$\mu=0$.
\end{proof}

\subsection{Proof of the adjoint inequalities}\label{sec:estimates}

\begin{proof}[Proof of Theorem~\ref{prop:scalar}]
\emph{Step 1: Inequality~\eqref{eq:basic-adjoint}.} We first show~$\|\lambda w\|_2\le C\|\mathcal L_{c_*}^*w\|_2$ for all small~$h_0$. Otherwise there are~$h_0\to0$ and functions~$w$ with~$\|\lambda w\|_2=1$ and~$\|\mathcal L_{c_*}^*w\|_2\to0$. They satisfy~\eqref{eq:adj-tests} with~$c=c_*\ge\frac{3}{4}$ and the starting angle zero. Corollary~\ref{cor:low}(i) gives~$\|w\|_2\to0$, and then Proposition~\ref{prop:high} gives~$\|\nabla_yw\|_2\to0$. This contradicts~$\|\lambda w\|_2^2=\|w\|_2^2+\|\nabla_yw\|_2^2=1$.

Next we claim~$\|hq_0Dw\|_2\le C(\|\lambda w\|_2+\|\mathcal L_{c_*}^*w\|_2)$ for all small~$h_0$. Otherwise there are~$h_0\to0$ and functions~$w$ for which the right side without the constant is one and~$B=\|hq_0Dw\|_2\to\infty$. The functions~$B^{-\frac{1}{2}}w$ satisfy~\eqref{eq:adj-tests}, but~$\|hq_0D(B^{-\frac{1}{2}}w)\|_2=B^{\frac{1}{2}}\to\infty$ contradicts~\eqref{eq:carrier-bound}. Since~$hq_0=h\lambda(1+h^2\lambda^2)^{-\frac{1}{2}}\ge\frac{1}{2}\min(1,h\lambda)$ and since~$D-\partial_\tau=\mathbf b\cdot\nabla_y+\frac{1}{2}\diver_y\mathbf b$ is bounded from~$H^1_y$ to~$L^2_y$, the two estimates prove~\eqref{eq:basic-adjoint}.

\emph{Step 2: Inequality~\eqref{eq:large-shift} for constant~$c$.} Let~$\overline c\ge c_*$. We claim that there are~$h_*>0$ and~$C$ such that~\eqref{eq:large-shift} holds for all constants~$c\in[c_*,\overline c]$ and all~$w$ with~$h<h_*$ on the support. Otherwise there are sequences of constants~$c$ and functions~$w$ with left side one, right side tending to zero and~$\sup h\to0$ on the support. After passing to a subsequence~$c$ converges in~$[c_*,\overline c]$. If we replace~$c$ by its limit, then~$\mathcal L_c^*w$ changes by~$o(1)(\|Dw\|_2+\|w\|_2)=o(1)$. We translate the time so that the support of~$w$ begins just after~$\tau=0$. This replaces~$h_0$ by the value of~$h$ at the new origin, which tends to zero, and changes the starting angle of~$\Theta$. Proposition~\ref{prop:high} allows arbitrary starting angles. The functions~$w$ satisfy~\eqref{eq:adj-tests}, and~$\|w\|_2\le\sup h\,\|h^{-1}w\|_2\to0$. So Proposition~\ref{prop:high} gives~$\|\lambda w\|_2\to0$. For~$h\lambda\ge2$ we have~$h^{-1}\le\frac{\lambda}{2}$, and for~$h\lambda\le2$ the right side of~\eqref{eq:large-shift} bounds~$h^{-1}w$. Hence~$\|h^{-1}w\|_2\to0$. Since~$D$ is skew, the real part of the pairing with~$w$ is
\[ \operatorname{Re}\langle\mathcal L_c^*w,w\rangle=-\|Dw\|_2^2+c^2\|w\|_2^2+\langle(M+h^{-2}\mathcal V+\mathcal V_1)w,w\rangle\,, \]
and therefore~$\|Dw\|_2^2\le C(\|\lambda w\|_2^2+\|h^{-1}w\|_2^2)+\|\mathcal L_c^*w\|_2\|w\|_2\to0$. Thus~$\|\partial_\tau w\|_2\to0$ as well, and the left side of~\eqref{eq:large-shift} tends to zero, a contradiction.

\emph{Step 3: Variable~$c$.} Let~$c(\tau)$ be as in the theorem, with~$|c'|\le\iota_*$. Fix a real function~$\chi\in C_c^\infty((-1,1))$ with~$\int\chi^2=1$. For~$\varkappa\ge1$ and~$s\in\R$ put
\[ \chi_s(\tau)=\chi\Big(\frac{\tau-s}{\varkappa}\Big),\qquad c_s=c(\max(\tau_1,s)),\qquad |||g_s|||^2=\int_\R\|g_s\|_2^2\,\frac{ds}{\varkappa}\,. \]
For every~$g\in L^2(d\tau\,dy)$ we have~$|||\chi_sg|||=\|g\|_2$, $|||\chi_s'g|||=C\varkappa^{-1}\|g\|_2$ and~$|||\chi_s''g|||=C\varkappa^{-2}\|g\|_2$. The multipliers in~$\lambda$ and~$h$ commute with~$\chi_s$, and
\[ |||\partial_\tau(\chi_sw)|||^2=\|\partial_\tau w\|_2^2+C\varkappa^{-2}\|w\|_2^2\,, \]
because~$\int_\R\chi_s\chi_s'\,ds=0$. The function~$\chi_sw$ has its support in that of~$w$, so Step~2 applies to it with the constant~$c_s\in[c_*,\overline c]$. We square these inequalities and integrate in~$s$. With
\[ E_s=\mathcal L_{c_s}^*(\chi_sw)-\chi_s\mathcal L_c^*w=2\chi_s(c_s-c)Dw+\chi_s(c_s^2-c^2-c')w+2\chi_s'(D+c_s)w+\chi_s''w \]
this gives
\[ \|\lambda w\|_2+\|\partial_\tau w\|_2+\|h^{-1}w\|_2\le C\big(\|\mathcal L_c^*w\|_2+\|{\bf1}_{h\lambda\le2}h^{-1}w\|_2+|||E_s|||\big)\,. \]
On the support of~$w$ we have~$\tau\ge\tau_1$, and~$|\tau-s|\le\varkappa$ where~$\chi_s$ is not zero. Hence~$|c_s-c(\tau)|\le\varkappa\iota_*$ there and
\[ |||E_s|||\le C\big(\varkappa^{-1}+(\varkappa+1)\iota_*\big)\big(\|Dw\|_2+\|w\|_2\big)\le C'\big(\varkappa^{-1}+(\varkappa+1)\iota_*\big)\big(\|\partial_\tau w\|_2+\|\lambda w\|_2\big)\,, \]
where the constants depend on~$\overline c$ but not on~$\varkappa$ or~$\iota_*$. We choose first~$\varkappa$ large and then~$\iota_*$ small, so that the last term is absorbed in the left side. This proves~\eqref{eq:large-shift} with the same~$h_*$ as in Step~2.
\end{proof}

\emph{Remark.} The geometry of the phase is necessary for Proposition~\ref{prop:high}. If~$\mathbf b=0$ and~$-M$ is, up to a term of first order, $e^{2\delta\tau}$ times the Laplacian of a flat metric which contains closed geodesics of one length, then one can construct waves along these geodesics whose frequency~$k$ is an end of an instability interval. They satisfy~\eqref{eq:adj-tests} and~\eqref{eq:small-w}, but their gradients do not tend to zero. Their defect measure lies on closed curves with~$v=0$.
\section{The weighted inverse and the nonlinear solution}\label{sec:inverse-solution}

We prove Theorem~\ref{prop:regular} and Proposition~\ref{prop:near-cone}. By duality, \eqref{eq:basic-adjoint} gives a solution of~$\mathcal Lq=F$ which decays like~$e^{-100\delta\tau}$ in~$L^2$. This controls neither the products in~\eqref{eq:remainder} nor the smoothness of~$q$, and we cannot repeat the argument with larger and larger rates, since the solutions might differ. In Section~\ref{sec:weights} we therefore use the single weight~\eqref{eq:weights}. It increases by at most~$e^{\frac{\delta\tau}{32}}$ when~$h\lambda$ passes~$K_i$. The commutators which this produces are supported in an instability interval of the oscillator, and there~\eqref{eq:gap-form} makes them small. In Section~\ref{sec:regular} we join the resulting solution, at frequencies between~$h^{-4}$ and~$h^{-5}$, to a solution of the wave equation which is computed backward from~$\tau=\infty$ and has one derivative more than the source, at every order. Section~\ref{sec:solution} contains the contraction and the proof of smoothness. It uses only Theorem~\ref{prop:regular}, Section~\ref{sec:starting-times} and the formulas~\eqref{eq:two-forms}, so that Sections~\ref{sec:weights} and~\ref{sec:regular} can be skipped.

\subsection{Coefficients, levels and starting times}\label{sec:starting-times}

The constants~$C$ in this section depend on rows~1 to~9 of Table~\ref{tab:constants}, and~$C_n$ depends also on~$n$. They do not depend on~$h_0$, on the starting times~$A_i$ or on~$\tau_*$ unless we say so. The norms~$\|\cdot\|_{L^2_y}$ and~$\|\cdot\|_{H^j_y}$ are taken at a fixed time~$\tau$, and~$\|\cdot\|_2$ is the norm of~$L^2(d\tau\,dy)$ on~$(\tau_*,\infty)\times\R^3$.

\subsubsection*{Extension of the coefficients}
Let~$Y=\mathbf b\cdot\nabla_y+\frac12\diver_y\mathbf b$, so that~$D=\partial_\tau+Y$ and~$Y$ is skew in~$L^2_y$. From now on~$\mathbf b,b^{ij},\mathcal V_1$ denote the extensions of these coefficients to~$y\in\R^3$ in Corollary~\ref{cor:wave-coefficients}(iv). They satisfy the same bounds, the matrix~$b^{ij}$ is uniformly positive, and for large~$|y|$ we have~$\mathbf b=0$, $\mathcal V_1=0$ and~$b^{ij}=\delta^{ij}$. The operators
\begin{equation} \label{eq:extended}
 \mathcal L=(D-c_\delta)^2+M+h^{-2}\mathcal V+\mathcal V_1,\qquad \mathcal L^*=(D+c_\delta)^2+M+h^{-2}\mathcal V+\mathcal V_1
\end{equation}
are defined for~$\tau>0$ and all~$y\in\R^3$. By~\eqref{eq:adjoint} they agree with the operators of Section~\ref{sec:results} where~$\kappa\ge-\frac18$.

We call a function~$U(\tau,y)$ a \emph{coefficient} if it is smooth, vanishes outside a fixed compact set of points~$y$ and satisfies
\begin{equation} \label{eq:coefficient}
 |\partial_y^\beta U|\le C\quad(|\beta|\le50),\qquad |\partial_y^\beta U|\le C_\beta h^{-10-\frac{|\beta|}{2}}\quad\text{for all }\beta\,.
\end{equation}
Let~$\widehat U(\tau,z)$ be the unitary Fourier transform in~$y$. Then for all integers~$m\ge0$
\begin{equation} \label{eq:coefficient-transform}
 |\widehat U(\tau,z)|\le C\av z^{-50},\qquad |\widehat U(\tau,z)|\le C_mh^{-10-\frac m2}\av z^{-m}\,.
\end{equation}
By Proposition~\ref{prop:approx-wave}, $\mathcal V_1$, the entries of~$\mathbf b$ and of~$b^{ij}$ minus the identity, and the derivatives of~$\mathbf b,b^{ij}$ in~$\tau$ of order at most three are coefficients. So are their derivatives in~$y$ of order at most four, fixed cutoffs in~$y$, and products of at most three of these functions. Multiplication by~$U$ is convolution with~$(2\pi)^{-\frac32}\widehat U$ on the Fourier side. We call~$z=\xi-\xi'$ the \emph{shift} from the input frequency~$\xi'$ to the output frequency~$\xi$, and write~$\lambda'=\av{\xi'}$.

\subsubsection*{The levels}
Put~$\zeta=h\xi$ and~$k=(b^{ij}\zeta_i\zeta_j)^{\frac12}$. In Section~\ref{sec:transport} we had~$k^2=h^2+b^{ij}\zeta_i\zeta_j$ instead. We take~$C_b$ so large that for all~$y$, $0<h\le1$ and~$K\ge1$
\begin{equation} \label{eq:Cb}
 k\ge\frac K2\ \Longrightarrow\ h\lambda>\frac{10K}{C_b},\qquad\qquad k\le2K\ \Longrightarrow\ h\lambda<\frac{C_bK}{10}\,.
\end{equation}
This is possible since~$k$ is comparable to~$|\zeta|$ and~$|\zeta|\le h\lambda\le1+|\zeta|$. Recall~\eqref{eq:levels} and~\eqref{eq:weights}, in particular~$f_0=100\delta\tau$. We write~$\mathcal W_+=\mathcal W_{1/C_b}$ and~$\mathcal W_-=\mathcal W_{C_b}$, and have~$\mathcal W_-\le\mathcal W_+$, since~$\mathcal W_s$ is nonincreasing in~$s$. The levels~$i\le i(\tau)=\#\{i:\tau\ge A_i-\sqrt{A_i}\}$ are called \emph{active} at time~$\tau$. Figure~\ref{fig:weights} shows the first three levels.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  >={Stealth[length=4.5pt]},
  jump/.style={line width=0.9pt},
  start/.style={line width=0.4pt,dash pattern=on 2.5pt off 1.8pt},
  tick/.style={line width=0.4pt},
  every node/.style={font=\small}]
  \fill[black!7]  (2.2,0.65) rectangle (12.4,4.75);
  \fill[black!15] (4.9,1.2) rectangle (12.4,4.75);
  \fill[black!24] (8.3,1.75) rectangle (12.4,4.75);
  \draw[start] (2.2,0)--(2.2,4.75) (4.9,0)--(4.9,4.75) (8.3,0)--(8.3,4.75);
  \draw[jump] (2.2,0.65)--(12.4,0.65) (4.9,1.2)--(12.4,1.2) (8.3,1.75)--(12.4,1.75);
  \foreach \Y/\l in {0.65/sK_1,1.2/sK_2,1.75/sK_3} \draw[tick] (0.07,\Y)--(-0.07,\Y) node[left] {$\l$};
  \foreach \X/\l in {2.2/A_1,4.9/A_2,8.3/A_3} \draw[tick] (\X,0.07)--(\X,-0.07) node[below] {$\l$};
  \node at (1.1,1.55) {$e^{f_0}$};
  \node at (3.55,1.55) {$e^{f_1}$};
  \node at (6.6,1.75) {$e^{f_2}$};
  \node at (10.35,2.13) {$e^{f_3}$};
  \fill[white] (0,3.12)--(12.4,3.62)--(12.4,4.207)--(0,3.54)--cycle;
  \fill[pattern=north east lines,pattern color=black!55] (0,3.12)--(12.4,3.62)--(12.4,4.207)--(0,3.54)--cycle;
  \draw[tick] (0,3.12)--(12.4,3.62) node[right] {$\lambda=h^{-4}$};
  \draw[tick] (0,3.54)--(12.4,4.207) node[right] {$\lambda=h^{-5}$};
  \node at (10.35,2.95) {duality};
  \node at (10.35,4.45) {backward evolution};
  \draw[->] (0,0)--(13.0,0) node[below] {$\tau$};
  \draw (0,0)--(0,2.32);
  \draw[->] (0,2.42)--(0,5.1) node[left] {$h\lambda$};
  \draw[tick] (-0.1,2.27)--(0.1,2.37) (-0.1,2.37)--(0.1,2.47);
\end{tikzpicture}
\caption{The weight~$\mathcal W_s$ (schematic, three levels). Level~$i$ starts at the time~$A_i$ and finally adds~$\frac{\delta}{32}$ to the rate of decay at all frequencies~$h\lambda\ge sK_i$. Darker regions have faster decay. The weight is continuous across the dashed lines and jumps across the thick lines. Each~$K_i$ is one of the~$k_j$ in Theorem~\ref{prop:gaps}, and the form~$S$ gives the control which the jump requires. In the hatched strip we join the inverse obtained by duality and the one obtained by solving backward from~$\tau=\infty$.}\label{fig:weights}
\end{figure}

\subsubsection*{The choice of~$h_0$, $A_i$ and~$\tau_*$}
All conditions on these numbers are the following. After the choices in row~9 we fix a nondecreasing sequence~$\overline C_n\ge K_n^{16}+30$, $n\ge1$, such that~$\overline C_n$ is larger than
\begin{itemize}
\item $h_*^{-1}$ for the number~$h_*$ of Theorem~\ref{prop:scalar}(ii) with~$\overline c=c_*+\frac{n\delta}{32}$,
\item $8C_n$ for the finitely many constants~$C_n$ in Section~\ref{sec:weights}, and~$\big(\sum_{j\le n}4^{j+2}\Gamma_j^2\big)^2$ for the constants~$\Gamma_j$ in~\eqref{eq:level-sum},
\item the constants~$C_m$ in~\eqref{eq:coefficient-transform} and in~\eqref{eq:smooth-tail} below for all orders at most~$100n$ and for the finitely many coefficients that occur.
\end{itemize}
None of these constants depends on~$h_0$ or on the starting times. We take~$h_0\le\min(\overline h,e^{-1})$ and choose successively~$A_1,A_2,\dots$ with
\begin{equation} \label{eq:starting-times}
 A_n\ge2(A_{n-1}+t_{n-1}+10),\qquad \left|\log h\left(\tfrac{A_n}2\right)\right|\ge\overline C_n,\qquad A_n\ge\overline C_n|\log h(A_n)|^{\frac12}\,.
\end{equation}
For~$n=1$ the terms~$A_{n-1}$ and~$t_{n-1}$ are omitted. Such numbers exist, since~$|\log h(\tau)|=|\log h_0|+\delta\tau$. Finally~$\tau_*\ge A_1$, and~$\tau_*$ is larger than finitely many bounds which depend on all preceding choices. A statement which holds for all sufficiently large~$\tau$ gives such a bound.

If~$i(\tau)=n\ge1$, then~$\tau\ge A_n-\sqrt{A_n}\ge\frac{A_n}2$. Since~$x\le e^{\frac x8}$ for~$x\ge30$, we get
\begin{equation} \label{eq:active}
 K_{i(\tau)}\le|\log h|^{\frac1{16}},\qquad \overline C_{i(\tau)}\le h^{-\frac18}\qquad\text{if }i(\tau)\ge1\,.
\end{equation}

\subsubsection*{Consequences}
Only active levels contribute to~$f$ and to the weights at time~$\tau$. Since~$0\le\phi_i(t)\le\max(t,0)$ and~$\delta\tau\le|\log h|$, each of them adds at most~$\frac{|\log h|}{32}$ to the exponent. So for all~$s>0$ and~$i\ge1$
\begin{equation} \label{eq:weight-order}
 e^{f_0}\le\mathcal W_s\le e^f\le h^{-\frac{i(\tau)}{32}}e^{f_0},\qquad e^{f_i}\le h^{-\frac1{32}}e^{f_{i-1}}\,.
\end{equation}
The growth of~$K_i$ and~\eqref{eq:active} give~$i(\tau)\le C(1+\log|\log h|)$, hence
\begin{equation} \label{eq:f-growth}
 f'\le C\big(1+\log|\log h|\big),\qquad f'(\tau)\to\infty\quad\text{as }\tau\to\infty\,.
\end{equation}
For all sufficiently large~$\tau$ we have, again by~\eqref{eq:active},
\begin{equation} \label{eq:high-weight}
 \mathcal W_s(\tau,\lambda)=e^{f(\tau)}\qquad\text{for }\lambda\ge\frac{h^{-2}}{10},\ 0<s\le4C_b\,.
\end{equation}
Large shifts are negligible even against the largest quotient~$e^{f-f_0}$ of the weights: for each of the finitely many coefficients~$U$ in the choice of~$\overline C_n$, all~$R,N\ge0$ and~$c>0$ we have
\begin{equation} \label{eq:tails}
 h^{-i(\tau)}\int_{|z|\ge\frac ch}\av z^N|\widehat U(\tau,z)|\,dz\le h^R\qquad\text{for all sufficiently large }\tau\,.
\end{equation}
Indeed, let~$n=i(\tau)$ and take~$m=100n$ in~\eqref{eq:coefficient-transform}. By~\eqref{eq:active} the left side is at most~$Cc^{-100n}h^{49n-N-14}$, and~$c^{-100n}\le h^{-n}$ as soon as~$h\le c^{100}$. Since~$i(\tau)\to\infty$, this proves~\eqref{eq:tails}. If a constant may depend on everything except~$\tau$, we use~\eqref{eq:coefficient-transform} directly: for all~$R,N,c$
\begin{equation} \label{eq:crude-tails}
 \int\av z^N|\widehat U(\tau,z)|\,dz\le C_Nh^{-C_N},\qquad \int_{|z|\ge\frac ch}\av z^N|\widehat U(\tau,z)|\,dz\le C_{R,N,c}h^R\,.
\end{equation}

\subsection{One inverse with increasing weights}\label{sec:weights}

\begin{proposition}\label{prop:weights}
Let~$h_0$ and~$A_1,A_2,\dots$ be chosen as in Section~\ref{sec:starting-times}. For all sufficiently large~$\tau_*$ every~$w\in C_c^\infty((\tau_*,\infty)\times\mathbb B_2)$ satisfies
\begin{equation} \label{eq:weighted}
 \big\|\,|\log h|^{-\frac14}\mathcal W_+^{-1}\lambda w\big\|_2+\big\|\,|\log h|^{-\frac14}\mathcal W_+^{-1}\min(1,h\lambda)\,\partial_\tau w\big\|_2\le C\|\mathcal W_-^{-1}\mathcal L^*w\|_2
\end{equation}
with~$C$ independent of~$\tau_*$.
\end{proposition}

\begin{corollary}\label{cor:weighted-inverse}
Let~$\|F\|_{\mathcal X_0}=\big\|\,|\log h|^{\frac14}\mathcal W_+\lambda^{-1}F\big\|_2$ be the first of the two norms in~\eqref{eq:source}. For the same~$h_0,A_i$ and all sufficiently large~$\tau_*$ there is a real linear map~$\mathcal I$ which assigns to every~$F$ on~$(\tau_*,\infty)\times\R^3$ with~$\|F\|_{\mathcal X_0}<\infty$ a function~$\mathcal IF$ on~$(\tau_*,\infty)\times\R^3$ with
\begin{equation} \label{eq:weighted-inverse}
 \mathcal L\,\mathcal IF=F\quad\text{on }(\tau_*,\infty)\times\mathbb B_2,\qquad \|\mathcal W_-\,\mathcal IF\|_2\le C\|F\|_{\mathcal X_0}\,.
\end{equation}
The equation holds in the sense of distributions.
\end{corollary}

\begin{proof}
Let~$w$ be as in Proposition~\ref{prop:weights}. By Plancherel, Cauchy--Schwarz and~\eqref{eq:weighted}
\[ |\langle w,F\rangle|\le\big\|\,|\log h|^{-\frac14}\mathcal W_+^{-1}\lambda w\big\|_2\,\|F\|_{\mathcal X_0}\le C\|\mathcal W_-^{-1}\mathcal L^*w\|_2\,\|F\|_{\mathcal X_0}\,. \]
Hence~$\mathcal W_-^{-1}\mathcal L^*w\mapsto\langle w,F\rangle$ is well defined and bounded on the space of these functions. Let~$v$ represent it in the closure of this space in~$L^2$, and set~$\mathcal IF=\mathcal W_-^{-1}v$. Then~$\langle\mathcal L^*w,\mathcal IF\rangle=\langle w,F\rangle$ for all~$w$, which is the equation, and~$\|\mathcal W_-\mathcal IF\|_2=\|v\|_2$. The choice of~$v$ is unique, hence linear in~$F$. It is real for real~$F$, since~$\mathcal L^*$ has real coefficients and the weights are real and even in~$\xi$.
\end{proof}

To prove Proposition~\ref{prop:weights} we decompose~$w=\sum_jT_jw$, where~$T_jw$ has frequencies between about~$\frac{K_j}h$ and~$\frac{K_{j+1}}h$, and apply Theorem~\ref{prop:scalar} to~$e^{-f_j}T_jw$. The decomposition uses cutoffs~$Q_i$ near~$k=K_i$.

\subsubsection*{Operators localized near one level}
Fix~$i\ge1$. A \emph{symbol of level~$i$} is a function~$\varphi(\tau,y,\zeta)$, scalar or matrix valued, which vanishes for~$k\ge2K_i$ and is the sum of a function of~$(\tau,\zeta)$ and a function with the properties~\eqref{eq:coefficient} of a coefficient. All bounds hold uniformly in~$\zeta$ and also for the derivatives in~$\zeta$, with constants~$C_i$. The symbol is \emph{localized} if it vanishes for~$k\le\frac{K_i}2$. Examples are smooth functions of~$k$ and~$\theta$ with these supports, if they do not depend on~$k$ near~$k=0$. A \emph{polynomial symbol} is a polynomial in~$\zeta$ of degree at most two whose coefficients are functions of~$\tau$ bounded by~$C_i$ or coefficients in the sense of~\eqref{eq:coefficient}, or sums of these.

Let~$\Op_h(\varphi)=\Op(\varphi(\tau,y,h\xi))$ with the Weyl quantization of Section~\ref{sec:weyl}. By~\eqref{eq:weyl-operators}
\begin{equation} \label{eq:Y-M}
 Y=ih^{-1}\Op_h(\mathbf b\cdot\zeta),\qquad M=h^{-2}\Op_h(k^2)+\frac14\partial_i\partial_jb^{ij}\,.
\end{equation}
In the formula for~$Y$, in the factors~$\frac hi$ and~$\frac1{ih}$ and in~$i\,\mathbf b\cdot\xi$ below, $i$ is the imaginary unit and not the level. Let~${\bf1}_i$ and~${\bf1}_i'$ be the multipliers with the characteristic functions of
\[ \frac{K_i}{C_b}\le h\lambda\le C_bK_i\qquad\text{and}\qquad\frac{2K_i}{C_b}\le h\lambda\le\frac{C_bK_i}2\,. \]
We call an operator~$B(\tau)$ on functions of~$y$, defined for~$i(\tau)\ge i$, \emph{negligible} at level~$i$ if~$\|\lambda^mB\lambda^m\|\le C_{i,m}h^m$ in~$L^2_y$ for all~$m\ge0$, and write~$B\equiv B'$ if~$B-B'$ is negligible.

\begin{lemma}\label{lem:localize}
Let~$\varphi$ be a symbol of level~$i$ and let~$\varkappa$ be a symbol of level~$i$ or a polynomial symbol.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item The operators~$\Op_h(\varphi)$, $\Op_h(\varkappa)\Op_h(\varphi)$ and~$\Op_h(\varphi)\Op_h(\varkappa)$ are bounded in~$L^2_y$ by~$C_i$. With~$\{\varkappa,\varphi\}=\partial_\zeta\varkappa\cdot\partial_y\varphi-\partial_y\varkappa\cdot\partial_\zeta\varphi$ we have
\[ \|\Op_h(\varkappa)\Op_h(\varphi)-\Op_h(\varkappa\varphi)\|\le C_ih,\qquad \|[\Op_h(\varkappa),\Op_h(\varphi)]-\tfrac hi\Op_h(\{\varkappa,\varphi\})\|\le C_ih^3\,, \]
the second if~$\varphi$ or~$\varkappa$ is scalar.
\item Let~$B$ be a product of at most three operators~$\Op_h(\varphi_\nu)$, where each~$\varphi_\nu$ is a symbol of level~$i$ or a polynomial symbol and at least one is a localized symbol. Then~$B\equiv{\bf1}_i'B\,{\bf1}_i'$. Moreover~${\bf1}_i'Y(1-{\bf1}_i)\equiv0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) In Lemma~\ref{lem:narrow-calculus} the constants~$A,A'$ and~$K$ are now bounded by~$C_i$. The case~$l=1$ of~\eqref{eq:narrow-product} is the first formula, and with~\eqref{eq:gap-norm} it gives the bounds for the operators. In the commutator we take~$l=3$. If one factor is scalar, the terms with~$j=0$ and~$j=2$ cancel, and those with~$j=1$ add up to~$\frac hi\Op_h(\{\varkappa,\varphi\})$.

(ii) We apply Lemma~\ref{lem:separated}(ii) to~$(1-{\bf1}_i')B$ and~${\bf1}_i'B(1-{\bf1}_i')$. By~\eqref{eq:coefficient} all symbols satisfy~\eqref{eq:growing-symbols} with~$j=10$. By~\eqref{eq:Cb} the localized symbol is supported in~$\frac{10K_i}{C_b}<h\lambda<\frac{C_bK_i}{10}$, at a distance of at least~$\frac{c_i}h$ in~$\xi$ from the support of~$1-{\bf1}_i'$. The last assertion is the same lemma for the symbols~${\bf1}_i'$, $i\,\mathbf b\cdot\xi$ and~$1-{\bf1}_i$.
\end{proof}

\subsubsection*{The cutoffs~$Q_i$}
Let~$K_i=k_j$ in the notation of Theorem~\ref{prop:gaps}, and let~$\chi_i(k)$ be a smooth function which increases from zero to one on~$|k-K_i|\le\min(w_j,\frac{K_i}{16})$ and is constant on both sides of this interval. Then~$1-\chi_i$ is a symbol of level~$i$. We multiply the integral kernel of~$\Op_h(1-\chi_i)$ by a smooth real function of~$y-y'$ which is equal to one near zero and vanishes if~$|y-y'|$ is at least half the distance of~$\mathbb B_2$ from the complement of~$\{\kappa>-\frac18\}$, and define~$Q_i$ as one minus this operator. Thus~$Q_iw$ is a smooth function with compact support in~$(\tau_*,\infty)\times\{\kappa>-\frac18\}$ if~$w\in C_c^\infty((\tau_*,\infty)\times\mathbb B_2)$. By Lemma~\ref{lem:separated}(iii) the truncation of the kernel is negligible, and
\[ Q_i\equiv1-\Op_h(1-\chi_i)=\Op_h(\chi_i)\,, \]
also after at most two derivatives in~$\tau$. In particular~$Q_i$ and~$\partial_\tau Q_i$ are bounded by~$C_i$ in~$L^2_y$, and~$Q_i$ also in~$H^1_y$. By~\eqref{eq:Cb} the symbol~$\chi_i$ vanishes at low frequencies and~$1-\chi_i$ vanishes at high frequencies, and Lemma~\ref{lem:separated}(ii) gives as before
\begin{equation} \label{eq:Q-tails}
 Q_i{\bf1}_{h\lambda\le\frac{2K_i}{C_b}}\equiv{\bf1}_{h\lambda\le\frac{2K_i}{C_b}}Q_i\equiv0,\qquad (1-Q_i){\bf1}_{h\lambda\ge\frac{C_bK_i}2}\equiv{\bf1}_{h\lambda\ge\frac{C_bK_i}2}(1-Q_i)\equiv0\,,
\end{equation}
and the same for~$\partial_\tau Q_i$ in both cases. Up to negligible terms the commutators~$[D,Q_i]$, $[D,[D,Q_i]]$, $[M,Q_i]$ and~$[\mathcal V_1,Q_i]$ do not change if~$Q_i$ is replaced by~$\Op_h(\chi_i)$ or by~$-\Op_h(1-\chi_i)$. We use the first form below and the second form above the annulus of~${\bf1}_i'$ and see that they satisfy~$B\equiv{\bf1}_i'B\,{\bf1}_i'$. We claim that all four are bounded by~$C_i$ up to negligible terms, and more precisely that
\begin{equation} \label{eq:D-commutator}
 [D,Q_i]\equiv\Op_h(\varkappa_i)+O(C_ih^2),\qquad \varkappa_i=\partial_\tau\chi_i+\{\mathbf b\cdot\zeta,\chi_i\}\,,
\end{equation}
where~$\partial_\tau$ acts at fixed~$\xi$. The real function~$\varkappa_i$ is a localized symbol and vanishes where~$\chi_i'(k)=0$. By~\eqref{eq:Y-M} and Lemma~\ref{lem:localize}(i), applied to~$1-\chi_i$,
\[ [Y,Q_i]\equiv\Op_h(\{\mathbf b\cdot\zeta,\chi_i\})+O(C_ih^2),\qquad [M,Q_i]\equiv\frac1{ih}\Op_h(\{k^2,\chi_i\})+O(C_ih)\,, \]
and~$[\mathcal V_1,Q_i]\equiv O(C_ih)$. The bracket in the second formula is zero, since~$\chi_i$ is a function of~$k$. Together with~$[\partial_\tau,Q_i]=\partial_\tau Q_i\equiv\Op_h(\partial_\tau\chi_i)$ this proves~\eqref{eq:D-commutator} and the bounds for~$[M,Q_i]$ and~$[\mathcal V_1,Q_i]$. Finally
\[ [D,[D,Q_i]]=\partial_\tau^2Q_i+2[Y,\partial_\tau Q_i]+[\partial_\tau Y,Q_i]+[Y,[Y,Q_i]]\,. \]
The first three terms are bounded by~$C_i$, by the formula for~$[Y,Q_i]$ with~$\mathbf b$ or~$\partial_\tau\mathbf b$. In the last term, the commutator of~$Y$ with the leading part of~$[Y,Q_i]$ is bounded for the same reason, and~$Y$ costs at most~$C_ih^{-1}$ on the remainder~$O(C_ih^2)$, because this remainder is a difference of two operators with~$B\equiv{\bf1}_i'B\,{\bf1}_i'$.

\subsubsection*{Weighted errors}
Let~$w\in C_c^\infty((\tau_*,\infty)\times\mathbb B_2)$, $v=\mathcal L^*w$ and~$\mathbf z=(h^{-1}w,Dw)^t$. At each time~$\tau$ let~$E_w,E_v\ge0$ be given by
\[ E_w^2=|\log h|^{-\frac12}\big(\|\mathcal W_+^{-1}\lambda w\|_{L^2_y}^2+\|\mathcal W_+^{-1}\min(1,h\lambda)\,\partial_\tau w\|_{L^2_y}^2\big),\qquad E_v=\|\mathcal W_-^{-1}v\|_{L^2_y}\,. \]
Let~$1\le i\le n=i(\tau)$. On the annulus of~${\bf1}_i$ at most~$i$ of the numbers~$\frac{K_1}{C_b},\frac{K_2}{C_b},\dots$ are below~$h\lambda$. Hence~$\mathcal W_-\le\mathcal W_+\le e^{f_i}\le h^{-\frac1{32}}e^{f_{i-1}}$ and~$h\lambda\ge1$ there, and
\begin{equation} \label{eq:annular-cost}
 e^{-f_{i-1}}\big(\|{\bf1}_i\lambda w\|_{L^2_y}+\|{\bf1}_i\partial_\tau w\|_{L^2_y}+\|{\bf1}_iv\|_{L^2_y}\big)\le2|\log h|^{\frac14}h^{-\frac1{32}}(E_w+E_v)\,.
\end{equation}
At arbitrary frequencies~$\min(1,h\lambda)\ge h$ and~$\mathcal W_\pm\le h^{-\frac n{32}}e^{f_0}$. So the norms of~$\lambda w$, $\partial_\tau w$ and~$v$ in~$L^2_y$ are at most~$2e^{f_0}|\log h|^{\frac14}h^{-1-\frac n{32}}(E_w+E_v)$. A negligible operator gains~$C_{i,m}h^m$. With~$m=2n+20$ this proves for operators~$B$ which are negligible at a level~$i\le n$
\begin{equation} \label{eq:negligible-cost}
 e^{-f_0}\big(\|\lambda Bw\|_{L^2_y}+\|B\,\partial_\tau w\|_{L^2_y}+\|B\mathbf z\|_{L^2_y}+\|Bv\|_{L^2_y}\big)\le C_nh^2(E_w+E_v)\,.
\end{equation}
The power of~$h$ has to increase with~$n$ here, because~$e^{f-f_0}$ is larger than every fixed power of~$h^{-1}$ at late times. Finally let~$B\equiv{\bf1}_i'B\,{\bf1}_i'$ with~$\|B\|\le C_i$. By the last assertion of Lemma~\ref{lem:localize}, $\|{\bf1}_i'\mathbf z\|_{L^2_y}\le C_i(\|{\bf1}_i\lambda w\|_{L^2_y}+\|{\bf1}_i\partial_\tau w\|_{L^2_y})$ up to a negligible operator applied to~$w$. Therefore
\begin{equation} \label{eq:localized-cost}
 e^{-f_{i-1}}\big(\|B\mathbf z\|_{L^2_y}+\|Bv\|_{L^2_y}\big)\le C_n|\log h|^{\frac14}h^{-\frac1{32}}(E_w+E_v)\,,
\end{equation}
and~$e^{-2f_{i-1}}|\langle B\mathbf z,\mathbf z\rangle|$ and~$e^{-2f_{i-1}}|\langle B\mathbf z,(0,v)^t\rangle|$ are at most~$C_n|\log h|^{\frac12}h^{-\frac1{16}}(E_w^2+E_v^2)$. Here we estimate both entries of~$\langle{\bf1}_i'B\,{\bf1}_i'\mathbf z,\mathbf z\rangle$ on the annulus. For the negligible operator~$B-{\bf1}_i'B\,{\bf1}_i'$ we use its norm~$C_nh^{2n+20}$, which outweighs the bounds at arbitrary frequencies for both entries.

\subsubsection*{The gain in an instability interval}
Let~$\vartheta_i(\tau)$ increase smoothly from zero to one on~$[A_i-\sqrt{A_i},A_i]$ with~$|\vartheta_i'|\le CA_i^{-\frac12}$ and~$|\vartheta_i''|\le CA_i^{-1}$, and be constant on both sides.

\begin{lemma}\label{lem:gap-weight}
For~$i\ge1$ and~$w\in C_c^\infty((\tau_*,\infty)\times\mathbb B_2)$
\begin{equation} \label{eq:weighted-gap}
 \|\vartheta_ie^{-f_{i-1}}[\mathcal L^*,Q_i]w\|_2^2\le\int_{i(\tau)\ge i}C_{i(\tau)}h^{\frac14}(E_w^2+E_v^2)\,d\tau\,.
\end{equation}
\end{lemma}

\begin{proof}
Along the solutions of Hill's equation the form~$S$ of Theorem~\ref{prop:gaps}(ii) grows at a fixed rate in~$\theta$, hence at the rate~$h^{-1}$ in~$\tau$. This gains a factor~$h$ in the integral of~$\|\Op_h(\varkappa_i)\mathbf z\|_{L^2_y}^2$, while the weights cost~$h^{-\frac1{16}}$ by~\eqref{eq:localized-cost}. With~$K_i=k_j$ as above put
\[ \mathsf B=\begin{pmatrix}0&1\\-k^2-\mathcal V&0\end{pmatrix},\qquad \mathsf S=C_i\varkappa_i^2\begin{pmatrix}1&0\\0&\frac1k\end{pmatrix}S\begin{pmatrix}1&0\\0&\frac1k\end{pmatrix}\,. \]
Since~$\varkappa_i=0$ for~$|k-K_i|\ge w_j$, this is a localized symbol~$\mathsf S$. For a solution~$X(\theta)$ of~\eqref{eq:hill} we have~$(X,\frac{X'}k)^t=\operatorname{diag}(1,\frac1k)(X,X')^t$, and~$\varkappa_i$ does not depend on~$\theta$. So~\eqref{eq:gap-form} gives for a large constant~$C_i$
\begin{equation} \label{eq:gap-form-2}
 \partial_\theta\mathsf S+\mathsf B^t\mathsf S+\mathsf S\mathsf B\ge\varkappa_i^2I\,.
\end{equation}
By~\eqref{eq:Y-M} and the definition of~$v$
\[ D\mathbf z=h^{-1}\Op_h(\mathsf B)\mathbf z+\begin{pmatrix}\delta&0\\-h(c_\delta^2+\mathcal V_1+\frac14\partial_i\partial_jb^{ij})&-2c_\delta\end{pmatrix}\mathbf z+\begin{pmatrix}0\\v\end{pmatrix}\,. \]
Since~$\Op_h(\mathsf S)$ is self-adjoint and~$Y$ is skew, $\langle\Op_h(\mathsf S)\mathbf z,\mathbf z\rangle$ has in~$L^2_y$ the derivative~$\langle[D,\Op_h(\mathsf S)]\mathbf z,\mathbf z\rangle+2\operatorname{Re}\langle\Op_h(\mathsf S)D\mathbf z,\mathbf z\rangle$ in~$\tau$. In the commutator the derivative of~$\theta$ gives~$h^{-1}\Op_h(\partial_\theta\mathsf S)$. The other terms are bounded, since they contain at most two derivatives of~$\mathbf b$ and~$b^{ij}$ in~$\tau$. By Lemma~\ref{lem:localize}
\[ \frac d{d\tau}\langle\Op_h(\mathsf S)\mathbf z,\mathbf z\rangle=h^{-1}\big\langle\Op_h(\partial_\theta\mathsf S+\mathsf B^t\mathsf S+\mathsf S\mathsf B)\mathbf z,\mathbf z\big\rangle+2\operatorname{Re}\langle\Op_h(\mathsf S)(0,v)^t,\mathbf z\rangle \]
up to terms~$\langle B\mathbf z,\mathbf z\rangle$ with operators~$B$ as in~\eqref{eq:localized-cost}. By~\eqref{eq:gap-form-2} and Lemma~\ref{lem:narrow-calculus}(i) the operator~$\Op_h(\partial_\theta\mathsf S+\mathsf B^t\mathsf S+\mathsf S\mathsf B-\varkappa_i^2I)$ is bounded below by~$-C_ih$. We apply this to~${\bf1}_i'\mathbf z$. Moreover~$\Op_h(\varkappa_i)^2=\Op_h(\varkappa_i^2)+O(C_ih)$. Hence, up to terms of the same kind,
\[ \frac d{d\tau}\langle\Op_h(\mathsf S)\mathbf z,\mathbf z\rangle\ge h^{-1}\|\Op_h(\varkappa_i)\mathbf z\|_{L^2_y}^2-2|\langle\Op_h(\mathsf S)(0,v)^t,\mathbf z\rangle|\,. \]
We multiply by~$\vartheta_i^2e^{-2f_{i-1}}h$ and integrate over~$\tau$. The function~$\vartheta_i$ vanishes for~$i(\tau)<i$, and the derivative of this factor is at most~$C_ie^{-2f_{i-1}}h$. By~\eqref{eq:localized-cost}
\begin{equation} \label{eq:gap-gain}
 \|\vartheta_ie^{-f_{i-1}}\Op_h(\varkappa_i)\mathbf z\|_2^2\le\int_{i(\tau)\ge i}C_{i(\tau)}|\log h|^{\frac12}h^{1-\frac1{16}}(E_w^2+E_v^2)\,d\tau\,.
\end{equation}

It remains to compare this with the commutator. Since~$h^{-2}\mathcal V$ commutes with~$Q_i$,
\[ [\mathcal L^*,Q_i]w=2[D,Q_i]Dw+\big([D,[D,Q_i]]+2c_\delta[D,Q_i]+[M,Q_i]+[\mathcal V_1,Q_i]\big)w\,. \]
The operators in the bracket are bounded and localized, and~$w$ is~$h$ times the first component of~$\mathbf z$. By~\eqref{eq:localized-cost} these terms are at most~$C_n|\log h|^{\frac14}h^{1-\frac1{32}}(E_w+E_v)$ after multiplication by~$e^{-f_{i-1}}$. By~\eqref{eq:D-commutator} the first term is~$2\Op_h(\varkappa_i)Dw$ up to an error~$O(C_ih^2)Dw$. The operator in the error is a difference of localized operators, and we estimate it in the same way. With~\eqref{eq:gap-gain} for the main part this proves~\eqref{eq:weighted-gap}, since~$|\log h|^{\frac12}h^{\frac{15}{16}}\le Ch^{\frac14}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:weights}]
Put~$Q_0=1$, $\vartheta_0=1$ and~$T_j=\vartheta_jQ_j-\vartheta_{j+1}Q_{j+1}$ for~$j\ge0$. At each time~$\sum_jT_j=1$, and~$T_j=0$ if~$j>i(\tau)$. Let
\[ B_j=\|e^{-f_j}\lambda T_jw\|_2+\|e^{-f_j}\min(1,h\lambda)\,\partial_\tau(T_jw)\|_2\,. \]

\emph{Step 1: one level.} We have~$e^{-f_j}\mathcal L^*e^{f_j}=\mathcal L_c^*$ with~$c=c_\delta+f_j'$. For~$j=0$ this is~$c_*$, and we apply~\eqref{eq:basic-adjoint} to~$e^{-f_0}T_0w$. For~$j\ge1$ we apply~\eqref{eq:large-shift} to~$e^{-f_j}T_jw$ with~$\overline c=c_*+\frac{j\delta}{32}$ and~$\tau_1=\frac{A_j}2$. By~\eqref{eq:starting-times} the support of~$T_jw$ lies in~$\tau>\tau_1$, we have~$h<h_*$ there, and~$\phi_1',\dots,\phi_{j-1}'$ are already constant. So~$|c'|=\frac\delta{32}|\phi_j''(\tau-A_j)|\le\iota_*$. The function~$T_jw$ has compact support in~$\{\kappa>-\frac18\}$ by the choice of the kernel of~$Q_i$. Since~$f_j'\le C_j$ and~$\lambda\ge1$, we can move the time derivative past~$e^{-f_j}$ and obtain
\begin{equation} \label{eq:level-test}
 B_j\le C_j\big(\|e^{-f_j}T_jv\|_2+\|e^{-f_j}[\mathcal L^*,T_j]w\|_2+{\bf1}_{j\ge1}\|e^{-f_j}{\bf1}_{h\lambda\le2}h^{-1}T_jw\|_2\big)\,.
\end{equation}

\emph{Step 2: the right side.} We claim that there are~$\Gamma_j\ge1$, which depend only on~$j$ and rows~1 to~9, such that
\begin{equation} \label{eq:level-sum}
 B_j^2\le\Gamma_j^2\int E_v^2\,d\tau+\frac14\int_{i(\tau)\ge\max(j,1)}(E_w^2+E_v^2)\,d\tau\,.
\end{equation}
Let~$n=i(\tau)\ge\max(j,1)$. By~\eqref{eq:Q-tails} the last term in~\eqref{eq:level-test} contains only negligible operators, since~$\frac{K_j}{C_b}>100$. We split~$v$ into the frequencies with~$\mathcal W_-\le e^{f_j}$ and those with~$\mathcal W_->e^{f_j}$. The first part contributes at most~$C_jE_v$. In the second we have~$h\lambda\ge C_bK_{j+1}$ and~$\tau>A_{j+1}$, so that~$\vartheta_j=\vartheta_{j+1}=1$ and~$T_j=(1-Q_{j+1})-(1-Q_j)$ is negligible on this part by~\eqref{eq:Q-tails}. By~\eqref{eq:negligible-cost} all negligible terms are at most~$C_nh^2(E_w+E_v)$. In the commutator, the terms~$\vartheta_i[\mathcal L^*,Q_i]w$ with~$i\in\{j,j+1\}$, $i\ge1$, are bounded by Lemma~\ref{lem:gap-weight}, because~$f_j\ge f_{i-1}$. The other terms are~$2\vartheta_i'(D+c_\delta)Q_iw+\vartheta_i''Q_iw$ up to sign, with the same~$i$. On the support of~$\vartheta_i'$ we have~$i(\tau)=i$ and~$f=f_{i-1}=f_i=f_j$, hence~$e^{-f_j}\le\mathcal W_+^{-1}$. The operators~$Q_i$ and~$\partial_\tau Q_i$ are bounded in~$L^2_y$, $Q_i$ also in~$H^1_y$, and by~\eqref{eq:Q-tails} we may insert~${\bf1}_{h\lambda\ge1}$ before~$\partial_\tau w$. So these terms are at most~$C_n(A_n^{-\frac12}|\log h|^{\frac14}+h^2)(E_w+E_v)$, and they vanish unless~$A_n-\sqrt{A_n}\le \tau\le A_n$. Altogether we obtain~\eqref{eq:level-sum} with~$C_n\big(h^{\frac14}+A_n^{-1}|\log h|^{\frac12}{\bf1}_{\tau\le A_n}\big)$, $n=i(\tau)$, in place of~$\frac14$. By~\eqref{eq:active} and the last condition in~\eqref{eq:starting-times} this is at most~$\frac{2C_n}{\overline C_n}\le\frac14$.

\emph{Step 3: summation.} At a time~$\tau$ with~$i(\tau)=n$ we write~$w=\sum_{j\le n}T_jw$. At the frequencies with~$\mathcal W_+<e^{f_j}$ we have~$j\ge1$ and~$h\lambda<\frac{K_j}{C_b}$, and there~$T_jw$ and~$\partial_\tau(T_jw)$ contain only negligible operators by~\eqref{eq:Q-tails}. At all other frequencies~$\mathcal W_+^{-1}\le e^{-f_j}$. Since~$\sum_{j\le n}4^{j+2}\Gamma_j^2\le\overline C_n^{\frac12}\le|\log h|^{\frac12}$ by the choice of~$\overline C_n$ and~\eqref{eq:starting-times}, the Cauchy--Schwarz inequality gives
\[ |\log h|^{-\frac14}\sum_{j\le n}\|e^{-f_j}\lambda T_jw\|_{L^2_y}\le\Big(\sum_{j\le n}4^{-j-2}\Gamma_j^{-2}\|e^{-f_j}\lambda T_jw\|_{L^2_y}^2\Big)^{\frac12}\,. \]
The same holds for the time derivatives. Since~$\sum_j4^{-j-2}=\frac1{12}$ and~$\Gamma_j\ge1$, \eqref{eq:level-sum} gives
\[ \int E_w^2\,d\tau\le2\sum_j\frac{B_j^2}{4^{j+2}\Gamma_j^2}+\int C_{i(\tau)}h^2(E_w^2+E_v^2)\,d\tau\le\Big(\frac16+\frac1{24}+\frac14\Big)\int E_v^2\,d\tau+\Big(\frac1{24}+\frac14\Big)\int E_w^2\,d\tau\,. \]
The integral of~$E_w^2$ is finite, and we conclude~$\int E_w^2\,d\tau\le\int E_v^2\,d\tau$. This is~\eqref{eq:weighted} with~$C=\sqrt2$.
\end{proof}

\subsection{Spatial regularity of the inverse}\label{sec:regular}

Fix real cutoffs~$\chi,\widetilde\chi\in C_c^\infty(\mathbb B_2)$ such that~$\chi=1$ near~$\overline{\mathbb B_1}$ and~$\widetilde\chi=1$ near~$\supp\chi$. We look for the solution of~$\mathcal Lq=F$ on~$\mathbb B_1$ in the form~$q=\chi(P_{\rm s}w+z)$. Here~$P_{\rm s}$ is a cutoff to frequencies below about~$h^{-5}$, $w=\mathcal IF'$ is given by Corollary~\ref{cor:weighted-inverse}, and~$z$ solves~$((D-c_\delta)^2+M)z=(1-P_{\rm s})F'$ backward from~$\tau=\infty$. The source~$F'$ differs from~$F$ by the errors~$\chi[\mathcal L,P_{\rm s}]w$ and~$\chi(h^{-2}\mathcal V+\mathcal V_1)z$, and we show that both are small in~$\mathcal X$. After the Fourier transform in~$y$ this space is a weighted space~$L^2$, hence complete. We write
\begin{equation} \label{eq:two-forms}
 \mathcal L=\partial_\tau^2+Y_1\partial_\tau+Y_2+h^{-2}\mathcal V,\quad Y_1=2(Y-c_\delta),\quad Y_2=\partial_\tau Y+(Y-c_\delta)^2+M+\mathcal V_1\,.
\end{equation}
Here~$\partial_\tau Y$ is the operator~$Y$ with~$\partial_\tau\mathbf b$ in place of~$\mathbf b$. The differential operators~$Y_1,\partial_\tau Y_1$ and~$Y_2$ in~$y$ have order one, one and two, and their coefficients are sums of constants and of coefficients in the sense of~\eqref{eq:coefficient}.

\subsubsection*{Products and the time derivative}

\begin{lemma}\label{lem:weighted-product}
Let~$U$ be one of the coefficients in~\eqref{eq:tails}, $0<s<s'\le4C_b$, and let~$\omega(\tau,\xi)>0$ satisfy~$\omega(\tau,\xi)\le C\av{\xi-\xi'}^8\omega(\tau,\xi')$. For all sufficiently large~$\tau$
\begin{equation} \label{eq:weighted-product}
 \|\mathcal W_{s'}\,\omega\,Uv\|_{L^2_y}\le C\|\mathcal W_s\,\omega\,v\|_{L^2_y}\,.
\end{equation}
\end{lemma}

\begin{proof}
As above~$\lambda$ and~$\lambda'$ belong to the output and the input frequency. If~$\mathcal W_{s'}(\tau,\lambda)\le\mathcal W_s(\tau,\lambda')$, we use the bounded moment of order eight of~$\widehat U$ and Young's inequality, as in~\eqref{eq:shift-estimate}. Otherwise there is an active level~$i$ with~$h\lambda\ge s'K_i$ and~$h\lambda'<sK_i$. Then~$|\xi-\xi'|\ge\lambda-\lambda'\ge\frac{(s'-s)K_1}h$. The quotient of the weights is at most~$e^{f-f_0}\le h^{-\frac{i(\tau)}{32}}$, and we apply~\eqref{eq:tails} and Young's inequality.
\end{proof}

The lemma applies to products of~$\lambda^{\pm1},\lambda_h^{-1},\lambda_h^{-2}$ and~$\varpi_4$ of total order at most eight. For a derivative~$\partial^\beta$ of order~$j$ we use it with~$\lambda_h^{-j}$ and~$\|\mathcal W_s\lambda_h^{-j}\partial^\beta v\|_{L^2_y}\le\|\mathcal W_sv\|_{L^2_y}$.

\begin{lemma}\label{lem:temporal}
For all sufficiently large~$\tau_*$ and all~$F$ with~$\|F\|_{\mathcal X_0}<\infty$ the function~$w=\mathcal IF$ satisfies
\begin{equation} \label{eq:temporal}
 \|\mathcal W_{2C_b}\,\widetilde\chi w\|_2+\|\mathcal W_{2C_b}\lambda_h^{-1}\partial_\tau(\widetilde\chi w)\|_2\le C\|F\|_{\mathcal X_0}\,.
\end{equation}
\end{lemma}

\begin{proof}
The construction of~$\mathcal I$ gives no bound for~$\partial_\tau w$. But if we treat the terms with~$Y_1$ and~$Y_2$ as sources, the equation is an ordinary differential equation in~$\tau$ for almost every frequency, and we interpolate on intervals of length~$\lambda_h^{-1}$. Put~$g=\widetilde\chi w$. Since~$\mathcal Lw=F$ on~$\mathbb B_2$, we have in the sense of distributions
\[ g''=\partial_\tau g_1+g_2,\qquad g_1=-\widetilde\chi Y_1w,\qquad g_2=\widetilde\chi\big(F+(\partial_\tau Y_1)w-Y_2w-h^{-2}\mathcal Vw\big)\,. \]
Lemma~\ref{lem:weighted-product} with~$s=C_b$ and~$s'=\frac32C_b$, the inequalities~$h^{-1}\le\lambda_h$, $\lambda_h^{-2}\le\lambda^{-1}$ and~$\mathcal W_-\le\mathcal W_+$, and~\eqref{eq:weighted-inverse} give
\begin{equation} \label{eq:fixed-time}
 \|\mathcal W_{\frac32C_b}g\|_2+\|\mathcal W_{\frac32C_b}\lambda_h^{-1}g_1\|_2+\|\mathcal W_{\frac32C_b}\lambda_h^{-2}g_2\|_2\le C\big(\|\mathcal W_-w\|_2+\|\mathcal W_-\lambda^{-1}F\|_2\big)\le C\|F\|_{\mathcal X_0}\,.
\end{equation}
This contains the first bound, since~$\mathcal W_{2C_b}\le\mathcal W_{\frac32C_b}$. By Fubini, $\widehat g,\widehat g_1,\widehat g_2$ are for almost every~$\xi$ square integrable functions of~$\tau$ on bounded intervals~$(\tau_*,b)$. With test functions~$\phi(\tau)\psi(y)$ we find for each~$\phi\in C_c^\infty((\tau_*,\infty))$ that~$\int(\phi''\,\widehat g+\phi'\,\widehat g_1-\phi\,\widehat g_2)(\tau,\xi)\,d\tau=0$ for almost every~$\xi$. Countably many~$\phi$ suffice, dense in~$C^2$ with supports in common compact sets. So for almost every~$\xi$ we have~$\widehat g''=\widehat g_1'+\widehat g_2$ on~$(\tau_*,\infty)$, and~$\widehat g'-\widehat g_1$ is a primitive of~$\widehat g_2$.

For such a~$\xi$ let~$\tau_1=\tau_*$, $\tau_{m+1}=\tau_m+\lambda_h(\tau_m)^{-1}$ and~$J_m=[\tau_m,\tau_{m+1}]$. These intervals cover~$(\tau_*,\infty)$, since~$\lambda_h$ is bounded on bounded intervals. As~$|J_m|\le h(\tau_m)$, we have~$\lambda_h(\tau_m)\le\lambda_h\le2\lambda_h(\tau_m)$ on~$J_m$. We have
\begin{equation} \label{eq:interval}
 \|\widehat g'\|_{L^2(J_m)}\le C\big(|J_m|^{-1}\|\widehat g\|_{L^2(J_m)}+\|\widehat g_1\|_{L^2(J_m)}+|J_m|\,\|\widehat g_2\|_{L^2(J_m)}\big)\,.
\end{equation}
Indeed, by scaling we may replace~$J_m$ by~$[0,1]$. Then~$\widehat g'-\widehat g_1-\int_0^\cdot\widehat g_2$ is a constant. It is the slope of the affine function by which~$\widehat g$ differs from the primitive of~$\widehat g_1+\int_0^\cdot\widehat g_2$ that vanishes at zero, and the slope of an affine function is at most~$\sqrt{12}$ times its norm in~$L^2([0,1])$.

If~$\tau_*$ is large, we also have~$\sup_{J_m}\mathcal W_{2C_b}\le2\inf_{J_m}\mathcal W_{\frac32C_b}$. To see this let~$\tau,\tau'\in J_m$. Since~$\frac{h(\tau')}{h(\tau)}\ge e^{-\delta h(\tau_m)}\ge\frac34$, every level with~$h(\tau)\lambda\ge2C_bK_i$ satisfies~$h(\tau')\lambda\ge\frac32C_bK_i$. Let~$j$ be the number of the latter levels. By~\eqref{eq:f-growth} the function~$f_j$ varies on~$J_m$ by at most~$|J_m|\sup_{J_m}f'\le\log2$. Hence~$\mathcal W_{2C_b}(\tau,\lambda)\le e^{f_j(\tau)}\le2e^{f_j(\tau')}=2\mathcal W_{\frac32C_b}(\tau',\lambda)$. We multiply~\eqref{eq:interval} by~$|J_m|\inf_{J_m}\mathcal W_{\frac32C_b}$, square, sum over~$m$ and integrate over~$\xi$. Together with~\eqref{eq:fixed-time} this proves~\eqref{eq:temporal}.
\end{proof}

\subsubsection*{The commutator with the frequency cutoff}

Let~$\varphi$ be a smooth nonincreasing function on~$\R$ with~$\varphi=1$ on~$(-\infty,0]$ and~$\varphi=0$ on~$[1,\infty)$, and set
\begin{equation} \label{eq:log-cutoff}
 p_{\rm s}(\tau,\xi)=\varphi\Big(\frac{\log\lambda}{|\log h|}-4\Big),\quad\text{so that}\quad |\partial_\tau^j\partial_\xi^\beta p_{\rm s}|\le C_{j,\beta}|\log h|^{-1}\lambda^{-|\beta|}\,{\bf1}_{h^{-4}\le\lambda\le h^{-5}}
\end{equation}
for~$j+|\beta|\ge1$, because~$\partial_\tau|\log h|=\delta$. The factor~$|\log h|^{-1}$ comes from the logarithmic length of the range and outweighs the loss~$|\log h|^{\frac14}$ in~\eqref{eq:source}. If the cutoff fell from one to zero while~$\lambda$ doubled, this factor would be missing, and the commutator would in general not be small, even after the gain of one derivative.

Let~$\chi_0(y)$ be a smooth, even and real function which is equal to one near zero, and whose support is so small that~$\widetilde\chi=1$ near~$\supp\chi+\supp\chi_0$. We define~$P_{\rm s}$ as the convolution operator whose kernel is~$\chi_0$ times the kernel of the multiplier~$p_{\rm s}$. Then~$P_{\rm s}$ is real, and near~$\supp\chi$ the values of~$P_{\rm s}w$ depend only on those of~$w$ where~$\widetilde\chi=1$. Moreover~$P_{\rm s}$ is the multiplier with the function~$p_{\rm s}+e_{\rm s}$, where for all integers~$j,l,R\ge0$
\begin{equation} \label{eq:smooth-tail}
 |\partial_\tau^je_{\rm s}|\le C_{j,l,R}h^R\lambda^{-l},\qquad h^{-i(\tau)}|\partial_\tau^je_{\rm s}|\le h^R\lambda^{-l}\quad\text{for all sufficiently large }\tau\,.
\end{equation}
To see this, let~$n\ge2$. The kernel of~$e_{\rm s}$ is the product of~$(\chi_0-1)|y|^{-2n}$ and of the kernel of the multiplier~$(-\Delta_\xi)^np_{\rm s}$. The first factor is smooth with integrable derivatives of all orders, so its Fourier transform decreases faster than every power. By~\eqref{eq:log-cutoff}
\[ |\partial_\tau^je_{\rm s}(\tau,\xi)|\le C\int\av{\xi-\xi'}^{-l-4}\lambda(\xi')^{-2n}\,{\bf1}_{\lambda(\xi')\ge h^{-4}}\,d\xi'\le Ch^{4(2n-l)}\lambda(\xi)^{-l}\,, \]
and~$n$ is arbitrary. The second bound in~\eqref{eq:smooth-tail} follows from the first, the choice of~$\overline C_n$ and~\eqref{eq:active}, as in~\eqref{eq:tails}.

\begin{lemma}\label{lem:join}
For all sufficiently large~$\tau_*$ and all~$F$ with~$\|F\|_{\mathcal X_0}<\infty$ the function~$w=\mathcal IF$ satisfies
\begin{equation} \label{eq:join-error}
 \big\|\,|\log h|^{\frac14}e^f\lambda^{-1}\varpi_4\,\chi[\mathcal L,P_{\rm s}]w\big\|_2\le C|\log h(\tau_*)|^{-\frac34}\|F\|_{\mathcal X_0}\,.
\end{equation}
For every~$n\ge0$ we have, with the classes~$\mathcal S_n$ of Section~\ref{sec:results},
\begin{equation} \label{eq:all-join}
 \chi[\mathcal L,P_{\rm s}]w\in\mathcal S_n,\qquad {\bf1}_{\lambda\ge h^{-2}}\,\chi P_{\rm s}w\in\mathcal S_n\,,
\end{equation}
and~$\chi P_{\rm s}w$, $\partial_\tau(\chi P_{\rm s}w)$ belong to~$L^2(I;H^n(\R^3))$ for every bounded interval~$I\subset(\tau_*,\infty)$.
\end{lemma}

\begin{proof}
By the choice of~$\chi_0$ we may replace~$w$ by~$g=\widetilde\chi w$, for which we have~\eqref{eq:temporal}. The potential~$h^{-2}\mathcal V$ commutes with~$P_{\rm s}$, and by~\eqref{eq:two-forms}
\begin{equation} \label{eq:join-terms}
 [\mathcal L,P_{\rm s}]g=2(\partial_\tau P_{\rm s})\partial_\tau g+(\partial_\tau^2P_{\rm s})g+Y_1(\partial_\tau P_{\rm s})g+[Y_1,P_{\rm s}]\partial_\tau g+[Y_2,P_{\rm s}]g\,.
\end{equation}
Multiplication by~$\chi$ is bounded in the norm with~$\lambda^{-1}\varpi_4$. For~\eqref{eq:join-error} it is therefore sufficient to bound~$e^f\lambda^{-1}\varpi_4$ times each of these terms in~$L^2_y$ by
\begin{equation} \label{eq:join-goal}
 C|\log h|^{-1}\big(\|\mathcal W_{2C_b}g\|_{L^2_y}+\|\mathcal W_{2C_b}\lambda_h^{-1}\partial_\tau g\|_{L^2_y}\big)\,.
\end{equation}

\emph{The part~$e_{\rm s}$.} By~\eqref{eq:weight-order} $e^f\le h^{-\frac{i(\tau)}{32}}\mathcal W_{2C_b}$. The differential operators cost at most two powers of~$\lambda$ in the input or in the output, and~$\lambda^{-1}\le2h^{-1}\lambda_h^{-1}$. By~\eqref{eq:smooth-tail} the contribution of~$e_{\rm s}$ is at most~$h$ times the norms in~\eqref{eq:join-goal}.

\emph{The first three terms with~$p_{\rm s}$.} By~\eqref{eq:log-cutoff} the derivatives~$\partial_\tau p_{\rm s}$ and~$\partial_\tau^2p_{\rm s}$ are at most~$C|\log h|^{-1}$ and are supported in~$h^{-4}\le\lambda\le h^{-5}$. There~$\varpi_4\le2$, $\lambda_h\le2\lambda$, and~$\mathcal W_{2C_b}=e^f$ by~\eqref{eq:high-weight}. This gives~\eqref{eq:join-goal} for the first two terms. For the third we use in addition~$\|\lambda^{-1}\varpi_4Y_1v\|_{L^2_y}\le C\|\varpi_4v\|_{L^2_y}$.

\emph{The commutators with~$p_{\rm s}$.} The operators~$Y_1,Y_2$ are sums of terms~$U\partial^\beta$, where constant~$U$ do not contribute. Suppose that~$p_{\rm s}(\tau,\xi)\ne p_{\rm s}(\tau,\xi')$. If~$|z|\le\frac{\lambda'}2$, then~$\frac{\lambda'}2\le\lambda\le2\lambda'$, both frequencies lie between~$\frac12h^{-4}$ and~$2h^{-5}$, and
\[ |p_{\rm s}(\tau,\xi)-p_{\rm s}(\tau,\xi')|\le\frac{C\,|\log\lambda-\log\lambda'|}{|\log h|}\le\frac{C|z|}{|\log h|\,\lambda'}\,. \]
Here~$\varpi_4\le C$ at the output, and~$\mathcal W_{2C_b}=e^f$ and~$\lambda'+h^{-1}\le2\lambda'$ at the input. The factor~$\lambda^{-1}\lambda'^{-1}$ compensates for two derivatives on~$g$, or one derivative on~$\partial_\tau g$ and the factor~$\lambda_h^{-1}$. The remaining factor~$|z||\widehat U|$ is integrable. If~$|z|>\frac{\lambda'}2$, then~$\lambda\le3|z|$ and~$|z|\ge\frac13h^{-4}$, because one of the frequencies is at least~$h^{-4}$. All powers of the frequencies are bounded by powers of~$|z|$, and~$e^f\le h^{-\frac{i(\tau)}{32}}\mathcal W_{2C_b}(\tau,\lambda')$. By~\eqref{eq:tails} this part is at most~$h$ times the norms in~\eqref{eq:join-goal}. This proves~\eqref{eq:join-error}, since~$|\log h|^{-\frac34}$ is decreasing in~$\tau$.

\emph{The classes~$\mathcal S_n$.} Now the constants may depend on everything except~$\tau$. By~\eqref{eq:f-growth} we have~$h^{-B}\le C_Be^f$ for every~$B$. In the preceding estimates we replace the factor~$e^f\lambda^{-1}\varpi_4$ by~$h^{-B}\lambda^n$. In the first three terms and at comparable frequencies all powers of~$\lambda$ and~$\lambda'$ cost at most a power of~$h^{-1}$, and so do the shifts by~\eqref{eq:crude-tails}, while the input has the weight~$e^f$. In the region~$|z|>\frac{\lambda'}2$ and for the part~$e_{\rm s}$ we use~\eqref{eq:crude-tails} and~\eqref{eq:smooth-tail}, which give every power of~$h$, and~$\mathcal W_{2C_b}\ge1$. This proves the first assertion in~\eqref{eq:all-join}. For the second let~$\lambda\ge h^{-2}$ be the output frequency of the multiplication by~$\chi$. Inputs with~$\lambda'\ge\frac12h^{-2}$ have the weight~$e^f$, and~$\lambda'^n|p_{\rm s}+e_{\rm s}|\le C_nh^{-5n}$. All other inputs require a shift~$|z|\ge\frac12h^{-2}$, and~$\widehat\chi$ decreases faster than every power. Finally~$h$ is bounded below on~$I$, so~$\lambda^n(p_{\rm s}+e_{\rm s})$ and~$\lambda^n\partial_\tau(p_{\rm s}+e_{\rm s})$ are bounded there by~$C\lambda_h^{-1}$. This gives the last assertion.
\end{proof}

\subsubsection*{Backward evolution}
We invert~$(D-c_\delta)^2+M$ from~$\tau=\infty$. For an integer~$l$ put~$\omega_l(\tau)=|\log h|^{\frac14}e^fh^l$, and let~$\operatorname{Dom}(\mathcal G)$ be the space of functions~$g$ on~$(\tau_*,\infty)\times\R^3$ with
\[ \|\omega_l\lambda^{j-1}g\|_2<\infty\qquad\text{for }(j,l)=(0,0),\ (4,20),\ (-1,-4),\ (3,16)\,. \]
The first two pairs correspond to the two norms in~\eqref{eq:source}, and we need the other two for the term~$h^{-2}\mathcal V$ in~$\mathcal L$.

\begin{lemma}\label{lem:backward}
For all sufficiently large~$\tau_*$ there is a real linear map~$\mathcal G$ on~$\operatorname{Dom}(\mathcal G)$ with~$((D-c_\delta)^2+M)\,\mathcal Gg=g$ on~$(\tau_*,\infty)\times\R^3$ and
\begin{equation} \label{eq:G}
 \|\omega_l\lambda^j\mathcal Gg\|_2+\|\omega_l\lambda^{j-1}\partial_\tau\mathcal Gg\|_2\le C\|\omega_l\lambda^{j-1}g\|_2
\end{equation}
for the four pairs~$(j,l)$, where~$C$ does not depend on~$\tau_*$. For every integer~$n\ge1$
\begin{equation} \label{eq:G-gain}
 g\in\operatorname{Dom}(\mathcal G)\cap\mathcal S_{n-1}\quad\Longrightarrow\quad\mathcal Gg\in\mathcal S_n,\quad\partial_\tau\mathcal Gg\in\mathcal S_{n-1}\,.
\end{equation}
\end{lemma}

\begin{proof}
We solve a regularized equation backward from a finite time, estimate its energy at every order~$j$ uniformly, and pass to a weak limit. The exponential growth in the energy inequality does no harm, since the weights~$\omega_l$ grow faster than every exponential.

\emph{Step 1: a regularized equation.} Let~$\Pi_\iota$ be the multiplier~$\varphi(\iota\lambda-1)$, $0<\iota\le1$, with the function~$\varphi$ from above, and put~$Y_\iota=\Pi_\iota Y\Pi_\iota$, $M_\iota=\Pi_\iota M\Pi_\iota$. On functions with frequencies~$\lambda\le\frac2\iota$ these are bounded operators which depend differentiably on~$\tau$. Let~$(z_1,z_2)$ be the solution of the linear ordinary differential equation
\begin{equation} \label{eq:regularized}
 (\partial_\tau+Y_\iota-c_\delta)z_1=z_2,\qquad(\partial_\tau+Y_\iota-c_\delta)z_2=-M_\iota z_1+{\bf1}_{\tau<\frac1\iota}\Pi_\iota g
\end{equation}
in this space which vanishes for~$\tau\ge\frac1\iota$. It is linear in~$g$ and real if~$g$ is real. For an integer~$j\ge-1$ let~$Z_\nu=\lambda^{j-1}z_\nu$, $\nu=1,2$, and
\[ e_j^2=\|Z_1\|_{L^2_y}^2+\langle M_\iota Z_1,Z_1\rangle+\|Z_2\|_{L^2_y}^2\,. \]
Uniformly in~$\iota$ this is comparable to the square of~$\|z_1\|_{H^{j-1}_y}+\|\Pi_\iota z_1\|_{H^j_y}+\|z_2\|_{H^{j-1}_y}$.

\emph{Step 2: the energy inequality.} We have
\begin{gather*}
 \partial_\tau Z_1=Z_2+c_\delta Z_1-Y_\iota Z_1+r_1,\qquad \partial_\tau Z_2=c_\delta Z_2-Y_\iota Z_2-M_\iota Z_1+{\bf1}_{\tau<\frac1\iota}\lambda^{j-1}\Pi_\iota g+r_2\,,\\
 r_1=\Pi_\iota[Y,\lambda^{j-1}]\Pi_\iota z_1,\qquad r_2=\Pi_\iota[Y,\lambda^{j-1}]\Pi_\iota z_2+\Pi_\iota[M,\lambda^{j-1}]\Pi_\iota z_1\,.
\end{gather*}
When we differentiate~$e_j^2$, the terms~$\pm2\operatorname{Re}\langle M_\iota Z_1,Z_2\rangle$ cancel, and~$Y_\iota$ drops out of the first and of the third square because it is skew. It remains to bound the term
\[ 2\operatorname{Re}\langle M_\iota Z_1,Y_\iota Z_1\rangle=\big\langle\big([M,\Pi_\iota^2]Y-[Y,\Pi_\iota^2]M+\Pi_\iota^2[M,Y]\big)\Pi_\iota Z_1,\Pi_\iota Z_1\big\rangle\,. \]
The operator~$[M,Y]$ has order two and bounded coefficients, and maps~$H^1_y$ to~$H^{-1}_y$. The kernels of~$[M,\Pi_\iota^2]$ and~$[Y,\Pi_\iota^2]$ contain the factor~$\varphi(\iota\lambda-1)^2-\varphi(\iota\lambda'-1)^2$. With the shift~$z=\xi-\xi'$ it is at most~$C\iota|z|$. It vanishes unless~$\iota\min(\lambda,\lambda')\le2$, and in this case~$\iota(\lambda+\lambda')\le C\av z$. So~$[M,\Pi_\iota^2]:L^2_y\to H^{-1}_y$ and~$[Y,\Pi_\iota^2]:H^{-1}_y\to H^{-1}_y$ are bounded uniformly in~$\iota$, and the term is at most~$C\|\Pi_\iota Z_1\|_{H^1_y}^2\le Ce_j^2$. Since~$\partial_\tau b^{ik}$ is bounded, we obtain
\begin{equation} \label{eq:energy}
 |(e_j^2)'|\le Ce_j^2+Ce_j\big(\|g\|_{H^{j-1}_y}+\|r_1\|_{H^1_y}+\|r_2\|_{L^2_y}\big)\,.
\end{equation}

\emph{Step 3: commutators with powers of~$\lambda$.} The kernel of~$[Y,\lambda^m]$ is a constant times~$\widehat{\mathbf b}(\tau,z)\cdot(\xi+\xi')(\lambda'^m-\lambda^m)$. Let~$r\in\{0,1\}$. If~$|z|\le\frac{\lambda'}2$, then~$\lambda$ and~$\lambda'$ are comparable, and~$\lambda^r$ times the kernel is at most~$C_m|z||\widehat{\mathbf b}|\lambda'^{m+r}$. Otherwise~$\lambda$ and~$\lambda'$ are at most~$3\av z$, and the same quantity is at most~$C_m\av z^{C_m}|\widehat{\mathbf b}|\lambda'^{m+r-1}$. By~\eqref{eq:coefficient-transform} we get, first with the uniformly bounded moments of~$\widehat{\mathbf b}$ and for~$m\ge4$ with~\eqref{eq:crude-tails} in the second region,
\begin{equation} \label{eq:power-commutator}
 \|[Y,\lambda^m]v\|_{H^r_y}\le C_m\|v\|_{H^{m+r}_y}+{\bf1}_{m\ge4}C_mh^{-C_m}\|v\|_{H^{m+r-1}_y},\qquad m\ge-2\,.
\end{equation}
The same argument bounds~$\|[M,\lambda^m]v\|_{L^2_y}$ by the right side with~$r=1$, since the constant part of~$b^{ij}$ commutes with~$\lambda^m$. It is essential that the constant in the first term does not grow as~$h\to0$.

\emph{Step 4: weights.} By~\eqref{eq:energy} and~\eqref{eq:power-commutator} with~$m=j-1$ there are constants~$C_j$, independent of~$\iota,h_0,A_i,\tau_*$, with
\begin{equation} \label{eq:backward}
 e_j(\tau)\le C_j\int_\tau^\infty e^{C_j(\tau'-\tau)}\Big(\|g(\tau')\|_{H^{j-1}_y}+{\bf1}_{j\ge5}h(\tau')^{-C_j}e_{j-1}(\tau')\Big)\,d\tau'\,.
\end{equation}
Let~$\omega(\tau)>0$ satisfy~$\omega'\ge(C_j+1)\omega$. Then~$\omega(\tau)\le\omega(\tau')e^{-(C_j+1)(\tau'-\tau)}$ for~$\tau'\ge \tau$, and Young's inequality in time gives
\[ \|\omega e_j\|_{L^2_\tau}\le C_j\big\|\omega\big(\|g\|_{H^{j-1}_y}+{\bf1}_{j\ge5}h^{-C_j}e_{j-1}\big)\big\|_{L^2_\tau}\,. \]
For the four pairs~$(j,l)$ we take~$\omega=\omega_l$. This is allowed for large~$\tau_*$, since~$\frac{\omega_l'}{\omega_l}=f'+\frac\delta{4|\log h|}-l\delta\to\infty$ by~\eqref{eq:f-growth}. By the first equation in~\eqref{eq:regularized}, $\|\partial_\tau z_1\|_{H^{j-1}_y}\le Ce_j$ for these~$j$. Hence
\begin{equation} \label{eq:regularized-bound}
 \|\omega_l\lambda^{j-1}z_1\|_2+\|\omega_l\lambda^j\Pi_\iota z_1\|_2+\|\omega_l\lambda^{j-1}\partial_\tau z_1\|_2\le C\|\omega_l\lambda^{j-1}g\|_2\,.
\end{equation}
Now let~$g\in\mathcal S_{n-1}$. We take~$\omega=h^{-B}$ with~$B\delta\ge C_j+1$. For~$n\le4$ we use this with~$j=n$, and for~$n\ge5$ successively with~$j=4,5,\dots,n$, where~$B$ decreases by~$C_j$ in each step and can be arbitrarily large at the beginning. It follows that~$\|h^{-B}\lambda^n\Pi_\iota z_1\|_2$ is bounded uniformly in~$\iota$ for every~$B$. The same holds for~$\|h^{-B}\lambda^{n-1}\partial_\tau z_1\|_2$, since~$\|\partial_\tau z_1\|_{H^{n-1}_y}\le C_nh^{-C_n}e_n$.

\emph{Step 5: the limit.} The space~$\operatorname{Dom}(\mathcal G)$ with the sum of the squares of its four norms is a separable Hilbert space. By~\eqref{eq:regularized-bound} the maps~$g\mapsto z_1$ from it to the space with the norm~$\|\omega_0\lambda^{-1}\cdot\|_2$ are uniformly bounded. Hence there is one sequence~$\iota\to0$ along which~$z_1$ converges weakly for all~$g$. The limit~$\mathcal Gg$ is linear in~$g$ and real for real~$g$. By~\eqref{eq:regularized}, for every~$\psi\in C_c^\infty((\tau_*,\infty)\times\R^3)$
\[ \int\!\!\int z_1\big((\partial_\tau+Y_\iota+c_\delta)^2+M_\iota\big)\psi\,dy\,d\tau=\int\!\!\int{\bf1}_{\tau<\frac1\iota}\,g\,\Pi_\iota\psi\,dy\,d\tau\,. \]
The coefficients are smooth, so the function multiplied by~$z_1$ converges in every~$H^j_y$, uniformly in~$\tau$, to~$((D+c_\delta)^2+M)\psi$. This gives the equation for~$\mathcal Gg$. Also~$\Pi_\iota z_1$ converges weakly to~$\mathcal Gg$, because~$\Pi_\iota\psi\to\psi$. The bounds~\eqref{eq:regularized-bound} and those for~$g\in\mathcal S_{n-1}$ therefore pass to~$\mathcal Gg$.
\end{proof}

Let~$F\in \mathcal X$. We claim that~$(1-P_{\rm s})F\in\operatorname{Dom}(\mathcal G)$ and that~$z=\mathcal G(1-P_{\rm s})F$ satisfies for large~$\tau_*$
\begin{equation} \label{eq:terminal}
\begin{aligned}
 \big\|\,|\log h|^{\frac14}e^f\varpi_4z\big\|_2+\big\|\,|\log h|^{\frac14}e^f\varpi_4\lambda^{-1}\partial_\tau z\big\|_2&\le C\|F\|_\mathcal X\,,\\
 \|\chi(h^{-2}\mathcal V+\mathcal V_1)z\|_\mathcal X&\le Ch(\tau_*)^2\|F\|_\mathcal X\,.
\end{aligned}
\end{equation}
The function~$1-p_{\rm s}$ is supported in~$\lambda\ge h^{-4}$, where~$\mathcal W_+=e^f$. There the weights~$\omega_l\lambda^{j-1}$ for~$(j,l)=(0,0)$ and~$(4,20)$ are those of the norm~\eqref{eq:source}, and the other two weights are smaller, since~$h^{-4}\lambda^{-2}\le\lambda^{-1}$ and~$h^{16}\lambda^2\le h^{20}\lambda^3$. For the part~$-e_{\rm s}$ of~$1-P_{\rm s}$ we have~$\omega_l\lambda^{j-1}|e_{\rm s}|\le|\log h|^{\frac14}\mathcal W_+\lambda^{-1}$ by~\eqref{eq:weight-order} and~\eqref{eq:smooth-tail}. Hence all four norms of~$(1-P_{\rm s})F$ are at most~$C\|F\|_\mathcal X$. Since~$\varpi_4=1+h^{20}\lambda^4$, the pairs~$(0,0)$ and~$(4,20)$ in~\eqref{eq:G} give the first line. In the second line the norm of~$\mathcal X$ of a function~$v$ is at most~$\|\omega_0\lambda^{-1}v\|_2+\|\omega_{20}\lambda^3v\|_2$. Multiplication by~$\chi$ and~$\chi\mathcal V_1$ is bounded in~$H^{-1}_y$ and~$H^3_y$. The factor~$h^{-2}$ is~$h^2$ times~$h^{-4}$, and the pairs~$(-1,-4)$ and~$(3,16)$ in~\eqref{eq:G} give the claim.

\begin{proof}[Proof of Theorem~\ref{prop:regular}]
\emph{(i)} For~$F\in \mathcal X$ we solve
\begin{equation} \label{eq:selection}
\begin{gathered}
 F'=F-\chi\big([\mathcal L,P_{\rm s}]w+(h^{-2}\mathcal V+\mathcal V_1)z\big)\,,\\
 w=\mathcal IF',\qquad z=\mathcal G(1-P_{\rm s})F',\qquad q=\chi(P_{\rm s}w+z)\,.
\end{gathered}
\end{equation}
Since~$\lambda^{-1}\varpi_4=\lambda^{-1}+h^{20}\lambda^3$, the inequalities~\eqref{eq:join-error} and~\eqref{eq:terminal} show that the operator which is applied to~$F'$ on the right of the first line has norm at most~$C(|\log h(\tau_*)|^{-\frac34}+h(\tau_*)^2)\le\frac12$ in~$\mathcal X$ for large~$\tau_*$. Hence~$F'$ exists, depends linearly on~$F$, is real for real~$F$, and~$\|F'\|_\mathcal X\le2\|F\|_\mathcal X$. Near~$\overline{\mathbb B_1}$ we have~$\chi=1$. There~$P_{\rm s}\mathcal Lw=P_{\rm s}F'$, although~$\mathcal Lw=F'$ holds only on~$\mathbb B_2$. This is why we cut off the kernel of~$P_{\rm s}$: by the choice of~$\chi_0$ only values on~$\mathbb B_2$ enter. So on~$\mathbb B_1$
\[ \mathcal Lq=P_{\rm s}F'+[\mathcal L,P_{\rm s}]w+(1-P_{\rm s})F'+(h^{-2}\mathcal V+\mathcal V_1)z=F\,. \]
To prove~\eqref{eq:regular} we write~$\chi P_{\rm s}w=\chi P_{\rm s}\widetilde\chi w$. The functions~$\varpi_4(p_{\rm s}+e_{\rm s})$ and~$\varpi_4\partial_\tau(p_{\rm s}+e_{\rm s})$ are bounded. By~\eqref{eq:temporal} the function~$P_{\rm s}\widetilde\chi w$ satisfies~\eqref{eq:regular} with the weight~$\mathcal W_{2C_b}$, and Lemma~\ref{lem:weighted-product} for~$U=\chi$ with~$s=2C_b$, $s'=4C_b$ gives the bound for~$\chi P_{\rm s}w$. For~$\chi z$ we use~\eqref{eq:terminal}, $\mathcal W_{4C_b}\le e^f$ and~$\lambda_h^{-1}\le\lambda^{-1}$. Finally~$\supp q\subset\supp\chi$.

\emph{(ii)} Let~$F\in \mathcal X$, $n\ge4$ and~${\bf1}_{\lambda\ge h^{-4}}F\in\mathcal S_n$. By~\eqref{eq:f-growth} the weight~$e^fh^{20}$ is larger than a constant times~$h^{-B}$ for every~$B$. Since~$\varpi_4\ge h^{20}\lambda^4$, \eqref{eq:terminal} gives~$z\in\mathcal S_4$. Suppose~$z\in\mathcal S_j$ with~$4\le j\le n$. We show that~$(1-P_{\rm s})F'\in\mathcal S_j$ and treat the three terms of~$F'$ in~\eqref{eq:selection} separately. The multiplier~$1-P_{\rm s}=(1-p_{\rm s})-e_{\rm s}$ is bounded.
\begin{itemize}
\item Since~$1-p_{\rm s}$ is supported in~$\lambda\ge h^{-4}$, the hypothesis gives~$(1-p_{\rm s})F\in\mathcal S_n$. The weights in the norm~$\|F\|_{\mathcal X_0}$ are at least~$\lambda^{-1}$, hence~$\lambda^{-1}F\in L^2$, and~$e_{\rm s}F$ belongs to every class~$\mathcal S_i$ by~\eqref{eq:smooth-tail}.
\item The term~$\chi[\mathcal L,P_{\rm s}]w$ belongs to every class~$\mathcal S_i$ by~\eqref{eq:all-join}, since~$w=\mathcal IF'$ with~$F'\in \mathcal X$. The term~$\chi(h^{-2}\mathcal V+\mathcal V_1)z$ belongs to~$\mathcal S_j$, since by~\eqref{eq:crude-tails} multiplication by a coefficient costs in~$H^j_y$ only a power of~$h^{-1}$.
\end{itemize}
We proved above that~$(1-P_{\rm s})F'\in\operatorname{Dom}(\mathcal G)$. Therefore~\eqref{eq:G-gain} applies and gives~$z\in\mathcal S_{j+1}$, $\partial_\tau z\in\mathcal S_j$. After the step~$j=n$ we have~$z\in\mathcal S_{n+1}$ and~$\partial_\tau z\in\mathcal S_n$, and the same holds for~$\chi z$. Lemma~\ref{lem:join} contains the corresponding properties of~$\chi P_{\rm s}w$, and both assertions follow for~$q=\chi P_{\rm s}w+\chi z$.
\end{proof}

\subsection{The nonlinear solution}\label{sec:solution}

We solve~\eqref{eq:remainder} by a contraction in~$\mathcal X$. Since the numbers~$K_i$ are sparse, a product costs only a factor~$h^{-\frac1{32}}$, and every factor~$q$ after the first is at most of size~$e^{-f_0}h^{-20}$.

Let~$U_l=\binom pl\sigma^{\frac{1-l}2}V^{p-l}$ for~$2\le l\le p$ be the functions in~\eqref{eq:remainder}. We multiply~$\mathcal R$ and~$U_l$ by a fixed real cutoff with compact support in~$\mathbb B_1$ which is equal to one on~$\mathbb B_0$, and keep the notation. By Proposition~\ref{prop:approx-wave}, $\mathcal R$ and~$U_l$ are then coefficients in the sense of~\eqref{eq:coefficient}, and~$\|\mathcal R\|_{H^4_y}\le Ch^{199}$. For all sufficiently large~$\tau$ we have
\begin{equation} \label{eq:noncoeff}
 \|\mathcal W_+\varpi_4\mathcal R\|_{L^2_y}\le Ce^{f_0}h^{180},\qquad\|\mathcal W_+\varpi_4U_l\|_{L^2_y}\le Ce^{f_0},\qquad\|\widehat{U_l}\|_{L^1_\xi}\le C\,.
\end{equation}
The last bound follows from~\eqref{eq:coefficient-transform}. Where~$h\lambda<\frac{K_1}{C_b}$ we have~$\mathcal W_+=e^{f_0}$ and~$\varpi_4\le2\lambda^4$, and the first two bounds follow from the bounds in~$H^4_y$. Where~$h\lambda\ge\frac{K_1}{C_b}$ we have~$\mathcal W_+\le h^{-\frac{i(\tau)}{32}}e^{f_0}$ and~$\lambda\ge h^{-1}$. Since~$\widehat{\mathcal R}$ and~$\widehat{U_l}$ are bounded, the square of the norm over this region is at most~$e^{2f_0}h^{-\frac{i(\tau)}{16}}$ times an integral as in~\eqref{eq:tails}.

Let~$\xi=\xi_0+\dots+\xi_l$ with~$l\le p$, and let~$\lambda_{\max}$ be the largest of the numbers~$\av{\xi_\nu}$. Then
\begin{equation} \label{eq:product-weight}
 (\mathcal W_+\varpi_4)(\tau,\lambda)\le Ch^{-\frac1{32}}(\mathcal W_{4C_b}\varpi_4)(\tau,\lambda_{\max})\,.
\end{equation}
Indeed, $\lambda\le(p+1)\lambda_{\max}$. A level~$i$ which is counted on the left and not on the right satisfies~$\frac{h\lambda_{\max}}{4C_b}<K_i\le C_b(p+1)h\lambda_{\max}$. Since~$K_{i+1}>10^5pC_b^4K_i$, there is at most one such level, and by~\eqref{eq:weight-order} its cost is at most~$h^{-\frac1{32}}$.

Now let~$v_0,\dots,v_l$ be functions of~$y$. We apply~\eqref{eq:product-weight} on the Fourier side and bound the value at~$\lambda_{\max}$ by the sum of the values at all~$\av{\xi_\nu}$. Young's inequality gives
\begin{equation} \label{eq:product}
 \|\mathcal W_+\varpi_4\,v_0v_1\cdots v_l\|_{L^2_y}\le Ch^{-\frac1{32}}\sum_{\nu=0}^l\|\mathcal W_{4C_b}\varpi_4v_\nu\|_{L^2_y}\prod_{\nu'\ne\nu}\|\widehat{v_{\nu'}}\|_{L^1_\xi}\,.
\end{equation}

\begin{lemma}\label{lem:nonlinear}
For all sufficiently large~$\tau_*$ and~$F\in \mathcal X$ the function~$q=q(F)$ of Theorem~\ref{prop:regular} satisfies
\begin{equation} \label{eq:field-L1}
 \|\mathcal W_{4C_b}\varpi_4q\|_2+\big\|e^{f_0}h^{20}\,\widehat q\,\big\|_{L^2_\tau L^1_\xi}+\big\|e^{f_0}h^{20}\,\widehat q\,\big\|_{L^\infty_\tau L^1_\xi}\le C\|F\|_\mathcal X\,.
\end{equation}
For~$2\le l\le p$ and~$F_1,\dots,F_l\in \mathcal X$ we have
\begin{equation} \label{eq:nonproduct}
 \Big\|h^{-2}U_l\prod_{\nu=1}^lq(F_\nu)\Big\|_\mathcal X\le C\sup_{\tau>\tau_*}\Big(|\log h|^{\frac14}h^{-2-\frac1{32}-20l}e^{-(l-1)f_0}\Big)\prod_{\nu=1}^l\|F_\nu\|_\mathcal X\,.
\end{equation}
\end{lemma}

\begin{proof}
We have~$h^{20}\lambda^3\lambda_h=h^{20}\lambda^4+h^{19}\lambda^3\le2\varpi_4$. By~\eqref{eq:regular} and~$\mathcal W_{4C_b}\ge e^{f_0}$ the function~$v=e^{f_0}h^{20}q$ and its time derivative~$e^{f_0}h^{20}(\partial_\tau q+80\delta q)$ are bounded in~$L^2_\tau H^3_y$ by~$C\|F\|_\mathcal X$. The Sobolev inequality in time on the half-line bounds~$v$ in~$L^\infty_\tau H^3_y$, and~$\|\widehat v\|_{L^1_\xi}\le C\|v\|_{H^3_y}$. This proves~\eqref{eq:field-L1}.

The norm~\eqref{eq:source} satisfies for large~$\tau_*$
\begin{equation} \label{eq:X-bound}
 \|F\|_\mathcal X\le2\big\|\,|\log h|^{\frac14}\mathcal W_+\varpi_4F\big\|_2\,,
\end{equation}
since~$\lambda^{-1}\le\varpi_4$, and since~$e^f=\mathcal W_+$ and~$h^{20}\lambda^3\le\varpi_4$ for~$\lambda\ge h^{-2}$. We apply~\eqref{eq:product} with~$v_0=U_l$ and~$v_\nu=q(F_\nu)$. In the term~$\nu=0$ we use~\eqref{eq:noncoeff} and~\eqref{eq:field-L1}, for one factor in~$L^2_\tau L^1_\xi$ and for the others in~$L^\infty_\tau L^1_\xi$. This gives the factor~$e^{f_0}(e^{-f_0}h^{-20})^l$. In the other terms one factor~$q(F_\nu)$ is taken with its weight in~$L^2$, and we have~$l-1$ factors~$e^{-f_0}h^{-20}$, which is smaller. This proves~\eqref{eq:nonproduct}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:near-cone}]
\emph{Step 1: the solution.} We have~$e^{-f_0}=h_0^{-100}h^{100}$. The supremum in~\eqref{eq:nonproduct} tends to zero as~$\tau_*\to\infty$, since~$100(l-1)>20l+3$ for~$l\ge2$. By~\eqref{eq:X-bound} and~\eqref{eq:noncoeff} also~$\|\mathcal R\|_\mathcal X\to0$, because~$e^{f_0}h^{180}=h_0^{100}h^{80}$. For large~$\tau_*$ the map~$F\mapsto\mathcal R-h^{-2}\sum_{l=2}^pU_l\,q(F)^l$ is therefore a contraction of the closed unit ball of real functions in~$\mathcal X$ into itself. For differences we write~$q(F)^l-q(\widetilde F)^l$ as a sum of~$l$ products which contain the factor~$q(F-\widetilde F)$. Let~$F$ be the fixed point and~$q=q(F)$. The cutoff in~$\mathcal R$ and~$U_l$ is equal to one on~$\mathbb B_0\subset\mathbb B_1$, so~$\mathcal Lq=F$ is~\eqref{eq:remainder} on~$(\tau_*,\infty)\times\mathbb B_0$. The bound~\eqref{eq:small-q} follows from the~$L^\infty_\tau L^1_\xi$ norm in~\eqref{eq:field-L1}.

\emph{Step 2: derivatives in~$y$.} We show for all~$n\ge4$
\begin{equation} \label{eq:induction}
 {\bf1}_{\lambda\ge h^{-2}}\,q\in\mathcal S_n,\qquad q,\partial_\tau q\in L^2(I;H^{n-1}(\R^3))\quad\text{for every bounded interval }I\subset(\tau_*,\infty)\,.
\end{equation}
For~$n=4$ this follows from~\eqref{eq:regular}, since~$\varpi_4\ge h^{20}\lambda^4$, $\varpi_4\lambda_h^{-1}\ge\frac12h^{20}\lambda^3$, and~$\mathcal W_{4C_b}=e^f$ for~$\lambda\ge h^{-2}$. Suppose that~\eqref{eq:induction} holds for some~$n\ge4$. By Theorem~\ref{prop:regular}(ii) it holds for~$n+1$ if~${\bf1}_{\lambda\ge h^{-4}}F\in\mathcal S_n$, where~$F=\mathcal R-h^{-2}\sum_{l=2}^pU_lq^l$. By~\eqref{eq:coefficient}, for every coefficient~$U$ and every integer~$j\ge n$
\[ \|{\bf1}_{\lambda\ge h^{-2}}U\|_{H^n_y}\le h^{2(j-n)}\|U\|_{H^j_y}\le C_jh^{2(j-n)-10-\frac j2}\,. \]
Here~$j$ is arbitrary, so~${\bf1}_{\lambda\ge h^{-2}}U\in\mathcal S_n$. This applies to~$\mathcal R$ and~$U_l$. In a product~$U_lq^l$ with output frequency~$\lambda\ge h^{-4}$ the largest input frequency satisfies~$\lambda_{\max}\ge\frac\lambda{p+1}\ge h^{-2}$ for large~$\tau_*$. We put the factor~$\lambda^n\le(p+1)^n\lambda_{\max}^n$ on this input. As in~\eqref{eq:product}
\[ \|{\bf1}_{\lambda\ge h^{-4}}U_lq^l\|_{H^n_y}\le C_n\Big(\|{\bf1}_{\lambda\ge h^{-2}}U_l\|_{H^n_y}\|\widehat q\|_{L^1_\xi}^l+\|{\bf1}_{\lambda\ge h^{-2}}\,q\|_{H^n_y}\|\widehat{U_l}\|_{L^1_\xi}\|\widehat q\|_{L^1_\xi}^{l-1}\Big)\,. \]
The norms in~$L^1_\xi$ are bounded in time by~\eqref{eq:noncoeff} and~\eqref{eq:field-L1}, and the factor~$h^{-2}$ is harmless in the classes~$\mathcal S_n$. This proves~\eqref{eq:induction} for all~$n$.

\emph{Step 3: derivatives in~$\tau$.} By~\eqref{eq:two-forms} we have~$\partial_\tau^2q=F-Y_1\partial_\tau q-Y_2q-h^{-2}\mathcal Vq$ on~$\mathbb B_0$, where~$F=\mathcal R-h^{-2}\sum_lU_lq^l$ and all coefficients are smooth. By~\eqref{eq:induction} and the Sobolev inequality in time, $q$ is continuous in~$\tau$ with values in~$H^n(\R^3)$ for all~$n$. The right side of the equation is locally square integrable in~$\tau$ with values in~$H^n_{\rm loc}(\mathbb B_0)$, so~$\partial_\tau q$, and therefore also the right side, is continuous in~$\tau$ with values in this space. Differentiating the equation successively in~$\tau$ we find the same for all derivatives of~$q$ in~$\tau$. Hence~$q\in C^\infty((\tau_*,\infty)\times\mathbb B_0)$.
\end{proof}
\appendix
\section{Hill's equation}\label{sec:hill}

We prove Theorem~\ref{prop:gaps}. It concerns Hill's equation~$X''+(k^2+\mathcal V)X=0$ with the potential~$\mathcal V=pP^{p-1}$, which comes from the nonlinear oscillator~$P''+P^p=0$, for large odd~$p$. Its main point is a lower bound for the widths of the instability intervals. We find such intervals near frequencies~$k_j\to\infty$ whose quotients~$\frac{k_{j+1}}{k_j}$ are bounded independently of~$p$. Their widths are at least~$c_pe^{-2a_pk_j}$, where~$a_p$ is the distance from the real axis to the nearest singularity of~$\mathcal V$.

The difficulty is the limit~$p\to\infty$. In suitable units~$\mathcal V$ tends to~$2\operatorname{sech}^2z$, which does not reflect waves of any frequency. The instability intervals therefore close in the limit, and an approximation of the transfer matrix with an error tending to zero gives no lower bound for their widths. We need the reflection coefficient~$\mathfrak b$ to first order in~$\frac{1}{p+1}$. The identity~\eqref{eq:reflection-identity} expresses it by the difference of the two potentials. At low frequencies, in the same units, we use this identity on the real line (Lemma~\ref{lem:transfer}). At high frequencies~$\mathfrak b$ is exponentially small at the centers~$k_j$ of the intervals, and we use the identity on a line close to the nearest singularity of~$\mathcal V$, where the leading term is a residue (Lemmas~\ref{lem:strip} and~\ref{lem:reflection}). The remaining frequencies lie between two absolute multiples of~$p$. We omit them, which only increases the bound for the quotients.

Subsection~\ref{sec:choosing-intervals} chooses the intervals and constructs the form~$S$. Subsections~\ref{sec:current} and~\ref{sec:small-hill} prove part~(iii) and use only Subsection~\ref{sec:oscillator}. We need no other section, only the definitions and the properties of~$P$ in Section~\ref{sec:results}. Besides the theorem, the other sections use three statements of this appendix: the two explicit solutions for~$k=0$ (Lemma~\ref{lem:second-solution}), a bound for the current (Lemma~\ref{lem:current}), and a form of~$\Psi$ which is regular at~$k=0$ (Lemma~\ref{lem:regular-frame}). All proofs can be skipped. In this appendix~$C,c$ are absolute constants and~$C_p,c_p$ depend only on~$p$.

\subsection{The oscillator}\label{sec:oscillator}

Recall that~$P$ is even with a positive maximum at zero, solves~$P''+P^p=0$ and satisfies~$P(\theta+\pi)=-P(\theta)$, and that~$\mathcal V=pP^{p-1}$, $\alpha=\frac{2}{p-1}$ and~$\ell=1+2\alpha$. Put
\[ \varsigma=\frac{1}{p+1},\qquad \varkappa=\sqrt{\frac{p+1}{2}}\,P(0)^{\frac{p-1}{2}},\qquad z=\varkappa\theta,\qquad z_\varsigma=\frac{\pi\varkappa}{2},\qquad F(z)=\frac{P(\theta)}{P(0)}\,. \]
Thus~$z$ is a scaled angle and~$z_\varsigma$ the scaled quarter period. For the scaled frequency we write~$\beta=\frac{k}{\varkappa}$. Since~$\varsigma p=1-\varsigma$, Hill's equation~\eqref{eq:hill} becomes
\begin{equation} \label{eq:hill-scaled}
 X_{zz}+(\beta^2+U_\varsigma)X=0,\qquad U_\varsigma(z)=\frac{\mathcal V(\theta)}{\varkappa^2}=2(1-\varsigma)F(z)^{p-1},\qquad \frac{X'}{k}=\frac{X_z}{\beta}\,.
\end{equation}
The energy~$(P')^2+2\varsigma P^{p+1}$ is constant and~$P$ decreases on~$[0,\frac{\pi}{2}]$ to the value zero. Hence~$F_z=-2\varsigma(1-F^{p+1})^{\frac{1}{2}}$ for~$0\le z\le z_\varsigma$. The substitution~$F=\cosh^{-2\varsigma}v$ gives, for~$0\le z<z_\varsigma$,
\begin{equation} \label{eq:pulse}
 z=\int_0^v\cosh^{-2\varsigma}v'\,dv',\qquad F(z)=\cosh^{-2\varsigma}v,\qquad U_\varsigma(z)=2(1-\varsigma)\cosh^{-2+4\varsigma}v\,,
\end{equation}
and~$z=z_\varsigma$ corresponds to~$v=\infty$. From~$e^{-2\varsigma v}\le\cosh^{-2\varsigma}v\le2^{2\varsigma}e^{-2\varsigma v}$ we obtain
\begin{equation} \label{eq:quarter}
 \frac{1}{2\varsigma}\le z_\varsigma\le\frac{2^{2\varsigma}}{2\varsigma},\qquad \varkappa=\frac{1}{\pi\varsigma}+O(1)\,.
\end{equation}

\begin{lemma}[Two solutions for~$k=0$]\label{lem:second-solution}
The functions~$P'$ and~$\alpha P+\theta P'$ solve~$X''+\mathcal VX=0$. Their Wronskian
\[ E=P'(\alpha P+\theta P')'-P''(\alpha P+\theta P')=(1+\alpha)(P')^2+\alpha P^{p+1}=(1+\alpha)P'\left(\tfrac{\pi}{2}\right)^2 \]
is a positive constant, and~$\av{(P')^2}_\theta=\av{P^{p+1}}_\theta=\frac{E}{\ell}$. As~$p\to\infty$ we have~$P(0)\to1$ and~$|P'(\frac{\pi}{2})|\to\frac{2}{\pi}$.
\end{lemma}

\begin{proof}
We differentiate the equation for~$P$ in~$\theta$, and the equation for its solutions~$c^\alpha P(c\theta)$ in~$c$ at~$c=1$. This gives the two solutions. Their Wronskian is constant, and~$(\alpha P+\theta P')'=(1+\alpha)P'+\theta P''$ and~$PP''=-P^{p+1}$ give the formula for~$E$. At~$\frac{\pi}{2}$ we have~$P=0$ and~$P'\ne0$. Integration by parts over~$[0,\pi]$ gives~$\av{(P')^2}_\theta=-\av{PP''}_\theta=\av{P^{p+1}}_\theta$, and the mean of~$E$ is~$(1+2\alpha)\av{(P')^2}_\theta$. Finally~$P(0)=(2\varsigma\varkappa^2)^{\frac{1}{p-1}}\to1$ and~$|P'(\frac{\pi}{2})|=2\varsigma\varkappa P(0)\to\frac{2}{\pi}$ by~\eqref{eq:quarter}.
\end{proof}

Let~$U_0(z)=2\operatorname{sech}^2z$. On the real line let~$U_\varsigma^\circ$ be equal to~$U_\varsigma$ for~$|z|\le z_\varsigma$ and zero otherwise. For~$\varsigma\le\frac{1}{4}$ and all real~$z$ we have
\begin{equation} \label{eq:pulse-L1}
 |U_\varsigma^\circ(z)-U_0(z)|\le C\varsigma(1+|z|)^2e^{-|z|}\,.
\end{equation}

To prove~\eqref{eq:pulse-L1} we may take~$z\ge0$, since both potentials are even. First let~$z<z_\varsigma$ and take~$v$ from~\eqref{eq:pulse}. Since~$0\le\log\cosh v'\le v'$, we have~$0\le1-\cosh^{-2\varsigma}v'\le2\varsigma v'$ and~$0\le1-\cosh^{-4\varsigma}v\le4\varsigma v$. Hence~$0\le v-z\le\varsigma v^2$. Since~$-2+4\varsigma\le-1$, we have~$\cosh^{-2+4\varsigma}v\le2e^{-v}$, so that~$|U_\varsigma(z)|\le4e^{-z}$ and
\[ |U_\varsigma(z)-U_0(v)|=2\cosh^{-2+4\varsigma}v\,\big|(1-\varsigma)-\cosh^{-4\varsigma}v\big|\le4e^{-v}(\varsigma+4\varsigma v)\le16\varsigma(1+z)e^{-z}\,. \]
If~$4\varsigma z\le1$, then the integral in~\eqref{eq:pulse} with upper limit~$2z$ is at least~$2z-4\varsigma z^2\ge z$. Thus~$v\le2z$ and~$v-z\le4\varsigma z^2$. As~$|U_0'(v')|\le Ce^{-2v'}$ for~$v'\ge0$, we get~$|U_0(v)-U_0(z)|\le C\varsigma z^2e^{-2z}$, and~\eqref{eq:pulse-L1} follows. If~$4\varsigma z>1$, which by~\eqref{eq:quarter} includes all~$z\ge z_\varsigma$, both potentials are at most~$8e^{-z}$, and~$\varsigma z>\frac{1}{4}$.

\subsection{Transfer across a single pulse}

The following lemma compares two potentials on the line. We use it on the real axis and, with complex potentials, on a shifted line.

\begin{lemma}\label{lem:left-normalized}
Let~$\beta>0$ and let~$U$ be a piecewise continuous integrable function on~$\R$ with complex values. There are a unique solution~$f_U$ of~$f''+(\beta^2+U)f=0$ with~$e^{-i\beta z}(f_U,f_U')\to(1,i\beta)$ as~$z\to-\infty$, and numbers~$\mathfrak a_U,\mathfrak b_U$ such that~$f_U-\mathfrak a_Ue^{i\beta z}-\mathfrak b_Ue^{-i\beta z}$ and its derivative tend to zero as~$z\to+\infty$. For two such functions~$U_1,U_2$ we have, with norms in~$L^\infty(\R)$ and~$L^1(\R)$,
\begin{equation} \label{eq:jost-bounds}
 \|f_U\|_\infty\le e^{\frac{\|U\|_1}{\beta}},\qquad \|f_{U_1}-f_{U_2}\|_\infty\le\frac{1}{\beta}e^{\frac{\|U_1\|_1+\|U_2\|_1}{\beta}}\|U_1-U_2\|_1\,,
\end{equation}
\begin{equation} \label{eq:reflection-identity}
 2i\beta(\mathfrak b_{U_1}\mathfrak a_{U_2}-\mathfrak a_{U_1}\mathfrak b_{U_2})=\int_\R(U_1-U_2)f_{U_1}f_{U_2}\,dz\,.
\end{equation}
\end{lemma}

\begin{proof}
Write~$f_U=e^{i\beta z}\varphi$. The equation and the condition at~$-\infty$ are equivalent to
\begin{equation} \label{eq:volterra}
 \varphi(z)=1-\int_{-\infty}^zI_\beta(z-z')U(z')\varphi(z')\,dz',\qquad I_\beta(r)=\int_0^re^{-2i\beta r'}\,dr'=\frac{1-e^{-2i\beta r}}{2i\beta}\,.
\end{equation}
Since~$|I_\beta(r)|\le\frac{1}{\beta}$ for~$r\ge0$, the iterated integrals of degree~$n$ are at most~$\frac{1}{n!}(\frac{\|U\|_1}{\beta})^n$. This gives a unique bounded solution and the first bound in~\eqref{eq:jost-bounds}. Let~$\varphi_1,\varphi_2$ belong to~$U_1,U_2$. Then~$\varphi_1-\varphi_2$ solves the equation for~$U_1$ in which the term~$1$ is replaced by~$-\int_{-\infty}^zI_\beta(z-z')(U_1-U_2)\varphi_2\,dz'$, and Gronwall's inequality gives the second bound. Letting~$z\to\infty$ in~\eqref{eq:volterra} we find~$\mathfrak a_U,\mathfrak b_U$, with
\begin{equation} \label{eq:ab-formulas}
 2i\beta(\mathfrak a_U-1)=-\int_\R U\varphi\,dz,\qquad 2i\beta\,\mathfrak b_U=\int_\R e^{2i\beta z}U\varphi\,dz\,.
\end{equation}
Finally~$(f_{U_1}f_{U_2}'-f_{U_1}'f_{U_2})'=(U_1-U_2)f_{U_1}f_{U_2}$. The Wronskian on the left vanishes at~$-\infty$ and tends to the left side of~\eqref{eq:reflection-identity} at~$+\infty$.
\end{proof}

If~$U$ is real, then~$\overline{f_U}$ is a solution too. The transfer matrix, which maps the coefficients of~$e^{i\beta z},e^{-i\beta z}$ on the left to those on the right, is therefore~$\big(\begin{smallmatrix}\mathfrak a_U&\overline{\mathfrak b_U}\\\mathfrak b_U&\overline{\mathfrak a_U}\end{smallmatrix}\big)$, and~$|\mathfrak a_U|^2-|\mathfrak b_U|^2=1$ by the constancy of the Wronskian. If~$U$ is also even, then~$f_U(-z)$ is a solution, equal to~$\mathfrak a_U\overline{f_U}+\mathfrak b_Uf_U$ by its behavior on the left. On the right its coefficient of~$e^{i\beta z}$ is zero. This gives~$\mathfrak a_U(\overline{\mathfrak b_U}+\mathfrak b_U)=0$, so~$\mathfrak b_U\in i\R$.

The potential~$U_0$ has no reflection. A direct computation shows
\begin{equation} \label{eq:reflectionless}
 f_{U_0}(z)=e^{i\beta z}\,\frac{i\beta-\tanh z}{i\beta+1},\qquad \mathfrak a_{U_0}=\frac{i\beta-1}{i\beta+1},\qquad \mathfrak b_{U_0}=0\,.
\end{equation}

We write~$\mathfrak a(\beta),\mathfrak b(\beta)$ for the numbers~$\mathfrak a_U,\mathfrak b_U$ of the potential~$U=U_\varsigma^\circ$. They determine the transfer matrix~$\mathsf M(k)$ of Hill's equation~\eqref{eq:hill} from~$\theta=-\frac{\pi}{2}$ to~$\theta=\frac{\pi}{2}$ for the vector~$(X,\frac{X'}{k})^t=(X,\frac{X_z}{\beta})^t$, where~$k=\varkappa\beta$. The waves~$e^{\pm i\beta z}$ have the vectors~$e^{\pm i\beta z}(1,\pm i)^t$, and~$\beta z=\mp\frac{\pi k}{2}$ at the two ends. In the basis~$(1,i)^t,(1,-i)^t$ the transfer matrix therefore becomes~$\big(\begin{smallmatrix}\mathfrak ae^{i\pi k}&\overline{\mathfrak b}\\\mathfrak b&\overline{\mathfrak a}e^{-i\pi k}\end{smallmatrix}\big)$. Passing to the standard basis and using~$\mathfrak b\in i\R$ we get
\begin{equation} \label{eq:gap-center}
 \mathsf M(k)=\begin{pmatrix}\operatorname{Re}(\mathfrak ae^{i\pi k})&\operatorname{Im}(\mathfrak ae^{i\pi k})\\-\operatorname{Im}(\mathfrak ae^{i\pi k})&\operatorname{Re}(\mathfrak ae^{i\pi k})\end{pmatrix}+\operatorname{Im}\mathfrak b\begin{pmatrix}0&1\\1&0\end{pmatrix}\,.
\end{equation}

\begin{lemma}\label{lem:transfer}
The functions~$\mathfrak a,\mathfrak b$ extend to continuously differentiable functions on~$[0,\infty)$ with~$\mathfrak a(0)=-1$. For absolute constants~$c,\beta_0>0$,
\begin{equation} \label{eq:transfer}
 |\mathfrak a'|+|\mathfrak b'|\le C,\qquad |\mathfrak b|\le C\varsigma\min\left(\beta,\frac{1}{\beta}\right),\qquad |\mathfrak b|\ge c\varsigma\beta\quad(0<\beta\le\beta_0)\,,
\end{equation}
where the first two bounds hold for all~$\beta>0$.
\end{lemma}

\begin{proof}
\emph{Step 1: Dependence on~$\beta$.} For~$U=U_\varsigma^\circ$ equation~\eqref{eq:volterra} defines~$\varphi(z,\beta)$ for all real~$\beta$, with~$I_0(r)=r$, and~$\varphi$ is smooth in~$\beta$. We claim
\begin{equation} \label{eq:phi-derivatives}
 |\partial_\beta^j\varphi(z,\beta)|\le C(1+|z|)^{j+1},\qquad 0\le j\le4\,,
\end{equation}
for all real~$\beta$. We have~$|\partial_\beta^iI_\beta(r)|\le(2r)^{i+1}$ for~$r\ge0$ and~$z-z'\le(1+|z|)(1+|z'|)$, and by~\eqref{eq:pulse-L1} the integrals~$\int(1+|z|)^n|U_\varsigma^\circ|\,dz$ are bounded by~$C_n$. For~$j=0$ we divide~\eqref{eq:volterra} by~$1+|z|$ and apply Gronwall's inequality with the weight~$(1+|z'|)^2|U_\varsigma^\circ(z')|$. For~$j\ge1$ the terms of the differentiated equation in which~$i\ge1$ derivatives fall on~$I_\beta$ are at most~$C(1+|z|)^{i+1}\int(1+|z'|)^{j+2}|U_\varsigma^\circ|\,dz'$ by induction, and Gronwall's inequality applies as before.

At~$\beta=0$ the function~$\varphi$ solves~$\varphi''+U_\varsigma^\circ\varphi=0$ and equals one for~$z\le-z_\varsigma$. By Lemma~\ref{lem:second-solution} it is~$P'(\theta)/|P'(\frac{\pi}{2})|$ for~$|z|\le z_\varsigma$, since~$P''$ vanishes at~$\theta=\pm\frac{\pi}{2}$, and it equals~$-1$ for~$z\ge z_\varsigma$. Hence~$\int U_\varsigma^\circ\varphi\,dz=-\int\varphi''\,dz=0$ at~$\beta=0$. By~\eqref{eq:phi-derivatives} the right sides of~\eqref{eq:ab-formulas} are smooth functions of~$\beta\in\R$ with bounded derivatives on~$|\beta|\le1$. They vanish at zero, so we can divide by~$\beta$. Thus~$\mathfrak a,\mathfrak b$ extend smoothly to~$\beta=0$ and~$|\mathfrak a'|+|\mathfrak b'|\le C$ on~$[0,1]$. For~$\beta\ge1$ this bound follows by differentiating~\eqref{eq:ab-formulas} and using~\eqref{eq:phi-derivatives}. For~$z\ge z_\varsigma$ and~$\beta=0$ we have~$-1=\varphi=\mathfrak a(0)+\mathfrak b(0)$.

\emph{Step 2: The upper bound for~$\mathfrak b$.} By~\eqref{eq:reflection-identity} with~$U_1=U_\varsigma^\circ$, $U_2=U_0$ and~\eqref{eq:reflectionless},
\begin{equation} \label{eq:b-integral}
 2i\beta\,\mathfrak b(\beta)=\frac{1}{i\beta-1}\int_\R(U_\varsigma^\circ-U_0)\,e^{2i\beta z}\varphi(z,\beta)(i\beta-\tanh z)\,dz\,.
\end{equation}
For~$\beta\ge1$ we have~$|i\beta-\tanh z|\le|i\beta-1|$ and~$|\varphi|\le C$ by~\eqref{eq:jost-bounds}. With~\eqref{eq:pulse-L1} this gives~$|\mathfrak b|\le\frac{C\varsigma}{\beta}$. The right side of~\eqref{eq:b-integral} is a smooth function of~$\beta\in\R$, whose derivatives of order at most four are bounded by~$C\varsigma$ on~$|\beta|\le1$ because of~\eqref{eq:pulse-L1} and~\eqref{eq:phi-derivatives}. It takes complex conjugate values at~$\beta$ and~$-\beta$, since~$\varphi(z,-\beta)=\overline{\varphi(z,\beta)}$, and it is real for~$\beta>0$, since~$\mathfrak b\in i\R$. So it is even, and by Step~1 it vanishes at~$\beta=0$. Taylor's formula yields
\begin{equation} \label{eq:b-cubic}
 \mathfrak b(\beta)=\mathfrak b'(0)\beta+O(\varsigma\beta^3),\qquad |\mathfrak b'(0)|\le C\varsigma,\qquad 0<\beta\le1\,.
\end{equation}
Hence~$|\mathfrak b|\le C\varsigma\beta$ on~$(0,1]$, $\mathfrak b(0)=0$ and~$\mathfrak a(0)=-1$.

\emph{Step 3: The slope at zero.} We show
\begin{equation} \label{eq:b-slope}
 \mathfrak b'(0)=\frac{i\pi\varkappa\alpha^2}{2(1+\alpha)(1+2\alpha)}\,.
\end{equation}
Since~$\alpha=\frac{2\varsigma}{1-2\varsigma}$ and~$\varkappa\varsigma$ is bounded above and below, this gives~$|\mathfrak b'(0)|\ge c\varsigma$, and by~\eqref{eq:b-cubic} the last bound in~\eqref{eq:transfer} holds for a small~$\beta_0$.

By~\eqref{eq:gap-center} we have~$2\operatorname{Im}\mathfrak b=\mathsf M_{12}+\mathsf M_{21}$. We fix~$p$ and compute the two entries to first order in~$k$ as~$k\to0$. The first column of~$\mathsf M$ belongs to the solution~$X$ with~$X=1$, $X'=0$ at~$-\frac{\pi}{2}$. It tends to~$-P'/P'(\frac{\pi}{2})$, since~$P''(\pm\frac{\pi}{2})=0$. We integrate~$(X'P'-XP'')'=-k^2XP'$ and use~$\av{(P')^2}_\theta=\frac{E}{\ell}$ and~$E=(1+\alpha)P'(\frac{\pi}{2})^2$ to obtain
\[ \mathsf M_{21}=\frac{X'(\frac{\pi}{2})}{k}=-\frac{k}{P'(\frac{\pi}{2})}\int_{-\frac{\pi}{2}}^{\frac{\pi}{2}}XP'\,d\theta=\pi k\,\frac{1+\alpha}{1+2\alpha}+o(k)\,. \]
The second column belongs to the solution with~$X=0$, $X'=k$ at~$-\frac{\pi}{2}$. Divided by~$k$ it tends to~$-\frac{1}{(1+\alpha)P'(\frac{\pi}{2})}(\alpha P+\theta P'+\frac{\pi}{2}P')$, which has the value~$-\frac{\pi}{1+\alpha}$ at~$\frac{\pi}{2}$. Hence~$\mathsf M_{12}=-\frac{\pi k}{1+\alpha}+o(k)$, and the sum of the two entries is~$\frac{\pi k\alpha^2}{(1+\alpha)(1+2\alpha)}+o(k)$. As~$k=\varkappa\beta$, this is~\eqref{eq:b-slope}.
\end{proof}

\subsection{The nearest complex singularity}

We return to the periodic potential~$U_\varsigma$ and continue it to complex~$z$. Let
\[ K_\varsigma=\int_0^{\frac{\pi}{2}}\cos^{-2\varsigma}\!v\,dv,\qquad C_\varsigma=\frac{2(1-\varsigma)}{(1-2\varsigma)^2}\,. \]
Since~$\cos v\ge1-\frac{2v}{\pi}$ on~$[0,\frac{\pi}{2}]$, we have~$\frac{\pi}{2}\le K_\varsigma\le\frac{\pi}{2(1-2\varsigma)}$. In particular~$0\le K_\varsigma-\frac{\pi}{2}\le C\varsigma$, and~$K_\varsigma<2$ for~$\varsigma\le\frac{1}{16}$. The potential~$U_0$ has a double pole at~$\frac{i\pi}{2}$. We show that the singularity of~$U_\varsigma$ nearest to the real axis lies at~$iK_\varsigma$, and we compare the two potentials after moving both singularities to the same point.

\begin{lemma}\label{lem:strip}
For every sufficiently large odd~$p$ the potential~$U_\varsigma$ extends holomorphically to the strip~$|\operatorname{Im}z|<K_\varsigma$, and this strip is maximal. For~$\beta\ge1$ and~$x\in\R$ put
\[ \widetilde U_\varsigma(x)=\frac{1}{\beta^2}U_\varsigma\left(iK_\varsigma+\frac{x-i}{\beta}\right){\bf1}_{|x|\le\beta z_\varsigma},\qquad \widetilde U_0(x)=\frac{1}{\beta^2}U_0\left(\frac{i\pi}{2}+\frac{x-i}{\beta}\right)\,. \]
As~$\beta\to\infty$ and~$\varsigma\to0$, with no relation between the two parameters, we have in~$L^1(\R,dx)$
\begin{equation} \label{eq:strip-limit}
 \widetilde U_0\longrightarrow-\frac{2}{(x-i)^2},\qquad \frac{\widetilde U_\varsigma-\widetilde U_0}{\varsigma}\longrightarrow-\frac{6}{(x-i)^2}\,.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: Continuation.} We invert the function~$F$ of~\eqref{eq:pulse}. Consider
\[ \vartheta(r)=\frac{1}{2\varsigma}\int_0^r(1-r'^{\,p+1})^{-\frac{1}{2}}\,dr' \]
for complex~$r$ outside the~$p+1$ half-lines~$e^{2\pi ij\varsigma}[1,\infty)$, $0\le j\le p$, with the root equal to one at~$r'=0$. The differential equation for~$F$ gives~$\vartheta(F(z))=z_\varsigma-z$ for~$0\le z\le z_\varsigma$. We determine the image of the sector~$0<\arg r<\pi\varsigma$. The function~$\vartheta$ is continuous on the closed sector, also at~$r=\infty$ because~$\frac{p+1}{2}>1$. On the boundary it behaves as follows.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=0.25em]
\item It maps~$[0,1]$ increasingly onto~$[0,z_\varsigma]$.
\item For~$r'>1$, approached from the sector, $1-r'^{\,p+1}$ is negative with argument~$-\pi$, so the integrand is~$i(r'^{\,p+1}-1)^{-\frac{1}{2}}$. The substitution~$r'=\cos^{-2\varsigma}v$ shows that~$\vartheta$ maps~$[1,\infty]$ increasingly onto the segment from~$z_\varsigma$ to~$z_\varsigma+iK_\varsigma$.
\item On~$\arg r=\pi\varsigma$ we have~$r^{p+1}\le0$, so~$\vartheta$ maps this half-line injectively into~$e^{i\pi\varsigma}[0,\infty)$. It starts at~$0$ and ends at~$\vartheta(\infty)=z_\varsigma+iK_\varsigma$.
\end{enumerate}
Thus~$\vartheta$ maps the boundary of the sector bijectively onto the boundary of the triangle with vertices~$0,z_\varsigma,z_\varsigma+iK_\varsigma$. By the argument principle it maps the sector conformally onto the interior of the triangle. The triangle has the angle~$\pi\varsigma=\frac{\pi}{p+1}$ at zero and a right angle at~$z_\varsigma$. Since~$\vartheta(\overline r)=\overline{\vartheta(r)}$ and~$\vartheta(e^{2\pi i\varsigma}r)=e^{2\pi i\varsigma}\vartheta(r)$, the function~$\vartheta$ maps the plane without the~$p+1$ half-lines bijectively onto the interior of a regular polygon with~$p+1$ sides and center zero. One side is~$z_\varsigma+i[-K_\varsigma,K_\varsigma]$, and since~$p+1$ is even, $-z_\varsigma+i[-K_\varsigma,K_\varsigma]$ is another one.

The inverse of~$\vartheta$ is holomorphic in the polygon, which contains the rectangle between these two sides by convexity. Hence~$F(z)=\vartheta^{-1}(z_\varsigma-z)$ continues~$F$ to~$0<\operatorname{Re}z<2z_\varsigma$, $|\operatorname{Im}z|<K_\varsigma$. By~(b) it has continuous real boundary values on~$i(-K_\varsigma,K_\varsigma)$. The reflection~$F(-\overline z)=\overline{F(z)}$ continues it to~$|\operatorname{Re}z|<2z_\varsigma$, and~$F(z+2z_\varsigma)=-F(z)$, which holds for real~$z$, to the strip~$|\operatorname{Im}z|<K_\varsigma$. So~$U_\varsigma=2(1-\varsigma)F^{p-1}$ is holomorphic in this strip. By~(b) the function~$F$ is positive on~$i(-K_\varsigma,K_\varsigma)$ and~$F(iy')\to\infty$ as~$y'\uparrow K_\varsigma$. Hence there is no larger strip.

\emph{Step 2: The potential near~$iK_\varsigma$.} There is an absolute constant~$\iota\in(0,1)$ such that, for all sufficiently small~$\varsigma$ and all~$w$ with~$|w|<\iota$ and~$\operatorname{Im}w<0$,
\begin{equation} \label{eq:strip-local}
\begin{aligned}
 &\left|U_0\big(\tfrac{i\pi}{2}+w\big)+\frac{2}{w^2}\right|\le C,\\
 &\left|U_\varsigma(iK_\varsigma+w)-U_0\big(\tfrac{i\pi}{2}+w\big)+\frac{C_\varsigma-2}{w^2}\right|\le C\varsigma\big(1+|\log|w||\big)\,.
\end{aligned}
\end{equation}
To prove this, let~$w\in-i(0,K_\varsigma)$ and~$f=\left(\frac{C_\varsigma}{U_\varsigma(iK_\varsigma+w)}\right)^{\frac{1}{2}}=\frac{1}{1-2\varsigma}F^{-\frac{p-1}{2}}>0$. We insert~$F_z^2=4\varsigma^2(1-F^{p+1})$, $\varsigma(p-1)=1-2\varsigma$ and~$\frac{p+1}{p-1}=1+\alpha=\frac{1}{1-2\varsigma}$ and obtain
\[ f_w^2=\big((1-2\varsigma)f\big)^{2+2\alpha}-1,\qquad f_{ww}=\big((1-2\varsigma)f\big)^{1+2\alpha}\,. \]
As~$w\to0$ we have~$f\to0$ and~$f_w\to i$, because~$f$ is positive and decreases to zero as~$iw\downarrow0$. Therefore
\begin{equation} \label{eq:pole-equation}
 f(w)=iw+\int_0^w(w-w')\big((1-2\varsigma)f(w')\big)^{1+2\alpha}\,dw'\,.
\end{equation}
Now consider this equation in the half-disk~$|w|<\iota$, $\operatorname{Im}w<0$, with integration along segments, for holomorphic functions with~$|f(w)-iw|\le\frac{1}{2}|w|$. Since~$\operatorname{Re}(iw)>0$, such functions have~$|\arg f|<\frac{2\pi}{3}$, and the principal power satisfies~$|f^{1+2\alpha}|\le C|w|$. The integral is at most~$C|w|^3$, and the right side is a contraction with respect to~$\sup\frac{|f|}{|w|}$ if~$\iota$ is small. On the imaginary axis the function~$f$ defined above satisfies~$|f-iw|\le\frac{1}{2}|w|$ for small~$|w|$, since~$f_w\to i$. By uniqueness it agrees there with the solution, which we also denote by~$f$. The identity theorem gives~$U_\varsigma(iK_\varsigma+w)=C_\varsigma f(w)^{-2}$ in the half-disk. All this also holds for~$\varsigma=\alpha=0$, where the solution is~$f_0(w)=i\sinh w$ and~$U_0(\frac{i\pi}{2}+w)=2f_0(w)^{-2}$.

From~\eqref{eq:pole-equation} we have~$|f-iw|\le C|w|^3$. Hence~$f^{-2}+w^{-2}=\frac{(f-iw)(f+iw)}{w^2f^2}$ is bounded, also for~$f_0$. This is the first bound in~\eqref{eq:strip-local}. Furthermore~$\big|\big((1-2\varsigma)f\big)^{1+2\alpha}-f\big|\le C\varsigma|w|(1+|\log|w||)$. Subtracting the equations for~$f$ and~$f_0$ we get
\[ |f(w)-f_0(w)|\le C\varsigma|w|^3\big(1+|\log|w||\big)+C\int_{[0,w]}|w-w'|\,|f(w')-f_0(w')|\,|dw'|\,, \]
and for small~$\iota$ the integral can be absorbed, so that~$|f-f_0|\le C\varsigma|w|^3(1+|\log|w||)$. The left side of the second bound in~\eqref{eq:strip-local} is the absolute value of
\[ (C_\varsigma-2)\big(f^{-2}+w^{-2}\big)+2\,\frac{(f_0-f)(f_0+f)}{f^2f_0^2}\,, \]
which is at most~$C\varsigma(1+|\log|w||)$.

\emph{Step 3: Comparison away from the singularity.} Fix~$\iota$ from Step~2. We claim that for~$\varsigma$ sufficiently small, $-K_\varsigma<\operatorname{Im}w<0$ and~$|\operatorname{Re}w|\ge\frac{\iota}{2}$,
\begin{equation} \label{eq:strip-far}
 \big|{\bf1}_{|\operatorname{Re}w|\le z_\varsigma}U_\varsigma(iK_\varsigma+w)-U_0\big(\tfrac{i\pi}{2}+w\big)\big|\le C\varsigma(1+|\operatorname{Re}w|)^2e^{-|\operatorname{Re}w|}\,.
\end{equation}
By the symmetry~$z\mapsto-\overline z$ we may assume~$s=\operatorname{Re}w>0$. The point~$z=iK_\varsigma+w$ lies on a vertical segment of length at most~$K_\varsigma<2$ which starts at the point~$s$ of the real axis.

First let~$\frac{\iota}{2}\le s\le\frac{c_1}{\varsigma}$ with a small constant~$c_1$. By~\eqref{eq:pulse} the real axis is parametrized by~$v$ with~$\frac{dv}{dz}=\cosh^{2\varsigma}v$, and~$0\le v-s\le4\varsigma s^2$ at the point~$s$, as in the proof of~\eqref{eq:pulse-L1}. We solve this equation along the vertical segment. As long as~$|v-z|\le\frac{s}{2}$, we have~$\operatorname{Re}v\ge\frac{s}{2}$, so
\[ \log\cosh v=v-\log2+\log(1+e^{-2v}) \]
is defined and at most~$C(1+s)$ in absolute value, and~$|\cosh^{2\varsigma}v-1|\le C\varsigma(1+s)$. Integration over the segment gives~$|v-z|\le C\varsigma s^2$, which is less than~$\frac{s}{2}$ if~$c_1$ is small. So the solution exists on the whole segment. By the identity theorem~$F(z)=\cosh^{-2\varsigma}v$ and~$U_\varsigma(z)=2(1-\varsigma)\cosh^{-2+4\varsigma}v$. Since~$|\cosh v|\ge ce^{\operatorname{Re}v}$ for~$\operatorname{Re}v\ge\frac{\iota}{4}$,
\[ |U_\varsigma(z)-U_0(v)|=2|\cosh v|^{-2}\,\big|(1-\varsigma)\cosh^{4\varsigma}v-1\big|\le C\varsigma(1+s)e^{-s}\,. \]
On the segment from~$v$ to~$\frac{i\pi}{2}+w$ the real part is at least~$\frac{s}{2}$ and~$|U_0'|\le Ce^{-s}$. Therefore~$|U_0(v)-U_0(\frac{i\pi}{2}+w)|\le Ce^{-s}(|v-z|+K_\varsigma-\frac{\pi}{2})\le C\varsigma(1+s)^2e^{-s}$, and~\eqref{eq:strip-far} holds.

Now let~$25\le s\le z_\varsigma$. On the vertical segment~$|\partial_{\operatorname{Im}z}F|=2\varsigma|1-F^{p+1}|^{\frac{1}{2}}\le3\varsigma$ as long as~$|F|\le1$. At the point~$s$ we have~$0\le F\le2^{2\varsigma}e^{-2\varsigma v}\le e^{-2\varsigma(s-1)}$, where~$2\varsigma(s-1)\le2$ by~\eqref{eq:quarter}. Hence on the segment
\[ |F|\le e^{-2\varsigma(s-1)}+6\varsigma\le e^{-2\varsigma(s-1)}(1+6e^2\varsigma)\le e^{-2\varsigma(s-24)}<1\,, \]
and this bound persists up to the point~$z$. It gives
\begin{equation} \label{eq:strip-decay}
 |U_\varsigma(z)|\le2|F|^{p-1}\le2e^{-2(1-2\varsigma)(s-24)}\le Ce^{-s}\qquad(25\le s\le z_\varsigma)\,.
\end{equation}
For~$s\ge\frac{c_1}{\varsigma}$, where~$\frac{c_1}{\varsigma}\ge25$ for small~$\varsigma$, both terms on the left of~\eqref{eq:strip-far} are therefore at most~$Ce^{-s}\le\frac{C}{c_1}\varsigma s\,e^{-s}$. This includes~$s>z_\varsigma$, where the first term is zero.

\emph{Step 4: The limits.} Let~$\beta\ge\frac{2}{\iota}$ and~$w=s-\frac{i}{\beta}$, $s\in\R$. For~$|s|\le\frac{\iota}{2}$ we use~\eqref{eq:strip-local}, where~$|\log|w||\le|\log|s||$. For~$|s|\ge\frac{\iota}{2}$ we use~\eqref{eq:strip-far}, $|C_\varsigma-2|\le C\varsigma$ and~$|U_0(\frac{i\pi}{2}+w)|=2|\sinh w|^{-2}\le2\sinh^{-2}s$. All bounds are integrable in~$s$, so
\[ \int_\R\left|U_0\big(\tfrac{i\pi}{2}+w\big)+\frac{2}{w^2}\right|ds\le C,\qquad \int_\R\left|{\bf1}_{|s|\le z_\varsigma}U_\varsigma(iK_\varsigma+w)-U_0\big(\tfrac{i\pi}{2}+w\big)+\frac{C_\varsigma-2}{w^2}\right|ds\le C\varsigma\,. \]
With~$x=\beta s$, $w=\frac{x-i}{\beta}$, $\frac{C_\varsigma-2}{\varsigma}=6+O(\varsigma)$ and~$\int_\R\frac{dx}{|x-i|^2}=\pi$ this becomes
\[ \left\|\widetilde U_0+\frac{2}{(x-i)^2}\right\|_1\le\frac{C}{\beta},\qquad \left\|\frac{\widetilde U_\varsigma-\widetilde U_0}{\varsigma}+\frac{6}{(x-i)^2}\right\|_1\le C\left(\varsigma+\frac{1}{\beta}\right)\,, \]
which proves~\eqref{eq:strip-limit}.
\end{proof}

The triangle in Step~1 gives~$K_\varsigma=z_\varsigma\tan\pi\varsigma$. In the variable~$\theta=\frac{z}{\varkappa}$ the maximal strip of~$\mathcal V$ has the half-width~$a_p=\frac{K_\varsigma}{\varkappa}$, and~$z_\varsigma=\frac{\pi\varkappa}{2}$. Hence
\[ a_p=\frac{\pi}{2}\tan\frac{\pi}{p+1}\,, \]
for every odd~$p\ge3$, because Step~1 holds for all these~$p$. We do not use this formula.

\subsection{Reflection on the shifted line}

If~$X$ solves~\eqref{eq:hill-scaled}, then~$f(x)=X(iK_\varsigma+\frac{x-i}{\beta})$ solves~$f''+(1+\widetilde U_\varsigma)f=0$ for~$|x|\le\beta z_\varsigma$. We apply Lemma~\ref{lem:left-normalized} to~$\widetilde U_\varsigma$ and~$\widetilde U_0$ with the frequency one in place of~$\beta$.

\begin{lemma}\label{lem:reflection}
There are absolute constants~$\beta_1\ge1$ and~$c>0$ such that~$|\mathfrak b_{\widetilde U_\varsigma}|\ge c\varsigma$ for all~$\beta\ge\beta_1$ and all sufficiently large odd~$p$.
\end{lemma}

\begin{proof}
By~\eqref{eq:reflectionless}, evaluated at~$z=\frac{i\pi}{2}+\frac{x-i}{\beta}$ and normalized,
\[ f_{\widetilde U_0}(x)=e^{ix}\,\frac{i\beta-\tanh z}{i\beta+1},\qquad \mathfrak a_{\widetilde U_0}=\frac{i\beta-1}{i\beta+1},\qquad \mathfrak b_{\widetilde U_0}=0\,. \]
The identity~\eqref{eq:reflection-identity} gives
\begin{equation} \label{eq:shifted-identity}
 2i\,\frac{i\beta-1}{i\beta+1}\,\frac{\mathfrak b_{\widetilde U_\varsigma}}{\varsigma}=\int_\R\frac{\widetilde U_\varsigma-\widetilde U_0}{\varsigma}\,f_{\widetilde U_\varsigma}f_{\widetilde U_0}\,dx\,.
\end{equation}
Let~$\beta\to\infty$ and~$\varsigma\to0$ independently. By~\eqref{eq:strip-limit} both potentials converge in~$L^1$ to~$-\frac{2}{(x-i)^2}$. The function
\[ f_*(x)=e^{ix}\left(1+\frac{i}{x-i}\right)=e^{ix}\frac{x}{x-i} \]
solves~$f''+\big(1-\frac{2}{(x-i)^2}\big)f=0$ and is normalized on the left. By~\eqref{eq:jost-bounds} the functions~$f_{\widetilde U_\varsigma},f_{\widetilde U_0}$ converge to~$f_*$ uniformly on~$\R$. The right side of~\eqref{eq:shifted-identity} therefore tends to
\[ -6\int_\R\frac{x^2e^{2ix}}{(x-i)^4}\,dx=-6\cdot\frac{2\pi i}{3!}\,\frac{d^3}{dx^3}\big(x^2e^{2ix}\big)\Big|_{x=i}=-6\cdot\frac{2\pi i}{6}\,(-4i)e^{-2}=-8\pi e^{-2}\,. \]
Hence~$\frac{1}{\varsigma}\mathfrak b_{\widetilde U_\varsigma}\to4\pi ie^{-2}$, and the lemma holds with~$c=2\pi e^{-2}$.
\end{proof}

\subsection{The instability intervals}\label{sec:choosing-intervals}

\begin{proof}[Proof of Theorem~\ref{prop:gaps}\textup{(i)}, \textup{(ii)}]
By Lemma~\ref{lem:strip} the maximal strip of~$\mathcal V$ has the half-width~$a_p=\frac{K_\varsigma}{\varkappa}$, so that~$a_pk=\beta K_\varsigma$. Throughout, $p$ is sufficiently large, and~$\mathfrak a,\mathfrak b$ are evaluated at~$\beta=\frac{k}{\varkappa}$.

\emph{Step 1: The centers.} Since~$|\mathfrak a|^2=1+|\mathfrak b|^2\ge1$, there is a continuous argument~$\vartheta(k)$ of~$\mathfrak ae^{i\pi k}$ with~$\vartheta(0)=\pi$. By~\eqref{eq:transfer} and~\eqref{eq:gap-center}
\begin{equation} \label{eq:phase-count}
 |\vartheta'(k)-\pi|\le\frac{C}{\varkappa},\qquad \|\partial_k\mathsf M(k)\|\le C\,.
\end{equation}
For large~$p$ and every integer~$n\ge2$ there is therefore a unique~$k^{(n)}>0$ with~$\vartheta(k^{(n)})=\pi n$, and
\begin{equation} \label{eq:center-spacing}
 k^{(n)}=(n-1)\big(1+O(\varkappa^{-1})\big),\qquad k^{(n+1)}-k^{(n)}=1+O(\varkappa^{-1})\,.
\end{equation}
Let~$\beta_0\le1$ and~$\beta_1$ be the constants of Lemmas~\ref{lem:transfer} and~\ref{lem:reflection}. We keep the numbers~$k^{(n)}$ with~$k^{(n)}\le\beta_0\varkappa$ or~$k^{(n)}\ge\beta_1\varkappa$ and denote them in increasing order by~$k_1<k_2<\dots$. For large~$p$ the first one is~$k_1=k^{(2)}$, and~$\frac{1}{2}\le k_1\le2$ by~\eqref{eq:center-spacing}. The differences~$k_{j+1}-k_j$ are at least~$\frac{1}{2}$. If~$k_j$ and~$k_{j+1}$ are neighbors in the full sequence, then~$\frac{k_{j+1}}{k_j}\le1+\frac{2}{k_j}\le5$. Otherwise~$\frac{k_{j+1}}{k_j}\le\frac{\beta_1\varkappa+2}{\beta_0\varkappa-2}\le\frac{2\beta_1}{\beta_0}$. This gives the absolute constant~$C_{\rm gap}$. At fixed~$p$ all~$k^{(n)}\ge\beta_1\varkappa$ are kept, so~$\frac{k_{j+1}}{k_j}\to1$.

\emph{Step 2: The widths.} Let~$\mathfrak b_j=\mathfrak b(\frac{k_j}{\varkappa})$ and~$w_j=\iota|\mathfrak b_j|$ with a small absolute constant~$\iota$, which is chosen in Step~3. The bound~$|\mathfrak b|\le\frac{C\varsigma}{\beta}$ gives~$w_j\le\frac{C}{k_j}$. For the finitely many~$k_j\le\beta_0\varkappa$ we have~$w_j\ge c_p>0$ by~\eqref{eq:transfer}. For~$k_j\ge\beta_1\varkappa$ we prove
\begin{equation} \label{eq:b-lower}
 |\mathfrak b_j|\ge c\varsigma e^{-2\beta K_\varsigma}=c\varsigma e^{-2a_pk_j},\qquad \beta=\frac{k_j}{\varkappa}\,.
\end{equation}
At~$k=k_j=k^{(n)}$ we have~$\mathfrak ae^{i\pi k}=(-1)^n|\mathfrak a|$, so that~\eqref{eq:gap-center} reads
\begin{equation} \label{eq:matrix-at-center}
 \mathsf M(k_j)=(-1)^n|\mathfrak a|I+\operatorname{Im}\mathfrak b_j\begin{pmatrix}0&1\\1&0\end{pmatrix}\,.
\end{equation}
We transport~\eqref{eq:hill-scaled} from~$-z_\varsigma$ to~$z_\varsigma$ along the other three sides of the rectangle with height~$K_\varsigma-\frac{1}{\beta}$. Let~$\mathsf V$ be the transfer matrix in the coordinates~$(X,\frac{X_z}{\beta})$ along the vertical side at~$-z_\varsigma$. By periodicity it is also the one at~$z_\varsigma$. The potential is holomorphic in the rectangle, so the transfer matrix along the upper side is
\[ \mathsf V\mathsf M(k_j)\mathsf V^{-1}=(-1)^n|\mathfrak a|I+\operatorname{Im}\mathfrak b_j\,\mathsf V\begin{pmatrix}0&1\\1&0\end{pmatrix}\mathsf V^{-1}\,. \]
On the vertical side the coefficient matrix has norm at most~$\beta+\frac{|U_\varsigma|}{\beta}$, and~$U_\varsigma$ is bounded there by~\eqref{eq:strip-decay} and evenness. Hence~$\|\mathsf V\|+\|\mathsf V^{-1}\|\le Ce^{\beta K_\varsigma}$. On the upper side we pass at both ends to the coefficients of~$e^{ix},e^{-ix}$, where~$x=\beta\operatorname{Re}z$. This changes a multiple of the identity into a diagonal matrix, and the other term by bounded factors. The entry in row two and column one is~$\mathfrak b_{\widetilde U_\varsigma}$, so~$|\mathfrak b_{\widetilde U_\varsigma}|\le Ce^{2\beta K_\varsigma}|\mathfrak b_j|$, and Lemma~\ref{lem:reflection} gives~\eqref{eq:b-lower}. This completes the proof of~\eqref{eq:gaps}.

\emph{Step 3: Instability.} At~$k_j=k^{(n)}$ put~$\mathsf S_0=\pm\big(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\big)$ with the sign of~$(-1)^n\operatorname{Im}\mathfrak b_j$. Then~$\mathsf S_0^2=I$, and by~\eqref{eq:matrix-at-center}
\[ \mathsf M(k_j)=(-1)^n\Big((1+|\mathfrak b_j|^2)^{\frac{1}{2}}I+|\mathfrak b_j|\mathsf S_0\Big)\,. \]
For large~$p$ we have~$|\mathfrak b_j|\le C\varsigma\le\frac{1}{10}$, hence
\[ \mathsf M(k_j)^t\mathsf S_0\mathsf M(k_j)-\mathsf S_0=2|\mathfrak b_j|(1+|\mathfrak b_j|^2)^{\frac{1}{2}}I+2|\mathfrak b_j|^2\mathsf S_0\ge\frac{3}{2}|\mathfrak b_j|I\,. \]
By~\eqref{eq:phase-count} we can choose~$\iota$ so small that~$\|\mathsf M(k)-\mathsf M(k_j)\|\le\frac{1}{4}|\mathfrak b_j|$ for~$|k-k_j|\le4w_j$, that these intervals are disjoint, and that~$k\ge\frac{1}{4}$ on them. Both matrices have norm less than two, so
\begin{equation} \label{eq:form-increment}
 \mathsf M(k)^t\mathsf S_0\mathsf M(k)-\mathsf S_0\ge\frac{1}{2}|\mathfrak b_j|I,\qquad |k-k_j|\le4w_j\,.
\end{equation}
If~$|\operatorname{tr}\mathsf M(k)|\le2$, then~$\mathsf M(k)$ has an eigenvalue of modulus one, since its determinant is one, and for a corresponding eigenvector~$\mathbf e$ we have~$\mathbf e^*(\mathsf M^t\mathsf S_0\mathsf M-\mathsf S_0)\mathbf e=0$. This contradicts~\eqref{eq:form-increment}. Thus the interval~$|k-k_j|\le4w_j$ lies in an instability interval, and~(i) is proved.

\emph{Step 4: The form~$S$.} We construct~$S$ on~$|k-k_j|\le4w_j$. Let~$\mathsf F_k(\theta)$ solve~$\partial_\theta\mathsf F_k=\mathsf A\mathsf F_k$ with~$\mathsf F_k(-\frac{\pi}{2})=I$. Then~$\mathsf F_k(\frac{\pi}{2})=\mathsf M(k)$ and~$\det\mathsf F_k=1$. Let~$\chi$ be a fixed smooth nondecreasing function with~$\chi=0$ for~$\theta\le-\frac{\pi}{4}$ and~$\chi=1$ for~$\theta\ge\frac{\pi}{4}$. For~$|\theta|\le\frac{\pi}{2}$ we interpolate between~$\mathsf S_0$ and~$\mathsf M^t\mathsf S_0\mathsf M$ by
\[ \mathsf R(\theta,k)=(1-\chi)\Big(\mathsf S_0+\frac{|\mathfrak b_j|}{40}\big(\theta+\tfrac{\pi}{2}\big)I\Big)+\chi\,\mathsf M^t\Big(\mathsf S_0+\frac{|\mathfrak b_j|}{40}\big(\theta-\tfrac{\pi}{2}\big)I\Big)\mathsf M\,, \]
and define~$S=(\mathsf F_k^{-1})^t\,\mathsf R\,\mathsf F_k^{-1}$. We compute
\[ \mathsf R_\theta=\frac{|\mathfrak b_j|}{40}\big((1-\chi)I+\chi\mathsf M^t\mathsf M\big)+\chi'\Big(\mathsf M^t\mathsf S_0\mathsf M-\mathsf S_0-\frac{|\mathfrak b_j|}{40}\big((\tfrac{\pi}{2}-\theta)\mathsf M^t\mathsf M+(\theta+\tfrac{\pi}{2})I\big)\Big)\,. \]
Since~$\|\mathsf M\|\le2$ and~$\det\mathsf M=1$, we have~$\frac{1}{4}I\le\mathsf M^t\mathsf M\le4I$. By~\eqref{eq:form-increment} the factor of~$\chi'$ is at least~$(\frac{1}{2}-\frac{\pi}{10})|\mathfrak b_j|I\ge0$, and hence~$\mathsf R_\theta\ge\frac{|\mathfrak b_j|}{160}I$. Therefore
\[ S_\theta+\mathsf A^tS+S\mathsf A=(\mathsf F_k^{-1})^t\,\mathsf R_\theta\,\mathsf F_k^{-1}\ge\frac{|\mathfrak b_j|}{160\,\|\mathsf F_k\|^2}I\,. \]

\emph{Step 5: Periodicity and bounds.} By the periodicity of~$\mathsf A$ we have~$\mathsf F_k(\theta+\pi)=\mathsf F_k(\theta)\mathsf M$. For~$\theta$ near~$-\frac{\pi}{2}$ both~$S(\theta,k)$ and the formula for~$S(\theta+\pi,k)$ are therefore equal to
\[ (\mathsf F_k(\theta)^{-1})^t\Big(\mathsf S_0+\frac{|\mathfrak b_j|}{40}\big(\theta+\tfrac{\pi}{2}\big)I\Big)\mathsf F_k(\theta)^{-1}\,. \]
So the extension of~$S$ with period~$\pi$ is smooth. It is real and symmetric.

It remains to bound~$\mathsf F_k$ at fixed~$p$ for~$k\ge\frac{1}{4}$ and~$|\theta|\le\frac{\pi}{2}$. The entries~$\pm k$ of~$\mathsf A$ form a skew-symmetric matrix, so~$|\partial_\theta|\mathbf e|^2|\le\frac{2\mathcal V}{k}|\mathbf e|^2\le8\|\mathcal V\|_\infty|\mathbf e|^2$ for every solution of~$\mathbf e_\theta=\mathsf A\mathbf e$. Thus~$\mathsf F_k(\theta)\mathsf F_k(\theta')^{-1}$ is bounded by~$C_p$ for all~$\theta,\theta'$, which together with~$|\mathfrak b_j|=\frac{w_j}{\iota}$ proves~\eqref{eq:gap-form}. All derivatives of~$\mathsf A$ in~$k$ of positive order are bounded for~$k\ge\frac{1}{4}$. We differentiate the equation for~$\mathsf F_k$ in~$k$ and use variation of constants. By induction every derivative of~$\mathsf F_k$ in~$k$ is bounded, uniformly in~$k\ge\frac{1}{4}$, and the same holds for~$\mathsf F_k^{-1}$, which has the same entries up to order and sign, and for~$\mathsf M$. Since~$\mathsf S_0$ and~$|\mathfrak b_j|$ do not depend on~$k$, the matrix~$S$ and its derivatives in~$k$ are bounded uniformly in~$j$. A derivative in~$\theta$ can be expressed by the equation for~$\mathsf F_k$ and costs a factor~$C_p(1+k)$. This proves~(ii).
\end{proof}

\subsection{The current}\label{sec:current}

For a solution~$X$ of~\eqref{eq:hill} let~$Y=\frac{X'}{k}$. With~$\mathsf J=\frac{1}{2i}\big(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\big)$ we have
\[ \mathsf A^*\mathsf J+\mathsf J\mathsf A=0,\qquad \binom XY^*\mathsf J\binom XY=\operatorname{Im}(\overline XY)=\frac{1}{k}\operatorname{Im}(\overline XX')\,. \]
Hence this quantity, the current of~$X$, is constant in~$\theta$. It distinguishes the two directions of propagation.

\begin{lemma}[Current]\label{lem:current}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item Let~$k>0$, let~$X$ solve~\eqref{eq:hill} and put~$Y=\frac{X'}{k}$. If~$|X|^2$, $|Y|^2$ and~$\overline XY$ have period~$2\pi$, then
\[ \av{|Y|^2}_\theta=\Big\langle\Big(1+\frac{\mathcal V}{k^2}\Big)|X|^2\Big\rangle_\theta,\qquad \frac{\mathsf J\,\partial_k\mathsf A}{i}=\frac{1}{2}\operatorname{diag}\left(1-\frac{\mathcal V}{k^2},1\right)\,. \]
Consequently the quadratic form of~$\frac{1}{i}\mathsf J\,\partial_k\mathsf A$ at the vector~$(X,Y)^t$ has the mean~$\av{|X|^2}_\theta$.
\item There is an absolute constant~$C$ such that for all sufficiently large odd~$p$, all~$k\ge k_-=\frac{1}{8}$ and every solution~$X$ of~\eqref{eq:hill} on~$[0,2\pi]$
\begin{equation} \label{eq:current-bound}
 \frac{1}{k}\big|\operatorname{Im}(\overline XX')\big|\le C\int_0^{2\pi}|X|^2\,d\theta\,.
\end{equation}
\end{enumerate}
\end{lemma}

The constant in~\eqref{eq:current-bound} does not depend on~$p$, although the maximum of~$\mathcal V$ tends to infinity with~$p$.

\begin{proof}
The equation gives
\begin{equation} \label{eq:product-derivative}
 \frac{1}{k}(\overline XY)'=|Y|^2-\left(1+\frac{\mathcal V}{k^2}\right)|X|^2\,.
\end{equation}
Integration over a period proves the first identity in~(i). The second one follows by multiplication, and the last assertion is the combination of the two.

For~(ii) let~$p$ be so large that~$|P'|\le|P'(\frac{\pi}{2})|\le1$, see Lemma~\ref{lem:second-solution}. For~$|\theta-\frac{\pi}{2}|\le\frac{1}{2}$ we then have~$|P|\le\frac{1}{2}$ and~$0\le\mathcal V\le p2^{1-p}\le1$. Let~$0\le\chi\le1$ be a fixed smooth function which is supported in this interval and equal to one for~$|\theta-\frac{\pi}{2}|\le\frac{1}{4}$. We multiply~\eqref{eq:product-derivative} by~$\chi^2$ and integrate by parts. The real part is
\[ \int\chi^2|Y|^2\,d\theta=\int\chi^2\left(1+\frac{\mathcal V}{k^2}\right)|X|^2\,d\theta-\frac{2}{k}\operatorname{Re}\int\chi\chi'\,\overline XY\,d\theta\,. \]
The last term is at most~$\frac{1}{2}\int\chi^2|Y|^2+\frac{2}{k^2}\int(\chi')^2|X|^2$. Since~$k\ge\frac{1}{8}$, it follows that~$\int\chi^2|Y|^2\le C\int_0^{2\pi}|X|^2$. The current is constant, so by the Cauchy--Schwarz inequality
\[ |\operatorname{Im}(\overline XY)|\int\chi^2\,d\theta\le\left(\int\chi^2|X|^2\,d\theta\right)^{\frac{1}{2}}\left(\int\chi^2|Y|^2\,d\theta\right)^{\frac{1}{2}}\le C\int_0^{2\pi}|X|^2\,d\theta\,. \qedhere \]
\end{proof}

\subsection{Two traveling solutions near zero}\label{sec:small-hill}

The matrix~$\mathsf A$ is singular at~$k=0$. We remove the singularity by using the two solutions of Lemma~\ref{lem:second-solution} as a basis.

\begin{lemma}\label{lem:regular-frame}
Let~$E$ be the constant of Lemma~\ref{lem:second-solution}, and put
\[ \mathsf Q(\theta,k)=\begin{pmatrix}P'&k\alpha P\\[0.4ex]\frac{P''}{k}&(1+\alpha)P'\end{pmatrix},\qquad \mathsf A_0(\theta,k)=\frac{1}{E}\begin{pmatrix}k\alpha PP'&E+k^2\alpha^2P^2\\-(P')^2&-k\alpha PP'\end{pmatrix}\,. \]
For~$k>0$,
\begin{equation} \label{eq:regular-change}
 \mathsf Q_\theta=\mathsf A\mathsf Q-k\mathsf Q\mathsf A_0,\qquad \mathsf Q^*\mathsf J\mathsf Q=E\,\mathsf J\,.
\end{equation}
For every sufficiently large odd~$p$ there are a smooth function~$\nu$ on~$[0,k_-]$ and a smooth invertible matrix~$\Psi_0(\theta,k)$ on~$\R\times[0,k_-]$, of period~$\pi$ in~$\theta$ and with complex conjugate columns, such that
\begin{equation} \label{eq:frame-zero}
 \partial_\theta\Psi_0=k\mathsf A_0\Psi_0-\Psi_0\operatorname{diag}(i\nu,-i\nu),\qquad E\,\Psi_0^*\mathsf J\Psi_0=\operatorname{diag}(1,-1)\,,
\end{equation}
\begin{equation} \label{eq:frame-at-zero}
 \Psi_0(\theta,0)=\frac{1}{\sqrt{E\nu'(0)}}\begin{pmatrix}1&1\\i\nu'(0)&-i\nu'(0)\end{pmatrix},\qquad \nu(0)=0,\qquad \nu'(0)=\frac{1}{\sqrt\ell}\,.
\end{equation}
For~$0<k\le k_-$ the matrix~$\Psi=\mathsf Q\Psi_0$ satisfies~\eqref{eq:frame}, and~$|\nu'-1|\le C\alpha$ on~$[0,k_-]$ with an absolute constant~$C$.
\end{lemma}

Only~$\mathsf Q$ is singular at~$k=0$, and only in its second row. The mean identity in~\eqref{eq:frame} contains the first row and therefore holds for~$0\le k\le k_-$. The lemma contains Theorem~\ref{prop:gaps}(iii).

\begin{proof}
\emph{Step 1: The change of variables.} From~$P'''=-\mathcal VP'$, $\mathcal VP=-pP''$ and~$\alpha p=2+\alpha$ we get
\[ \mathsf A\mathsf Q-\mathsf Q_\theta=\begin{pmatrix}0&kP'\\-kP'&P''-k^2\alpha P\end{pmatrix}\,. \]
Since~$\det\mathsf Q=E$, multiplication by~$\mathsf Q^{-1}$ from the left gives~$k\mathsf A_0$. The second identity in~\eqref{eq:regular-change} holds for every real matrix with determinant~$E$. The matrix~$\mathsf A_0$ is real and polynomial in~$k$, and has period~$\pi$ in~$\theta$ and trace zero.

\emph{Step 2: The reduced evolution.} Let~$\mathsf F(\theta,k)$ solve~$\mathsf F_\theta=k\mathsf A_0\mathsf F$ with~$\mathsf F(0,k)=I$. It is real and smooth in~$(\theta,k)$, also at~$k=0$, and has determinant one. As~$p\to\infty$ the matrix~$\mathsf A_0$ is close to~$2i\mathsf J=\big(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\big)$. Indeed, $0\le1-\frac{(P')^2}{E}$ has the integral~$\pi(1-\frac{1}{\ell})\le2\pi\alpha$ over~$[0,\pi]$, and the other entries of the difference are at most~$C\alpha$ by Lemma~\ref{lem:second-solution}. Hence~$\int_0^\pi\|\mathsf A_0-2i\mathsf J\|\,d\theta\le C\alpha$. We have~$(2i\mathsf J)^2=-I$, so~$e^{2ik\theta\mathsf J}=\cos(k\theta)I+\sin(k\theta)\,2i\mathsf J$, and variation of constants gives
\begin{equation} \label{eq:reduced-evolution}
 \|\mathsf F(\theta,k)-e^{2ik\theta\mathsf J}\|\le C\alpha k,\qquad 0\le\theta\le\pi,\quad 0\le k\le k_-\,.
\end{equation}

\emph{Step 3: The exponent.} Write~$\mathsf F(\pi,k)=f(k)I+k\mathsf D(k)$, where~$f$ is half the trace and~$\mathsf D$ has trace zero. Since~$\mathsf F(\pi,0)=I$, the matrix~$\mathsf D$ is smooth on~$[0,k_-]$. By~\eqref{eq:reduced-evolution} at~$\theta=\pi$ we have, uniformly in~$k$,
\[ f=\cos\pi k+O(\alpha),\qquad \mathsf D=\frac{\sin\pi k}{k}\,2i\mathsf J+O(\alpha)\,, \]
and~$\frac{\sin\pi k}{k}\ge3$ on~$[0,k_-]$. For large~$p$ the numbers~$f$, $\mathsf D_{12}$ and~$\det\mathsf D$ are therefore bounded below by positive constants. Let~$\varphi=(\det\mathsf D)^{\frac{1}{2}}$. The determinant of~$\mathsf F(\pi,k)$ is~$f^2+k^2\varphi^2=1$. Thus~$0\le k\varphi<1$, and
\[ \nu(k)=\frac{1}{\pi}\arcsin(k\varphi(k)) \]
is smooth on~$[0,k_-]$ with~$f+ik\varphi=e^{i\pi\nu}$. Since~$\mathsf D^2=-\varphi^2I$, the vector~$\mathbf e=(\mathsf D_{12},-\mathsf D_{11}+i\varphi)^t$ satisfies~$\mathsf D\mathbf e=i\varphi\mathbf e$ and hence~$\mathsf F(\pi,k)\mathbf e=e^{i\pi\nu}\mathbf e$. At~$k=0$ we have
\[ \mathsf D(0)=\int_0^\pi\mathsf A_0(\theta,0)\,d\theta=\pi\begin{pmatrix}0&1\\-\frac{1}{\ell}&0\end{pmatrix},\qquad \nu'(0)=\frac{\varphi(0)}{\pi}=\frac{1}{\sqrt\ell},\qquad\mathbf e=\pi\binom{1}{i\nu'(0)}\,. \]

\emph{Step 4: The matrix~$\Psi_0$.} Its first column is
\[ \Psi_{0,+}=(E\,\mathsf D_{12}\varphi)^{-\frac{1}{2}}\,e^{-i\nu\theta}\,\mathsf F(\theta,k)\mathbf e\,, \]
and the second is the complex conjugate. The columns are smooth, and they have period~$\pi$ because~$\mathsf F(\theta+\pi,k)=\mathsf F(\theta,k)\mathsf F(\pi,k)$. The first equation in~\eqref{eq:frame-zero} follows from~$\mathsf F_\theta=k\mathsf A_0\mathsf F$. For the normalization we use~$\mathsf F^*\mathsf J\mathsf F=\mathsf J$ and~$\mathbf e^*\mathsf J\mathbf e=\mathsf D_{12}\varphi$, while~$\mathbf e^t\mathsf J\mathbf e=0$ since~$2i\mathsf J$ is real and skew-symmetric. In particular~$\Psi_0$ is invertible. At~$k=0$ we have~$\mathsf F=I$, which gives~\eqref{eq:frame-at-zero}.

\emph{Step 5: The matrix~$\Psi$.} Let~$k>0$ and~$\Psi=\mathsf Q\Psi_0$. The first two equations in~\eqref{eq:frame} follow from~\eqref{eq:regular-change} and~\eqref{eq:frame-zero}, and~$\Psi$ changes its sign under~$\theta\mapsto\theta+\pi$ since~$\mathsf Q$ does. Let~$\Psi_+$ be the first column. We differentiate its equation in~$k$ and use~$\mathsf A^*\mathsf J+\mathsf J\mathsf A=0$ and~$\Psi_+^*\mathsf J\Psi_+=1$ to get
\[ \partial_\theta(\Psi_+^*\mathsf J\,\partial_k\Psi_+)=\Psi_+^*\mathsf J(\partial_k\mathsf A)\Psi_+-i\nu'\,. \]
The left side has mean zero. The function~$e^{i\nu\theta}\Psi_+$ is a solution vector of~\eqref{eq:hill}, and its products are those of~$\Psi_+$, hence periodic. So Lemma~\ref{lem:current}(i) gives~$\nu'=\av{|(\Psi_+)_1|^2}_\theta$. The second column is the complex conjugate and has the same mean.

Finally we estimate this mean. The vector~$(1,i)^t$ is an eigenvector of~$2i\mathsf J$ with eigenvalue~$i$, and~$\mathbf e=\frac{\sin\pi k}{k}(1,i)^t+O(\alpha)$. By~\eqref{eq:reduced-evolution} we get~$\Psi_{0,+}=E^{-\frac{1}{2}}e^{i(k-\nu)\theta}(1,i)^t+O(\alpha)$ for~$0\le\theta\le\pi$. Therefore
\[ |(\Psi_+)_1|^2=\big|P'(\Psi_{0,+})_1+k\alpha P(\Psi_{0,+})_2\big|^2=\frac{(P')^2}{E}+O(\alpha)\,, \]
and~$\nu'=\frac{1}{\ell}+O(\alpha)=1+O(\alpha)$ by Lemma~\ref{lem:second-solution}. At~$k=0$ this follows by continuity.
\end{proof}
\section{Tools}\label{app:tools}

Each of the five subsections first states what the other sections cite, and the proofs can be skipped. Section~\ref{sec:averages} is also used in Sections~\ref{sec:cauchy} and~\ref{sec:heat-proof}, and Section~\ref{sec:weyl} in Section~\ref{sec:defect}.

\subsection{Averages and commutators}\label{sec:averages}

\subsubsection*{The rotation fields}
Let~$S_J\subset\R^3$ be the round sphere of radius~$J$ with points~$\omega$, and let~$\mathbf e_i$ be the coordinate unit vectors of~$\R^3$. In this subsection~$J\ge1$ is arbitrary. The rotations about the coordinate axes give the vector fields
\begin{equation} \label{eq:rotation-frame}
 X_i=\frac{1}{J}(\mathbf e_i\times\omega)\cdot\nabla_\omega,\quad i=1,2,3,\qquad \sum_i(X_if)^2=|\nabla_\omega f|^2,\qquad \sum_iX_i^2f=\Delta_\omega f\,.
\end{equation}
They are divergence free, hence skew in~$L^2(S_J)$. Every tangent vector~$v$ satisfies~$v=\sum_i\langle v,X_i\rangle X_i$, which implies the two identities. The brackets~$[X_i,X_j]$ are combinations of the~$X_i$ with constant coefficients of size at most one, and all covariant derivatives of the~$X_i$ are bounded uniformly in~$J\ge1$.

In Sections~\ref{sec:interior} and~\ref{sec:phase-wave} we measure lengths on~$S_J$ in units of~$\eps$, that is, we use the fields~\eqref{eq:rotation-frame} of the sphere of radius~$\frac{J}{\eps}$. On~$S_J$ they are~$X_i=\frac{\eps}{J}(\mathbf e_i\times\omega)\cdot\nabla_\omega$, with~$\sum_i(X_if)^2=\eps^2|\nabla_\omega f|^2$ and~$\sum_iX_i^2=\eps^2\Delta_\omega$.

\subsubsection*{Averages}
An average over short translations commutes with constant-coefficient operators, but not with a variable coefficient. The commutator is small and absorbs one derivative. Section~\ref{sec:interior} needs this with constants which do not depend on the radius of the sphere.

Let~$\mathcal Z$ be a product of lines, circles and at most one sphere~$S_J$, with the product measure. The fields~$X_i$ on~$\mathcal Z$ are the derivatives in orthonormal directions on the flat factors and the rotation fields on the sphere. They are skew in~$L^2(\mathcal Z)$. We define the norms of~$C^n(\mathcal Z)$ and~$H^n(\mathcal Z)$ by the words in the~$X_i$ of length at most~$n$.

We average over all rotations of the sphere and over the translations along some constant vector fields of length at most one on the flat factors, for example along a single direction of a torus. In the rest of this subsection only these vector fields and the rotation fields are denoted by~$X_i$. Let~$\mathcal G$ be the product of the translation groups~$\R$ and of~$SO(3)$ with its invariant measure~$dg$, and let~$U_gf=f\circ g^{-1}$ for~$g\in\mathcal G$. Fix an even nonnegative function~$\varphi\in C_c^\infty(-1,1)$ with~$\varphi\ne0$. For a width~$0<\varsigma\le1$ put
\[ \Pi_\varsigma=\int_{\mathcal G}\varphi_\varsigma(g)\,U_g\,dg\,,\qquad\int_{\mathcal G}\varphi_\varsigma\,dg=1\,, \]
where~$\varphi_\varsigma$ is a constant times the product of the functions~$\varphi(\frac{t_i}{\varsigma})$ of the translations by~$t_iX_i$ and of~$\varphi(\frac{J\vartheta}{\varsigma})$ with the angle~$\vartheta\in[0,\pi]$ of the rotation.

\begin{lemma}[Averages]\label{lem:averages}
Let~$\Pi=\Pi_\varsigma$. The constants~$C$ depend only on~$\varphi$ and on the number of the fields.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item The operator~$\Pi$ is a self-adjoint contraction of~$L^2(\mathcal Z)$. It commutes with all~$X_i$, with the derivatives in all flat directions and with~$\Delta_\omega$. Moreover~$\|X_i\Pi f\|_2\le\frac{C}{\varsigma}\|f\|_2$ and~$\|(\Pi-1)f\|_2\le C\varsigma\sum_i\|X_if\|_2$.
\item Let~$B$ be a bounded operator on~$L^2(\mathcal Z)$ whose commutators~$[X_i,B]$ are bounded. Then
\begin{equation} \label{eq:average-commutator}
 \|[\Pi,B]\|\le C\varsigma\sum_i\|[X_i,B]\|,\qquad
 \|[\Pi,B]X_j\|+\|X_j[\Pi,B]\|\le C\sum_i\|[X_i,B]\|
\end{equation}
for the norms of operators on~$L^2(\mathcal Z)$.
\item Let~$w>0$ satisfy~$|X_iw|\le\beta w$ for all~$i$ with some~$\beta\le1$. Then the norm of~$w\Pi w^{-1}-\Pi$ is at most~$C\beta\varsigma$, and its norm after composition with~$X_j$ on either side is at most~$C\beta$. If also~$|X_iX_l\log w|\le\beta$ for all~$i,l$, the commutators~$[X_l,w\Pi w^{-1}]$ satisfy the same two bounds.
\item Let~$\Pi_\varsigma^{\HH}$ be the product of averages of width~$\varsigma$ along constant fields~$X_i$ on flat factors and of the operator on~$\HH^3$ which preserves constants and whose kernel is a constant times~$\varphi(\frac{\dist(x,x')}{\varsigma})$. This is a self-adjoint contraction of~$L^2$. It commutes with the isometries of~$\HH^3$ and with the derivatives in all flat directions, and satisfies the bounds in~(i) with~$\nabla_{\HH^3}$ in place of the~$X_i$ on the sphere. Let~$a$ be a bounded function with~$|\nabla_{\HH^3}a|+\sum_i|X_ia|\le\varpi_0$, where the function~$\varpi_0>0$ varies on unit balls by at most a bounded factor. Then
\begin{equation} \label{eq:hyperbolic-average}
 \big|[\Pi_\varsigma^{\HH},a]f\big|\le C\varsigma\varpi_0\,\Pi_\varsigma^1|f|,\qquad
 \big|[\Pi_\varsigma^{\HH},a]Xf\big|+\big|X[\Pi_\varsigma^{\HH},a]f\big|\le C\varpi_0\,\Pi_\varsigma^1|f|\,.
\end{equation}
Here~$X$ is one of the~$X_i$ or a vector field on~$\HH^3$ which is bounded by one together with its first derivatives, and~$\Pi_\varsigma^1$ is the operator~$\Pi_\varsigma^{\HH}$ with~${\bf1}_{(-1,1)}$ in place of~$\varphi$.
\end{enumerate}
\end{lemma}

In~(ii) the operator~$B$ can be the multiplication by a bounded function~$a$ with bounded derivatives, and then~$[X_i,B]$ is the multiplication by~$X_ia$. The operator~$\Pi_\varsigma^1$ is bounded in~$L^2$, also with a weight which varies on unit balls by at most a bounded factor.

\begin{proof}
The function~$\varphi_\varsigma$ is invariant under~$g\mapsto g^{-1}$ and under conjugation, and it has mass one. This gives the first two sentences of~(i). For the generator~$X_i$ let~$g_t$ be the one-parameter group with~$\frac{d}{dt}U_{g_t}f=X_iU_{g_t}f$, and let~$L_i$ be the derivative of functions of~$g\in\mathcal G$ along~$gg_t$ at~$t=0$. Then
\[ L_iU_g=U_gX_i,\qquad \int_{\mathcal G}|L_i\varphi_\varsigma|\,dg\le\frac{C}{\varsigma}\,, \]
for the rotations because~$|L_i\vartheta|\le\frac{1}{J}$. Integration by parts in~$g$ gives the bound for~$\Pi X_i=X_i\Pi$. On the support of~$\varphi_\varsigma$ we have~$g=g_1$ for a one-parameter group~$g_t$ with generator~$\sum_is_iX_i$, $|s_i|\le\varsigma$. Hence~$\|U_gf-f\|_2\le\varsigma\sum_i\|X_if\|_2$, which proves~(i), and in the same way
\begin{equation} \label{eq:translated-operator}
 \big\|U_gBU_g^{-1}-B\big\|\le\varsigma\sum_i\|[X_i,B]\|,\qquad L_j\big(U_gBU_g^{-1}\big)=U_g[X_j,B]U_g^{-1}\,.
\end{equation}

Since~$[\Pi,B]=\int\varphi_\varsigma(U_gBU_g^{-1}-B)U_g\,dg$, the first bound in~\eqref{eq:average-commutator} follows. We replace~$U_gX_j$ by~$L_jU_g$ and integrate by parts,
\[ [\Pi,B]X_j=-\int_{\mathcal G}\Big((L_j\varphi_\varsigma)\big(U_gBU_g^{-1}-B\big)+\varphi_\varsigma\,U_g[X_j,B]U_g^{-1}\Big)U_g\,dg\,. \]
By~\eqref{eq:translated-operator} the norm is at most~$C\sum_i\|[X_i,B]\|$. Since~$X_j$ commutes with~$\Pi$, we have~$X_j[\Pi,B]=[\Pi,B]X_j+[\Pi,[X_j,B]]$, and the last term has norm at most~$2\|[X_j,B]\|$.

For~(iii) we have~$w\,U_gw^{-1}=\frac{w}{U_gw}\,U_g$. The bound on~$w$ gives~$|\frac{w}{U_gw}-1|\le C\beta\varsigma$ on the support of~$\varphi_\varsigma$ and~$|L_j\frac{w}{U_gw}|\le C\beta$. The estimate and, with~$X_j$ on the right, the integration by parts are those of~(ii). The case of~$X_j$ on the left follows by taking adjoints, since~$w^{-1}$ satisfies the same hypothesis. With~$q=X_l\log w$ we have
\[ [X_l,w\Pi w^{-1}]=w[q,\Pi]w^{-1}=[q,w\Pi w^{-1}]=[q,\Pi]+[q,w\Pi w^{-1}-\Pi]\,. \]
If~$|X_iq|\le\beta$, the first commutator satisfies the two bounds by~(ii). So does the second one by the first part of~(iii), since~$|q|\le\beta$ and~$[X_j,q]=X_jq$.

In~(iv) the kernel is symmetric and invariant. On its support the difference~$a(x')-a(x)$ is at most~$C\varsigma\varpi_0(x)$. A derivative in~$x$ or~$x'$ of the product of the kernel with this difference costs~$\frac{C}{\varsigma}$ if it falls on~$\varphi$, and replaces the difference by~$C\varpi_0(x)$ otherwise. This proves~\eqref{eq:hyperbolic-average} after an integration by parts. The bound for~$(\Pi_\varsigma^{\HH}-1)f$ follows by integrating the gradient of~$f$ along geodesics, because the geodesic flow preserves the measure on unit tangent vectors.
\end{proof}

The next bound contains only derivatives of the coefficient, and it does not depend on the size of its support.

\begin{lemma}[Commutators with multipliers]\label{lem:commutators}
Let~$d\in\{0,-2\}$, and let~$A$ be a function on~$\R^3$ with~$|\partial^\beta A(\xi)|\le\av{\xi}^{d-|\beta|}$ for~$|\beta|\le3$. We denote the Fourier multiplier with symbol~$A$ by the same letter. Let~$a$ be a bounded function on~$\R^3$ with bounded derivatives of order at most~$10$. For all integers~$-5\le u\le5$ and an absolute constant~$C$,
\begin{equation} \label{eq:commute-local}
 \|[A,a]v\|_{H^{u+1-d}(\R^3)}\le C\|\nabla a\|_{C^9(\R^3)}\|v\|_{H^u(\R^3)}\,.
\end{equation}
\end{lemma}

\begin{proof}
Multiplication by~$a$ is bounded on~$H^u$ for~$|u|\le10$, so it suffices to consider~$v$ whose Fourier transform is smooth with compact support. Let~$P_i$ be the Fourier projection onto the shell~$2^{i-1}\le|\xi|<2^i$ for~$i\ge1$ and onto~$|\xi|<1$ for~$i=0$. We claim
\begin{equation} \label{eq:commutator-blocks}
 \|P_i[A,a]P_l\|_{L^2\to L^2}\le C\|\nabla a\|_{C^9}
 \begin{cases}2^{i(d-1)},&|i-l|\le1\,,\\ 2^{-10\max(i,l)},&|i-l|\ge2\,.\end{cases}
\end{equation}

\emph{Neighboring shells.} Let~$A_i=A\chi_i$, where~$\chi_i$ is a smooth cutoff at the scale~$2^i$ which is equal to one on the two shells, supported in~$2^{i-3}\le|\xi|\le2^{i+2}$ for~$i\ge2$ and in a fixed ball for~$i\le1$. Then~$P_i[A,a]P_l=P_i[A_i,a]P_l$. If~$K_i$ is the convolution kernel of~$A_i$, then~$[A_i,a]$ has the kernel~$K_i(x-x')(a(x')-a(x))$, and
\[ \|[A_i,a]\|_{L^2\to L^2}\le\|\nabla a\|_\infty\int_{\R^3}|x||K_i(x)|\,dx\,. \]
The function~$2^{-id}A_i(2^i\xi)$ has support in a fixed ball and bounded derivatives of order at most three. By Plancherel~$1+|x|^3$ times its kernel is bounded in~$L^2$, so by the Cauchy--Schwarz inequality~$|x|$ times its kernel is bounded in~$L^1$. Scaling back we get~$\int|x||K_i|\,dx\le C2^{i(d-1)}$.

\emph{Distant shells.} Let~$n=\max(i,l)$. For~$\xi$ in the shell~$i$ and~$\xi'$ in the shell~$l$ we have~$2^{n-2}\le|\xi-\xi'|\le2^{n+1}$. Take~$\chi\in C_c^\infty(\R^3\setminus\{0\})$ equal to one for~$\frac{1}{8}\le|\xi|\le4$ and let~$a_n$ be the image of~$a$ under the multiplier~$\chi(2^{-n}\xi)$. The Fourier transform of~$a-a_n$ vanishes for~$2^{n-3}<|\xi|<2^{n+2}$, so that~$P_iaP_l=P_ia_nP_l$. The multiplier~$\chi(\xi)|\xi|^{-10}$ has an integrable kernel, and by scaling
\[ \|a_n\|_\infty\le C2^{-10n}\|\Delta^5a\|_\infty\le C2^{-10n}\|\nabla a\|_{C^9}\,. \]
Since~$A$ is bounded and commutes with the projections, \eqref{eq:commutator-blocks} follows.

\emph{Summation.} The norm of~$H^u$ is equivalent to the~$\ell^2$ norm of~$2^{iu}\|P_iv\|_2$. The weighted blocks have the additional factor~$2^{i(u+1-d)-lu}$. For~$|i-l|\le1$ its product with~$2^{i(d-1)}$ is at most~$2^5$. For~$|i-l|\ge2$ the factor is at most~$2^{8\max(i,l)}$, because
\[ \max(0,u+1-d)+\max(0,-u)\le8\qquad\text{for }-5\le u\le5,\ -2\le d\le0\,. \]
So the weighted distant blocks are at most~$C2^{-2\max(i,l)}\|\nabla a\|_{C^9}$, and Schur's test for matrices gives~\eqref{eq:commute-local}.
\end{proof}

\subsection{Symmetric systems}\label{sec:cauchy}

Sections~\ref{sec:transition} and~\ref{sec:phase-wave} estimate solutions of first-order symmetric systems uniformly in~$\eps$. Here we fix all parameters, prove that the solutions exist, and say when they can be continued.

Let~$\mathcal Z$ be as in Section~\ref{sec:averages}, of dimension at most four, with the derivatives~$X_i$ in all flat directions and the rotation fields. We consider systems
\begin{equation} \label{eq:symmetric-system}
 A^0\partial_tu+\sum_iA^iX_iu=F
\end{equation}
for functions~$u(t,x)$ with values in~$\R^l$, where~$A^0,A^i$ are symmetric matrices and~$A^0$ is positive definite. The letters~$t$ and~$x\in\mathcal Z$ are local to this subsection.

Let~$e(x)$ be the distance of the component of~$x$ in one factor, a plane or the sphere, from a fixed point of this factor. For a nonincreasing~$C^1$ function~$b(t)>0$, less than half the injectivity radius of this factor, put~$\mathcal Z_t=\{x\in\mathcal Z:e(x)<b(t)\}$. Suppose that
\begin{equation} \label{eq:cone-condition}
 -b'(t)A^0+\sum_i(X_ie)A^i\ge0\qquad\text{where }e(x)=b(t)\,.
\end{equation}
Let~$V$ satisfy~$A^0\partial_tV+\sum_iA^iX_iV=G$ with~$\partial_tV,X_iV,G\in L^\infty_tL^2$, let~$A^0$ be Lipschitz continuous in~$(t,x)$ and~$A^i$ bounded and Lipschitz continuous in~$x$, and let~$\varpi(x)\ge0$ be a bounded Lipschitz function. Since the~$X_i$ are divergence free and~$|\nabla e|=1$, integration by parts gives for almost every~$t$
\begin{equation} \label{eq:moving-energy}
\begin{aligned}
 \frac{d}{dt}\int_{\mathcal Z_t}\varpi\,V\cdot A^0V\,dx
 \le{}&\int_{\mathcal Z_t}\varpi\Big(V\cdot\Big(\partial_tA^0+\sum_iX_iA^i\Big)V+2V\cdot G\Big)dx\\
 &+\int_{\mathcal Z_t}\sum_i(X_i\varpi)\,V\cdot A^iV\,dx\,.
\end{aligned}
\end{equation}
The difference of the two sides is the integral of~$\varpi\,V\cdot\big(-b'A^0+\sum_i(X_ie)A^i\big)V$ over~$\partial\mathcal Z_t$. If~$\mathcal Z_t$ is replaced by~$\mathcal Z$, equality holds.

\begin{lemma}[Extension]\label{lem:extension}
Let~$\mathcal D$ be an open set with compact smooth boundary in a Riemannian manifold, let~$n\ge0$, and let a neighborhood of~$\overline{\mathcal D}$ be given. There is a linear operator which extends functions from~$\mathcal D$ to the manifold, with support in this neighborhood, and which is bounded in the norms of~$C^j$ and of~$H^j$ for~$0\le j\le n$. The same operator acts on functions which depend on further variables in a line, a circle or a sphere, and commutes with the derivatives in these variables.
\end{lemma}

\begin{proof}
Let~$s$ be the distance from~$\partial\mathcal D$, negative in~$\mathcal D$, and~$x'\in\partial\mathcal D$ the closest point. For small~$s\ge0$ define the extension by
\[ \chi(s)\sum_{j=0}^nc_jf(-2^{-j}s,x'),\qquad \sum_{j=0}^nc_j(-2^{-j})^i=1\quad(0\le i\le n)\,, \]
with a cutoff~$\chi$ equal to one near zero. The Vandermonde system for the~$c_j$ is solvable, and the derivatives in~$s$ of order at most~$n$ agree at~$s=0$.
\end{proof}

Parts~(i) and~(ii) of the next lemma are versions of the standard existence, uniqueness and continuation theorem for symmetric systems on~$\R^m$, see~\cite{Kato} and~\cite[Chapter~2]{Majda}. We give a proof because here~$\mathcal Z$ can contain a sphere, and because we need the theorem also on domains~$\mathcal Z_t$ which shrink with~$t$ (part~(iii)). Under the condition~\eqref{eq:cone-condition} no boundary condition is needed on them.

\begin{lemma}[Symmetric systems]\label{lem:symmetric-systems}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item \emph{Linear systems.} Let~$n\ge1$, let~$A^0,A^i,B$ be functions of~$(t,x)\in[t_0,t_1]\times\mathcal Z$ which are bounded and continuous together with~$\partial_tA^0$ and with their derivatives in~$x$ of order at most~$n+1$, and let~$A^0\ge c>0$. For all~$u_0\in H^n(\mathcal Z)$ and~$F\in L^1([t_0,t_1];H^n(\mathcal Z))$ the system
\[ A^0\partial_tu+\sum_iA^iX_iu+Bu=F,\qquad u(t_0)=u_0\,, \]
has a unique solution~$u\in C([t_0,t_1];H^n(\mathcal Z))$, and
\begin{equation} \label{eq:linear-system}
 \sup_{t_0\le t\le t_1}\|u(t)\|_{H^n}\le C\Big(\|u_0\|_{H^n}+\int_{t_0}^{t_1}\|F(t)\|_{H^n}\,dt\Big)\,.
\end{equation}
Here~$C$ depends only on~$n,c,t_1-t_0$ and the bounds for the coefficients.
\item \emph{Quasilinear systems.} Let~$\mathcal Z$ be compact, let~$\mathcal U\subset[t_0,t_1]\times\mathcal Z\times\R^l$ be relatively open and let the coefficients~$A^0,A^i,F$ in~\eqref{eq:symmetric-system} be functions~$A(t,x,u)$ of class~$C^{n+3}$ on~$\mathcal U$, $n\ge8$. A solution on an interval~$I$ is a function~$u\in L^\infty_{\rm loc}(I;H^n)\cap C(I;H^{n-1})$ with~$(t,x,u(t,x))\in\mathcal U$ for~$t\in I$ which satisfies~\eqref{eq:symmetric-system}. For every~$u_0\in H^n$ with~$(t_0,x,u_0(x))\in\mathcal U$ there is a solution with~$u(t_0)=u_0$ on some interval~$[t_0,t_2]$, $t_2>t_0$, and two solutions with the same initial value coincide on their common interval. Let~$u$ be a solution on~$[t_0,t_2)$, and suppose that~$\|u(t)\|_{H^8}$ is bounded and that the points~$(t,x,u(t,x))$ stay in a compact subset of~$\mathcal U$. Then~$\|u(t)\|_{H^n}$ is bounded on~$[t_0,t_2)$, and~$u$ extends to~$[t_0,t_1]$ or to an interval~$[t_0,t_2']$ with~$t_2'>t_2$.
\item \emph{Shrinking domains.} Part~\textup{(ii)} holds for functions on~$\mathcal Z_t$, with the norms of~$H^n(\mathcal Z_t)$ and with~$x\in\overline{\mathcal Z_t}$ in the conditions on~$\mathcal U$, if~\eqref{eq:cone-condition} holds at all points of~$\mathcal U$ with~$e(x)=b(t)$. Here a solution on~$I$ is a function which for every~$s\in I$ is a solution on~$I\cap[t_0,s]$ in the sense of~\textup{(ii)}, with~$\mathcal Z_s$ in place of~$\mathcal Z$, and for which~$\|u(t)\|_{H^n(\mathcal Z_t)}$ is locally bounded. The factor which contains the disks may be a plane.
\end{enumerate}
\end{lemma}

By~\eqref{eq:symmetric-system} the derivatives~$\partial_t^iu$ of a solution in~(ii) or~(iii) are bounded in~$H^{n-i}$ for~$0\le i\le n$. If the data lie in~$H^{n+1}$ and the coefficients are of class~$C^{n+4}$, then by~(ii) and~(iii) the solution stays in~$H^{n+1}$ as long as its~$H^8$ norm is bounded and its values stay in a compact subset of~$\mathcal U$. The equations differentiated at most~$n$ times then hold in~$L^2$, and~\eqref{eq:moving-energy} applies to them. It therefore suffices that an energy contains one derivative less than the data.

\begin{proof}
We regularize with the averages~$\Pi=\Pi_\varsigma$ of Lemma~\ref{lem:averages} in all directions~$X_i$ and let~$\varsigma\to0$.

\emph{Step 1: Products.} Since~$\dim\mathcal Z\le4$, the supremum of a function is bounded by its norm in~$H^3$. Consider a product of derivatives of~$u$ in which every factor has order at most~$j$ and the sum of the orders is at most~$j+1$, where~$j\ge8$. All factors but one have order at most~$\lfloor\frac{j+1}{2}\rfloor\le j-3$. We bound these in the supremum norm and the last one in~$L^2$, so the product is bounded in~$L^2$ in terms of~$\|u\|_{H^j}$. If~$j\ge9$, then~$\lfloor\frac{j+1}{2}\rfloor+3\le j-1$, and the bound is~$C(1+\|u\|_{H^j})$ with a constant that depends only on~$\|u\|_{H^{j-1}}$.

\emph{Step 2: Energy.} In~(ii) put~$B^i=(A^0)^{-1}A^i$, $f=(A^0)^{-1}F$ and consider
\begin{equation} \label{eq:regularized-system}
 \partial_tu=-\sum_i\Pi\big(B^i(t,x,u)X_i\Pi u\big)+f(t,x,u),\qquad u(t_0)=u_0\,.
\end{equation}
The right side is a locally Lipschitz function of~$u\in H^n$, because~$X_i\Pi$ is bounded in~$H^n$. Hence there is a solution~$u^\varsigma$ on a short interval. Fix a compact neighborhood~$\mathcal U_0\subset\mathcal U$ of the points~$(t_0,x,u_0(x))$ and a constant~$K_0$. As long as~$(t,x,u^\varsigma)\in\mathcal U_0$ and~$\|u^\varsigma\|_{H^n}\le K_0$, the following constants depend on~$\mathcal U_0,K_0$ and not on~$\varsigma$. We have~$\|\partial_tu^\varsigma\|_{H^{n-1}}\le C$. For a word~$I$ of length at most~$n$ in the~$X_i$, Step~1 gives for~$V=Iu^\varsigma$
\[ \partial_tV=-\sum_i\Pi(B^iX_i\Pi V)+G,\qquad\|G\|_2\le C\,, \]
since~$I$ commutes with~$\Pi$, the bracket~$[I,X_i]$ is a combination of words no longer than~$I$, and in all other terms of~$G$ at least one derivative falls on~$B^i$. The principal part contributes
\[ -2\int\Pi(A^0V)\cdot B^iX_i\Pi V=\int\Pi V\cdot(X_iA^i)\Pi V-2\int[\Pi,A^0]V\cdot B^iX_i\Pi V \]
to the derivative of~$\int V\cdot A^0V$, because~$\Pi$ is self-adjoint, $A^0B^i=A^i$ and~$A^i$ is symmetric. In the last term~$X_i\Pi$ costs~$\frac{C}{\varsigma}$ and~$[\Pi,A^0]$ gains~$C\varsigma$ by Lemma~\ref{lem:averages}. The derivative of~$A^0(t,x,u^\varsigma)$ in~$t$ is bounded. Hence the sum~$E_n$ of the energies~$\int V\cdot A^0V$ over all words of length at most~$n$ satisfies~$|E_n'|\le C$. It is equivalent to~$\|u^\varsigma\|_{H^n}^2$ with constants depending only on~$\mathcal U_0$, and~$|u^\varsigma(t,x)-u_0(x)|\le C(t-t_0)$. If~$K_0$ is large in terms of~$\|u_0\|_{H^n}$, both assumptions therefore persist on an interval~$[t_0,t_2]$ which does not depend on~$\varsigma$.

\emph{Step 3: Limit and uniqueness.} Let~$w=u^\varsigma-u^{\varsigma'}$ with~$\varsigma'\le\varsigma$. By Lemma~\ref{lem:averages}(i) and the bounds of Step~2, replacing~$\Pi_{\varsigma'}$ by~$\Pi_\varsigma$ in the equation for~$u^{\varsigma'}$ costs~$O(\varsigma)$ in~$L^2$. Hence
\[ \partial_tw=-\sum_i\Pi_\varsigma\big(B^i(t,x,u^\varsigma)X_i\Pi_\varsigma w\big)+G,\qquad \|G\|_2\le C(\|w\|_2+\varsigma)\,. \]
The calculation of Step~2 and Gronwall's inequality give~$\|w\|_2\le C\varsigma$ on~$[t_0,t_2]$. By interpolation with the bound in~$H^n$ the functions~$u^\varsigma$ converge in~$C([t_0,t_2];H^{n-1})$ to a function~$u\in L^\infty([t_0,t_2];H^n)$, and~\eqref{eq:regularized-system} converges to~\eqref{eq:symmetric-system}. The difference~$w$ of two solutions~$u,u'$ satisfies~$A^0(t,x,u)\partial_tw+\sum_iA^i(t,x,u)X_iw=G$ with~$|G|\le C|w|$, because~$\partial_tu'$ and~$X_iu'$ are bounded. So~\eqref{eq:moving-energy} on~$\mathcal Z$ gives uniqueness.

\emph{Step 4: Continuation.} Let~$u$ be as in the last part of~(ii) and suppose that~$\|u(t)\|_{H^{j-1}}$ is bounded on~$[t_0,t_2)$, where~$9\le j\le n$. By weak compactness~$u(t)\in H^n$ for every~$t$. Consider the regularized solutions which start at a time~$t'$ from~$u(t')$. They converge to~$u$ in~$H^{n-1}$ on a short interval after~$t'$, so there their norms in~$H^{j-1}$ exceed the bound for~$u$ by at most one. By Step~1 the constants in the energy estimate of order~$j$ now depend only on the bound for~$\|u\|_{H^{j-1}}$ and on the compact set, and~$|E_j'|\le C(1+E_j)$. Since~$E_j$ is lower semicontinuous under weak convergence, the energy of~$u$ satisfies
\[ 1+E_j(t)\le e^{C(t-t')}(1+E_j(t')) \]
for~$t$ in a short interval after each~$t'<t_2$, with one constant~$C$. The supremum of the times up to which this holds with~$t'=t_0$ is~$t_2$, again by lower semicontinuity. Induction on~$j$ gives the bound in~$H^n$. Then~$\partial_tu$ is bounded in~$H^{n-1}$, so~$u(t)$ converges in~$H^{n-1}$ as~$t\to t_2$, and the limit lies in~$H^n$ and satisfies the condition on~$\mathcal U$. Steps~2 and~3 with this initial value extend the solution.

\emph{Step 5: Linear systems.} For~(i) let first~$u_0\in H^{n+1}$ and~$F\in C([t_0,t_1];H^{n+1})$. In~\eqref{eq:regularized-system} with~$f=(A^0)^{-1}(F-Bu)$ the coefficients do not depend on~$u$, and all their derivatives in Step~2 are bounded in the supremum norm. So the restrictions on the dimension, on~$n$ and on~$\mathcal Z$ are not needed, the regularized solutions exist on~$[t_0,t_1]$, and
\[ |E_j'|\le C\big(E_j+\|F\|_{H^j}E_j^{\frac{1}{2}}\big),\qquad j=n,n+1\,. \]
As in Step~3 they converge in~$C([t_0,t_1];H^n)$, and the limit satisfies~\eqref{eq:linear-system}. General data are approximated, since the estimate is linear. Uniqueness follows from~\eqref{eq:moving-energy} on~$\mathcal Z$.

\emph{Step 6: Shrinking domains.} The disks lie in a square of the plane, which we identify with a torus, so we may assume that~$\mathcal Z$ is compact. Uniqueness follows from~\eqref{eq:moving-energy} for the difference~$w$ as in Step~3. For the local solution after a time~$t'$ extend the initial value~$u(t')$ from~$\mathcal Z_{t'}$ to~$\widetilde u\in H^n(\mathcal Z)$ by Lemma~\ref{lem:extension}. We choose a cutoff~$\chi(x)$ equal to one near~$\overline{\mathcal Z_{t'}}$ and with so small a support that~$(t',x,\widetilde u(x))\in\mathcal U$ for~$x\in\supp\chi$. The matrices~$\chi A^0+(1-\chi)I$, $\chi A^i$ and~$\chi F$ are defined where~$x\notin\supp\chi$ or~$(t,x,u)\in\mathcal U$ and satisfy the hypotheses of~(ii). Part~(ii) gives a solution on~$\mathcal Z$ for a short time. In~$\mathcal Z_t$ it solves the original system.

For the continuation we need the energy inequality of Step~4 on~$\mathcal Z_t$, for the energies~$E_j(t)$ defined by integrals over~$\mathcal Z_t$. Approximate~$\widetilde u$ in~$H^n(\mathcal Z)$ by functions in~$H^{n+1}(\mathcal Z)$. The corresponding solutions exist on a common interval and stay in~$H^{n+1}$ by the proof of~(ii), which uses~$n+3$ derivatives of the coefficients at the order~$n+1$. They converge to~$u$ in~$H^{n-1}$ by the~$L^2$ estimate for differences. We can apply~\eqref{eq:moving-energy} to their derivatives of order at most~$n$. The radii of the disks are bounded below, so the constants in Step~1 on~$\mathcal Z_t$ and in Lemma~\ref{lem:extension} are uniform. This gives~$E_j'\le C(1+E_j)$, in the limit the inequality of Step~4, and by induction on~$j$ the bound for~$\|u(t)\|_{H^n(\mathcal Z_t)}$ on~$[t_0,t_2)$. On~$\mathcal Z_{t_2}$, which is contained in all~$\mathcal Z_t$ with~$t<t_2$, the derivative~$\partial_tu$ is thus bounded in~$H^{n-1}$. So~$u(t)$ converges in~$H^{n-1}(\mathcal Z_{t_2})$ as~$t\to t_2$. The limit lies in~$H^n(\mathcal Z_{t_2})$, and its values satisfy the condition on~$\mathcal U$ in~$\overline{\mathcal Z_{t_2}}$, since those of~$u$ stay in a compact set. The local solution with this initial value extends~$u$ beyond~$t_2$.
\end{proof}

\subsection{The heat equation on the sphere}\label{sec:heat-proof}

We prove Lemma~\ref{lem:heat}. As there, $\kappa_-=1-\eps^{\frac{1}{8}}$, $d_1=\eps^{-\frac{1}{256}}$, and~$F$ is the function of Lemma~\ref{lem:envelopes}. We put~$T_J=-\frac{1}{4}\Delta_\omega$ on the sphere~$S_J$ and~$b=d_1^4$.

The angular frequencies which the heat flow damps slowly must be integrated from~$\kappa=\infty$, the others from~$\kappa=\kappa_-$. A sharp projection onto low frequencies is not bounded in the supremum norm. We replace it by a weighted average~$E_a$ of the heat semigroup over times at least~$a$. It contains no smaller times, so it can be composed with the backward flow over any time less than~$a$, and~$1-E_a$ still damps at every polynomial rate. The same average of~$F$ is small, because the integral of~$F$ over each Voronoi region vanishes.

\begin{proof}[Proof of Lemma~\ref{lem:heat}]
For small~$\eps$ we have~$J\ge1$ and~$40d_1<\pi J$, since~$J=\sinh\frac{1}{2\eps}$. Let~$X_i$ be the fields~\eqref{eq:rotation-frame} of~$S_J$. The norm~$\|f\|_n$ is the maximum of~$\sup|Wf|$ over the words~$W$ in the~$X_i$ of length at most~$n$. This norm is equivalent to the norm of~$C^n(S_J)$ with constants independent of~$J$. No constant below depends on~$J$ or~$\eps$.

\emph{Step 1: The heat semigroup.} For smooth~$g$ let~$e^{-sT_J}g$ be the smooth solution~$u(s)$ of~$\partial_su=-T_Ju$ on~$[0,\infty)\times S_J$ with~$u(0)=g$, obtained by expansion in spherical harmonics. For~$s>0$ it is given by a smooth kernel~$p_s(\omega,\omega')$. By uniqueness~$e^{-sT_J}$ commutes with rotations, hence with the~$X_i$. By the maximum principle it is then a contraction in every norm~$\|\cdot\|_n$. By~\eqref{eq:rotation-frame},
\[ (\partial_s+T_J)(X_iu)^2=-\frac{1}{2}|\nabla_\omega X_iu|^2\le0,\qquad (\partial_s+T_J)u^2=-\frac{1}{2}|\nabla_\omega u|^2\,. \]
Hence~$(\partial_s+T_J)(s|\nabla_\omega u|^2+2u^2)\le0$, and the maximum principle gives~$s|\nabla_\omega u(s)|^2\le2\sup|g|^2$. We claim that
\begin{equation} \label{eq:heat-smoothing}
 \|X_ie^{-sT_J}g\|_n\le\Big(\frac{2}{s}\Big)^{\frac{1}{2}}\|g\|_n,\qquad \|T_J^le^{-sT_J}g\|_n\le\Big(\frac{3l}{s}\Big)^l\|g\|_n,\quad l\ge1\,.
\end{equation}
The word~$WX_i$ has the form~$X_jW'$ with a word~$W'$ whose length is that of~$W$. In~$X_jW'e^{-sT_J}g=X_je^{-sT_J}W'g$ the first field acts on the semigroup and the others on~$g$, which proves the first bound. In~$T_J=-\frac{1}{4}\sum_iX_i^2$ we let one factor~$X_i$ act on each half of the time interval and obtain the constant~$\frac{3}{4}\cdot\frac{4}{s}=\frac{3}{s}$ for~$l=1$. For~$l>1$ we divide the interval into~$l$ equal parts.

\emph{Step 2: An average over long times.} Define a function~$\varphi$ on~$[1,\infty)$ and operators~$E_{a,r}$, $0\le r\le a$, $a>0$, by
\[ \varphi(\vartheta)=\frac{c}{\vartheta}e^{-x}\sin x\quad\text{for }\vartheta=1+4x^4,\ x\ge0,\qquad E_{a,r}=\int_1^\infty\varphi(\vartheta)e^{-(\vartheta a-r)T_J}\,d\vartheta\,, \]
with a constant~$c>0$, and put~$E_a=E_{a,0}$.
The function~$\varphi$ decreases faster than every power of~$\vartheta$, and for a suitable~$c$
\begin{equation} \label{eq:heat-moments}
 \int_1^\infty\varphi(\vartheta)\,d\vartheta=1,\qquad \int_1^\infty\vartheta^l\varphi(\vartheta)\,d\vartheta=0,\quad l\ge1\,.
\end{equation}
Indeed, the integral of~$\vartheta^l\varphi$ is~$c$ times the imaginary part of~$\int_0^\infty16x^3(1+4x^4)^{l-1}e^{-(1-i)x}\,dx$. For~$l\ge1$ expand the power. Since~$(1-i)^4=-4$, the integral of~$x^{4j+3}e^{-(1-i)x}$ is~$(4j+3)!\,(-4)^{-j-1}$, which is real. For~$l=0$ the imaginary part is the integral of~$\frac{16x^3}{1+4x^4}e^{-x}\sin x$. It is positive, because the integrand is positive on~$(0,\pi)$, the interval~$(1,2)$ contributes at least~$\frac{128}{65}e^{-2}\sin1>\frac{1}{5}$, and~$(\pi,\infty)$ at most~$\frac{4}{\pi}e^{-\pi}<\frac{1}{10}$ in absolute value.

Since~$\vartheta a-r\ge0$, contraction shows that~$E_{a,r}$ is bounded by~$\int|\varphi|$ in every norm~$\|\cdot\|_n$. For each integer~$j\ge0$ we have
\begin{equation} \label{eq:heat-low}
 \|(1-E_a)e^{-sT_J}g\|_n\le C_j\Big(1+\frac{s}{a}\Big)^{-j}\|g\|_n,\qquad s\ge0\,.
\end{equation}
For~$s\le a$ or~$j=0$ this follows from the uniform bound. For~$s>a$ and~$j\ge1$ apply Taylor's formula at~$\vartheta=0$ to the function~$\vartheta\mapsto e^{-(s+\vartheta a)T_J}g$, with a remainder of order~$j$. By~\eqref{eq:heat-smoothing} the remainder is at most~$\frac{\vartheta^j}{j!}\big(\frac{3ja}{s}\big)^j\|g\|_n$. On integration against~$\varphi$ the constant term gives~$e^{-sT_J}g$, and the terms of orders~$1,\dots,j-1$ vanish by~\eqref{eq:heat-moments}. The same operator~$E_a$ serves for all~$j$.

\emph{Step 3: The inhomogeneous equation.} Define
\[ U(\kappa)=\int_{\kappa_-}^\kappa(1-E_{b+t})e^{-(\kappa-t)T_J}f(t)\,dt-\int_\kappa^\infty E_{b+t,\,t-\kappa}f(t)\,dt\,. \]
The operator~$E_{b+t,\,t-\kappa}$ takes the place of~$E_{b+t}e^{(t-\kappa)T_J}$. It contains no backward heat flow, because~$t-\kappa<b+t$. In the first integral~\eqref{eq:heat-low} gives the factor~$C_j\big(\frac{b+t}{b+\kappa}\big)^j$. In both integrals, using~$t\ge\kappa$ in the second, $j$ powers of the decay of the source yield~$(1+\frac{\kappa}{b})^{-j}$. If the source bounds are~$C_j(1+\frac{t}{b})^{-j}$, two more powers integrate to at most~$Cb$. If they are~$C_j(1+t)^{-j}$, we use~$(1+t)^{-j-2}\le(1+\frac{t}{b})^{-j}(1+t)^{-2}$ and integrate the last factor to obtain a constant. This proves the bounds for~$U$ in every norm~$\|\cdot\|_n$.

For smooth~$g$ the map~$s\mapsto e^{-sT_J}g$ is differentiable on~$[0,\infty)$ in every norm~$\|\cdot\|_n$ with derivative~$-T_Je^{-sT_J}g$. Thus~$\partial_\kappa$ acts on both integrands as~$-T_J$. The integrands are continuous up to~$t=\kappa$, and the bounds just used, applied to~$T_Jf$, justify the differentiation under the integrals. The endpoints contribute~$(1-E_{b+\kappa})f(\kappa)+E_{b+\kappa}f(\kappa)=f(\kappa)$. This proves~$(\partial_\kappa+T_J)U=f$, with a right derivative at~$\kappa_-$. Repeated use of~$\partial_\kappa U=f-T_JU$ gives the bounds for all derivatives in~$\kappa$.

\emph{Step 4: The slow part of~$F$.} We claim that for every smooth~$g$ on~$S_J$
\begin{equation} \label{eq:heat-cells}
 \Big|\int_{S_J}gF\,d\omega\Big|\le Cd_1\sup|F|\int_{S_J}|\nabla_\omega g|\,d\omega\,.
\end{equation}
Let~$\mathcal C$ be one of the Voronoi regions of the~$20d_1$-separated set in Lemma~\ref{lem:envelopes}. Points with several nearest centers form a set of measure zero. Since~$\int_{\mathcal C}F=0$, the integral of~$gF$ over~$\mathcal C$ is the average over~$\omega'\in\mathcal C$ of~$\int_{\mathcal C}(g(\omega)-g(\omega'))F(\omega)\,d\omega$. The regions have diameter at most~$40d_1$ and contain balls of radius~$10d_1$, whose area is at least~$cd_1^2$. So the left side of~\eqref{eq:heat-cells} is at most
\[ Cd_1^{-2}\sup|F|\iint_{\dist(\omega,\omega')\le40d_1}|g(\omega)-g(\omega')|\,d\omega\,d\omega'\,. \]
In geodesic polar coordinates about~$\omega$, with the distance~$r$ and the unit tangent vector~$\mathbf e$ at~$\omega$, we have~$d\omega'\le r\,dr\,d\mathbf e$. We bound the difference by the integral of~$|\nabla_\omega g|$ along the geodesic from~$\omega$ to~$\omega'$. The geodesic flow preserves the measure~$d\omega\,d\mathbf e$ on unit tangent vectors, and the double integral is therefore at most~$\int_0^{40d_1}2\pi r^2\,dr\int_{S_J}|\nabla_\omega g|\,d\omega$. This proves the claim.

Take~$g(\omega')=p_s(\omega,\omega')$. The kernel is invariant under simultaneous rotation of both points, so~$X_i$ in~$\omega'$ acts on it as~$-X_i$ in~$\omega$, and~$|\nabla_{\omega'}p_s|\le\sum_i|X_ip_s|$. The integral in~$\omega'$ of~$|X_ip_s(\omega,\omega')|$ is the norm of the functional~$v\mapsto X_ie^{-sT_J}v(\omega)$ on continuous functions. By~\eqref{eq:heat-smoothing} and density of the smooth functions it is at most~$(\frac{2}{s})^{\frac{1}{2}}$. Thus~$\sup|e^{-sT_J}F|\le Cd_1s^{-\frac{1}{2}}\sup|F|$. For a word~$X_iW$ of positive length,~\eqref{eq:heat-smoothing} gives~$\sup|X_iWe^{-sT_J}F|\le(\frac{2}{s})^{\frac{1}{2}}\sup|WF|$. Since~$d_1\ge1$ and the derivatives of~$F$ are bounded, integration against~$\varphi$ over the times~$s=\vartheta b\ge d_1^4$ gives
\[ \|E_bF\|_n\le C_n\frac{d_1}{d_1^2}=\frac{C_n}{d_1}\,. \]

\emph{Step 5: The Laplacian at~$\kappa=1$.} Let the source bounds be~$C_j(1+\kappa)^{-j}$. Put~$F_0=F-\Delta_\omega U(\kappa_-)$ and define
\[ V(\kappa)=-\frac{1}{4}\int_{\kappa-\kappa_-}^\infty(1-E_b)e^{-sT_J}F_0\,ds,\qquad \bar G_0=U+V\,. \]
The bounds for~$U$ give uniform bounds for all derivatives of~$F_0$. By~\eqref{eq:heat-low} with~$j+2$ in place of~$j$ the integral converges in every norm and~$\|V(\kappa)\|_n\le C_{n,j}b(1+\frac{\kappa}{b})^{-j}$, since~$1+\frac{\kappa}{b}\le2\big(1+\frac{\kappa-\kappa_-}{b}\big)$. The same bounds with two more derivatives allow us to apply~$\Delta_\omega$ under the integral. Integrating~$\partial_se^{-sT_J}F_0=-T_Je^{-sT_J}F_0$ we find
\[ \Delta_\omega V(\kappa)=(1-E_b)e^{-(\kappa-\kappa_-)T_J}F_0,\qquad \partial_\kappa V=\frac{1}{4}\Delta_\omega V=-T_JV\,. \]
Thus~$V$ solves the homogeneous equation. By~\eqref{eq:heat-low}, applied also to~$T_J^lF_0$, the functions~$\Delta_\omega V$ and~$\partial_\kappa^{l+1}V$, $l\ge0$, are bounded by~$C_{n,j,l}(1+\frac{\kappa}{b})^{-j}$ without the factor~$b$. By Step~3 the same bounds hold for~$U$. This gives the required bounds for~$\bar G_0$.

At~$\kappa_-$ we obtain
\[ \Delta_\omega\bar G_0(\kappa_-)=\Delta_\omega U(\kappa_-)+(1-E_b)F_0=F-E_bF+E_b\Delta_\omega U(\kappa_-)\,. \]
The second term is~$O(\frac{1}{d_1})$ by Step~4. The last one is~$-4\int\varphi(\vartheta)T_Je^{-\vartheta bT_J}U(\kappa_-)\,d\vartheta=O(b^{-1})$ by~\eqref{eq:heat-smoothing}. Finally~$\partial_\kappa\Delta_\omega\bar G_0$ is uniformly bounded, and integration from~$\kappa_-$ to one contributes~$O(\eps^{\frac{1}{8}})$. These estimates hold in every norm~$\|\cdot\|_n$. Since~$\frac{1}{d_1}=\eps^{\frac{1}{256}}$ and~$b^{-1}=\eps^{\frac{1}{64}}$, they give~\eqref{eq:heat-trace}.
\end{proof}

\subsection{Weyl calculus and frequency shifts}\label{sec:weyl}

Sections~\ref{sec:transport} and~\ref{sec:inverse-solution} localize functions of~$y\in\R^3$ in frequency, while the coefficients depend on~$y$. The frequencies can be bounded or comparable to~$\frac{1}{h}$, the cutoffs can vary on very short intervals of~$h|\xi|$, and some errors have to be smaller than every power of~$h$. In all these cases we use only that multiplication by a function which is smooth in~$y$ rarely shifts the frequency by a large amount. Lemma~\ref{lem:weyl-shift} expresses this by one norm and one estimate, and the other statements specialize it.

All operators act at fixed~$\tau$ on functions of~$y$ with values in some~$\mathbb C^l$, and the constants do not depend on~$\tau$. We use the unitary Fourier transform~$\widehat u(\xi)=(2\pi)^{-\frac{3}{2}}\int e^{-iy\cdot\xi}u(y)\,dy$, and~$\lambda=\av{\xi}$. A function of~$\xi$ also denotes the corresponding multiplier. A symbol~$q(y,\xi)$ is a matrix which is smooth in~$y$ and equal to a function~$q_\infty(\xi)$ for~$y$ outside a fixed ball. Put
\[ \Op(q)u(y)=(2\pi)^{-3}\iint e^{i(y-y')\cdot\xi}q\Big(\frac{y+y'}{2},\xi\Big)u(y')\,dy'\,d\xi \]
and~$\widehat q(z,\xi)=(2\pi)^{-3}\int e^{-iy\cdot z}(q-q_\infty)(y,\xi)\,dy$. Since~$q=q_\infty+\int e^{iy\cdot z}\widehat q(z,\cdot)\,dz$, the definition means
\begin{equation} \label{eq:weyl-kernel}
 \widehat{\Op(q)u}(\xi)=q_\infty(\xi)\widehat u(\xi)+\int_{\R^3}\widehat q\Big(z,\xi-\frac{z}{2}\Big)\widehat u(\xi-z)\,dz\,.
\end{equation}
The symbol is evaluated at the midpoint of the frequencies before and after the shift~$z$. We take~\eqref{eq:weyl-kernel} as the definition for symbols which grow in~$\xi$. The adjoint of~$\Op(q)$ is~$\Op(q^*)$.

An \emph{order function} is a function~$E(\xi)>0$ with
\[ E(\xi)\le C_E\av{\xi-\xi'}^{n_E}E(\xi')\qquad\text{for all }\xi,\xi'\in\R^3\,, \]
where~$n_E\ge0$ is an integer.
Examples are~$\lambda^j$ and, uniformly for~$0<h\le1$, the powers of~$1+h\lambda$ and of~$\lambda_h=\lambda+h^{-1}$, with~$n_E$ the absolute value of the exponent. Products and sums of order functions are order functions. Consider operators of the form
\[ \widehat{Yu}(\xi)=Y_0(\xi)\widehat u(\xi)+\int_{\R^3}Y(\xi,z)\widehat u(\xi-z)\,dz,\qquad \|Y\|_{n,E}=\sup_{\xi,z}\frac{|Y_0(\xi)|+\av{z}^n|Y(\xi,z)|}{E(\xi)}\,. \]
Here~$E$ is the size of~$Y$ at the frequency~$\xi$ and~$n$ the decay in the shift. A bounded multiplier~$g(\xi)$, smooth or not, has~$\|g\|_{n,1}=\sup|g|$ for all~$n$.

For two symbols let
\[ q\#_jf=\frac{1}{j!\,(2i)^j}\big(\partial_\xi\cdot\partial_{y'}-\partial_y\cdot\partial_{\xi'}\big)^jq(y,\xi)f(y',\xi')\Big|_{(y',\xi')=(y,\xi)},\qquad j\ge0\,, \]
with the matrices in this order. So~$q\#_0f=qf$ and~$q\#_1f=\frac{1}{2i}\{q,f\}$, where~$\{q,f\}=\partial_\xi q\cdot\partial_yf-\partial_yq\cdot\partial_\xi f$. If~$q$ or~$f$ is scalar, then~$f\#_jq=(-1)^jq\#_jf$.

\begin{lemma}[Frequency shifts]\label{lem:weyl-shift}
Let~$n\ge4$. The constants~$C$ depend only on~$n$, $j$, $l$, the fixed ball and the numbers~$C_E,n_E$ of the order functions.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item Let~$\mathcal W_1,\mathcal W_2$ be multipliers, $j\ge0$, $n\ge j+4$, and suppose that~$E(\xi)|\mathcal W_1(\xi)\mathcal W_2(\xi')|\le A\av{\xi-\xi'}^j$ for all~$\xi,\xi'$. Then
\begin{equation} \label{eq:shift-estimate}
 \|\mathcal W_1Y\mathcal W_2\|_{L^2_y\to L^2_y}\le CA\,\|Y\|_{n,E}\,.
\end{equation}
\item If~$|\partial_y^\beta q(y,\xi)|\le E(\xi)$ for~$|\beta|\le n+n_E$, then~$\|\Op(q)\|_{n,E}\le C$.
\item Let~$l\ge1$ and let~$E_i,F_i$, $0\le i\le l$, be order functions such that
\[ |\partial_y^\beta\partial_\xi^\gamma q|\le E_{|\gamma|}(\xi),\qquad |\partial_y^\beta\partial_\xi^\gamma f|\le F_{|\gamma|}(\xi)\qquad\text{for }|\gamma|\le l,\ |\beta|+|\gamma|\ge l,\ |\beta|\le n+l+n_0\,, \]
where~$n_0$ is the largest sum of the exponents of~$E_i$ and~$F_{l-i}$. Then
\begin{equation} \label{eq:weyl-expansion}
 \Op(q)\Op(f)=\sum_{j=0}^{l-1}\Op(q\#_jf)+R,\qquad \|R\|_{n,E}\le C,\quad E=\sum_{i=0}^lE_iF_{l-i}\,.
\end{equation}
\end{enumerate}
\end{lemma}

For example, take~$\mathcal W_1=\lambda^{r-j}$, $\mathcal W_2=\lambda^{-r}$ and~$E=\lambda^j$. Then the hypothesis of~(i) holds with~$|r|$ in place of~$j$, and~\eqref{eq:shift-estimate} bounds~$Y$ from~$H^r_y$ to~$H^{r-j}_y$ if~$n\ge|r|+4$.

\begin{proof}
\emph{(i)} The Fourier transform of~$\mathcal W_1Y\mathcal W_2u$ is at most~$A\|Y\|_{n,E}$ times~$|\widehat u|+\av{\cdot}^{j-n}*|\widehat u|$, and~$j-n\le-4$. Young's inequality gives~\eqref{eq:shift-estimate}.

\emph{(ii)} Integration by parts in~$y$ gives~$|\widehat q(z,\xi-\frac{z}{2})|\le C\av{z}^{-n-n_E}E(\xi-\frac{z}{2})\le C\av{z}^{-n}E(\xi)$.

\emph{(iii)} If the frequency~$\xi'$ is shifted by~$z_2$ and then by~$z_1$, and~$\bar\xi=\xi'+\frac{z_1+z_2}{2}$ is the midpoint, the symbols are evaluated at~$\bar\xi+\frac{z_2}{2}$ for~$q$ and at~$\bar\xi-\frac{z_1}{2}$ for~$f$. So the symbol of~$\Op(q)\Op(f)$ at~$(y,\bar\xi)$ is
\[ \iint e^{iy\cdot(z_1+z_2)}\,\widehat q\Big(z_1,\bar\xi+\frac{z_2}{2}\Big)\widehat f\Big(z_2,\bar\xi-\frac{z_1}{2}\Big)dz_1\,dz_2\,, \]
where the constant parts~$q_\infty$ and~$f_\infty$ are included as point masses at~$z_1=0$ and~$z_2=0$. Replace~$\frac{z_1}{2},\frac{z_2}{2}$ in the arguments by~$t\frac{z_1}{2},t\frac{z_2}{2}$ and expand in~$t$ to the order~$l$ at~$t=0$. A factor~$z_1$ corresponds to~$-i\partial_y$ on~$q$ and a factor~$z_2$ to~$-i\partial_y$ on~$f$, so the terms of order~$j<l$ are the symbols~$q\#_jf$. In the remainder a term with~$i$ derivatives~$\partial_\xi$ on~$q$ and~$l-i$ on~$f$ contains~$l-i$ factors~$z_1$ and~$i$ factors~$z_2$. Only derivatives of total order at least~$l$ of~$q$ and of~$f$ enter, and with~$n+n_0$ further derivatives in~$y$ its density is at most
\[ C\av{z_1}^{-n-n_0}\av{z_2}^{-n-n_0}E_i\Big(\bar\xi+\frac{tz_2}{2}\Big)F_{l-i}\Big(\bar\xi-\frac{tz_1}{2}\Big)\le C\av{z_1}^{-n}\av{z_2}^{-n}E_i(\xi)F_{l-i}(\xi)\,, \]
where~$\xi=\bar\xi+\frac{z_1+z_2}{2}$ is the frequency after the shifts. Integration over~$z_1+z_2=z$ gives the bound for~$R$.
\end{proof}

\subsubsection*{Symbols of fixed order}
We say that a family of symbols, depending on~$\tau$ and~$h$, is \emph{uniform of order~$j$} if
\[ |\partial_y^\beta\partial_\xi^\gamma q|\le C_\gamma\lambda^{j-|\gamma|}\qquad\text{for }|\beta|\le60\text{ and all }\gamma\,, \]
with constants independent of~$\tau$ and~$h$. The coefficients of~\eqref{eq:adjoint} are extended to~$y\in\R^3$ by~\eqref{eq:extended-coefficients}. By Corollary~\ref{cor:wave-coefficients}(iv) they are uniform of order zero, so~$\lambda_b=(1+b^{ij}\xi_i\xi_j)^{\frac{1}{2}}$ is uniform of order one. With~$k=h\lambda_b$ the functions~$g(k)$ and~$g(h\lambda)$ are uniform of order zero if all~$(k\partial_k)^ig$ are bounded. The definition says nothing about derivatives in~$\tau$. But~$\partial_\tau\mathbf b$ and~$\partial_\tau b^{ij}$ are also uniform of order zero, and~$\partial_\tau k=(\partial_\tau\log\lambda_b-\delta)k$ at fixed~$\xi$. Hence the derivatives in~$\tau$ at fixed~$\xi$ of~$\lambda_b$, $g(k)$ and~$g(h\lambda)$ are uniform of the same orders as these functions. An operator has \emph{order~$j$} if it is bounded from~$H^r_y$ to~$H^{r-j}_y$ for~$|r|\le8$, uniformly in~$\tau$ and~$h$. Symbols may depend on~$\theta$, which is constant at fixed~$\tau$.

\begin{corollary}\label{cor:weyl-rules}
Let~$q,f$ be uniform symbols of orders~$j,j'\in[-4,4]$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item The operator~$\Op(q)$ has order~$j$, and
\begin{equation} \label{eq:weyl}
 \Op(q)\Op(f)=\Op\Big(qf+\frac{1}{2i}\{q,f\}\Big)+R,\qquad R\text{ of order }j+j'-2\,.
\end{equation}
Without the bracket the error has order~$j+j'-1$. If~$q$ or~$f$ is scalar, then~$[\Op(q),\Op(f)]-\frac{1}{i}\Op(\{q,f\})$ has order~$j+j'-3$. A product of at most three operators of the forms~$\Op(q)$ and~$R$ has as its order the sum of their orders.
\item In~\eqref{eq:adjoint} we have
\begin{equation} \label{eq:weyl-operators}
 D=\partial_\tau+i\Op(\mathbf b\cdot\xi),\qquad M=\Op\Big(b^{ij}\xi_i\xi_j+\frac{1}{4}\partial_i\partial_jb^{ij}\Big),\qquad [\partial_\tau,\Op(q)]=\Op(\partial_\tau q)\,.
\end{equation}
\item For every small~$h_0$ let a function~$u_h$ be given, bounded in~$L^2(d\tau\,dy)$ uniformly in~$h_0$, and suppose that~$\|{\bf1}_{\lambda\le r}u_h\|_2\to0$ as~$h_0\to0$ for every~$r$. We say that~$u_h$ vanishes at bounded frequencies. Here and in Section~\ref{sec:defect} the index~$h$ of such a family only means that its members depend on~$h_0$. If~$Y_h$ has order zero, $Y_hu_h$ vanishes at bounded frequencies. If~$Y_h$ has order~$-1$, then~$\|Y_hu_h\|_2\to0$.
\end{enumerate}
\end{corollary}

\begin{proof}
For~(i) use Lemma~\ref{lem:weyl-shift} with~$E_i=C\lambda^{j-i}$, $F_i=C\lambda^{j'-i}$ and~$l\le3$. The terms~$\#_2$ cancel in the commutator if one symbol is scalar. With~$n=40$ in~\eqref{eq:shift-estimate} each of the operators~$\Op(q)$, $\Op(f)$ and~$R$ has the required bound for~$|r|\le36$, and at most~$n+l+11<60$ derivatives in~$y$ are used. The index~$r$ changes by at most~$11$ in each factor, so products of three factors are bounded for~$|r|\le8$.

For~(ii) the product formula is exact for polynomials in~$\xi$. Since~$\partial_j=i\Op(\xi_j)$, we have~$\mathbf b\cdot\nabla_y+\frac{1}{2}\diver_y\mathbf b=i\Op(\mathbf b\cdot\xi)$ and
\[ b^{jl}\Op(\xi_l)=\Op\Big(b^{jl}\xi_l+\frac{i}{2}\partial_lb^{jl}\Big),\qquad \Op(\xi_j)\Op(g^j)=\Op\Big(\xi_jg^j-\frac{i}{2}\partial_jg^j\Big)\,. \]
In~$M=\Op(\xi_j)b^{jl}\Op(\xi_l)$ the terms of first order in~$\xi$ cancel, because~$b^{jl}$ is symmetric.

For~(iii) note that~$\|u_h\|_{L^2_\tau H^{-1}_y}\le\|{\bf1}_{\lambda\le r}u_h\|_2+\frac{1}{r}\|u_h\|_2$, so~$u_h\to0$ in~$L^2_\tau H^{-1}_y$. An operator of order~$-1$ maps~$H^{-1}_y$ to~$L^2_y$, and~$\|{\bf1}_{\lambda\le r}Y_hu_h\|_2\le r\|Y_hu_h\|_{L^2_\tau H^{-1}_y}$.
\end{proof}

\subsubsection*{Separated frequencies}
A cutoff in~$h\lambda$ or in~$k$ is constant except where~$h\lambda$ is bounded above and below. The next lemma allows us to restrict commutators with such cutoffs to this region, since we may subtract a constant from the cutoff.

\begin{lemma}[Separated supports]\label{lem:separated}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item Let~$\phi,\phi',q_1,\dots,q_m$, $m\le4$, be uniform symbols of orders~$j,j',j_1,\dots,j_m$ with~$|j|+|j'|+\sum|j_i|\le8$, and put~$Q=\Op(q_1)\cdots\Op(q_m)$. Let~$I,I'\subset[0,\infty)$ be intervals with a positive distance, which do not depend on~$\tau$ and~$h$. Suppose that~$\phi$ is supported where~$k\in I$ and~$\phi'$ where~$k\in I'$, or the same with~$h\lambda$ in place of~$k$. Then
\[ \|\lambda^n\Op(\phi)Q\Op(\phi')\lambda^n\|_{L^2_y\to L^2_y}\le Ch^n,\qquad 0\le n\le10\,. \]
\item Let~$Q=\Op(q_1)\cdots\Op(q_m)$, where each symbol is smooth in~$\xi$ or independent of~$y$, and for a fixed~$j$
\begin{equation} \label{eq:growing-symbols}
 |\partial_y^\beta q_i(y,\xi)|\le C_\beta h^{-j-\frac{|\beta|}{2}}\lambda^j\qquad\text{for all }\beta\,.
\end{equation}
Suppose that the supports in~$\xi$ of two of the symbols have a distance of at least~$\frac{c}{h}$, and that one of the symbols is supported in~$h\lambda\le C$. Then~$\|\lambda^nQ\lambda^n\|_{L^2_y\to L^2_y}\le C_nh^n$ for every~$n$. The constants~$C_n$ depend on~$n,j,m,c,C$ and on the constants~$C_\beta$.
\item Let~$q$ be supported in~$h\lambda\le C$ with~$|\partial_y^\beta\partial_\xi^\gamma q|\le C_{\beta\gamma}h^{|\gamma|-j-\frac{|\beta|}{2}}$ for all~$\beta,\gamma$. Let~$\chi\in C_c^\infty(\R^3)$ be equal to one near zero, and let~$\Op(q)_\chi$ be the operator whose integral kernel is the kernel of~$\Op(q)$ times~$\chi(y-y')$. Then~$\|\lambda^n(\Op(q)_\chi-\Op(q))\lambda^n\|_{L^2_y\to L^2_y}\le C_nh^n$ for every~$n$. The derivatives of~$\Op(q)_\chi-\Op(q)$ in~$\tau$ satisfy the same if those of~$q$ satisfy the same bounds as~$q$, because the cutoff commutes with~$\partial_\tau$.
\end{enumerate}
\end{lemma}

In~(ii) one of the symbols can be the indicator function of a set of frequencies.

\begin{proof}
\emph{Large shifts.} The kernel of a product~$\Op(q_1)\cdots\Op(q_m)$ is an integral over shifts~$z_1,\dots,z_m$ with~$\sum z_i=\xi-\xi'$, where~$q_i$ is evaluated at a frequency~$\xi_i$ which differs from~$\xi$ and from~$\xi'$ by at most~$\sum|z_i|$. If two of the symbols have supports at a distance~$Z$ in~$\xi$, only shifts with~$\sum|z_i|\ge Z$ contribute.

\emph{(ii)} Here~$|z_i|=\max_l|z_l|\ge\frac{c}{mh}$ for some~$i$. One of the frequencies~$\xi_l$ satisfies~$\lambda(\xi_l)\le\frac{C}{h}$. Hence~$\lambda$ is at most~$C|z_i|$ at all frequencies which occur, including~$\xi$ and~$\xi'$. With~$n'$ derivatives in~$y$ in the factor with the largest shift and with a fixed number of them in the others, the integrand of the kernel of~$\lambda^nQ\lambda^n$ is at most
\[ C_{n'}h^{-C'-\frac{n'}{2}}\,\av{z_i}^{2n+C'-n'}\prod_{l\ne i}\av{z_l}^{-4}\,, \]
where~$C'$ depends on~$j$ and~$m$, but not on~$n,n'$. By Young's inequality the norm is at most~$C_{n'}h^{-C'-\frac{n'}{2}}h^{n'-2n-C'-3}$, and~$n'$ is arbitrary.

\emph{(i)} After taking adjoints we may assume~$\sup I<\inf I'$. Since~$\lambda$ and~$\lambda_b$ are comparable, there are constants~$0<c_1<C_1$ with
\[ h\lambda\le\frac{C_1}{4}\text{ on }\supp\phi,\qquad h\lambda\ge4c_1\text{ on }\supp\phi'\,. \]
Let~$1=\chi_-+\chi_0+\chi_+$ be a smooth partition into functions of~$h\lambda$ with supports in~$h\lambda\le2c_1$, in~$c_1\le h\lambda\le C_1$ and in~$h\lambda\ge\frac{C_1}{2}$. Then~$\phi\chi_+=0$, $\phi'\chi_-=0$ and
\[ \Op(\phi)Q\Op(\phi')=\Op(\phi\chi_-)Q\Op(\phi')+\Op(\phi\chi_0)Q\Op(\phi'\chi_+)+\Op(\phi\chi_0)Q\Op(\phi'\chi_0)\,. \]
In the first two terms the values of~$\lambda$ on the supports of the outer symbols differ by a factor of two. If~$\xi_1,\xi_2$ are the corresponding frequencies and~$\lambda(\xi_1)\le\frac{1}{2}\lambda(\xi_2)$, then~$\sum|z_i|\ge\frac{1}{2}\lambda(\xi_2)\ge\frac{c}{h}$, and the values of~$\lambda$ at all other frequencies are at most~$3\sum|z_i|$. The factors~$\lambda^n$ on both sides, $h^{-n}$ and the powers~$\lambda^{|j|},\lambda^{|j'|},\lambda^{|j_i|}$ from the symbols are therefore together at most~$C\prod\av{z_i}^{3n+8}$. This is integrable against the densities, which decrease like~$\av{z_i}^{-60}$, since~$3n+8+4\le42$.

In the third term take a function~$\widetilde\chi_0$ of~$h\lambda$ which is one on~$[\frac{c_1}{2},2C_1]$ and vanishes outside~$[\frac{c_1}{4},4C_1]$. We may replace~$q_i$ by~$q_i\widetilde\chi_0$ and the outer factors~$\lambda^n$ by~$\lambda^n\widetilde\chi_0$, because the differences are again products in which the values of~$\lambda$ on the supports of two symbols differ by a factor of two. All symbols are now supported where~$\lambda$ is comparable to~$\frac{1}{h}$. A symbol of order~$j_i$ is at most~$Ch^{-|j_i|}$ there, and a derivative in~$\xi$ gains a factor~$h$. We apply~\eqref{eq:weyl-expansion} to the products from left to right with constant order functions, keeping the terms of total order less than~$l=3n+8$. All these terms contain derivatives of~$\phi\chi_0$ and of~$\phi'\chi_0$ at the same point and vanish, since~$I$ and~$I'$ are disjoint. The remainders have norm at most~$Ch^{l-8}$ on~$L^2_y$, the outer factors at most~$Ch^{-n}$ each, and~$l-8-2n=n$. At most~$l+4\le42$ derivatives in~$y$ fall on one symbol.

\emph{(iii)} Multiplication of the kernel by~$\chi(y-y')$ replaces~$q$ by its convolution in~$\xi$ with~$K=(2\pi)^{-\frac{3}{2}}\widehat\chi$. We have~$\int K=\chi(0)=1$, and the moments of~$K$ of positive order vanish, because the derivatives of~$\chi$ vanish at zero. By Taylor's formula of order~$l$ the symbol~$\widetilde q$ of~$\Op(q)_\chi-\Op(q)$ satisfies
\[ |\partial_y^\beta\widetilde q(y,\xi)|\le C\int|K(\eta)||\eta|^l\sup_{0\le t\le1,\,|\gamma|=l}|\partial_y^\beta\partial_\xi^\gamma q(y,\xi-t\eta)|\,d\eta\le Ch^{l-j-\frac{|\beta|}{2}}(1+h\lambda)^{-2n}\,. \]
Here we used that~$(1+h\lambda(\xi))^{2n}\le C\av{\eta}^{2n}$ if~$h\lambda(\xi-t\eta)\le C$. By Lemma~\ref{lem:weyl-shift}(ii) with~$3n+4$ derivatives in~$y$ we have~$\|\Op(\widetilde q)\|_{n+4,E}\le C$ for~$E=h^{l-j-\frac{3n+4}{2}}(1+h\lambda)^{-2n}$. Since~$E(\xi)\lambda(\xi)^n\lambda(\xi')^n\le Ch^{l-j-\frac{3n+4}{2}-2n}\av{\xi-\xi'}^n$, \eqref{eq:shift-estimate} gives the assertion if~$l$ is large.
\end{proof}

\subsubsection*{Symbols with narrow supports}
In the scaled variable~$\zeta=h\xi$ write~$\Op_h(m)=\Op\big(m(y,h\xi)\big)$. On these symbols~$\{m,f\}$ in~$(y,\xi)$ is~$h$ times the bracket in~$(y,\zeta)$. In Section~\ref{sec:transport} the symbols vary on intervals of~$k$ so short that their derivatives are only bounded by a small negative power of~$h$.

\begin{lemma}[Narrow symbols]\label{lem:narrow-calculus}
Let~$A,A'\ge0$ and let~$m(y,\zeta)$ be a symbol with~$|\partial_y^\beta\partial_\zeta^\gamma m|\le A$ for~$|\beta|+|\gamma|\le30$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0.35em]
\item We have
\begin{equation} \label{eq:gap-norm}
 \|\Op_h(m)\|_{L^2_y\to L^2_y}\le\sup_{y,\zeta}\|m(y,\zeta)\|+ChA\,,
\end{equation}
and~$\langle\Op_h(m)u,u\rangle\ge-ChA\|u\|_{L^2_y}^2$ if~$m=m^*\ge0$.
\item If~$f(y,\zeta)$ satisfies the same bounds with~$A'$, then for~$l=1,2,3$
\begin{equation} \label{eq:narrow-product}
 \Big\|\Op_h(m)\Op_h(f)-\sum_{j<l}\Op(m\#_jf)\Big\|_{L^2_y\to L^2_y}\le Ch^lAA'\,,
\end{equation}
where~$m\#_jf$ is computed in~$(y,\xi)$, and the same holds for~$\Op_h(f)\Op_h(m)$. The sum is~$\Op_h(mf)$ for~$l=1$ and~$\Op_h(mf)+\frac{1}{2i}\Op(\{m,f\})$ for~$l=2$.
\item Let~$K\ge1$, let~$m$ be supported in~$h\lambda\le K$, and let~$f(y,\xi)$ be a symbol with
\[ |\partial_y^\beta\partial_\xi^\gamma f|\le A'(1+h\lambda)^2h^{|\gamma|}\qquad\text{for }|\beta|\le30,\ |\gamma|\le3\,. \]
Then the assertions of~\textup{(ii)} hold for~$\Op_h(m)\Op(f)$ and~$\Op(f)\Op_h(m)$ with~$CK^2h^lAA'$ in place of~$Ch^lAA'$. If~$m$ vanishes for~$h\lambda\le c$, it suffices to assume the bound~$A'(1+h\lambda)^2\lambda^{-|\gamma|}$ for the derivatives of~$f$.
\end{enumerate}
\end{lemma}

In Section~\ref{sec:transport} we have~$A=C_ph^{-\frac{1}{100}}$ and~$K=C_p|\log h|$, so the errors after the product and after the bracket are~$O_p(h^{1-\frac{1}{50}})$ and~$O_p(h^{2-\frac{1}{50}})$ if~$A'$ is of the same size in~(ii) or bounded in~(iii). The last class in~(iii) contains~$\mathbf b\cdot\zeta$, the matrix~$\mathsf A(\theta,k)$ of~\eqref{eq:hill} with~$\frac{1}{k}$ cut off near zero, the uniform symbols of order zero, and symbols in~$(y,\zeta)$ which are constant for large~$|\zeta|$.

\begin{proof}
\emph{(ii), (iii)} We use Lemma~\ref{lem:weyl-shift}(iii) with~$n=4$. In~(ii) the order functions are the constants~$Ah^i$ and~$A'h^i$. In~(iii) we have~$1\le CK^2(1+h\lambda)^{-2}$ on the support of~$m$, and we take~$E_i=CAK^2h^i(1+h\lambda)^{-2}$ and~$F_i=A'(1+h\lambda)^2h^i$. If~$m=0$ for~$h\lambda\le c$, then with
\[ E_i=CAK^2h^i\Big(\frac{\lambda}{\lambda_h}\Big)^3(1+h\lambda)^{-2},\qquad F_i=A'(1+h\lambda)^2\lambda^{-i} \]
we have~$E_iF_{l-i}\le CK^2AA'h^i\lambda_h^{i-l}\le CK^2h^lAA'$. The exponents of these order functions are at most eight and five, so fewer than~$30$ derivatives are used.

\emph{(i)} We compare~$\Op_h(m)$ with an average of~$m$ over Gaussian wave packets. For~$(y_0,\zeta_0)\in\R^6$ let
\[ g_{y_0,\zeta_0}(y)=(\pi h)^{-\frac{3}{4}}e^{\frac{i}{h}\zeta_0\cdot(y-y_0)-\frac{1}{2h}|y-y_0|^2},\qquad \widehat g_{y_0,\zeta_0}(\xi)=\Big(\frac{h}{\pi}\Big)^{\frac{3}{4}}e^{-iy_0\cdot\xi-\frac{1}{2h}|h\xi-\zeta_0|^2}\,, \]
and define the operator~$\mathcal G_m$ by
\[ \langle\mathcal G_mu,v\rangle=(2\pi h)^{-3}\int_{\R^6}\big\langle m(y_0,\zeta_0)\langle u,g_{y_0,\zeta_0}\rangle,\langle v,g_{y_0,\zeta_0}\rangle\big\rangle\,dy_0\,d\zeta_0\,. \]
Integration in~$y_0$ and the identity~$|h\xi-\zeta_0|^2+|h\xi'-\zeta_0|^2=2|\bar\zeta-\zeta_0|^2+\frac{h^2}{2}|\xi-\xi'|^2$ with~$\bar\zeta=\frac{h(\xi+\xi')}{2}$ give the kernel of~$\mathcal G_m$ in Fourier variables. At the shift~$z=\xi-\xi'$ it is
\[ e^{-\frac{h|z|^2}{4}}\int_{\R^3}(\pi h)^{-\frac{3}{2}}e^{-\frac{|\bar\zeta-\zeta_0|^2}{h}}\,\widehat m(z,\zeta_0)\,d\zeta_0\,, \]
with the point mass~$m_\infty$ at~$z=0$ treated in the same way. For~$m=1$ this shows~$\mathcal G_1=1$. Hence~$\|\mathcal G_m\|\le\sup\|m\|$ by the Cauchy--Schwarz inequality, and~$\mathcal G_m\ge0$ if~$m\ge0$. The kernel of~$\Op_h(m)$ is~$\widehat m(z,\bar\zeta)$ by~\eqref{eq:weyl-kernel}. The Gaussian in~$\zeta_0$ has mass one, mean~$\bar\zeta$ and variance of size~$h$, so Taylor's formula of second order bounds the difference of the two kernels by
\[ Ch\Big(|z|^2\sup_\zeta|\widehat m(z,\zeta)|+\sup_\zeta|\partial_\zeta^2\widehat m(z,\zeta)|\Big)\le ChA\av{z}^{-4}\,, \]
where we used six derivatives in~$y$. By Young's inequality~$\|\Op_h(m)-\mathcal G_m\|\le ChA$, and~(i) follows.
\end{proof}

\subsection{Defect measures}\label{sec:defect}

Defect measures~\cite{Gerard,Tartar} record where the squared norm of a sequence goes in position and frequency. We need them on a space with two frequency variables, compactified at infinity. Let
\[ \mathcal K=\T^2\times\overline{\mathbb B}\times S^2\times[0,\infty]\times[0,\infty]\times\R/2\pi\mathbb Z\,, \]
where~$\overline{\mathbb B}\subset\R^3$ is a closed ball. The points of~$\mathcal K$ are~$(\Theta,y,\widehat\xi,k,\hat k,\theta)$, and~$[0,\infty]$ carries the smooth structure of~$[0,1]$ by the coordinate~$\frac{x}{1+x}$. A test function~$\phi$ is a smooth function on~$\T^2\times\R^3\times S^2\times[0,\infty]^2\times\R/2\pi\mathbb Z$ which is independent of~$y$ for large~$|y|$. Given~$h_0>0$ and a starting angle~$\Theta_0\in\T^2$ we put~$h=h_0e^{-\delta\tau}$ and evaluate it at
\begin{equation} \label{eq:evaluated-test}
 \Theta=\frac{\Omega \tau}{\eps}+\Theta_0,\quad \widehat\xi=\frac{\xi}{|\xi|},\quad k=h\lambda_b,\quad \hat k=\frac{a_pk}{|\log h|},\quad \theta=\frac{1}{\delta h}\,,
\end{equation}
multiply by a fixed cutoff~$\chi(\xi)$ which vanishes for~$|\xi|\le1$ and is one for~$|\xi|\ge2$, and denote the resulting symbol by~$\phi_h$.

\begin{lemma}[Defect measures]\label{lem:defect-measure}
Let~$h_0\to0$ along a sequence, let the starting angles~$\Theta_0\in\T^2$ depend on~$h_0$ in any way, and let~$w_h$ be a bounded sequence in~$L^2(d\tau\,dy;\mathbb C^l)$, supported in~$\tau>0$. Suppose that~$w_h$ vanishes at bounded frequencies and that~$\|w_h\|_2\to0$ on the complement of every neighborhood of~$\overline{\mathbb B}$. Then there are a subsequence and a matrix~$\Sigma=(\Sigma_{ij})$ of finite complex measures on~$\mathcal K$ with
\begin{equation} \label{eq:defect-measure}
 \langle\Op(\phi_h)w_h,w_h\rangle\longrightarrow\int_{\mathcal K}\operatorname{tr}(\phi\,d\Sigma)
\end{equation}
for all test functions~$\phi$ with values in the~$l\times l$ matrices. The values of~$\Sigma$ on Borel sets are nonnegative Hermitian matrices, $\operatorname{tr}\Sigma(\mathcal K)=\lim\|w_h\|_2^2$, and~$\Sigma$ is supported on~$\{\hat k=0\}\cup\{k=\infty\}$.
\end{lemma}

For~$l=1$ we write~$\mu$ for~$\Sigma$. Since~$\Sigma$ has a density with respect to~$\operatorname{tr}\Sigma$ with values in the nonnegative Hermitian matrices, $\int\operatorname{tr}(\phi\,d\Sigma)\ge0$ for every continuous~$\phi$ with values in these matrices. For test functions which do not depend on~$\theta$ we use the same letters for the image of~$\Sigma$ under the projection which forgets~$\theta$.

\begin{proof}
The fields~$k\partial_k$ and~$\hat k\partial_{\hat k}$ are smooth on~$[0,\infty]$, and~$\xi$ enters~\eqref{eq:evaluated-test} only through~$\frac{\xi}{|\xi|}$ and~$\lambda_b$. Hence~$\phi_h$ is a uniform symbol of order zero, with constants bounded by a norm of~$\phi$ in some~$C^n$. In particular, for all~$\phi$ which do not depend on~$y$ outside a given ball,
\begin{equation} \label{eq:test-bound}
 |\langle\Op(\phi_h)w_h,w_h\rangle|\le C\|\phi\|_{C^n}\|w_h\|_2^2\,.
\end{equation}

\emph{Scalar sequences.} First let~$l=1$. By~\eqref{eq:test-bound} there is a subsequence along which the left side of~\eqref{eq:defect-measure} converges for a countable set of test functions, and hence for all, if for every integer~$r$ the set contains a subset, dense in~$C^n$, of the test functions which do not depend on~$y$ for~$|y|\ge r$. We denote the limit by~$L(\phi)$. For~$\phi=1$ we have~$L(1)=\lim\|w_h\|_2^2$, because~$1-\chi$ has compact support in~$\xi$. Let~$\phi\ge0$ and~$t>0$. The function~$g=(\phi+t)^{\frac{1}{2}}$ is a real test function, so~$\Op(g_h)$ is self-adjoint, and
\[ \|\Op(g_h)w_h\|_2^2=\langle\Op(\phi_h+t\chi)w_h,w_h\rangle+o(1) \]
by~\eqref{eq:weyl}. Here~$g_h^2$ differs from~$\phi_h+t\chi$ by a symbol with compact support in~$\xi$, and the errors of order~$-1$ tend to zero by Corollary~\ref{cor:weyl-rules}(iii). Thus~$L(\phi)+tL(1)\ge0$ for all~$t>0$, and~$L(\phi)\ge0$. Applied to~$\sup|\phi|\pm\phi$ this gives~$|L(\phi)|\le L(1)\sup|\phi|$ for real~$\phi$. The test functions are dense in the continuous functions on the compact space in which~$\R^3$ is replaced by~$\R^3\cup\{\infty\}$, so~$L$ is given by a nonnegative measure~$\mu$ of mass~$L(1)$ on this space.

If~$\phi$ vanishes for~$y$ in a neighborhood of~$\overline{\mathbb B}$, take a cutoff~$\chi_1(y)$ equal to one near~$\overline{\mathbb B}$ with~$\chi_1\phi=0$. Then~$\Op(\phi_h)w_h=\Op(\phi_h)\chi_1w_h+o(1)$, and~$\Op(\phi_h)\chi_1$ has order~$-1$. So~$L(\phi)=0$, and~$\mu$ is supported on~$\mathcal K$. If~$\phi$ is supported where~$\hat k\ge c$ and~$k\le C$ with~$c>0$, then~$\phi_h=0$ for small~$h_0$, since~$\hat k\le\frac{a_pC}{|\log h|}$ for~$k\le C$. This gives the last assertion on the support.

\emph{Vector sequences.} By polarization there is a common subsequence along which~$\langle\Op(\phi_h)w_{h,j},w_{h,i}\rangle$ converges for all scalar~$\phi$ and all~$i,j$, and the limits are given by complex measures~$\Sigma_{ji}$. For~$v\in\mathbb C^l$ the measure~$\sum_{i,j}\overline{v_j}\,\Sigma_{ji}\,v_i$ is the measure~$\mu\ge0$ of the scalar sequence~$v^*w_h$. Hence the values of~$\Sigma$ are nonnegative Hermitian matrices. Summation over the entries of a matrix~$\phi$ gives~\eqref{eq:defect-measure}.
\end{proof}

\section{Catalog of symbols}\label{sec:notation}

The tables list the symbols which occur in several sections, with the place of their definition. Table~\ref{tab:constants} contains the constants and the order in which they are chosen. Some letters have another meaning inside a single section or proof, which is stated there.

\begingroup
\small
\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}
\newcommand{\symbolwidth}{0.97\textwidth}
\newcommand{\symbolline}{\nointerlineskip\hbox to\textwidth{\hfil\vrule width\symbolwidth height0.4pt depth0pt\hfil}\nobreak}
\newcommand{\symbolcell}[2]{\parbox[t]{#1\textwidth}{\strut#2\strut}}
\newcommand{\symbolrow}[4]{\nointerlineskip\hbox to\textwidth{\hfil\hbox to\symbolwidth{\symbolcell{0.17}{#1}\hfil\symbolcell{0.55}{#2}\hfil\symbolcell{0.21}{\raggedright#3}}\hfil}#4\vskip1.6pt\relax}
\newcommand{\symbolhead}[1]{\nointerlineskip\hbox to\textwidth{\hfil\hbox to\symbolwidth{\strut\emph{#1}\hfil}\hfil}\nobreak\symbolline\vskip1.6pt\relax}
\newcommand{\symbolend}{\symbolline\vskip10pt plus2pt\relax}
\par\vskip4pt
\symbolhead{Equation, time and phase}
\symbolrow{$p$, $\alpha$, $\ell$}{The odd power; $\alpha=\frac{2}{p-1}$; $\ell=1+2\alpha$}{Sect.~\ref{sec:intro}, Sect.~\ref{sec:phase-equation}}{\nobreak}
\symbolrow{$\Box$, $[f,g]$}{$\partial_t^2-\Delta_x$; $f_tg_t-\nabla_xf\cdot\nabla_xg$}{Sect.~\ref{sec:phase-equation}}{\nobreak}
\symbolrow{$t$, $y$, $\hat t$}{From Section~\ref{sec:results} on, $t>0$ is the time to the vertex, the former~$-t$; $y=\frac{x}{t}$; $\hat t=-\log t$}{Sect.~\ref{sec:phase-equation}}{}
\symbolrow{$\tau$, $\psi$}{The slow time and its graph, $\hat t=\tau+\psi(\tau,y)$}{\eqref{eq:phase-graph}}{}
\symbolrow{$m$, $\delta$}{$m=\sqrt{[\tau,\tau]}$; the rate~$\delta$ in~$h=h_0e^{-\delta\tau}$}{Sect.~\ref{sec:phase-equation}}{}
\symbolrow{$h$, $h_0$, $\overline h$}{The small parameter~$h=h_0e^{-\delta\tau}$; its value at~$\tau=0$; the upper bound for~$h_0$}{Sect.~\ref{sec:phase-equation}, Prop.~\ref{prop:approx-wave}}{}
\symbolrow{$\theta$, $A$, $P$}{The phase, $\frac{d\theta}{d\tau}=\frac{1}{h}$; the amplitude~$(\frac{m}{h})^\alpha$; the periodic solution of~$P''+P^p=0$}{Sect.~\ref{sec:phase-equation}}{}
\symbolrow{$\mathcal B_\delta(\psi)$}{The phase operator; $\mathcal B_\delta(\psi)=0$ is the phase equation}{\eqref{eq:phase-equation}}{}
\symbolrow{$\psi_\delta$, $\psi_h$}{The exact phase; the corrected phase of the approximate wave}{Thm.~\ref{prop:phase-geometry}, Prop.~\ref{prop:approx-wave}}{\nobreak}
\symbolrow{$u_{\rm app}=AV$}{The approximate wave, with~$V=P+O(h^2)$}{Prop.~\ref{prop:approx-wave}}{\nobreak}
\symbolend

\symbolhead{Geometry of the phase}
\symbolrow{$\eps$, $L$, $L_0$}{The wavelength of the angular waves, fixed by~$p$; $L=\eps^2L_0$}{\eqref{eq:scale}}{\nobreak}
\symbolrow{$\kappa$, $\kappa_+$}{The radial variable near the cone, zero on the cone and increasing inward; $\kappa_+=\eps^{-\frac{1}{32}}$}{\eqref{eq:graph}, \eqref{eq:scale}}{\nobreak}
\symbolrow{$\omega$, $S_J$}{The angular variable, on the sphere of radius~$J=\sinh\frac{1}{2\eps}$}{Sect.~\ref{sec:phase-equation}}{}
\symbolrow{$G$, $R$}{The graph near the cone, $-\log(t+|x|)=\tau+\alpha G$; its slope~$R=2G_\kappa$}{\eqref{eq:graph}}{}
\symbolrow{$\rho$, $g$}{The hyperbolic radius, $|y|=\tanh\rho$; the graph inside the cone, $g=\psi+\log\cosh\rho$}{Sect.~\ref{sec:phase-equation}}{}
\symbolrow{$g_b,v_b,G_b,R_b$}{The radial solution, $v_b=g_b'$; the functions~$G,R$ which belong to it}{Sect.~\ref{sec:radial}}{}
\symbolrow{$\Theta$, $\Omega$}{The two angles~$\Theta=\frac{\Omega\tau}{\eps}\in\T^2$; $\Omega=\frac{(1,\sqrt2)}{10N}$}{Thm.~\ref{prop:phase-geometry}}{}
\symbolrow{$\partial_\Omega$, $\mathcal K$}{$\eps\partial_\tau$; the part~$\frac{\Lambda}{10N}\partial_\Theta$ of~$\eps\nabla_\omega$}{Sect.~\ref{sec:angular}}{}
\symbolrow{$\Lambda$, $N$}{The size of the wave vectors; the number of waves in each arithmetic progression}{Sect.~\ref{sec:angular}}{}
\symbolrow{$n_i,\eta_i,\lambda_i$}{The temporal, angular and radial frequencies of the~$i$th wave}{Sect.~\ref{sec:angular}}{}
\symbolrow{$\mathcal N_B(R)$, $\Gamma$}{The normal coefficient on~$\kappa=B$; $\mathcal N=-\eps^2\Gamma+O(\eps^3)$}{\eqref{eq:tilt}, \eqref{eq:Gamma}}{}
\symbolrow{$\hat W$, $\Upsilon_b$}{$1-|\nabla g|^2=\alpha\kappa\hat W$; the coefficient of~$R_\kappa$ for the radial solution}{\eqref{eq:W-hat}, Sect.~\ref{sec:radial}}{\nobreak}
\symbolrow{$\mathcal O$}{The part of~$S_J$ between the wave packets}{Thm.~\ref{prop:phase-geometry}}{\nobreak}
\symbolend

\symbolhead{Linearized equation and transport}
\symbolrow{$\mathcal D$, $\mathbf b$, $b^{ij}$}{$\mathcal D=\partial_\tau+\mathbf b\cdot\nabla_y$; the coefficients of the wave operator in~$(\tau,y)$}{\eqref{eq:metric}}{\nobreak}
\symbolrow{$D$, $M$}{$\mathcal D+\frac{1}{2}\diver_y\mathbf b$; $-\partial_i(b^{ij}\partial_j)$}{\eqref{eq:metric}}{\nobreak}
\symbolrow{$\mathcal L$, $\mathcal L_c^*$, $q$}{The linearized operator; its adjoint with the shift~$c$; the correction}{\eqref{eq:remainder}, \eqref{eq:adjoint}}{}
\symbolrow{$c_\delta$, $c_*$}{$1-\alpha-\alpha\delta$; $c_\delta+100\delta$}{\eqref{eq:metric}, Thm.~\ref{prop:scalar}}{}
\symbolrow{$\mathcal V$, $\mathsf A$}{The potential~$pP^{p-1}(\theta)$; the matrix of Hill's equation}{\eqref{eq:adjoint}, \eqref{eq:hill}}{}
\symbolrow{$k_j$, $w_j$, $a_p$}{The intervals~$|k-k_j|\le4w_j$ lie in instability intervals; the half-width of the strip on which~$\mathcal V$ is holomorphic}{Thm.~\ref{prop:gaps}}{}
\symbolrow{$\xi$, $\lambda$, $\lambda_h$}{The Fourier variable dual to~$y$; $(1+|\xi|^2)^{\frac{1}{2}}$; $\lambda+h^{-1}$}{Thm.~\ref{prop:scalar}, Thm.~\ref{prop:regular}}{}
\symbolrow{$\lambda_b$, $k$, $\hat k$}{$(1+b^{ij}\xi_i\xi_j)^{\frac{1}{2}}$; the frequency~$k=h\lambda_b$ in Hill's equation; $\hat k=\frac{a_pk}{|\log h|}$}{\eqref{eq:lambda-b}}{}
\symbolrow{$\zeta$, $\{f,g\}$}{The covector dual to~$y$ which stands for~$h\xi$; the Poisson bracket in~$(y,\zeta)$}{Sect.~\ref{sec:rays}}{}
\symbolrow{$v$, $Z_v$, $\mathfrak e$}{The control, $\dot\tau=-v$; the field of the trajectories; the expansion rate}{Sect.~\ref{sec:rays}}{}
\symbolrow{$\mu$}{The defect measure}{Sect.~\ref{sec:low-signs}}{\nobreak}
\symbolrow{$\Op(\phi)$, $\Op_h(\phi)$}{The Weyl quantization in~$y$; $\Op(\phi(\cdot,h\xi))$}{App.~\ref{sec:weyl}, Sect.~\ref{sec:growing}}{\nobreak}
\symbolend

\symbolhead{Exact solution, norms and conventions}
\symbolrow{$\mathbb B_0,\mathbb B_1,\mathbb B_2$}{Balls of points~$y$ which contain the closed unit ball}{Thm.~\ref{prop:regular}}{\nobreak}
\symbolrow{$K_i$, $A_i$, $\tau_*$}{The frequencies and the starting times of the levels; the initial time}{\eqref{eq:levels}}{\nobreak}
\symbolrow{$\mathcal W_s$, $f$}{The weight in time and frequency; the limit of its exponents}{\eqref{eq:weights}, \eqref{eq:levels}}{}
\symbolrow{$\mathcal X$, $\mathcal S_n$}{The space of sources; the class of functions with~$h^{-B}v\in L^2H^n$ for all~$B$}{\eqref{eq:source}}{}
\symbolrow{$\|\cdot\|_2$}{The norm of~$L^2(d\tau\,dy)$}{Thm.~\ref{prop:scalar}}{}
\symbolrow{$\av{\cdot}_\Theta$, $\av{\cdot}_\theta$}{The mean over~$\T^2$; the mean over a period of~$\theta$}{Sect.~\ref{sec:angular}, Thm.~\ref{prop:gaps}}{}
\symbolrow{$O(\eps^\infty)$}{At most~$C_j\eps^j$ for every~$j$}{Sect.~\ref{sec:waves}}{\nobreak}
\symbolrow{$C$, $c$}{Positive constants which may change from line to line}{Sect.~\ref{sec:results}}{\nobreak}
\symbolend

\endgroup

\end{document}